\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[margin=1.1in]{geometry}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{deep}{HTML}{183D62}
\definecolor{cold}{HTML}{086962}
\definecolor{hot}{HTML}{A04224}
\numberwithin{equation}{section}
\usepackage[hidelinks]{hyperref}
\usepackage[figure]{hypcap}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareTextFontCommand{\parahead}{\normalfont\bfseries\itshape}
\newcommand{\R}{\mathbb R}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\cM}{\mathcal M}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cJ}{\mathcal J}
\newcommand{\Tr}{\mathcal T}
\newcommand{\eps}{\epsilon}
\newcommand{\p}{\partial}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Ran}{\operatorname{Ran}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\pair}[2]{\left\langle #1,#2\right\rangle}
\newcommand{\vct}[1]{\mathbf{#1}}
\title[Dynamics near the mass-critical ground state]{Dynamics near the ground state for the 
two-dimensional mass-critical nonlinear 
Schr\"odinger equation}
\author[G. Chen]{Gong Chen}
\address{School of Mathematics, Georgia Institute of Technology, Atlanta, GA 30332, USA}
\email{gc@math.gatech.edu}
\thanks{The author was partially supported by NSF Grants DMS-2350301 and CAREER-DMS-2540992,
by the Simons Foundation MP-TSM-00002258, and by the AMS Stefan Bergman Fellowship.}
\date{}
\hypersetup{pdfauthor={Gong Chen},pdftitle={Dynamics near the ground state for the two-dimensional mass-critical nonlinear Schrodinger equation},pdfsubject={Classification, blow-up time and scattering near a solitary wave},bookmarksnumbered=true,bookmarksdepth=3}
\begin{document}
\begin{abstract}
We classify the forward dynamics of the two-dimensional focusing
cubic nonlinear Schr\"odinger equation in a weighted Sobolev neighborhood
of its ground state $Q$, without any symmetry assumption.
The data giving rise to forward global solutions with nonvanishing
local mass form a locally invariant $C^1$ manifold $\mathcal M$ of
codimension two. Each such solution decomposes as $t\to\infty$ into
a modulated soliton whose scale tends to a positive limit and a
remainder that scatters.

The same manifold determines the transition from scattering to log-log
blow-up near a minimal-mass blow-up solution. For each $T>0$,
multiplication by $e^{-i|x|^2/(4T)}$ maps $\mathcal M$ onto the set
of data near $e^{-i|x|^2/(4T)}Q$ for which blow-up occurs at the
conformal rate at time $T$. As $T$ varies, these manifolds locally
foliate a $C^1$ hypersurface separating the two regimes.

On the hypersurface the excess mass over that of $Q$ equals the mass
radiated by the corresponding solution on $\mathcal M$. At each fixed
mass slightly above that of $Q$, we construct a circle of data by varying
only the phase of a perturbation. The circle crosses the hypersurface
transversely at exactly four points, with scattering and log-log
blow-up alternating on the four arcs.

We also determine how the blow-up time and the scattering size
vary across the hypersurface. Let $u_s$ be a family of solutions
with forward lifespans $T(s)$. Suppose $u_0$ blows up at the conformal
rate and the $C^1$ curve $s\mapsto u_s(0)$ crosses the hypersurface
transversely at $s=0$, with log-log blow-up for $s>0$. As $s\downarrow0$,
\[
 \frac{T(0)-T(s)}{\sqrt{s}}\longrightarrow A_+,\qquad
 \sqrt{s}\int_0^\infty\|u_{-s}(t)\|_{L^4_x}^4\dd t
 \longrightarrow A_-,
\]
where $A_\pm>0$ depend on the parametrization. Their product depends
only on the solution at the crossing. In fact,
\[
 A_+A_-=2\pi\Big(\lim_{t\uparrow T(0)}(T(0)-t)\|\nabla u_0(t)\|_{L^2_x}\Big)^2 .
\]
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\setcounter{secnumdepth}{3}
\vspace*{-2\baselineskip}
\begingroup
\makeatletter
\def\l@section{\@tocline{1}{0pt}{3pc}{}{\advance\rightskip by 3pc}}
\makeatother
\tableofcontents
\endgroup
\vspace*{-2.5\baselineskip}
\addtolength{\abovedisplayskip}{0pt minus 1.6pt}
\addtolength{\belowdisplayskip}{0pt minus 1.6pt}
\addtolength{\belowdisplayshortskip}{0pt minus .6pt}

\section{Introduction}
\begingroup
\addtolength{\abovedisplayskip}{-0.25pt}
\addtolength{\belowdisplayskip}{-0.25pt}

We consider the focusing cubic nonlinear Schr\"odinger equation
in two space dimensions,
\begin{equation}\label{nls}
 i\p_t u+\Delta u+|u|^2u=0,\qquad
 (t,x)\in\R\times\R^2,\qquad u(0,x)=f(x).
\end{equation}
The scaling $u(t,x)\mapsto\lambda u(\lambda^2t,\lambda x)$, $\lambda>0$,
preserves \eqref{nls} and the mass $\|u(t)\|_{L^2_x}^2$.
Let $Q$ be the positive radial $H^1(\R^2)$ solution of
\[
                       -\Delta Q+Q-Q^3=0 .
\]
Scaling $e^{it}Q$ by $\lambda=\sqrt\omega$, $\omega>0$, gives
the standing wave $e^{i\omega t}Q_\omega$. Its spatial scale is
$\ell:=\omega^{-1/2}$ and its mass is independent of $\omega$, since
\[
 Q_\omega(x):=\sqrt\omega\,Q(\sqrt\omega x)=\ell^{-1}Q(x/\ell),
 \qquad \|Q_\omega\|_{L^2_x}^2=\|Q\|_{L^2_x}^2=:M .
\]

By Weinstein's sharp Gagliardo--Nirenberg inequality~\cite{Weinstein},
\[
 E(f):=\frac12\|\nabla f\|_{L^2_x}^2-\frac14\|f\|_{L^4_x}^4
 \ge\frac12\|\nabla f\|_{L^2_x}^2
       \left(1-\frac{\|f\|_{L^2_x}^2}{M}\right).
\]
For $f\in H^1_x$ of mass less than $M$, conservation of mass and
energy thus gives a uniform bound on $\|\nabla u(t)\|_{L^2_x}$.
For radial $L^2_x$ data below this mass, Killip, Tao and
Vi\c{s}an~\cite{KTV} proved global existence and scattering in both
time directions. Dodson~\cite[Theorem~1.6]{Dodson} removed the radial assumption.
At mass $M$ the standing wave $e^{it}Q$ fails to scatter.

For masses slightly above $M$, a solution may retain a soliton and
radiate the excess mass. Since all standing waves have mass $M$,
mass conservation alone gives no information on the soliton scale.

Bourgain~\cite[p.~42, (4.16)--(4.17)]{BourgainProblems}
asked whether a manifold of finite codimension near $Q$ gives rise to
solutions of the form $e^{it}Q$ plus a dispersive term. Martel,
Merle, Rapha\"el and Szeftel asked for a classification of the dynamics
near $Q$, see \cite[Section~2.7, question~3]{MMRS}.

We classify the forward dynamics in a weighted Sobolev neighborhood
of $Q$ without any symmetry assumption. The data for which the
solution retains a soliton of positive limiting scale form a $C^1$
manifold $\cM$ of codimension two. Two independent directions transverse
to $\cM$ at $Q$ correspond to changes in the quadratic phase and
the amplitude of $Q$.

\subsection{From the standing wave to minimal-mass blow-up}\label{intro:amplitude}
Even at mass $M$, an arbitrarily small change in the phase of $Q$
can lead to scattering or to finite-time blow-up.
For $b\in\R$ we introduce the quadratic phase
\[
 \varphi_b(x):=-\frac b4|x|^2,\qquad
 \mathcal L_b f(x):=e^{i\varphi_b(x)}f(x).
\]
We consider solutions $u$ of \eqref{nls} with $u(0)=\rho\mathcal L_bQ$, $\rho>0$.

\parahead{Quadratic phase perturbations.}
We first fix $\rho=1$ and vary $b$. The corresponding solution
$u_b$ has initial mass density $Q^2$ for every $b$, whereas the mass current
\[
 2\Ima(\overline{u_b}\nabla u_b)(0,x)
   =2Q(x)^2\nabla\varphi_b(x)=-b x Q(x)^2
\]
points inward for $b>0$ and outward for $b<0$.

In nonlinear optics $e^{it}Q$ describes a self-trapped beam,
see Chiao, Garmire and Townes~\cite{CGT}. The quadratic phase $\varphi_b$
changes the curvature of the incident wave front at fixed intensity $Q^2$,
see Talanov~\cite{Talanov} and Fibich and Papanicolaou~\cite[Section~2.2]{FP}.

The pseudo-conformal symmetry gives the evolution explicitly.
If $u$ solves \eqref{nls} with datum $f$, the solution with datum
$\mathcal L_b f$ is
\[
 (\mathcal C_b u)(t,x):=\frac{1}{1-bt}
 e^{-\frac{ib|x|^2}{4(1-bt)}}
 u\left(\frac{t}{1-bt},\frac{x}{1-bt}\right)
\]
as long as $1-bt>0$ and $s:=t/(1-bt)$ belongs to the lifespan
of $u$, see Cazenave and Weissler~\cite{CW} and Section~\ref{graphs}.
In particular, $u_b=\mathcal C_b(e^{it}Q)$ satisfies
\[
 |u_b(t,x)|=\frac{1}{1-bt}Q\left(\frac{x}{1-bt}\right),\qquad
 \int_{|x|\le (1-bt)R}|u_b(t,x)|^2\dd x=\int_{|y|\le R}Q(y)^2\dd y .
\]
Thus the radius of a disk centered at the origin and containing
a fixed fraction of the mass is proportional to $1-bt$, see
Figure~\ref{fig:mass-disks}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \foreach \shift/\slope/\colour/\parameter/\what in
    {0/1/cold/{-b_0}/Expansion,5.0/0/deep/{0}/Standing wave,10.0/-1/hot/{b_0}/Concentration}{
  \begin{scope}[shift={(\shift,0)},x=3.42cm,y=.355cm]
   \node at (.5,5.12) {\what, $b=\parameter$};
   \fill[\colour!9] (0,-2)--(1,{-2*(1+\slope)})
       --(1,{2*(1+\slope)})--(0,2)--cycle;
   \fill[\colour!27] (0,-1)--(1,{-1-\slope})
       --(1,{1+\slope})--(0,1)--cycle;
   \foreach \sign in {-1,1}{
    \draw[\colour,thick] (0,\sign)--(1,{\sign*(1+\slope)});
    \draw[\colour,densely dashed] (0,{2*\sign})--(1,{2*\sign*(1+\slope)});
   }
   \draw[thin,black!50] (1,-4.08)--(1,4.08);
   \draw[->,thin] (0,-4.17)--(0,4.38);
   \draw[->,thin] (-.04,0)--(1.12,0) node[right] {$b_0t$};
   \foreach \a in {-2,-1,1,2}{
    \draw[thin] (-.018,\a)--(.018,\a);
   }
   \node[below left] at (0,0) {$0$};
   \node[below] at (1,-4.08) {$1$};
   \ifnum\slope=-1
    \draw[hot,fill=white,line width=.85pt] (1,0) circle[radius=2pt];
   \fi
  \end{scope}
 }
 \node[above left] at (0,1.36) {$\frac{x_1}{R}$};
 \node[left] at (0,.71) {$2$};
 \node[left] at (0,-.71) {$-2$};
\end{tikzpicture}
\caption{The solutions with data $\mathcal L_bQ$ for
$b=-b_0,0,b_0$, where $b_0>0$. The solid
and dashed lines are the traces at $x_2=0$ of the circles
$|x|=(1-bt)R$ and $|x|=2(1-bt)R$, respectively. Each disk
retains its initial mass for $1-bt>0$.}
\label{fig:mass-disks}
\end{figure}

For $b<0$ the mass in each fixed ball tends to zero.
Scattering follows from Section~\ref{sec:local} since
\[
 \int_0^\infty\!\!\int_{\R^2}|u_b|^4\dd x\dd t
 =\|Q\|_{L^4_x}^4\int_0^\infty\frac{\dd t}{(1-bt)^2}
 =\frac{\|Q\|_{L^4_x}^4}{|b|}.
\]
For $b=0$ we recover the standing wave $e^{it}Q$. For $b>0$ the
solution concentrates at the origin at time $1/b$. Indeed,
\[
 (1-bt)^2\|\nabla u_b(t)\|_{L^2_x}^2
   =\|\nabla Q\|_{L^2_x}^2
      +\frac{b^2}{4}(1-bt)^2\|xQ\|_{L^2_x}^2 .
\]
We say that blow-up at a finite time $T$ occurs at the \emph{conformal rate} if
\[
 0<\liminf_{t\uparrow T}(T-t)\|\nabla u(t)\|_{L^2_x}
 \le\limsup_{t\uparrow T}(T-t)\|\nabla u(t)\|_{L^2_x}<\infty .
\]

At mass $M$, any solution that does not scatter forward is, up to
symmetries, a solitary wave or a pseudo-conformal solution blowing up
in finite positive time. Merle~\cite{Merle} classified finite-time
blow-up in $H^1_x$. Dodson~\cite{DodsonQ}
treated the rigidity problem in $L^2_x$, including the case of
global solutions which fail to scatter.

\parahead{Amplitude perturbations.}
We now fix $b>0$ and vary $\rho$ in $u(0)=\rho\mathcal L_bQ$.
For $0<\rho<1$ the solution scatters since $\rho^2M<M$.
For $\rho>1$ it blows up before $1/b$.
To see this, consider the variance
\[
 V(t):=\|xu(t)\|_{L^2_x}^2=\int_{\R^2}|x|^2|u(t,x)|^2\dd x .
\]
Glassey's virial identity~\cite{Glassey} gives $V''(t)=16E(u(0))$.
Differentiating the initial datum gives
$\nabla u(0)=\rho\mathcal L_b(\nabla Q-\frac{ib}{2}xQ)$.
Since $Q$ is real, we obtain
\[
 V'(0)=4\Ima\int_{\R^2}\overline{u(0)}\,x\cdot\nabla u(0)\dd x=-2bV(0),\qquad
 E(u(0))=E(\rho Q)+\frac{b^2}{8}V(0).
\]
The ground state is a critical point of $E+\tfrac12\|\cdot\|_{L^2_x}^2$.
Differentiating along $\lambda Q(\lambda x)$ at $\lambda=1$ gives
$2E(Q)=0$. Testing the equation for $Q$ against $Q$ then yields
\begin{equation}\label{ground-identities}
 \|\nabla Q\|_{L^2_x}^2=\tfrac12\|Q\|_{L^4_x}^4=M .
\end{equation}
Hence $E(\rho Q)=\frac12\rho^2(1-\rho^2)\|\nabla Q\|_{L^2_x}^2$.
Integrating the virial identity twice gives, for any $b\in\R$ and
any $t$ in the lifespan,
\begin{equation}\label{variance}
 V(t)=(1-bt)^2V(0)+4t^2\rho^2(1-\rho^2)\|\nabla Q\|_{L^2_x}^2 .
\end{equation}
For $b>0$ and $\rho>1$ the right hand side becomes negative before
$t=1/b$, which proves the assertion.

The threshold along this family is thus $\rho=1$ for every $b>0$.
For general data the variance need not measure the scale of the
soliton. Even a small amount of radiation at distance $R$ from the
origin contributes its mass times a factor of order $R^2$ to $V(t)$.

Bourgain and Wang~\cite{BW} constructed solutions blowing up at
the conformal rate with a prescribed regular part vanishing to high
order at the blow-up point. In two dimensions Merle, Rapha\"el and
Szeftel~\cite[Theorem~1.2]{MRS} constructed a continuous curve of
radial data parametrized by $\eta$. The solution scatters for
$\eta>0$, is a Bourgain--Wang solution for $\eta=0$ and blows up in
the log-log regime for $\eta<0$. They also used the pseudo-conformal
symmetry to study the instability of a solitary wave in the presence
of radiation, see \cite[Corollary~1.4]{MRS}.

We show that all the data near $\mathcal L_{b_0}Q$, $b_0>0$, giving
rise to blow-up at the conformal rate form a hypersurface, as
conjectured in the discussion following \cite[(1.14)]{MRS}.
To see how $\cM$ determines this hypersurface, let $T$ be close to
$1/b_0$. For data on $\cM$ the soliton scale $\ell(s)$ tends to
$\ell_*>0$, see Theorem~\ref{main}. Applying $\mathcal C_{1/T}$
gives a soliton concentrating at scale
\[
 \left(1-\frac{t}{T}\right)\ell(s)
 =\frac{\ell_*}{T}(T-t)(1+o(1)),\qquad
 s=\frac{Tt}{T-t}\to\infty\quad(t\uparrow T).
\]
Conversely, we show that every nearby solution blowing up at
the conformal rate at time $T$ has initial datum $f$ satisfying
\[
              \mathcal L_{-1/T}f=e^{i|x|^2/(4T)}f\in\cM .
\]
For fixed $T$ these data form the manifold $\mathcal L_{1/T}\cM$
of codimension two. As $T$ varies, these manifolds foliate a
$C^1$ hypersurface $\mathcal H$.

For fixed $b>0$, initial soliton parameters and initial radiation,
the mass of the datum on $\mathcal H$ is the threshold. Below it
the solution scatters and above it the solution blows up in the
log-log regime. This threshold varies with the radiation, so both
outcomes occur at each mass slightly above $M$, see Section~\ref{intro:sides}.

\subsection{Classification of the forward dynamics}\label{intro:localmass}
A unit ball centered on a traveling soliton contains a fixed fraction of its mass.
For $R>0$ set $B_R(y):=\{x:|x-y|<R\}$ and $B_R:=B_R(0)$.

\begin{definition}
A forward global solution $u$ of \eqref{nls} has \emph{nonvanishing local mass} if
\[
 \limsup_{t\to\infty}\sup_{y\in\R^2}\|u(t)\|_{L^2_x(B_1(y))}^2>0 .
\]
\end{definition}

Replacing $B_1(y)$ by $B_R(y)$ for any fixed $R>0$ gives the same
condition, since finitely many translates of either ball cover the other.

A forward global solution $u$ scatters if $e^{-it\Delta}u(t)\to u_+$
in $L^2_x$ for some $u_+\in L^2_x$. In this case the local mass vanishes
uniformly in the center even for radii $R(t)=o(t)$.
Indeed, for $g\in\mathcal S(\R^2)$,
\[
 \sup_y\|u(t)\|_{L^2_x(B_{R(t)}(y))}
 \le \|e^{-it\Delta}u(t)-u_+\|_{L^2_x}
       +\|u_+-g\|_{L^2_x}+C\frac{R(t)}{t}\|g\|_{L^1_x}
\]
by the dispersive estimate. Letting $t\to\infty$ and using the density of $\mathcal S(\R^2)$ in $L^2_x$ gives the claim.

In the log-log regime the concentrating profile has modulus
$\lambda(t)^{-1}Q((x-x(t))/\lambda(t))$. We use the normalization
of \cite[(14)--(15)]{MMRS}. For blow-up at time $T$ the scale satisfies
\[
 \lambda(t)=\sqrt{2\pi(T-t)}(\log|\log(T-t)|)^{-\frac{1}{2}}(1+o(1))
 \qquad(t\uparrow T).
\]

For each integer $N\ge0$ we use the real Banach space
\[
 \|f\|_{X_N}:=\sum_{|\alpha|+|\nu|\le N}\|x^\alpha\p^\nu f\|_{L^2_x},
 \qquad X_N:=\{f:\|f\|_{X_N}<\infty\}.
\]
We count derivatives and powers of $x$ together since
$\nabla\mathcal L_b g=\mathcal L_b(\nabla g-\frac{ibx}{2}g)$.
We write $\Sigma:=X_1$. For the inner products, see Section~\ref{sec:local}.

The coordinates $b$ and $\delta$ measure the two perturbations
in Section~\ref{intro:amplitude}. For $\mathcal L_bQ$ they are $(b,0)$,
and the explicit scale $\ell(t)=1-bt$ gives $\ell'(0)=-b$.
For a pure amplitude perturbation, $\delta((1+\eps)Q)=M\eps+O(\eps^2)$.
For general data $b$ specifies the quadratic phase to be removed.
The coordinate $\delta$ is half the mass difference from the
corresponding datum on $\mathcal H$ with the same $b$, initial soliton
parameters and initial radiation, see Section~\ref{intro:sides}.

\begin{theorem}\label{forward}
Let $N\ge3$ be an integer and fix $b_0\ge0$. In a neighborhood
of $\mathcal L_{b_0}Q$ in $X_N$ there exist real-valued $C^1$
functions $b,\delta$ with $(b,\delta)(\mathcal L_{b_0}Q)=(b_0,0)$.
For a datum $f$ in this neighborhood, let $u$ be the forward
solution of \eqref{nls} and set $b:=b(f)$, $\delta:=\delta(f)$.
\begin{enumerate}
\item If $\delta<0$, then $u$ scatters.

\item If $\delta=0$, the alternatives for $u$ are
\[
\begin{array}{r@{\quad}l}
 b<0 & \text{scattering},\\[1pt]
 b=0 & \text{global existence with nonvanishing local mass},\\[1pt]
 b>0 & \text{blow-up at the conformal rate at time }1/b.
\end{array}
\]

\item If $\delta>0$, let $T_\delta$ be the forward lifespan of the
solution with initial datum $\mathcal L_{-b}f$. This solution blows up
in the log-log regime at $T_\delta$. For the original solution $u$ we have
\[
\begin{array}{r@{\quad}l}
 1+bT_\delta<0 & \text{scattering},\\[1pt]
 1+bT_\delta=0 & \text{global existence without scattering, see }\eqref{expanding},\\[1pt]
 1+bT_\delta>0 & \text{log-log blow-up at time } T_\delta/(1+bT_\delta).
\end{array}
\]
\end{enumerate}
\end{theorem}

When $\delta>0$ and $b=-1/T_\delta$, the soliton expands and the
local mass vanishes although $u$ does not scatter. Among forward global
solutions near $Q$, precisely those with $b=\delta=0$ have nonvanishing
local mass, see Figure~\ref{fig:phase}.

\begin{theorem}\label{main}
Let $N\ge3$ be an integer and let $b,\delta$ be as in Theorem~\ref{forward}.
The differential of $(b,\delta)$ has rank two throughout each neighborhood.
\begin{enumerate}
\item Near $Q$, the set $\cM:=\{b=\delta=0\}$ is a locally invariant
$C^1$ manifold of codimension two containing all nearby solitary
waves. With $\Lambda:=1+x\cdot\nabla$, its tangent space at $Q$ is
\begin{equation}\label{tangent}
 T_Q\cM=\{g\in X_N:(\Rea g,Q)=(\Ima g,\Lambda Q)=0\}.
\end{equation}

For $f\in\cM$ the solution is global forward in time. In
\emph{a suitable Galilean frame} it admits the decomposition
\begin{equation}\label{res}
 u(t,x)=e^{i\gamma(t)+i\beta(t)\cdot (x-a(t))}
 Q_{\omega(t)}(x-a(t))+r(t,x),
\end{equation}
where the soliton scale $\ell(t)=\omega(t)^{-1/2}$ tends to $\omega_\infty^{-1/2}>0$,
the center $a(t)$ tends to $a_\infty$ and the boost $\beta(t)$
tends to zero as $t\to\infty$. For some $r_+\in\Sigma$ we have
\begin{equation}\label{scatter}
 \|r(t)\|_{L^\infty_x}\longrightarrow0,\qquad
 e^{-it\Delta}r(t)\longrightarrow r_+\quad\text{in }\Sigma .
\end{equation}

\item Near $Q$, $\mathcal H:=\{\delta=0\}$ is a locally invariant
$C^1$ hypersurface. For $b_1>0$ sufficiently small, it is locally
the disjoint union
\[
               \mathcal H=\bigcup_{|b|<b_1}\mathcal L_b\cM .
\]
For each fixed $b_0>0$ the same description holds near
$\mathcal L_{b_0}Q$, with $b$ ranging over a neighborhood of $b_0$.
For $T$ close to $1/b_0$, the data giving blow-up at the conformal
rate at time $T$ form the $C^1$ submanifold
$\mathcal L_{1/T}\cM=\{b=1/T,\,\delta=0\}$ of codimension two.

\item Let $f\in\cM$ and let $u_b$ be the solution with initial
datum $\mathcal L_b f$. If $b<0$, then $u_b$ scatters. If $b>0$, then
$u_b$ blows up at $T=1/b$ and
\[
 \lim_{t\uparrow T}(T-t)\|\nabla u_b(t)\|_{L^2_x}
 =\frac{\sqrt{\omega_\infty}}{b}\|\nabla Q\|_{L^2_x}.
\]
\end{enumerate}
\end{theorem}

\hypertarget{decay-rates}{To state the decay estimates}, we set for $t\ge0$
\[
 T_t:=1+t,\quad L_t:=\log(2+t),\qquad
 d(t):=T_t^{-1},\quad k(t):=T_t^{-1}L_t^{-2},\quad j(t):=T_t^{-1}L_t^{-4}.
\]
Write $\mathcal G_v f:=e^{iv\cdot x}f$ and
$\mathcal V_v u(t,x):=e^{iv\cdot x-it|v|^2}u(t,x-2vt)$.

\begin{corollary}\label{asymptotic}
Let $N\ge3$ be an integer and let $f\in\cM$ satisfy
$\|f-Q\|_{X_N}\le\eps$ for $\eps$ sufficiently small.
Write the solution with initial datum $f$ as $\mathcal V_v(S+r)$, where $S$ is
the modulated solitary wave in \eqref{res}. Then
$\sup_{t\ge0}(|\omega(t)-1|+|a(t)|)\lesssim\eps$ and, for all $t\ge0$,
\begin{align}
 |\beta|+|\omega'|&\lesssim\eps^2 j(t),&
 |\beta'|+|a'-2\beta|+|\gamma'-\omega|&\lesssim\eps^2 k(t)^2,\label{par}\\
 |\omega-\omega_\infty|+|a-a_\infty|&\lesssim \eps^2 L_t^{-3},&
 \|r(t)\|_{L^\infty_x}&\lesssim\eps d(t).\label{par2}
\end{align}
For $b>0$, let $u_b$ be the solution with initial datum $\mathcal L_b f$.
With $r_+$ as in \eqref{scatter},
\[
 u_b(t)-(\mathcal C_b\mathcal V_v S)(t)
 \longrightarrow e^{\frac{i\Delta}{b}}\mathcal L_b\mathcal G_v r_+
 \quad\text{in }H^1_x\quad\text{as }t\uparrow 1/b .
\]
For radial data we take $a=\beta=v=0$.
\end{corollary}

\begin{remark}\label{rem:phase-shift}
For Bourgain--Wang solutions, Martel, Merle, Rapha\"el and
Szeftel~\cite[(21) and Section~2.7, question~1]{MMRS} subtract
a fixed pseudo-conformal wave. In Corollary~\ref{asymptotic} we
subtract $\mathcal C_b\mathcal V_v S$, where the parameters of the
solitary wave $S$ in \eqref{res} depend on time. To compare the phases, write
\[
 \gamma(t)-\omega_\infty t=\gamma(0)
 +\int_0^t\big(\gamma'(s)-\omega(s)\big)\dd s
 +\int_0^t\big(\omega(s)-\omega_\infty\big)\dd s .
\]
By \eqref{par} the first integral converges since $k^2\in L^1_t$.
For the second, \eqref{par2} gives $|\omega(t)-\omega_\infty|\lesssim\eps^2 L_t^{-3}$,
but $L_t^{-3}\notin L^1_t$. Thus these estimates leave open whether
$\gamma(t)-\omega_\infty t$ converges as $t\to\infty$.
\end{remark}

\parahead{Local mass and the codimension of $\cM$.}
Let $u$ be the forward global solution with initial datum $f\in\cM$.
In the frame of \eqref{res}, the triangle inequality gives
\[
 \left|\|u(t)\|_{L^2_x(B_1(a(t)))}-
 \|Q_{\omega_\infty}\|_{L^2_x(B_1(0))}\right|
 \le\sqrt{\pi}\|r(t)\|_{L^\infty_x}
       +\|Q_{\omega(t)}-Q_{\omega_\infty}\|_{L^2_x}\longrightarrow0
\]
by \eqref{par2} and continuity of $\omega\mapsto Q_\omega$ in $L^2_x$.
Since $\|Q_{\omega_\infty}\|_{L^2_x(B_1)}>0$, the local mass does
not vanish and $u$ cannot scatter. Codimension two is optimal even
if we require only forward global existence and failure of scattering.
The following argument uses the virial identity only for Schwartz data
and thus applies even for $N=0$.

\begin{proposition}\label{minimum}
Let $N\ge0$ be an integer. Every $C^1$ hypersurface without
boundary through $Q$ in $X_N$ or $H^1(\R^2)$ contains data
arbitrarily close to $Q$ for which the solution scatters forward
or blows up in finite positive time.
\end{proposition}
\begin{proof}
Suppose instead that all solutions with data on the hypersurface
near $Q$ are forward global and fail to scatter. Let $F$ be a local
defining function with $\mathrm{d}F(Q)\ne0$. By Dodson's theorem
\cite[Theorem~1.6]{Dodson}, the mass restricted to $F=0$ has
a minimum at $Q$. Its differential therefore vanishes on
$\ker\mathrm{d}F(Q)$. The amplitude direction $Q$ is transverse
to the hypersurface since
$\left.\p_\rho\|\rho Q\|_{L^2_x}^2\right|_{\rho=1}=2M>0$.

As $Q$ is Schwartz, $(\rho,b)\mapsto\rho\mathcal L_bQ$ is smooth
in each of the spaces in the statement and
\[
 \left.\p_\rho F(\rho\mathcal L_b Q)\right|_{(\rho,b)=(1,0)}
 =\mathrm{d}F(Q)[Q]\ne0 .
\]
The implicit function theorem gives $\rho=\rho(b)$ near one with
$F(\rho\mathcal L_bQ)=0$. Thus $\rho^2M\ge M$ and $\rho\ge1$.
For $b>0$, global existence and \eqref{variance} give
\[
 0<b^2\|xu(1/b)\|_{L^2_x}^2
   =4\rho^2(1-\rho^2)\|\nabla Q\|_{L^2_x}^2\le0 .
\]
The strict inequality follows from mass conservation, since only the zero function has zero variance.
\end{proof}

\subsection{The mass threshold and the phase diagram}\label{intro:sides}
At each scale $\ell=\omega^{-1/2}$ near one, $\mathcal L_bQ_\omega\in\mathcal L_b\cM$
has mass $M$. To cross $\mathcal H$ we vary the mass at fixed $b$ and fixed initial radiation.

The \emph{initial radiation} is the component of the perturbation at $t=0$
associated with the essential spectrum of the linearized operator.
We denote its coordinate by $Y_0$, see Section~\ref{mod}.

In the frame of zero limiting velocity, $Y_0$ and the initial scale,
phase and center of the soliton determine a unique reference datum
$f_*\in\cM$, see Section~\ref{graph-coordinates}.
Twice the corrected mass $D$ equals $\|u\|_{L^2_x}^2-M$ minus a quadratic
form in the radiation, see Section~\ref{intro:ideas}. We obtain $f_\delta$
from $f_*$ by adding $\delta$ to $D(0)$ with all other coordinates fixed.

Restoring the Galilean boost and the quadratic phase gives the
unique representation
\[
 f=\mathcal L_b\mathcal G_v f_\delta,\qquad
 b=b(f),\quad v=v(f),\quad\delta=\delta(f),
\]
see Sections~\ref{graph-coordinates} and~\ref{endpoint-selection}.
Both phase factors preserve mass.
Since $f_\delta$ and $f_*$ have the same $Y_0$, the quadratic terms in $D(0)$ cancel. Hence
\[
 2\delta(f)=\|f_\delta\|_{L^2_x}^2-\|f_*\|_{L^2_x}^2
           =\|f\|_{L^2_x}^2-\|f_*\|_{L^2_x}^2 .
\]

For the reference solution, the scattering state of the remainder is
$r_+(f_*):=\lim_{t\to\infty}e^{-it\Delta}r(t)$ in $\Sigma$, see \eqref{scatter}.
In \eqref{res} the soliton has mass $M$ and the mixed term
is bounded by $2\|Q_{\omega(t)}\|_{L^1_x}\|r(t)\|_{L^\infty_x}=o(1)$.
Letting $t\to\infty$, we obtain
\[
 \|f_*\|_{L^2_x}^2=M+\|r_+(f_*)\|_{L^2_x}^2,\qquad
 2\delta(f)=\|f\|_{L^2_x}^2-M-\|r_+(f_*)\|_{L^2_x}^2 .
\]
Since we pass to the limit only along the reference solution, the second
identity holds even if the solution with datum $f$ blows up. At mass $M$ it gives
$\delta(f)\le0$. Thus blow-up at this mass requires $\delta(f)=0$ and
$b(f)>0$ and occurs at the conformal rate, see Theorem~\ref{forward}.

At $Q$ the radiation vanishes. The map
$f\mapsto Y_0(\mathcal G_{-v(f)}\mathcal L_{-b(f)}f)$ is $C^1$
from $X_3$ to $L^2_x$ by Section~\ref{endpoint-selection}.
For $f=Q+g$, Theorem~\ref{masslip}(2) thus gives
\[
 \|r_+(f_*)\|_{L^2_x}^2\sim\|Y_0\|_{L^2_x}^2\lesssim\|g\|_{X_3}^2 .
\]
Substituting in the mass identity, we obtain
\[
 \delta(Q+g)=(\Rea g,Q)+O(\|g\|_{X_3}^2),\qquad
 T_Q\mathcal H=\{g\in X_N:(\Rea g,Q)=0\}.
\]
Taking $g=(\rho-1)Q$ gives the amplitude expansion before
Theorem~\ref{forward}. For fixed $b_0>0$ and $\rho>1$ close to one,
$\delta(\rho\mathcal L_{b_0}Q)=\delta(\rho Q)>0$. Thus the blow-up
in Section~\ref{intro:amplitude} is of log-log type for these data.

Suppose now that $f$ gives rise to a Bourgain--Wang solution
blowing up at time $T$. Since the blow-up
rate is conformal, Theorems~\ref{forward} and~\ref{main} give
\[
 \delta(f)=0,\qquad b(f)=1/T,\qquad
 f=\mathcal L_{1/T}\mathcal G_v f_*\in\mathcal L_{1/T}\cM .
\]
Thus in the $(\delta,b)$ plane for this $f_*$ and $v$, the
Bourgain--Wang datum corresponds to $(0,1/T)$. Varying $\delta$
at fixed $b=1/T$ crosses $\mathcal H$ there. The right panel of
Figure~\ref{fig:phase} shows the special case $f_*=Q$, $v=0$,
when $\|\mathcal L_b f_\delta\|_{L^2_x}^2=M+2\delta$.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \begin{scope}
  \fill[deep!6] (-2.90,0) rectangle (2.90,2.10);
  \fill[cold!7] (-2.90,-2.10) rectangle (2.90,0);
  \draw[thin,black!65,->] (-3.05,0)--(3.17,0) node[right,black] {$\omega$};
  \draw[thin,black!65,->] (0,-2.20)--(0,2.40) node[above,black] {$b$};
  \draw[deep,thick] (-2.90,1.36)--(2.90,1.36);
  \draw[cold,thick] (-2.90,-1.36)--(2.90,-1.36);
  \draw[deep,very thick] (-2.90,0)--(2.90,0);
  \draw[cold,very thick,densely dotted] (0,-2.10)--(0,0);
  \draw[deep,very thick] (0,0)--(0,2.10);
  \node[deep] at (-1.48,1.68) {$b=1/T$};
  \node[deep] at (1.46,1.68) {$\mathcal L_{1/T}\cM$};
  \node[deep] at (-1.48,.29) {$b=0$};
  \node[deep] at (1.46,.29) {$\cM$};
  \node[cold] at (-1.48,-1.04) {$b=-1/T$};
  \node[cold] at (1.46,-1.04) {$\mathcal L_{-1/T}\cM$};
  \filldraw[fill=deep,draw=white,line width=.45pt] (0,1.36) circle (2.25pt);
  \filldraw[fill=cold,draw=white,line width=.45pt] (0,-1.36) circle (2.25pt);
  \filldraw[deep] (0,0) circle (2.1pt) node[below left] {$Q$};
 \end{scope}
 \begin{scope}[shift={(7.60,0)}]
  \fill[cold!7] (-3.43,-2.10) rectangle (3.75,2.10);
  \fill[hot!9] (0,0) plot[domain=0:1,samples=60] ({3.44*\x*\x},{-2.10*\x})
      --(3.75,-2.10)--(3.75,2.10)--(0,2.10)--cycle;
  \draw[thin,black!65,->](-3.56,0)--(4.02,0) node[right,black] {$\delta$};
  \draw[thin,black!65,->](0,-2.20)--(0,2.40) node[above,black] {$b$};
  \draw[cold,very thick,densely dotted] (0,-2.10)--(0,0);
  \draw[deep,very thick] (0,0)--(0,2.10);
  \draw[hot,thick,dashed] plot[domain=0:1,samples=60] ({3.44*\x*\x},{-2.10*\x});
  \node[cold] at (-1.73,.86) {scattering};
  \node[cold] at (-1.73,.41) {$\delta<0$};
  \node[hot] at (1.89,1.24) {log-log blow-up};
  \node[hot] at (1.89,.73) {$1+bT_\delta>0$};
  \node[cold] at (1.03,-1.80) {scattering};
  \node[anchor=east,deep] at (-.46,1.36) {conformal rate};
  \draw[deep,->](-.45,1.36)--(-.12,1.36);
  \filldraw[fill=deep,draw=white,line width=.45pt] (0,1.36) circle (2.25pt);
  \filldraw[fill=cold,draw=white,line width=.45pt] (0,-1.36) circle (2.25pt);
  \filldraw[deep] (0,0) circle (2.1pt) node[below left] {$Q$};
  \node[anchor=east,cold] at (-.46,-1.36) {scattering on $\mathcal H$};
  \draw[cold,->](-.45,-1.36)--(-.12,-1.36);
  \node[hot] at (2.36,-.57) {$b=-1/T_\delta$};
  \draw[hot,->](1.88,-.76)--(1.21,-1.17);
 \end{scope}
\end{tikzpicture}
\caption{On the left we vary $\omega$ near $1$ in $\mathcal L_bQ_\omega$.
The entire family lies in $\mathcal H$, with $\cM$ given by $b=0$.
On the right, $\mathcal L_b f_\delta$ with $f_*=Q$ lies in $\mathcal H$
precisely on the vertical axis. Both vertical axes represent the data
$\mathcal L_bQ$ of mass $M$, with the three points of Figure~\ref{fig:mass-disks} for $b_0=1/T$.
On the dashed curve $b=-1/T_\delta$, drawn to leading order, the
solution is global and contains an expanding soliton, see \eqref{expanding}.}
\label{fig:phase}
\end{figure}

\parahead{Perturbations at fixed mass.}
At a fixed mass above $M$, $\delta$ changes sign when the mass
radiated by the reference solution crosses the excess mass. Near $\mathcal L_{b_0}Q$, $b_0>0$, it
suffices to vary the phase of a single perturbation. Let $p\ne0$
be a real radial Schwartz function with $(p,Q)=0$. For $s>0$ set
\[
 f_\theta:=\mathcal L_{b_0}(Q+se^{i\theta}p),\qquad
 0\le\theta<2\pi .
\]
The mass of $f_\theta$ is independent of $\theta$, since
\[
 \|f_\theta\|_{L^2_x}^2=M+2s\cos\theta\,(p,Q)+s^2\|p\|_{L^2_x}^2
                        =M+s^2\|p\|_{L^2_x}^2 .
\]
For a suitable choice of $p$ and all sufficiently small $s>0$, the
circle meets $\mathcal H$ transversely at exactly four points, see
Proposition~\ref{circle}. Since $b(f_\theta)=b_0+O(s)>0$,
Theorem~\ref{forward} gives blow-up at the conformal rate at each
intersection. On the four open arcs, log-log blow-up and scattering
alternate, see Figure~\ref{fig:circle}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \begin{scope}
 \draw[black!45,->](-2.3,0)--(2.38,0) node[right,black] {$\Rea$};
 \draw[black!45,->](0,-2.12)--(0,2.25) node[above,black] {$\Ima$};
 \foreach \a in {45,135,225,315}{
   \draw[black!30,densely dashed](0,0)--(\a:1.72);
 }
 \foreach \a in {-45,135}{\draw [hot,line width=1.55pt](\a:1.72) arc[start angle=\a,delta angle=90,radius=1.72];}
 \foreach \a in {45,225}{\draw [cold,dash pattern=on 4pt off 1.7pt,line width=1.55pt](\a:1.72) arc[start angle=\a,delta angle=90,radius=1.72];}
 \foreach \a in {45,135,225,315}{\filldraw [deep](\a:1.72) circle (2.35pt);}
 \node[above right] at (1.72,0) {$1$};
 \node[above left] at (0,1.72) {$i$};
 \node[below left] at (-1.72,0) {$-1$};
 \node[below right] at (0,-1.72) {$-i$};
 \end{scope}
 \begin{scope}[shift={(4.05,0)}]
  \draw[hot,line width=1.55pt](0,.92)--(.8,.92);
  \node[right] at (1,.92) {log-log blow-up};
  \draw[cold,dash pattern=on 4pt off 1.7pt,line width=1.55pt](0,0)--(.8,0);
  \node[right] at (1,0) {scattering};
  \filldraw[deep] (.4,-.92) circle (2.35pt);
  \node[right] at (1,-.92) {blow-up at the conformal rate};
 \end{scope}
\end{tikzpicture}
\caption{Dynamics at fixed mass for $b_0>0$. Each point $e^{i\theta}$
represents the datum $f_\theta$. The four intersections with $\mathcal H$
are shown at their leading-order angles $\pi/4+j\pi/2$, $j=0,1,2,3$.}
\label{fig:circle}
\end{figure}

Along this circle $b(f_\theta)$ may vary. We can also cross
$\mathcal H$ at fixed mass and fixed $b(f)$.
Let $f\in\mathcal H$ be close to $\mathcal L_{b_0}Q$ in $X_N$,
$N\ge3$, and suppose $\|f\|_{L^2_x}^2>M$. By Corollary~\ref{masscurve}
there is a $C^1$ curve $\alpha\mapsto g(\alpha)$ in $X_N$ such that,
for $|\alpha|$ small,
\[
 g(0)=f,\quad \|g(\alpha)\|_{L^2_x}=\|f\|_{L^2_x},\quad
 b(g(\alpha))=b(f),\quad \delta(g(\alpha))=\alpha .
\]
The solution scatters for $\alpha<0$ and blows up in the log-log
regime for $\alpha>0$.

For each sufficiently small $s>0$, we construct three initial
data with the same mass above $M$ and the same phase coordinate
$b=s$, see Section~\ref{sec:tangent-curves}. All three tend to $Q$ as
$s\downarrow0$.
Their pairwise distances in $X_3$ are $o(s^k)$ for every $k>0$.
One solution scatters, one blows up at the conformal rate and
the third blows up in the log-log regime.

\parahead{The boundary between scattering and log-log blow-up near $Q$.}
For $\delta>0$ fix $f_\delta$ and $v$ and vary $b$ along a vertical
line as in Figure~\ref{fig:phase}. Let $w$ be the solution with datum
$\mathcal G_v f_\delta$. By Theorem~\ref{forward} it blows up at
$T_\delta$ in the log-log regime. For $u=\mathcal C_b w$ and
$s=t/(1-bt)$ we have
\[
  T_\delta-s=\frac{T_\delta-(1+bT_\delta)t}{1-bt},\qquad
  \|u(t)\|_{L^4_x}^4\dd t=\|w(s)\|_{L^4_x}^4\dd s .
\]
If $1+bT_\delta>0$, we reach $s=T_\delta$ at the finite time
$T_\delta/(1+bT_\delta)$. If $1+bT_\delta<0$, then $b<0$ and
$s$ increases to $-1/b<T_\delta$. In this case $u$ scatters since
\[
 \int_0^\infty\|u(t)\|_{L^4_x}^4\dd t
 =\int_0^{-1/b}\|w(s)\|_{L^4_x}^4\dd s<\infty .
\]

\parahead{The expanding soliton.}
On the dashed curve $b=-1/T_\delta$ we have
$s\uparrow T_\delta$ as $t\to\infty$. The concentrating profile
of $w$ at scale $\lambda(s)$ expands in the original variables since
\[
 \ell(t)=(1+t/T_\delta)\lambda(s),\qquad
 T_\delta-s=\frac{T_\delta^2}{t+T_\delta}.
\]
More precisely, on this curve there exist
$g_+\in L^2_x$, a center $a(t)\in\R^2$ and a phase $\gamma(t)\in\R$
such that, as $t\to\infty$,
\begin{equation}\label{expanding}
\begin{aligned}
 u(t,x)&=\frac{e^{i\gamma(t)+i|x|^2/(4(t+T_\delta))}}{\ell(t)}
 Q\left(\frac{x-a(t)}{\ell(t)}\right)
 +(e^{it\Delta}g_+)(x)+o_{L^2_x}(1),\\
 \ell(t)&=\sqrt{\frac{2\pi t}{\log\log t}}\,(1+o(1)).
\end{aligned}
\end{equation}
In Section~\ref{generalclass} we deduce \eqref{expanding} from the
blow-up profile of Merle and Rapha\"el~\cite{MRquant}.

By Section~\ref{intro:localmass}, the $L^2_x$ norm of the free wave
on any ball of radius $o(t)$ tends to zero uniformly in the center.
Since $\ell(t)\to\infty$ and $\ell(t)=o(\sqrt t)$, the triangle
inequality and a change of variables give, for each fixed $R>0$,
\begin{align*}
 \sup_y\|u(t)\|_{L^2_x(B_R(y))}
 &\le\frac{\sqrt\pi R}{\ell(t)}\|Q\|_{L^\infty_x}+o(1)\longrightarrow0,\\
 \|u(t)\|_{L^2_x(B_{\sqrt t}(a(t)))}^2
 &=\int_{|z|<\sqrt t/\ell(t)}Q(z)^2\dd z+o(1)\longrightarrow M .
\end{align*}
Thus the mass vanishes on balls of fixed radius. The second limit
nevertheless rules out scattering since $\sqrt t=o(t)$.

\subsection{The lifespan and the scattering size}\label{intro:lifespan}
To locate the dashed curve in Figure~\ref{fig:phase} we need
the lifespan $T_\delta$ as $\delta\downarrow0$. The same equation
for the scale determines the scattering size for $\delta<0$.

The variance identity suggests the time scale. Put $I:=\|xQ\|_{L^2_x}^2$.
For data $\rho Q$ of mass $\rho^2M=M\pm2h^2$, we use
\eqref{ground-identities} and \eqref{variance} with $b=0$ to obtain
\[
 \frac{V(t)}{V(0)}
 =1+\frac{4\|\nabla Q\|_{L^2_x}^2}{I}(1-\rho^2)t^2
 =1\mp\frac8I(ht)^2 .
\]
Thus the variance changes by a fixed fraction of its initial value
on the time scale $h^{-1}$, provided the solution exists that long. For general data
we follow the scale of the soliton.

We compare the lifespan for $\delta=h^2$ with the scattering
size $\int_0^\infty\|u(t)\|_{L^4_x}^4\dd t$ for $\delta=-h^2$.
Let $D(t;f)$ denote the corrected mass at time $t$ for initial datum $f$. Both leading terms depend on the limiting scale of the
soliton and on the first variation
of $D(t;f_\delta)$ at $\delta=0$. We differentiate at fixed time
before taking the limit.

\begin{theorem}\label{quantitative-transverse}
Let $f_*\in\cM$ have zero limiting velocity and satisfy
$\|f_*-Q\|_{X_3}\le\eps$ for $\eps$ sufficiently small.
Vary only $D(0)$ by $\delta$ as in Section~\ref{intro:sides}.
For $b\in\R$, denote by $u_{\delta,b}$ the solution with initial
datum $\mathcal L_b f_\delta$. For $\delta>0$, let $T_\delta$
be the forward lifespan of $u_{\delta,0}$.

The following limit exists and satisfies
\[
 d_*:=\lim_{t\to\infty}\left.\p_\delta D(t;f_\delta)\right|_{\delta=0}
      =1+O(\eps^2).
\]
Set $c_*:=\sqrt{8d_*/I}$, where $I=\|xQ\|_{L^2_x}^2$.
Both $c_*$ and the limiting scale $\ell_*:=\omega_\infty(f_*)^{-1/2}$
depend continuously on $f_*$ in $X_3$.

There are constants $C>0$ and $h_0\in(0,1)$, independent of $f_*$,
such that the following estimates hold for $0<h<h_0$ with $L:=\log(1/h)$.
\begin{enumerate}
\item For $\delta=h^2$ the blow-up time satisfies
\begin{equation}\label{quant-t}
 \left|hT_{h^2}-\frac{\ell_*^2}{c_*}\right|\le\frac{C}{L}.
\end{equation}
\item For $\delta=-h^2$ the scattering size satisfies, uniformly in $b\in\R$,
\begin{equation}\label{quant-four}
 \left|h\int_0^\infty\|u_{-h^2,b}(t)\|_{L^4_x}^4\dd t
 -\frac{\|Q\|_{L^4_x}^4}{c_*}
  \left(\frac{\pi}{2}+\arctan\frac{b\ell_*^2}{hc_*}\right)\right|
 \le\frac{C}{L}.
\end{equation}
\end{enumerate}
\end{theorem}

Figure~\ref{fig:lengths} illustrates the evolution of the soliton scale
$\ell(t)=\omega(t)^{-1/2}$. For $b=0$ we fix $\tau:=c_*ht/\ell_*^2$ and let
$h\downarrow0$. Then
\[
 \frac{\ell(t)^2}{\ell_*^2}\longrightarrow
 \begin{cases}
  1-\tau^2 & \delta=h^2,\quad 0<\tau<1,\\
  1+\tau^2 & \delta=-h^2,\quad \tau>0 .
 \end{cases}
\]
The value at $\tau=0$ in the left panel is obtained by taking
$h\downarrow0$ and then $\tau\downarrow0$. For $\delta=h^2$ the
limiting curve first vanishes at $\tau=1$. To obtain the upper
bound in \eqref{quant-t} we estimate the remaining lifespan once
$\ell$ reaches $h$, see Proposition~\ref{exitcrit}.

Now fix $\delta=-h^2$ and vary the quadratic phase.
Put $z:=b\ell_*^2/(hc_*)$, so that $bt=z\tau$. For $1-bt>0$
the change of scale and time under $\mathcal C_b$ replaces
$1+\tau^2$ by
\[
 (1-z\tau)^2\left(1+\left(\frac{\tau}{1-z\tau}\right)^2\right)
       =(1-z\tau)^2+\tau^2 .
\]
For $b>0$ this polynomial stays positive at $t=1/b$, where the
change of time is singular. For the continuation through this time,
see Sections~\ref{incoming} and~\ref{sec:uniform-rates}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,>=latex]
\begin{scope}[x=3.42cm,y=1.29cm]
 \node[anchor=base] at (.78,3.05) {$\ell(t)^2/\ell_*^2$ for $b=0$};
 \draw[->,thin] (0,-.10)--(0,2.71);
 \draw[->,thin] (-.06,0)--(1.60,0) node[right] {$\tau$};
 \draw[densely dotted,black!55] (0,1)--(1.47,1);
 \draw[densely dotted,black!55] (1,0)--(1,2);
 \draw[cold,very thick,densely dashed] plot[domain=0:1.24,samples=66] (\x,{1+\x*\x});
 \draw[hot,very thick] plot[domain=0:1,samples=60] (\x,{1-\x*\x});
 \fill[hot] (1,0) circle (1.7pt);
 \node[below] at (1,0) {$1$};
 \node[below left] at (0,0) {$0$};
 \node[left] at (0,1) {$1$};
 \node[cold,align=center] at (.44,2.12) {$\delta=-h^2$\\$1+\tau^2$};
 \node[hot,align=center] at (1.28,.53) {$\delta=h^2$\\$1-\tau^2$};
\end{scope}
\begin{scope}[shift={(10.10,0)},x=.594cm,y=.958cm]
 \node[anchor=base] at (0,4.106) {Normalized scattering size for $\delta=-h^2$};
 \draw[->,thin] (-4.85,0)--(4.85,0) node[right] {$z$};
 \draw[->,thin] (0,-.12)--(0,3.65);
 \draw[densely dotted,black!55](-4.6,3.14159)--(4.6,3.14159);
 \draw[densely dotted,black!55](-4.6,1.5708)--(0,1.5708);
 \draw[cold,very thick] plot[domain=-4.6:4.6,samples=105] (\x,{1.5707963+rad(atan(\x))});
 \fill[cold] (0,1.5707963) circle (1.7pt);
 \node[left] at (-4.6,3.14159) {$\pi$};
 \node[left] at (-4.6,1.5708) {$\frac{\pi}{2}$};
 \node[below] at (0,0) {$0$};
 \node[cold] at (2.52,1.47) {$\frac{\pi}{2}+\arctan z$};
 \node[below] at (-2.63,0) {outward phase};
 \node[below] at (2.63,0) {inward phase};
\end{scope}
\end{tikzpicture}
\caption{The horizontal axes are the rescaled time $\tau$ on the
left and the rescaled phase parameter $z$ on the right.
For $b=0$ the dashed curve on the left gives the marked point on the right,
since $\int_0^\infty(1+\tau^2)^{-1}\dd\tau=\pi/2$.}
\label{fig:lengths}
\end{figure}

Since $\|Q_\omega\|_{L^4_x}^4=\ell^{-2}\|Q\|_{L^4_x}^4$ and
$hc_*\dd t=\ell_*^2\dd\tau$, integrating $\ell(t)^{-2}$
gives the leading term in \eqref{quant-four}.
With $y:=z-1/\tau$ we obtain
\[
\begin{aligned}
 \frac{hc_*}{\|Q\|_{L^4_x}^4}\int_0^\infty\|u_{-h^2,b}(t)\|_{L^4_x}^4\dd t
 &=\int_0^\infty\frac{\dd\tau}{(1-z\tau)^2+\tau^2}+O(L^{-1})\\
 &=\int_{-\infty}^z\frac{\dd y}{1+y^2}+O(L^{-1}).
\end{aligned}
\]
The right panel of Figure~\ref{fig:lengths} shows $\pi/2+\arctan z$. For fixed
$b<0$ the normalized integral tends to zero, while the unscaled
integral has a positive limit, see Section~\ref{sec:uniform-rates}.
More generally, when $b/h\to-\infty$ the error bound $C/L$ may
exceed the leading term.

For fixed $b>0$ we have $z\to\infty$ and $y=0$ at $t=1/b$.
Since the error estimate holds on each subinterval, the contributions
to the normalized integral from $t<1/b$ and $t>1/b$ both tend to $\pi/2$.

\parahead{Transverse crossings.}
For $b$ in a compact subset of $(0,\infty)$,
$T_{h^2}^{-1}=c_*h/\ell_*^2+O(h/L)$ by \eqref{quant-t}
and $\pi/2-\arctan z=\arctan(1/z)=O(h)$, uniformly in $f_*$.
By Theorem~\ref{forward} and \eqref{quant-four},
\begin{align*}
 \frac{1}{b}-\frac{T_{h^2}}{1+bT_{h^2}}
 &=\frac{T_{h^2}^{-1}}{b(b+T_{h^2}^{-1})}
   =\frac{c_*h}{b^2\ell_*^2}+O\left(\frac{h}{L}\right),\\
 h\|u_{-h^2,b}\|_{L^4_{t,x}([0,\infty)\times\R^2)}^4
 &=\frac{\pi\|Q\|_{L^4_x}^4}{c_*}+O\left(\frac{1}{L}\right).
\end{align*}

These estimates hold on either side of each crossing in Figure~\ref{fig:circle}
even though the reference datum varies with the angle.
Let $u_s$ be a family of solutions with forward lifespans $T(s)$.
Suppose the $C^1$ curve $s\mapsto u_s(0)$ in $X_3$ crosses $\mathcal H$
at $s=0$ with
\[
 b_c:=b(u_0(0))>0,\qquad
 \kappa:=\left.\frac{\dd}{\dd s}\delta(u_s(0))\right|_{s=0}>0 .
\]
Then $\delta(u_{\pm s}(0))=\pm\kappa s+o(s)$ and
$b(u_s(0))^{-1}=T(0)+O(s)$. Taking $h=\sqrt{|\delta(u_{\pm s}(0))|}$
on the respective sides of the crossing gives, as $s\downarrow0$,
\[
 \frac{T(0)-T(s)}{\sqrt{s}}\longrightarrow
 A_+:=\frac{c_*\sqrt{\kappa}}{b_c^2\ell_*^2},\qquad
 \sqrt{s}\int_0^\infty\|u_{-s}(t)\|_{L^4_x}^4\dd t
 \longrightarrow A_-:=\frac{\pi\|Q\|_{L^4_x}^4}{c_*\sqrt{\kappa}}.
\]
Here $\ell_*,c_*$ are evaluated at the reference datum associated
with $u_0(0)$, see Corollary~\ref{circleclass}. Under the change
$s\mapsto as$, $a>0$, the two coefficients are multiplied by
$\sqrt a$ and $1/\sqrt a$, respectively.
Both $\kappa$ and $c_*$ cancel in the product. By Theorem~\ref{main}
and \eqref{ground-identities},
\[
 A_+A_-=\frac{\pi\|Q\|_{L^4_x}^4}{b_c^2\ell_*^2}
 =2\pi\left(\lim_{t\uparrow T(0)}(T(0)-t)\|\nabla u_0(t)\|_{L^2_x}\right)^2.
\]
Thus the product depends only on the solution at the crossing.

\parahead{The boundary near $Q$.}
For $\delta>0$, \eqref{quant-t} gives the equation of the dashed curve
in Figure~\ref{fig:phase},
\[
 b=-\frac{1}{T_\delta}
 =-\frac{c_*}{\ell_*^2}\sqrt\delta+
 O\left(\frac{\sqrt\delta}{\log(\frac{1}{\sqrt\delta})}\right)
 \quad\text{as }\delta\downarrow0 .
\]
For $\delta=h^2$ we approach the dashed curve from the scattering
region $b<-1/T_{h^2}$ by taking $-1/b=(1-h^\gamma)T_{h^2}$ with
$0<\gamma<2$. Then $1+bT_{h^2}=-h^\gamma/(1-h^\gamma)<0$.
Since $h^2=o(h^\gamma)$, Corollary~\ref{near-curve} gives, for fixed $f_*$,
\[
 \lim_{h\downarrow0}\frac{h}{\log(\frac{1}{h})}
 \int_0^\infty\|u_{h^2,b}(t)\|_{L^4_x}^4\dd t
 =\frac{\gamma\|Q\|_{L^4_x}^4}{2c_*}.
\]
Here we need the actual lifespan, since $h^\gamma$ is smaller
than the relative error bound $C/L$ in \eqref{quant-t}.

\parahead{A lower bound for the maximal scattering size.}
Every solution of mass $m<M$ is global and scatters in both time
directions, see Dodson~\cite[Theorem~1.6]{Dodson}. Set
\[
 S_{\max}(m):=\sup_{\|u(0)\|_{L^2_x}^2=m}
         \int_{\R}\|u(t)\|_{L^4_x}^4\dd t .
\]
Duyckaerts, Merle and Roudenko~\cite{DMR} studied $S_{\max}(m)$ as
$m\downarrow0$. Ma~\cite[Remark~1.4]{Ma} asked for its asymptotics as $m\uparrow M$.

Take $f_*=Q$ in Theorem~\ref{quantitative-transverse}, so that $\ell_*=1$
and $c_*=\sqrt{8/I}$. Given $m<M$ close to $M$, write $m=M-2h^2$ with $h>0$.
By Section~\ref{intro:sides} the solution $u_{-h^2,1}$ has mass $m$. Thus
\[
 S_{\max}(m)
 \ge\int_{\R}\|u_{-h^2,1}(t)\|_{L^4_x}^4\dd t
 \ge\int_0^\infty\|u_{-h^2,1}(t)\|_{L^4_x}^4\dd t .
\]
Since $\sqrt{M-m}=\sqrt{2}h$ and $\arctan(1/(hc_*))\to\pi/2$ as $h\downarrow0$,
\eqref{quant-four} with $b=1$ gives
\[
 \begin{aligned}
 \liminf_{m\uparrow M}\sqrt{M-m}\,S_{\max}(m)
 &\ge \lim_{h\downarrow0}\sqrt{2}h
             \int_0^\infty\|u_{-h^2,1}(t)\|_{L^4_x}^4\dd t\\
 &=\frac{\sqrt{2}\pi}{c_*}\|Q\|_{L^4_x}^4
 =\frac{\pi\sqrt I}{2}\|Q\|_{L^4_x}^4 .
 \end{aligned}
\]
We do not obtain a matching upper bound for arbitrary data of mass $m$.

For comparison, Duyckaerts and Merle~\cite[Section~5, Theorem~2]{DM}
obtained logarithmic growth of the maximal scattering size
below the ground state for the radial energy-critical NLS in
dimensions three through five. Ma~\cite[Theorem~1.3]{Ma}
proved a corresponding result in the mass-supercritical,
energy-subcritical case. In these problems the logarithm is related to an
exponentially growing mode of the linearized equation. Here the variation of the
scale in the linearized equation is of order $h^2t^2$.

\subsection{Related work}
\begingroup
\setlength{\parskip}{0pt plus 3pt}
For mass concentration of $H^1_x$ solutions of \eqref{nls} at blow-up
see Weinstein~\cite{WeinsteinConc}, Merle and Tsutsumi~\cite{MT}
in the radial case, Nawa~\cite{NawaMass,NawaProfiles,Nawa} and
Hmidi and Keraani~\cite{HK}. By a result of L.~Zhang~\cite[Theorem~1.2]{Zhang}
the singular part of the limiting mass measure consists of atoms
of mass at least $M$. Thus at most one atom occurs in our mass range.
For $L^2_x$ data Bourgain~\cite{Bourgain} proved concentration on
the parabolic scale in dimension two and B\'egout and Vargas~\cite{BV}
in arbitrary dimensions. For compactness of the rescaled profiles
see Merle and Vega~\cite{MV} and Keraani~\cite{Keraani}.

For a nonscattering solution with $0<\|u(0)\|_{L^2_x}^2-M\ll1$,
Fan~\cite[Theorem~1.1]{Fan} in the radial case and
Dodson~\cite[Theorem~3]{DodsonSeq} in the general case give
times $t_n$ tending to the forward endpoint of the lifespan and
parameters $\lambda_n>0$, $\gamma_n\in\R$, $x_n,\xi_n\in\R^2$ such that
\[
 \lambda_n e^{ix\cdot\xi_n-i\gamma_n}
 u(t_n,\lambda_n x+x_n)\rightharpoonup Q
 \quad\text{in }L^2(\R^2).
\]
For radial data one can take $x_n=\xi_n=0$. On the dashed curve in
Figure~\ref{fig:phase}, $t_n\to\infty$ and necessarily
$\lambda_n\to\infty$. Indeed, if $\lambda_n\le R$ along a subsequence,
then by \eqref{expanding} and the local mass estimate following it,
\[
 \|\lambda_n u(t_n,\lambda_n\,\cdot+x_n)\|_{L^2_x(B_1)}
 \le\sup_y\|u(t_n)\|_{L^2_x(B_R(y))}\longrightarrow0 .
\]
This contradicts weak lower semicontinuity since $\|Q\|_{L^2_x(B_1)}>0$.

\parahead{Blow-up rates.}
The formal analyses of Fra\u{\i}man~\cite{Fraiman} and Landman,
Papanicolaou, Sulem and Sulem~\cite{LPSS} led to the two-dimensional
log-log law. Fibich and Papanicolaou~\cite{FP} related the beam width
to the excess power near the center. Perelman~\cite{Perelman}
constructed log-log blow-up in one dimension.

Merle and Rapha\"el~\cite{MRupper,MRuniv,MR1,MRquant,MR2} and
Rapha\"el~\cite{Raphael} studied blow-up at masses slightly above $M$.
Merle and Rapha\"el~\cite{MRquant} proved that after subtraction of
the concentrating ground state the remainder converges strongly
in $L^2_x$. Under the pseudo-conformal transformation this limit gives
the scattering state of the free wave in \eqref{expanding}. We use the blow-up rate alternative in
\cite[Theorem~4(ii)]{MMRS} once we have excluded the conformal lower bound.
For radial solutions of arbitrary mass in $d\ge2$ dimensions, Kwak
and Kwon~\cite[Theorem~1.2]{KwakKwon} proved a sharp time-averaged
log-log bound on the effective radius of the core.

Martel and Naumkin~\cite{MN} constructed one-dimensional solutions
blowing up at the conformal rate with a cusp in the limiting profile.
Merle~\cite{MerlePoints} prescribed finitely many blow-up points.
For multi-bubble Bourgain--Wang solutions see R\"ockner, Su and
Zhang~\cite{RSZ} and for uniqueness under quantitative assumptions
see Cao, Su and Zhang~\cite{CSZ}. In dimension two Martel and
Rapha\"el~\cite{MartelRaphael} constructed interacting solitons which concentrate
logarithmically as $t\to\infty$.

\parahead{Manifolds of blow-up data.}
For the one-dimensional mass-critical NLS, Krieger and
Schlag~\cite[Theorem~1.3]{KS} proved a measurable version of
Perelman's conjecture on pseudo-conformal blow-up. They impose
one real condition and allow the blow-up time to vary. In Theorem~\ref{main}
this corresponds to $\delta=0$, $b>0$. Fixing $T$ imposes $b=1/T$.

For the self-dual Chern--Simons--Schr\"odinger equation, Kim and
Kwon~\cite{KK} constructed a set of blow-up data of codimension one
for equivariance index at least one and proved Lipschitz regularity
for index at least three.

\parahead{Dynamics near solitary waves.}
The decomposition into a modulated solitary wave and radiation goes
back to Soffer and Weinstein~\cite{SW} and Buslaev and Perel'man~\cite{BP}.
For the role of the mass derivative in orbital stability see
Vakhitov and Kolokolov~\cite{VK}, Weinstein~\cite{WeinsteinMod}
and Grillakis, Shatah and Strauss~\cite{GSS}.

In dimension two, Kirr and Zarnescu~\cite{KZ} studied small bound
states for the cubic NLS with an attractive potential. Cuccagna
and Tarulli~\cite[Theorem~1.1]{CT} proved asymptotic stability under
even perturbations for a class of ground states with positive mass
derivative, assuming spectral conditions and a Fermi golden rule.

For the mass-supercritical NLS, one scalar condition eliminates the
exponentially growing mode, see Krieger and Schlag~\cite{KSstable}
on the line and Schlag~\cite{Schlag} and Beceanu~\cite{Beceanu}
for the cubic NLS in $\R^3$. In the latter case Nakanishi and
Schlag~\cite[Theorems~1.1 and~1.2]{NS} classified radial solutions
with mass-energy product at most slightly above that of the ground
state. The center-stable manifold locally separates scattering from
blow-up. Their one-pass theorem excludes return after ejection.
The localized virial argument uses exponential growth along the
unstable mode near the soliton and a variational bound away from
it, see \cite[Lemmas~3.3--3.4 and Theorem~4.1]{NS}.

For \eqref{nls} the linearization at $e^{it}Q$ has no exponentially
growing mode, see Lemma~\ref{spec}. Moreover, since
$E(\lambda f(\lambda\,\cdot))=\lambda^2E(f)$, the virial functional
associated with the mass-preserving scaling is $2E(f)$.
For fixed $b>0$ we have $2E(\mathcal L_bQ)=b^2I/4>0$, so this
functional is positive on both sides of $\mathcal H$ near
$\mathcal L_bQ$, see Section~\ref{intro:amplitude}.

\parahead{Classification for other equations.}
Nakanishi and Schlag~\cite{NSrad,NSkg} classified the dynamics of
the cubic Klein--Gordon equation in $\R^3$ for energies at most
slightly above the ground state energy, first for radial and then
for general data. In each time direction the solution scatters to
zero, blows up in finite time or is trapped near the ground states
in the frame of zero momentum. All nine combinations occur.
Krieger, Nakanishi and Schlag~\cite{KNSkg} proved the corresponding
result on the line for even data and powers $p>5$.

For the energy-critical wave equation in dimensions three through
five, Kenig and Merle~\cite{KMwave} proved the dichotomy between
scattering and blow-up below the ground state energy.
In their classification at the threshold, Duyckaerts and
Merle~\cite{DMwave} constructed two solutions converging to the
ground state as $t\to\infty$. In backward time one scatters and
the other blows up. In dimensions three and five the one-pass
theorem of Krieger, Nakanishi and Schlag~\cite{KNSrad,KNSwave}
excludes return to a suitable neighborhood of the ground states
after exit, even at energies slightly above the threshold.
Their center-stable manifold~\cite[Theorem~1.1]{KNScs} contains
data for which the solution stays close to the ground state family
while the scale tends to zero in finite time, see the examples of
Krieger, Schlag and Tataru~\cite{KSTwave} in dimension three.
For the classification of all radial finite energy solutions in
dimension three see Duyckaerts, Kenig and Merle~\cite{DKMrad}.

For the critical generalized KdV equation, Martel, Merle and
Rapha\"el~\cite{MMR} distinguished blow-up, local convergence to a
soliton and exit. Martel, Merle, Nakanishi and
Rapha\"el~\cite[Sections~\mbox{3--4}]{MMNR} proved that the data in
the soliton regime form a $C^1$ hypersurface separating blow-up
from exit. They vary the amplitude at fixed orthogonal remainder
sufficiently localized on the right. For uniqueness they integrate
the equation for the soliton component of the difference of two such
solutions from infinity and use localized energy and virial estimates
for the remaining components, see also Remark~\ref{rem:gkdv}.

\par\endgroup
\endgroup

\begingroup
\addtolength{\abovedisplayskip}{-1.80pt}
\addtolength{\belowdisplayskip}{-1.80pt}
\subsection{Sketch of the main ideas}\label{intro:ideas}

For fixed initial radiation we seek the amplitude and the quadratic
phase for which the soliton scale converges to a positive limit.
\begin{enumerate}
\setlength{\itemsep}{3pt}
\item \textbf{Two conditions at infinity.}
At the linearized level, varying the amplitude of $Q$ produces
a term proportional to $t^2$ in the soliton scale. Varying the
quadratic phase at fixed mass produces a term proportional to $t$.
Convergence of the scale requires both coefficients to vanish.

\item \textbf{A localized correction to the mass.}
Local decay gives only one time moment for the quadratic term
in the amplitude equation. By integrating by parts in time and
subtracting a quadratic invariant of the linearized flow, we obtain
a cubic bound for the derivative of the corrected mass $D$.
We use this bound twice, first to obtain the second time moment needed
for convergence of the scale and then to distinguish the two
sides of $\mathcal H$ before the soliton scales separate.

\item \textbf{Contraction in a weaker norm.}
A standing wave of scale $\ell$ has phase $t/\ell^2$. If the
limiting scales of two iterates differ, their phase difference grows
linearly in time. An integration by parts removes the factor of $t$
at the expense of a time derivative of the radiation. We estimate
this derivative using the scaling vector field. We control the
radiation locally in $H^2_x$ and its differences locally in $L^2_x$.
\end{enumerate}

\subsubsection{Linearization at the standing wave}
For simplicity consider radial data. Write
$u=e^{i\gamma}(Q_\omega+p+iq)$ with $p,q$ real and determine
$\omega$ by $(p,|x|^2Q_\omega)=0$, see Section~\ref{mod} for
the choice of phase. Set
\[
 A:=(p,Q_\omega),\qquad B:=(q,\Lambda Q_\omega).
\]
The two perturbations vary $A$ and $B$ independently to first order. Indeed,
\[
 (Q,\Lambda Q)=0,\qquad
 (|x|^2Q,\Lambda Q)=I-\frac12\int_{\R^2}\operatorname{div}(|x|^2x)Q^2\dd x=-I .
\]
Thus the first variations of $(A,B)$ in the directions $Q$ and
$-i|x|^2Q/4$ are $(M,0)$ and $(0,I/4)$, respectively.

With $L_+:=-\Delta+1-3Q^2$ and $L_-:=-\Delta+1-Q^2$,
linearization at $e^{it}Q$ gives
\[
 p_t=L_-q-\tfrac12\omega'\Lambda Q,\qquad
 q_t=-L_+p-(\gamma'-\omega)Q .
\]
Using $L_-Q=0$, $L_+\Lambda Q=-2Q$ and
$L_-(|x|^2Q)=-4\Lambda Q$, we obtain
\[
 A'=0,\qquad B'=2A,\qquad
 0=(p_t,|x|^2Q)=-4B+\tfrac I2\omega'.
\]
Linearizing $\ell=\omega^{-1/2}$ at $\omega=1$ and integrating gives
\[
 \ell(t)-\ell(0)=-\tfrac12\big(\omega(t)-\omega(0)\big)
 =-\frac4I\big(tB(0)+t^2A(0)\big).
\]
The amplitude perturbation gives $-4M\eps t^2/I$. The phase
perturbation gives $-bt$, consistent with the scale $1-bt$ in
Figure~\ref{fig:mass-disks}. For the linearized scale to stay bounded
we need $A(0)=B(0)=0$, as in \eqref{tangent}. If $B(0)=0$ and
$|A(0)|\sim h^2$, the scale changes by order one at time $h^{-1}$.

\pagebreak[3]
\begin{remark}\label{rem:gkdv}
We compare $T_Q\cM$ with the tangent space to the threshold
manifold for the critical generalized KdV equation.
Let $R$ be the positive soliton, $-R''+R-R^5=0$. In \cite[Proposition~3.1]{MMNR}
the soliton regime is given by $(1+a(v))R+v$, $v\perp R$, with
$|a(v)|\lesssim\|v\|_{H^1_y}^2$. Thus $\mathrm{d}a(0)=0$ and
the tangent space $R^\perp$ has codimension one.

In the frame $y=x-t$ the linearized operator is $\p_yL_R$ with
$L_R:=-\p_y^2+1-5R^4$. Differentiating in translation and scale
gives, for $\Lambda_1 R:=R/2+yR'$,
\[
 L_RR'=0,\qquad L_R\Lambda_1R=-2R,\qquad
 e^{t\p_yL_R}\Lambda_1R=\Lambda_1R-2tR'.
\]
A translation absorbs this growth. If $\p_y(L_R\psi)=\Lambda_1R$
with $\psi$ rapidly decaying, then
\[
 0=\int_{\R}\p_y(L_R\psi)\dd y=\int_{\R}\Lambda_1R\dd y
 =-\tfrac12\int_{\R}R\dd y\ne0 .
\]
For the profile with a nonzero limit at $-\infty$, see \cite[Section~2]{MMR}.

For \eqref{nls}, $L_-(|x|^2Q)=-4\Lambda Q$ gives a localized
preimage of the scaling direction. The quadratic phase preserves
mass but gives $\ell'(0)=-b$ to first order. Thus the two
linearized constraints on $A(0)$ and $B(0)$ give the tangent
space of codimension two in \eqref{tangent}.
\end{remark}

\subsubsection{A localized correction to the mass}
For an exponentially growing mode $a'=\lambda a+F$, $\lambda>0$,
the condition at infinity gives
$a(t)=-\int_t^\infty e^{-\lambda(s-t)}F(s)\dd s$, see
\cite{KSstable,Schlag}. Here, even for the system
$A'=F$, $B'=2A$ with $A(\infty)=B(\infty)=0$, we have
\[
 B(t)=2\int_t^\infty(s-t)F(s)\dd s,\qquad
 \int_0^\infty|B(t)|\dd t\le\int_0^\infty s^2|F(s)|\dd s .
\]
To first order $\omega'$ is proportional to $B$, so we seek an $L^1_t$
bound for $B$. The local decay rate $k$ gives only one time moment
for a quadratic forcing,
\[
 k(t)=\frac{1}{(1+t)\log^2(2+t)},\qquad
 \int_2^\infty t k(t)^2\dd t<\infty,\qquad
 \int_2^\infty t^2 k(t)^2\dd t=\infty .
\]

\parahead{The quadratic term.}
Write $w:=p+iq$. By conservation of mass,
\[
 A+\tfrac12\|w\|_{L^2_x}^2=\tfrac12(\|u\|_{L^2_x}^2-M).
\]
For the linearized flow $p_t=L_-q$, $q_t=-L_+p$ with
the parameters fixed at $Q$ we have
\[
 \frac{\dd}{\dd t}\|w\|_{L^2_x}^2
 =2(q,(L_--L_+)p)=4\int_{\R^2}Q^2pq\dd x
 =\frac1i\int_{\R^2}Q^2(w^2-\bar w^2)\dd x .
\]
In the modulated equation $-\frac12\omega'\Lambda Q$ in $p_t$
contributes the additional quadratic term $-\omega'(p,\Lambda Q)$.

For the one-dimensional critical NLS, Krieger and Schlag~\cite[(3.23)--(3.24)]{KS}
encounter the same difference of squares. They impose
$\lambda_6(\infty)=0$ on the coefficient of a generalized zero
mode and integrate its Riccati equation backwards using an
integrating factor. For the dispersive component $U$ and an
even Schwartz function $\phi$ they bound
\[
 \left|\int_{T_0}^T t^2\int_\R
        \big(U^2-\bar U^2\big)(t,x)\phi(x)\dd x\dd t\right|
\]
uniformly in $T\ge T_0$, see \cite[Lemma~5.12]{KS}. The distorted
Fourier kernel coupling the two spectral branches vanishes at
$\xi=\eta$ by skew-symmetry and at $\xi=-\eta$ by parity.

\parahead{Integration by parts in the amplitude equation.}
Li and L\"uhrmann~\cite{LiLuhrmann} and Chen and L\"uhrmann~\cite{CLkink}
exploit a related cancellation for the one-dimensional cubic NLS
and the sine-Gordon kink, respectively. In both modulation equations
the mixed quadratic symbol contains the difference of the linear
phases as a factor, allowing integration by parts in time.
Here conservation of mass gives
$A'=-\tfrac12\p_t\|w\|_{L^2_x}^2$ directly. The difficulty is
that the radiation can carry positive mass to infinity.
Indeed, for radial data on $\cM$, \eqref{res}--\eqref{scatter} give
\[
 A(t)\longrightarrow0,\qquad
 A(t)+\tfrac12\|w\|_{L^2_x}^2\longrightarrow\tfrac12\|r_+\|_{L^2_x}^2 .
\]
We therefore seek a quadratic invariant of the linearized flow
which agrees with $\|w\|_{L^2_x}^2$ up to a spatially localized
error. For $\sigma:=\diag(1,-1)$ the positive spectral projection
of the free operator $\sigma(-\Delta+\omega)$ maps $(w,\bar w)^t$
to $(w,0)^t$. For the matrix linearization $H_\omega$, let
$P_{\pm,\omega}$ denote the projections onto the positive and negative
continuous spectral subspaces, respectively. We set
$Z:=e^{i\gamma}P_{+,\omega}(w,\bar w)^t$.

The negative spectral component is determined by the positive one.
Indeed, the antilinear involution $\cJ(f,g):=(\bar g,\bar f)$ fixes
$(w,\bar w)^t$ and satisfies $\cJ H_\omega=-H_\omega\cJ$.
Hence $\cJ P_{+,\omega}=P_{-,\omega}\cJ$, see Section~\ref{branchprojections}.
It follows that
\[
 P_{-,\omega}(w,\bar w)^t=\cJ P_{+,\omega}(w,\bar w)^t
 =e^{i\gamma}\cJ Z .
\]
Thus the continuous spectral component of $(w,\bar w)^t$ is
$e^{-i\gamma}Z+e^{i\gamma}\cJ Z$.

For fixed $\omega$, $P_{+,\omega}$ commutes with $H_\omega$
and $H_\omega^*\sigma=\sigma H_\omega$. Thus the linearized
flow preserves $\langle\sigma Z,Z\rangle=\|Z_1\|_{L^2_x}^2-
\|Z_2\|_{L^2_x}^2$. Moreover $P_{+,\omega}-\diag(1,0)$ is
exponentially localized, see Lemma~\ref{loc} and the earlier
estimates of Cuccagna~\cite[Lemma~5.12]{Cuccagna} and Cuccagna
and Tarulli~\cite[Lemma~3.5]{CT}. In particular, for some $c>0$,
\[
 \|e^{c|x|}(Z_1-e^{i\gamma}w)\|_{L^2_x}
 +\|e^{c|x|}Z_2\|_{L^2_x}\lesssim\|e^{-c|x|}w\|_{L^2_x}.
\]
We thus define the corrected mass
\[
 D:=A+\tfrac12\big(\|w\|_{L^2_x}^2-\langle\sigma Z,Z\rangle\big)
   =\tfrac12\big(\|u\|_{L^2_x}^2-M-\langle\sigma Z,Z\rangle\big).
\]
Expanding the squares and applying Cauchy--Schwarz gives
$|D-A|\lesssim\|e^{-c|x|}w\|_{L^2_x}^2$. Thus, if the radiation decays locally, the conditions $D(\infty)=0$ and $A(\infty)=0$ are equivalent.

\parahead{The equations for the corrected mass and the scale.}
Let $\chi(x):=e^{-c\sqrt{1+|x|^2}}$ with $c>0$ small. Suppose that
$\|\chi w(t)\|_{H^2_x}\lesssim\eps k(t)$, where $k(t)$ is the local
decay rate introduced above.
Since $(-\Delta+\omega-Q_\omega^2)Q_\omega=0$ and $(Q_\omega,\p_\omega Q_\omega)=0$,
differentiating $A=(p,Q_\omega)$ gives, by \eqref{real-evolution}
and \eqref{vel},
\[
 |A'(t)|\lesssim\|\chi w(t)\|_{H^2_x}^2
 +|\omega'(t)|\,\|\chi w(t)\|_{L^2_x}\lesssim\eps^2 k(t)^2 .
\]
The quadratic terms in $A'$ cancel in $D'$. Indeed, in the equation
for $Z$ the projection annihilates the phase and scaling directions.
Its time derivative contributes to $D'$ a localized quadratic form
multiplied by $\omega'$. The quadratic nonlinearity
contains $Q_\omega$ and is paired with $w$. The only term without
spatial decay cancels by $\Rea(i|w|^4)=0$, see \eqref{drhs}.
Thus \eqref{vel} and \eqref{sizes} give
\[
 |D'(t)|\lesssim\eps^3 k(t)^3,\qquad
 |B'-2\omega D|+\left|\omega'-\frac{8\omega^2}{I}B\right|
 \lesssim\eps^2 k(t)^2 .
\]
In the formula for $B$ in the model system we substitute
$A'=D'-(D-A)'$ and integrate by parts in time. This gives
\[
 \int_t^\infty(s-t)A'(s)\dd s
 =\int_t^\infty(s-t)D'(s)\dd s+\int_t^\infty(D-A)(s)\dd s .
\]
The boundary term vanishes since $s|(D-A)(s)|\lesssim\eps^2s k(s)^2\to0$.
Thus to bound $B$ in $L^1_t$ we need only one time moment of $D-A$.

The extra factor of $k(t)$ makes the second time moment of $D'$ finite,
\[
 \int_2^\infty t^2|D'(t)|\dd t
 \lesssim\eps^3\int_2^\infty t^2 k(t)^3\dd t
 \lesssim\eps^3\int_2^\infty\frac{\dd t}{t(\log t)^6}<\infty .
\]
For the nonlinear problem we impose $D(\infty)=B(\infty)=0$.
These conditions determine $D(0)$ and $B(0)$, which need not vanish.
Integrating first the equation for $D$ and then the one for $B$ gives, for $t\ge2$,
\[
 |D(t)|\lesssim\frac{\eps^3}{t^2(\log t)^6},\qquad
 |B(t)|\lesssim\int_t^\infty(|D|+\eps^2k^2)\dd s
 \lesssim\frac{\eps^2}{t(\log t)^4}.
\]
Consequently $\int_t^\infty|\omega'|\dd s\lesssim\eps^2(\log t)^{-3}$.
We next prove the local decay estimate and use it to control
differences of solutions satisfying the two conditions at infinity.

\subsubsection{Local decay and the construction of the manifold}
For radial data in $X_3$ set $P:=P_{+,1}$, $Y:=PZ$ and $z:=Y_1$.
On the fixed space $\Ran P$ the radiation equation \eqref{rad} reads
\[
 (i\p_t-H_1+1)Y=P\big(-(|z|^2z,0)^t+\mathfrak F\big).
\]
For $|\omega-1|\lesssim\eps$ and
$\|\chi Y\|_{H^2_x}+|B|+|D|\lesssim\eps k$, \eqref{fbound} gives
$\|\chi^{-1}\mathfrak F\|_{H^2_x}\lesssim\eps^2 k$.
Given $Y(0),\omega(0),\gamma(0)$, we determine $D(0),B(0)$
by the two conditions at infinity.

\parahead{Local decay.}
To obtain the decay $k(t)$ from the linear estimate of Erdo\u{g}an and
Green~\cite{EG} we must exclude bounded solutions at the spectral
thresholds. In the virial argument of Z.~Li~\cite[Section~3.1]{Li}
the boundary terms for $L_+f=g$, $L_-g=f$ must be taken together.
Their sum is $\frac R2\int_{\p B_R}(f-g)^2\dd S+o(1)$. It tends
to zero since $(-\Delta+2)(f-g)=Q^2(3f-g)$, even when $f$ and
$g$ have a common nonzero limit. The coercive estimate in
Appendix~\ref{virial} then applies.

The bound $\||z|^2z\|_{L^1_x}\le\|z\|_{L^2_x}^2\|z\|_{L^\infty_x}$
gives only $O(s^{-1})$. We retain the phases of $z$ and $\bar z$, which have opposite signs.
In Duhamel's formula the sources $f_j$ at times $v_j\le s/4$
propagate for $a_j:=s-v_j$. With $a^{-1}:=a_1^{-1}-a_2^{-1}+a_3^{-1}$,
completing the square in the three kernels gives
\[
 (e^{ia_1\Delta}f_1)\overline{(e^{ia_2\Delta}f_2)}(e^{ia_3\Delta}f_3)
 =e^{ia\Delta}h,\qquad
 \|h\|_{L^1_x}\lesssim\frac{a}{a_1a_2a_3}\prod_{j=1}^3\|f_j\|_{L^1_x}.
\]
Since $3s/5\le a\le3s/2$, we gain the integrable factor $a/(a_1a_2a_3)\lesssim s^{-2}$.
For a localized source $F$ with $\|\chi^{-1}F(v)\|_{L^2_x}\le k(v)$,
the dual Strichartz estimate gives, for $s\ge4$,
\[
 \left\|\int_{s/4}^s e^{i(s-v)\Delta}F(v)\dd v\right\|_{L^2_x}
 \lesssim\|F\|_{L^{4/3}_{t,x}([s/4,s])}
 \lesssim s^{3/4} k(s)\lesssim s^{-1/4}.
\]
Placing the other two factors in $L^2_x$ and $L^\infty_x$ gives
$O(s^{-5/4})$ in $L^1_x$. The spatial weights and \eqref{transfer}
cost at most powers of $L_s$, and $s^{-5/4}L_s^j\lesssim_j k(s)$
for each fixed $j\ge0$. By Lemma~\ref{triple} and \eqref{thirdpack}
the cubic Duhamel integral has local $L^2_x$ norm bounded by
\[
 C\eps^3\int_0^t k(t-s)k(s)\dd s
 \lesssim\eps^3 k(t)\int_0^{t/2}k(s)\dd s\lesssim\eps^3 k(t).
\]
The localized source $\mathfrak F$ contributes $O(\eps^2 k(t))$ by the same estimate.

\parahead{The scaling derivative.}
For data in $X_3$ the direct estimate for the homogeneous
evolution gives local decay $k$ in $L^2_x$ and only
$g:=d\sqrt{L_t}$ in $H^2_x$.
To recover the decay $k$ at order two we commute the equation with $\cD:=t\p_t+\frac12 x\cdot\nabla$.
The additional linear terms in \eqref{scaleeq} are spatially
localized and contain neither a factor of $t$ nor a derivative of $Y$.
Thus the local $L^2_x$ bound suffices to estimate $P\cD Y$
in the weak norm of \eqref{weak3},
\[
 \|P\cD Y\|_{\rm weak}\lesssim\|Y(0)\|_{X_3}+
 \sup_{t\ge0} k(t)^{-1}\|\chi Y(t)\|_{L^2_x}+\eps^2\lesssim\eps ,
\]
see Section~\ref{endpoint-selection}. For $t\ge1$ we have
\[
 t\p_tY=P\cD Y+[\cD,P]Y-\tfrac12 x\cdot\nabla Y,\qquad
 t\|\chi^{1/2}\p_tY\|_{L^2_x}\lesssim\eps g ,
\]
by Lemmas~\ref{loc} and~\ref{two-recovery}. We can now estimate
the Laplacian of $Y$ from the radiation equation.
The interior elliptic estimate gives
\[
 \|\chi Y\|_{H^2_x}\lesssim\eps(k+g/t)\lesssim\eps k,\qquad
 \frac{g}{tk}=\frac{L_t^{5/2}}{t}\lesssim1 .
\]
Reconstructing $w$ by \eqref{recon} gives the required bound
$\|\chi w\|_{H^2_x}\lesssim\eps k$.

\parahead{The norm for differences.}
For differences of iterates, denoted by $\Delta$ below, we
use the same weak norm. In particular,
\[
 \|\chi\Delta Y\|_{L^2_x}\le g\|\Delta Y\|_{\rm weak},\qquad
 \|\Delta Y(0)\|_{X_1}\le\|\Delta Y\|_{\rm weak}.
\]
This norm also controls the global $L^2_x$ norm and the source
in the free equation.
Replacing one factor $k$ by $g$ in the quadratic and cubic
terms gives the two weights
\[
 j_1:=T_tkg\gtrsim\int_t^\infty k(s)g(s)\dd s,\qquad
 n_1:=T_t k^2g\gtrsim\int_t^\infty k(s)^2g(s)\dd s .
\]
We use the distance
\[
 \Delta_*:=\|\Delta Y\|_{\rm weak}+
 \sup_{t\ge0}\left(\frac{|\Delta D|}{n_1}+\frac{|\Delta B|}{j_1}
 +|\Delta\omega|+\frac{|\Delta\gamma|}{T_t}+|\Delta\gamma'|\right).
\]
\parahead{The phase difference.}
Krieger and Schlag~\cite[pp.~10, 38]{KS} identify the growth
of the phase difference as an obstruction to contraction in their
norms and use the Schauder--Tikhonov theorem. Here \eqref{it}
gives $\omega_j'\in L^1_t$ and $|\gamma_j'-\omega_j|\lesssim\eps^2 k^2$
on each iterate. Thus the scale $\ell_j(t)=\omega_j(t)^{-1/2}$
has a limit $\ell_{j,\infty}$. Since $k^2\in L^1_t$, for two
iterates with the same initial phase we have
\[
 \frac{\Delta\gamma(t)}{t}
 =\frac1t\int_0^t\Delta\omega(s)\dd s+O(\eps^2/t)
 \longrightarrow \ell_{1,\infty}^{-2}-\ell_{2,\infty}^{-2}.
\]
This accounts for the weight $T_t^{-1}$ on $\Delta\gamma$.

In the radiation equation the phase difference
contributes at most $C\eps^2\Delta_*T_t k^2$ to
$\|\chi^{-1}\Delta\mathfrak F\|_{L^2_x}$ by \eqref{dradlocal}.
Since $T_t k^2\lesssim g$, this is within the weak source
bound. In the equation for $B$, however, the bound
$|\Delta\gamma|\le T_t\Delta_*$ leads to the factor
$\int_t^\infty T_s k(s)^2\dd s\sim L_t^{-3}$, which is not
integrable in $t$. To recover the lost power of time, write
each leading term of degree $m=2,3$ as a sum of harmonics
$e^{in\gamma}F$. At fixed phase, placing one factor in the weak
norm gives $|\Delta F|\lesssim\eps^{m-1}\Delta_* k^{m-1}g$.
For $n\ne0$ put $\Psi:=e^{in\gamma_1}-e^{in\gamma_2}$. Then
\[
 \Psi'=in\omega_1\Psi+in(\gamma_1'-\omega_1)\Psi
                +in e^{in\gamma_2}\Delta\gamma' .
\]
The last term contains $\Delta\gamma'$ in place of the linearly
growing difference $\Delta\gamma$. Solve for $\Psi$ and integrate
the term $\Psi'F/(in\omega_1)$ by parts. Here $F$ is evaluated
on the second trajectory, so the bound for $t\p_t Y$ above gives
\[
 |F|+t|F'|\lesssim\eps^m k^{m-1}g,\qquad t\ge1 .
\]
Using $|\Psi|\le |n|T_t\Delta_*$, $|\Delta\gamma'|\le\Delta_*$
and $T_t(|\omega_1'|+|\gamma_1'-\omega_1|)\lesssim\eps^2$, we obtain
\[
 \left|\int_t^\infty \Psi F\dd s\right|
 \lesssim\eps^m\Delta_*
 \left(T_t k(t)^{m-1}g(t)+\int_t^\infty k(s)^{m-1}g(s)\dd s\right).
\]
For $m=2,3$ these are the integrable weights $j_1,n_1$,
respectively. Thus we need no time derivative of $\Delta Y$, see \eqref{phaseparts} and \eqref{delint}.

\parahead{The contraction estimate.}
Denote the new iterate by a superscript $+$. We solve for $Y^+$
forward and integrate first $D^+$ and then $B^+$ from infinity.
In the cubic difference we put one factor in the weak norm
and the other two in \eqref{strong3}, see \eqref{thirdpack}.
For the same prescribed data this gives
\[
 \|\Delta Y^+\|_{\rm weak}\lesssim\eps\Delta_*,\qquad
 |\Delta D^+|\lesssim\eps^2\Delta_* n_1,\qquad
 |\Delta B^+|\lesssim\eps\Delta_* j_1 .
\]
Indeed, the contribution of $2\omega D^+$ to $|\Delta B^+|$ is
at most $C\eps^2\Delta_*\int_t^\infty n_1(s)\dd s
\lesssim\eps^2\Delta_* j_1(t)$ since we have already estimated
$\Delta D^+$. We use $B^+$ to determine $\omega^+$ and then
$\omega^+$ to determine $\gamma^+$, see \eqref{update}.
Since $j_1=T_t^{-1}L_t^{-3/2}$ is integrable,
$\Delta_*^+\le C\eps\Delta_*\le\Delta_*/2$ for small $\eps$,
see Section~\ref{endpoint-selection}.

The iterates converge in $C_tL^2_x$ on compact intervals.
Interpolation with the uniform $H^2_x$ bound gives convergence
in $C_tH^s_x$ for $1<s<2$, sufficient to pass to the limit in
the nonlinear terms. This determines the two initial values
$D(0),B(0)$ as functions of the prescribed data.

\parahead{The two conditions defining $\cM$.}
For nonradial data we impose in addition $\beta(\infty)=0$.
The two resulting equations for $\beta(0)$ determine the
Galilean frame in which the limiting velocity vanishes.

For a datum $g$, let $F_\beta(g),F_B(g),F_D(g)$ denote the
differences between its initial values of $\beta,B,D$ and those
selected for the same initial radiation, scale, phase and
center, see Section~\ref{graph-coordinates}. Given $f$ near $Q$, solve
\[
 F_\beta(g)=0,\qquad F_B(g)=0,\qquad
 g:=\mathcal G_{-v}\mathcal L_{-b}f
\]
for $v\in\R^2$ and $b\in\R$. Then $g$ differs from its reference
datum $f_*$ only in $D(0)$, so $\delta(f)=F_D(g)$.

The selected values vanish to first order at $Q$ by \eqref{it}.
The boost $\mathcal G_{-v}Q$ changes $\beta(0)$ by $-v$ and leaves
$B(0)$ unchanged. The variation $i|x|^2Q/4$ in $b$ is radial and
contributes $(|x|^2Q,\Lambda Q)/4=-I/4$ to $B(0)$.
Thus the implicit function theorem gives $v(f)$ and $b(f)$.
Since $(Q,\Lambda Q)=0$, we obtain
\[
 \mathrm{d}b(Q)[h]=\frac4I(\Ima h,\Lambda Q),\qquad
 \mathrm{d}\delta(Q)[h]=(\Rea h,Q).
\]
The two independent conditions $b=0$ and $\delta=0$ therefore
define $\cM$ locally.
For conformal blow-up at time $T$ we require $b=1/T$ and
$\delta=0$. Varying $T$ leaves only $\delta=0$ on the side $b>0$.

At the endpoint $X_3$ we must account for the two weights in
$\p_b g=i|x|^2g/4$. An increment $\tau$ in $b$ changes $g$
by $o(1)$ in $X_3$ and $O(|\tau|)$ in $X_1$.
Lemma~\ref{weak-selection} thus gives an $o(|\tau|)$ remainder
in the chain rule for the selected values.

\subsubsection{Scattering and blow-up at fixed mass}
Along the circle in Figure~\ref{fig:circle} we vary only the phase of
the perturbation. The data lie on $\mathcal H$ precisely when the
mass $\|r_+\|_{L^2_x}^2$ radiated by the reference solution equals
the fixed excess mass. To see why this happens at exactly four values
of the phase, we first relate the scattering state $r_+$ to the
initial radiation $Y(0)$.

\parahead{Local smoothing.}
An error quadratic in $\|Y(0)\|_{X_3}$ need not be small compared
with $\|Y(0)\|_{L^2_x}$. To estimate differences in $L^2_x$ we use local
smoothing for $E(t):=e^{-it(H_1-1)}P$ and its dual,
\[
 \|\chi E(t)g\|_{L^2_{t,x}}\lesssim\|g\|_{L^2_x},\qquad
 \left\|\int_J E(-s)F(s)\dd s\right\|_{L^2_x}
 \lesssim\|\chi^{-1}F\|_{L^2_{t,x}(J\times\R^2)} .
\]
Indeed, in the inner product induced by $\sigma$ on $\Ran P$,
the $TT^*$ kernel $\chi E(t-s)\sigma\chi$ has operator norm
$\lesssim k(|t-s|)$ on $L^2_x$. Since $k\in L^1(\R_+)$, the bounds
are uniform in $J$, see \eqref{tr:smoothing}--\eqref{local-propagator}.
For related estimates in two dimensions, see Mizumachi~\cite{Miz}
in the scalar case and Cuccagna and Tarulli~\cite{CT} in the matrix case.

In the frame of zero limiting velocity, fix the initial scale,
phase and center. Write $\Delta$ for differences of two solutions
on $\cM$ with data within $\eps$ of $Q$ in $X_3$, and $\mathscr W$
for the linear scattering map. Applying the two bounds to
$\Delta Y(0)$ and $\Delta\mathfrak F$ in \eqref{rad}, respectively,
we obtain by Lemma~\ref{massdiff}
\[
 \|\Delta r_+-\mathscr W\Delta Y(0)\|_{L^2_x}
 \lesssim\|\chi^{-1}\Delta\mathfrak F\|_{L^2_{t,x}}
       +\|\Delta(|z|^2z)\|_{L^1_tL^2_x}
 \lesssim\eps\|\Delta Y(0)\|_{L^2_x}.
\]
For $g\in\Ran P$ the second component of $E(t)g$ tends to zero in
$L^2_x$. Hence $\|\mathscr W g\|_{L^2_x}^2=\langle\sigma g,g\rangle$
by conservation of the quadratic form, see Theorem~\ref{masslip}.

\parahead{Rotation of the perturbation.}
For $b_0>0$ put $f_\theta:=\mathcal L_{b_0}(Q+se^{i\theta}p_n)$
as in Proposition~\ref{circle}. Since $(p_n,Q)=0$, the mass is independent
of $\theta$. For the reference datum $f_{*,\theta}$, Section~\ref{intro:sides} gives
\[
 2\delta(f_\theta)=s^2\|p_n\|_{L^2_x}^2-\|r_+(f_{*,\theta})\|_{L^2_x}^2 .
\]
For $f_{*,\theta}$ we have $Y(0)=sY_\theta+O_n(s^2)$ in $L^2_x$, where
$Y_\theta:=P(e^{i\theta}p_n,e^{-i\theta}p_n)^t$.
Comparing with the corresponding soliton, for which $Y(0)=0$,
and taking $\eps=O_n(s)$ gives
\[
 \|r_+(f_{*,\theta})\|_{L^2_x}^2
 =s^2\langle\sigma Y_\theta,Y_\theta\rangle+O_n(s^3).
\]
The potential $Q^2$ couples the two phases. The proof of
Proposition~\ref{circle} gives
\[
 (Y_\theta)_1=e^{i\theta}p_n-
 \frac{e^{-i\theta}Q^2p_n}{2(1+n^2)}+O_{L^2_x}(n^{-3}),\qquad
 (Y_\theta)_2=O_{L^2_x}(n^{-2}).
\]
The term $s^2\|p_n\|_{L^2_x}^2$ cancels in the mass difference.
The cross term contains $\Rea(e^{2i\theta})=\cos(2\theta)$.
By \eqref{circleq} and the differentiated expansion in Proposition~\ref{curv},
\[
 \frac{\delta(f_\theta)}{s^2}
 =\frac{\int Q^2p_n^2\dd x}{2(1+n^2)}\cos(2\theta)
       +O_{C^1_\theta}(n^{-3})+O_{C^1_\theta,n}(s).
\]
The coefficient of $\cos(2\theta)$ is comparable to $n^{-2}$. Dividing
by it leaves a $C^1$ error less than $1/4$ for $n$ large and then $s$ small.
On each of the four intervals $|\cos(2\theta)|\le1/2$ the endpoint signs
are opposite and $|2\sin(2\theta)|\ge\sqrt3$. Hence there is one simple zero
near each $\pi/4+j\pi/2$, $j=0,1,2,3$, and no others, see Figure~\ref{fig:circle}.

\parahead{Crossing at fixed $b$.}
Along the circle $b(f_\theta)$ may vary. At fixed $b$ we replace
$Y_0\ne0$ by $(1+r)Y_0$. The derivative of the reference mass at $r=0$ is
$2\langle\sigma Y_0,Y_0\rangle+O(\eps\|Y_0\|_{L^2_x}^2)>0$
by Proposition~\ref{submass}. Thus we can choose $r$ to offset the mass
change $2\delta$, see Corollary~\ref{masscurve}.

\subsubsection{Evolution on either side of the hypersurface}
To construct the curve in Section~\ref{intro:amplitude}, Merle,
Rapha\"el and Szeftel~\cite[Lemma~2.3, (2.15) and (2.17)--(2.21)]{MRS}
perturb the singular part of a Bourgain--Wang solution blowing up at $t=0$.
Up to a phase, their ansatz is $\lambda_\eta^{-1}P_\eta(x/\lambda_\eta)$,
where $P_\eta$ is a real radial profile with $P_0=Q$.
Scaling preserves its mass. With $I=\|xQ\|_{L^2_x}^2$
as in Section~\ref{intro:lifespan}, they obtain
\[
 \tfrac12\big(\|P_\eta\|_{L^2_x}^2-M\big)
 =-\tfrac I8\eta+o(|\eta|),\qquad
 \lambda_\eta(t)^2=t^2+\eta .
\]
The same $\eta$ determines the forcing in the Riccati equation for
$b_\eta:=-\lambda_\eta\lambda_\eta'=-t$,
\begin{equation}\label{intro:riccati-mrs}
 \lambda_\eta^2 b_\eta'+b_\eta^2=-(t^2+\eta)+t^2=-\eta .
\end{equation}

They solve backwards to $t=-1$. For $\eta>0$ they start at $t=0$,
when the scale is minimal and the quadratic phase vanishes.
Since $P_\eta$ is real and the conjugate of the regular part satisfies the
same hypotheses, the backward estimates for $\overline{u(-t)}$
give forward scattering for $u$.

For $\eta<0$ they prescribe data shortly before the first zero
$-\sqrt{|\eta|}$ of $\lambda_\eta$, when $-\lambda_\eta'=-t/\lambda_\eta$
is large. They verify Rapha\"el's criterion~\cite[Lemma~6]{Raphael}
for log-log blow-up and obtain a blow-up time $T_\eta^*<0$ with
$|T_\eta^*|$ comparable to $\sqrt{|\eta|}$, see
\cite[Proposition~3.1 and Section~4.3]{MRS}.

Here we must \emph{determine the analogue of $\eta$ from the given data}.
In the frame of zero limiting velocity the initial scale, phase, center
and radiation $Y_0$ determine a unique reference datum $f_*\in\cM$,
see Section~\ref{intro:sides}. The radiation need not be radial.
Changing only $D(0)$ by $\delta=\pm h^2$ gives $f_\delta$.
For fixed $b>0$ we compare $\mathcal L_b f_\delta$ with
$\mathcal L_b f_*\in\mathcal H$. If $r_+(f_*)\ne0$, both masses
$M+\|r_+(f_*)\|_{L^2_x}^2\pm2h^2$ exceed $M$ for small $h$.

By the pseudo-conformal symmetry we may first study the solution
with datum $f_\delta$ and restore the quadratic phase $\mathcal L_b$ in
\eqref{comparison-scale}. In physical time the leading terms of \eqref{tr:scaled} give
\begin{equation}\label{intro:riccati-B}
 \ell\ell'=-\frac{4B}{I},\qquad
 \ell^2\frac{\mathrm{d}}{\mathrm{d}t}\left(\frac{4B}{I}\right)
 +\left(\frac{4B}{I}\right)^2=\frac{8D}{I}.
\end{equation}
Recall that $b_\eta=-\tfrac12(\lambda_\eta^2)'$. By the first equation
in \eqref{intro:riccati-B}, $4B/I=-\tfrac12(\ell^2)'$ to leading order.
Comparing the second equation with \eqref{intro:riccati-mrs}, we see that
$8D/I$ plays the role of $-\eta$. The difficulty is that $D$ varies in time.
If $D(0;f_*)\ne0$, the two values $D(0;f_{\pm h^2})=D(0;f_*)\pm h^2$
have the same sign for small $h$.

\parahead{The choice of the comparison time.}
On $\cM$ the corrected mass tends to zero. We must wait until
$D(t;f_*)$ is negligible compared with $h^2$, while the change in
scale due to $\delta$ is still small. The latter is $O(h^2t^2)$
for $1\ll t\ll h^{-1}$, see \eqref{tr:diff0} and Section~\ref{third-early}.
We therefore require
\[
 D(t_{\rm in};f_*)=o(h^2),\qquad ht_{\rm in}=o(1).
\]
Set $L:=\log(1/h)$ and $t_{\rm in}:=1/(hL)$. With
$k(t)=(1+t)^{-1}\log^{-2}(2+t)$ a quadratic bound gives only
$\int_{t_{\rm in}}^\infty k(s)^2\dd s\sim hL^{-3}\gg h^2$.
Integrating the cubic estimate \eqref{sizes} from infinity gives
\[
 |D(t_{\rm in};f_*)|\lesssim\eps^3\int_{t_{\rm in}}^\infty k(s)^3\dd s
 \lesssim\frac{\eps^3}{t_{\rm in}^2(\log t_{\rm in})^6}
 \lesssim\eps^3h^2L^{-4}.
\]

\parahead{The first variation of the corrected mass.}
Write $\Delta D(t):=D(t;f_\delta)-D(t;f_*)$.
Since the initial radiation is fixed, $\Delta D(0)=\delta$.
By \eqref{sharpD},
\[
 \left|\frac{\Delta D(t)}{\delta}-\frac{\Delta D(S)}{\delta}\right|
 \lesssim(\log S)^{-2}+(ht)^2,\qquad 2\le S\le t\le t_{\rm in}.
\]
Letting $h\to0$ at fixed $S,t$ gives
$|\dot D(t)-\dot D(S)|\lesssim(\log S)^{-2}$ for
$\dot D(t):=\left.\p_\delta D(t;f_\delta)\right|_{\delta=0}$.
Thus $\dot D(t)$ has a limit $d_*$ with $|\dot D(S)-d_*|\lesssim(\log S)^{-2}$.
Differentiation at fixed phase leaves two small factors in each cubic
term. Integrating the phase variation by parts then gives
$|d_*-\dot D(0)|\lesssim\eps^2$, see Section~\ref{third-early}.

For $S=h^{-1/5}$ we have $\log S=L/5$ and $h^2S^7=h^{3/5}$.
Combining \eqref{sharpD} with the Taylor estimate
$|\Delta D(S)/\delta-\dot D(S)|\lesssim h^2(1+S)^7$
from \eqref{quant-chord} gives
\[
 \left|\frac{\Delta D(t_{\rm in})}{\delta}-d_*\right|
 \lesssim(\log S)^{-2}+(ht_{\rm in})^2+h^2(1+S)^7\lesssim L^{-2}.
\]
Adding $D(t_{\rm in};f_*)$ and using $\dot D(0)=1$, we obtain
\[
 D(t_{\rm in};f_\delta)=d_*\delta+O(h^2L^{-2}),\qquad
 d_*=1+O(\eps^2)>0 .
\]
The error is uniform in $f_*$, as needed for $C^1$ curves transverse to $\mathcal H$.

\parahead{The choice of $\eta$.}
We choose $\eta$ so that $\lambda_\eta$ and $\ell$ satisfy the same
equation to leading order. Eliminating $b_\eta$ from \eqref{intro:riccati-mrs}
and $B$ from the model system \eqref{intro:riccati-B} gives
\[
 \lambda_\eta^3\lambda_\eta''=\eta,\qquad
 \ell^3\ell''=\ell^2(\ell\ell')'-(\ell\ell')^2=-\frac{8D}{I}.
\]
Thus the constant $\eta$ in the profile equation must be the leading
term of $-8D/I$ at $t_{\rm in}$. We take $\eta:=-8d_*\delta/I=-c_*^2\delta$.

For $f_*=Q$, $Z(t;Q)=0$ and the first variation of
$\langle\sigma Z,Z\rangle$ vanishes. Hence $\dot D(t)=d_*=1$ and
$\tfrac12(\|P_\eta\|_{L^2_x}^2-M)=\delta+o(|\delta|)$.

\parahead{The evolution of the scale.}
On the time scale $h^{-1}$ the forcing can produce $B$ of order $h$,
so $B^2$ can be as large as $D$. Put $r:=ht$ and $m(r):=\ell(t)^2$.
At $r=ht_{\rm in}=L^{-1}\to0$ we have $\ell=\ell_*+O(L^{-2})$ and
$B/h=O(L^{-1})$, see the estimates preceding \eqref{quant-entry}.
Since $m'=-8B/(hI)$ in \eqref{intro:riccati-B}, the limiting initial
value problem for $\delta=\pm h^2$ is
\[
 \tfrac12mm''-\tfrac14(m')^2=\frac{\eta}{h^2}=\mp c_*^2,\qquad
 m(0)=\ell_*^2,\quad m'(0)=0 .
\]
Differentiation gives $mm'''=0$. Thus while $m>0$ it is a
quadratic polynomial. Substituting $m''(0)=2\eta/(h^2\ell_*^2)$
gives the two curves in Figure~\ref{fig:lengths},
\[
 m(r)=\ell_*^2+\frac{\eta r^2}{h^2\ell_*^2}
     =\ell_*^2\mp\frac{c_*^2}{\ell_*^2}r^2 .
\]

We now restore $\mathcal L_b$. For $1-bt>0$ and up to the first
zero, the pseudo-conformal transformation gives the comparison polynomial
\begin{equation}\label{comparison-scale}
 (1-bt)^2m\left(\frac{ht}{1-bt}\right)
 =\ell_*^2(1-bt)^2+\frac{\eta}{\ell_*^2}t^2
 =\ell_*^2(1-bt)^2-\frac{8d_*}{I\ell_*^2}\delta t^2 .
\end{equation}
After division by $t^2/\ell_*^2$ we recover the polynomial
$\lambda_\eta^2$ of Merle, Rapha\"el and Szeftel evaluated at $\ell_*^2(b-1/t)$.
Fix $b>0$. For $\delta=\pm h^2$ the two terms on the right of
\eqref{comparison-scale} are equal in magnitude when $|b-1/t|=c_*h/\ell_*^2$,
see Figure~\ref{fig:focus}.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,>=latex]
 \begin{scope}[x=10.25cm,y=11.2cm]
  \draw[->,thin] (.5,-.008)--(.5,.331) node[above] {$\ell^2$};
  \draw[->,thin] (.485,0)--(1.365,0) node[right] {$t$};
  \draw[black!55,densely dotted] (1,0)--(1,.316);
  \draw[cold,very thick,densely dashed] plot[domain=.5:1.30,samples=91]
      (\x,{(1-\x)^2+\x^2/9});
  \draw[deep,very thick] plot[domain=.5:1,samples=71] (\x,{(1-\x)^2});
  \draw[hot,very thick,dash pattern=on 6pt off 1.6pt on 1pt off 1.6pt]
      plot[domain=.5:.75,samples=51] (\x,{(1-\x)^2-\x^2/9});
  \fill[hot] (.75,0) circle (2pt);
  \fill[deep] (1,0) circle (2pt);
  \fill[cold] (1,.11111111) circle (2pt);
  \node[below] at (.5,-.004) {$\frac{1}{2b}$};
  \node[below,hot] at (.75,-.004) {$\big(b+\frac{c_*h}{\ell_*^2}\big)^{-1}$};
  \node[below,deep] at (1,-.004) {$\frac1b$};
 \end{scope}
 \begin{scope}[shift={(15.18,0)}]
  \draw[cold,very thick,densely dashed](0,3.06)--(.81,3.06);
  \node[right,cold] at (.9,3.06) {$\delta=-h^2$};
  \node[right] at (.9,2.62) {scattering};
  \draw[deep,very thick](0,1.91)--(.81,1.91);
  \node[right,deep] at (.9,1.91) {$\delta=0$};
  \node[right] at (.9,1.47) {conformal blow-up};
  \draw[hot,very thick,dash pattern=on 6pt off 1.6pt on 1pt off 1.6pt](0,.76)--(.81,.76);
  \node[right,hot] at (.9,.76) {$\delta=h^2$};
  \node[right] at (.9,.32) {log-log blow-up};
 \end{scope}
\end{tikzpicture}
\caption{Comparison curves for $\ell(t)^2$ with $c_*h/(b\ell_*^2)=1/3$.
The leftmost dot marks the first zero for $\delta=h^2$. At the reference
blow-up time $t=1/b$, the other two dots give the values $0$ for $\delta=0$
and $(c_*h/(b\ell_*))^2$ for $\delta=-h^2$.}
\label{fig:focus}
\end{figure}

The time between the two zeros is $c_*h/[b(b\ell_*^2+c_*h)]\sim_b h$.
For $\delta=-h^2$ the two terms in \eqref{comparison-scale} add, so
the predicted scale satisfies $\ell(t)\sim_b h$ for $|t-1/b|\le h$.
Since $\|Q_\omega\|_{L^4_x}^4=\ell^{-2}\|Q\|_{L^4_x}^4$, this interval alone
should contribute a term of order $h\cdot h^{-2}=h^{-1}$ to the scattering
size in Theorem~\ref{quantitative-transverse}.

\begin{enumerate}
\setlength{\itemsep}{3pt}
\item \textbf{The corrected mass.}
In deriving \eqref{comparison-scale} we replaced $D$ by $d_*\delta$.
Write $\dd s=\ell^{-2}\dd t$. When $|B|\sim h$, a term $B^3$ in $D_s$
could change $D$ by order $h^3\cdot h^{-1}=h^2$ in a single
$s$-interval of length $h^{-1}$. This is the size of $d_*\delta$ itself.
The coefficient of $B^3$ vanishes. Every cubic term in $D_s$ contains
radiation, see \eqref{tr:scaled}. Local smoothing gives
$|D-d_*\delta|\lesssim h^2/L$ from $t_{\rm in}$ until $\ell=h$
or the second conformal transformation, see \eqref{quant-block}.

\item \textbf{The first zero and the blow-up time.}
For $\delta=h^2$ we remove $\mathcal L_b$. Convergence to $m$
before its first zero gives only $\liminf_{h\downarrow0}hT_{h^2}\ge\ell_*^2/c_*$.
For the upper bound we follow the soliton until $\ell(t_e)=h$.
It is still contracting, with $B(t_e)\gtrsim h$. Averaging the
equation for $B$ controls the mixed terms without radial symmetry
and gives $T_{h^2}-t_e\lesssim h^2/B(t_e)\lesssim h$.

\item \textbf{Continuation past $t=1/b$.}
For fixed $b>0$ the time $t/(1-bt)$ tends to infinity as $t\uparrow1/b$.
For $\delta=-h^2$, stopping there would miss half the leading term in
\eqref{quant-four}, see Section~\ref{intro:lifespan}.
We write $\mathcal L_b=\mathcal L_{b-a}\mathcal L_a$ with $a:=Kh$ and
$K$ a large constant independent of $b$ and $h$. Removing only
$\mathcal L_{b-a}$ gives the time $s(t):=t/(1-(b-a)t)$ with $s(1/b)=1/a$.
For the role of quadratic oscillations in focusing, see Carles and Keraani~\cite{CK}.
\end{enumerate}

\parahead{Contraction for $\delta=h^2$.}
Take $b=0$ and let $t_e$ be the first time at which $\ell=h$. Put
$\xi:=h\int_0^t\ell(v)^{-2}\dd v$, $p:=B/h$ and $\widehat D:=D/h^2$.
On $[\xi_0,\xi_e]:=[\xi(t_{\rm in}),\xi(t_e)]$, \eqref{quant-block} gives
\[
 (\log\ell^2)_\xi=-8p/I+e_m,\qquad
 p_\xi=2\widehat D-4p^2/I+e_p,\qquad
 \int_{\xi_0}^{\xi_e}(|e_m|+|e_p|)\dd\xi\lesssim L^{-1}.
\]
Since $\widehat D_\xi=h^{-3}D_s$, we need local decay on intervals
of $s$-length $h^{-1}$. On each interval $J_j$ of length $\theta/h$ we fix the scale
at its left endpoint value $\mu_j$. Since $|(\log\ell)_s|\lesssim h$,
the relative change in scale is $O(\theta)$. In coordinates centered
at the soliton put $\mathcal A_0:=\|\chi\,\ell Z(t,\ell\,\cdot)\|_{L^2_x}$.
By \eqref{tr:frozen} the change of potential produces a localized
term of size $O(\theta\mathcal A_0)$. By the smoothing estimate
\eqref{endpointdual} its contribution to $\|\mathcal A_0\|_{L^2_s(J_j)}$
is at most $C\theta\|\mathcal A_0\|_{L^2_s(J_j)}$, uniformly in $|J_j|$.
We take $C\theta<1/2$ and absorb this term, see \eqref{tr:closeA}.

Together with the decay of the radiation from earlier intervals,
this gives \eqref{thirdwindows}. For instance, the contribution
of $O(h^2\mathcal A_0)$ in $D_s$ to the variation of $\widehat D$
is bounded, for $0<\alpha<1/2$, by
\[
 C\int_{J_j}\mathcal A_0\dd s
 \lesssim h^{-1/2}\|\mathcal A_0\|_{L^2_s(J_j)}
 \lesssim\mu_j^\alpha/L .
\]

Over an interval of length $O(L)$ the bound
$|\widehat D-d_*|\lesssim L^{-1}$ allows an accumulated error
of order one. We compare instead with $d_e:=\widehat D(\xi_e)$.
The exponential decrease of $\ell$ on successive intervals of
fixed $\xi$-length gives, by Section~\ref{sec:uniform-rates},
\[
 \int_{\xi_0}^{\xi_e}|\widehat D-d_e|\dd\xi
 \le\int_{\xi_0}^{\xi_e}(v-\xi_0)|\p_v\widehat D(v)|\dd v
 \lesssim\sum_{j\le CL}(1+j)(hL^2+e^{-cj}/L)\lesssim L^{-1}.
\]
With $c_e:=\sqrt{8d_e/I}$ put $\bar p:=(Ic_e/4)\tanh(c_e\xi)$.
Then
\[
 \left(\p_\xi+\tfrac4I(p+\bar p)\right)(p-\bar p)=2(\widehat D-d_e)+e_p .
\]
Since $p$ is bounded on an initial interval of length $O(1)$
and positive thereafter, the integrating factor from $v$ to $\xi$
is bounded by $C\cosh(c_e v)/\cosh(c_e\xi)\lesssim e^{-c_e(\xi-v)}$.
Variation of constants and $|p(\xi_0)|+\xi_0\lesssim L^{-1}$ give $\|p-\bar p\|_{L^1_\xi}\lesssim L^{-1}$.
Integrating the equation for $\log\ell^2$ and using
$h\dd t=\ell^2\dd\xi$ yields
\[
 \ell^2=\frac{\ell_*^2}{\cosh^2(c_e\xi)}(1+O(L^{-1})),\qquad
 ht_e=L^{-1}+\int_{\xi_0}^{\xi_e}\ell^2\dd\xi
     =\frac{\ell_*^2}{c_*}+O(L^{-1}),
\]
since $c_e=c_*+O(L^{-1})$ and $1-\tanh(c_e\xi_e)\lesssim h^2$.

\parahead{Blow-up without radial symmetry.}
At $t_e$ the perturbation at unit scale is small in $H^1_x$,
$B_e\gtrsim h$ and $\ell_e^2|E_G|\lesssim(\eps^2+h^2)B_e^2$,
where $E_G$ is the energy in the frame of zero momentum.
The upper bound on the remaining lifespan in \cite[(4.18)]{MRS}
is stated for radial data. Proposition~\ref{exitcrit} gives the bound
$T-t_e\lesssim\ell_e^2/B_e$ without radial symmetry.

Let $g$ be the projection of the perturbation onto the positive spectral
subspace of the linearization $H_1$ at $e^{it}Q$. For
$X^2:=\tfrac12\langle\sigma(H_1-1)g,g\rangle$, \eqref{exitenergy} gives
$2D-4B^2/I=2X^2-2\ell^2 E_G$ to leading order.
The mixed terms in \eqref{exitode} have no sign, but we can bound their
time averages. Near the threshold $1$, $X$ need not control $\|g\|_{L^2_x}$
in \eqref{tr:smoothing}. To account for $H_1-1$ in the $TT^*$ argument,
we integrate the dispersive bound \eqref{local-propagator} once in time.
Since $\int_v^\infty k(s)\dd s\lesssim1/\log(2+v)$, we obtain
\[
 \frac1J\int_0^J\|\chi e^{-ivH_1}g\|_{L^2_x}^2\dd v
 \lesssim\frac{X^2}{\log(2+J)},\qquad J\ge1,
\]
see \eqref{exitavg}. We choose $J$ large enough to absorb the resulting
bound $C|B|X/\sqrt{\log(2+J)}$ into $X^2$ and a small multiple of $B^2$.

To use the same linearized operator as the soliton contracts, we rescale at
the left endpoint of each interval as in \eqref{tr:frozen}. Set $t_0:=t_e$
and write $\ell_j:=\ell(t_j)$, $B_j:=B(t_j)$ and $X_j:=X(t_j)$.
Averaging over $[0,J]$ in the variable $v:=(t-t_j)/\ell_j^2$ gives
$t_{j+1}:=t_j+J\ell_j^2$. For this fixed $J$ we take the perturbation
small enough that $|\ell(t)/\ell_j-1|\ll1$ on $[t_j,t_{j+1}]$,
see \eqref{exitwindow}.

Set $L_j:=\ell_j e^{-\kappa B_j}$. In the increment of $\log L_j$,
the term $-\kappa JX_j^2$ from \eqref{exitstep} absorbs the error
$O_J(X_j^2)$ in $\log\ell$ once $\kappa$ is sufficiently large.
Since $JB_j\ll1$ and $L_j\sim\ell_j$, we obtain
\[
 \frac{B_{j+1}}{B_j}\ge e^{-JB_j/I}\ge\sqrt{\frac{L_{j+1}}{L_j}},
 \qquad
 \frac{L_j^2}{B_j}-\frac{L_{j+1}^2}{B_{j+1}}
 \ge(1-e^{-3JB_j/I})\frac{L_j^2}{B_j}
 \gtrsim J\ell_j^2=t_{j+1}-t_j .
\]
Summing gives $t_j\uparrow T<\infty$ and $T-t_j\lesssim\ell_j^2/B_j$.
Hence $\ell_j\to0$. On $[t_j,t_{j+1}]$ we have
$\|\nabla u(t)\|_{L^2_x}\sim\ell_j^{-1}$, so $T=T_{h^2}$ and
$T-t_e\lesssim\ell_e^2/B_e\lesssim h$, proving \eqref{quant-t}.

Moreover $(T-t)\|\nabla u(t)\|_{L^2_x}\lesssim\ell_j/B_j
\lesssim\sqrt{\ell_e\ell_j}/B_e\to0$.
This excludes the lower bound $c/(T-t)$ for the gradient norm.
Since the mass is slightly above $M$, the rate alternative in
\cite[Theorem~4(ii)]{MMRS} gives log-log blow-up, see Section~\ref{generalclass}.
Restoring the quadratic phase gives blow-up at $T/(1+bT)$ if $1+bT>0$
and the expanding soliton in \eqref{expanding} if $1+bT=0$.

\parahead{Scattering for $\delta=-h^2$.}
Let $v$ be the solution with datum $\mathcal L_a f_{-h^2}$, where $a=Kh$.
The comparison scale for $v$ in \eqref{comparison-scale} stays bounded
away from zero for fixed $K$. It equals $c_*/(K\ell_*)$ at $s=1/a$ and
returns to within $O(K^{-2})$ of $\ell_*$ at $s=2/a$, see \eqref{lcurve}.

We control $v$ on $[0,2/a]$. For $u:=u_{-h^2,b}$ we have
$u=\mathcal C_{b-a}v$ as long as $0\le s=t/(1-(b-a)t)\le2/a$.
If $b\le a/2$, then $s\uparrow1/(a-b)\le2/a$ as $t\to\infty$.
Thus $e^{-it\Delta}u(t)=\mathcal L_{b-a}e^{-is\Delta}v(s)$ converges
by \eqref{free-conformal} and continuity of $v$ at $1/(a-b)$.

Suppose $b>a/2$. We reach $s=2/a$ at $t_*:=2/(2b-a)>1/b$.
For $t\ge t_*$ we return to the time $q:=t/(1-bt)$ and write
$u=\mathcal C_b U$ with the signed factor $(1-bt)^{-1}$, see
Figure~\ref{fig:join}. Equating the two expressions for $u(t_*)$ gives
\[
 q(t_*)=-2/a,\qquad U(-2/a,x)=-e^{-ia|x|^2/4}v(2/a,-x).
\]
As $t\to\infty$, $q(t)\uparrow-1/b$. If $U$ extends to this time,
we compare it with the free solution which agrees with $U$ at $-1/b$.
By \eqref{free-conformal}, valid also for $1-bt<0$, this free solution
transforms into $e^{it\Delta}u_+$ with $u_+:=\mathcal L_b e^{i\Delta/b}U(-1/b)$.
Since $\mathcal C_b$ preserves the $L^2_x$ norm, we obtain by continuity
\[
 \|u(t)-e^{it\Delta}u_+\|_{L^2_x}
 =\|U(q)-e^{i(q+1/b)\Delta}U(-1/b)\|_{L^2_x}\longrightarrow0 .
\]
The datum for $U$ is independent of $b$, and $-1/b$ ranges over
$(-2/a,0)$ as $b$ varies in $(a/2,\infty)$. It therefore suffices
to continue $U$ to $q=0$.

To control the scale on this interval of length $2/(Kh)$, we integrate
its equation twice. For the local radiation norm $\mathcal A$ this
leads to $R\int_{J_R}\mathcal A^2\dd q$ on
$J_R:=\{q\in[-2/a,0]:R\le1-q<2R\}$. The dispersive bound
$\mathcal A\lesssim R^{-1}$ gives only $O(1)$ on each dyadic interval.
By \eqref{in:cancel} the spatially constant part of the incoming wave
cancels. The tail $\int_{\sqrt R}^\infty k(v)\dd v\lesssim(\log R)^{-1}$
then gives $R\int_{J_R}\mathcal A^2\dd q\lesssim(\log R)^{-2}$ for $R\ge2$,
see \eqref{in:boot2}. This bound is summable over dyadic $R$ and yields
the desired continuation, see Section~\ref{incoming}.

\parahead{The scattering size.}
The soliton contributes $\|Q\|_{L^4_x}^4/\ell^2$ per unit time. In the two variables $r=hs$ and $r'=hq$ the corresponding
approximations to $\ell^2$ are
\[
 m_-(r)=\ell_*^2(1-Kr)^2+c_*^2r^2/\ell_*^2,\qquad
 m_U(r')=\ell_*^2+c_*^2(r')^2/\ell_*^2 .
\]
Near $r'=0$ the error in $D/h^2$ need not be small.
In the integrated scale equation \eqref{scale-primitive}, a variation
of $D/h^2$ at time $y\le r'\le0$ contributes to the error in $\ell^2$
with a factor $(r'-y)^2\le y^2$. This gives an error $O_K(L^{-1})$
when we integrate $1/m_U$ in place of $\ell^{-2}$ in $r'$, uniformly
on subintervals. The same bound holds for $1/m_-$ in $r$.
By Lemma~\ref{radiation-fourth} the radiation contributes
$O_K(h^{1/4})$ to the rescaled space-time integral.

Set $y:=(b-1/t)/h$, so $t=1/b$ corresponds to $y=0$ for $b>0$. Since $y=K-1/r$ in the first integral
and $y=-1/r'$ in the second, both $\dd r/m_-(r)$ and
$\dd r'/m_U(r')$ become $\dd y/(\ell_*^2y^2+c_*^2/\ell_*^2)$.
When a change of variables at $t_*$ is needed, the intervals
meet at $y=K/2$. In either case $y$ runs from $-\infty$ to $b/h$.
Integration gives \eqref{quant-four} uniformly in $b$.

\subsection{Notation and local theory}\label{sec:local}
We use $A:=B$ or $B=:A$ to define $A$. For $A,B\ge0$, $A\lesssim B$
means $A\le CB$, and $A\sim B$ means $cB\le A\le CB$ with $0<c\le C$.
Unless indicated otherwise the constants may depend on the regularity
index and fixed cutoffs but are uniform in the small data and the time interval.

For complex-valued functions and two-component vectors we use
the real $L^2_x$ inner products
\[
 (f,g):=\Rea\int_{\R^2} f(x)\overline{g(x)}\dd x,\qquad
 \langle F,G\rangle:=(F_1,G_1)+(F_2,G_2).
\]
When using the Hermitian inner product we take it linear in the first
argument. For $\xi\in\R^2$ we write
\[
 \la\xi\ra:=(1+|\xi|^2)^{1/2},\qquad
 \widehat f(\xi):=\frac{1}{2\pi}\int_{\R^2} e^{-ix\cdot\xi}f(x)\dd x .
\]
For a time interval $J$ and $1\le p,q<\infty$ we use the norms
\[
 \|u\|_{L^q_tL^p_x(J)}
 :=\left(\int_J\left(\int_{\R^2}|u(t,x)|^p\dd x\right)^{\frac{q}{p}}\dd t\right)^{\frac{1}{q}},
 \qquad
 \|f\|_{H^m_x}:=\|\la\xi\ra^m\widehat f\|_{L^2_\xi}.
\]
We use the essential supremum for infinite exponents, write $L^p_{t,x}$ for
$p=q$ and omit $J$ when it is fixed.

Finiteness of the $L^4_{t,x}$ norm gives a criterion for continuation
on finite intervals and for scattering on half-lines, see Cazenave
and Weissler~\cite{CWlocal}. By scattering in $X_N$ we mean
convergence of the free profile $e^{-it\Delta}u(t)$ in $X_N$ as $t\to\infty$.

Regularity in $X_k$, $k\ge0$ an integer, persists on compact intervals of
existence. On sufficiently short intervals $J$ about $t_0$ we have
\[
 \sum_{|\alpha|+|\nu|\le k}
 \|x^\alpha\p^\nu u\|_{L^\infty_tL^2_x(J)\cap L^4_{t,x}(J)}
 \lesssim_k\|u(t_0)\|_{X_k}.
\]
We may take the same $J$ for nearby data. For $k\ge3$ the flow is
smooth in $X_k$, see Section~\ref{local-estimates}.

\subsection{Organization of the paper}
Section~\ref{linear} gives the linear estimates and the local
decay of the cubic term. In Section~\ref{sec:graphs} we construct
the two manifolds. To separate the estimates for the scale
from those for the center, we first study radial perturbations
in Section~\ref{sec:radial}. We work there with $N\ge12$ to
control six derivatives before the second conformal change of
variables. Section~\ref{generalentry} treats the center and boost
and proves the blow-up criterion.

In Section~\ref{sec:three} we prove the classification in $X_3$.
By persistence of regularity the same classification holds on
restriction to $X_N$ for $N>3$.
Section~\ref{sec:uniform-rates} gives the uniform estimates for the
lifespan and the scattering size. In Section~\ref{massmetric}
we study the radiation map, perturbations at fixed mass and curves
tangent to $\mathcal H$ at $Q$.

Appendix~\ref{gap} gives a second proof of the spectral gap and
threshold regularity. Appendix~\ref{virial} uses the bounds on $Q(0)$
from Appendix~\ref{gap} to prove virial coercivity.
Appendix~\ref{indep-calc} verifies the compact interval bounds independently.

\noindent\textbf{Acknowledgments.}
My interest in this problem goes back to my days as a Ph.D.~student,
when I first came across it in Jean Bourgain's
survey~\cite{BourgainProblems}. I am grateful to Dallas Albritton,
Marius Beceanu, Baoping Liu, Kenji Nakanishi, Wilhelm Schlag and
Guixiang Xu for many inspiring discussions over the years,
including those on topics related to this problem.

\noindent\textbf{AI statement.}
I used OpenAI's Codex, GPT-5.6, GPT-6.0 and GPT-6.3 to assist with
mathematical computations, to check the references and to refine
the exposition.

\section{The linearized flow and the cubic interaction}\label{linear}
The construction of $\cM$ requires integrable decay of the
radiation near the soliton. The free dispersive estimate in
two dimensions gives only $O(t^{-1})$.
We prove that the Duhamel integral in the radiation equation
preserves the local decay rate $k(t)=(1+t)^{-1}\log^{-2}(2+t)$,
see Lemma~\ref{linmap}.

For the linearized flow the gain comes from the regularity of the
two spectral thresholds. After recalling the local theory in $X_N$,
we exclude nonzero eigenvalues and bounded threshold states and
derive the weighted dispersive estimate~\eqref{disp}. The cubic term is not localized near the soliton.
Estimating its $L^1_x$ norm directly leads to a logarithmic loss. We avoid this loss by retaining
the phases of the three free evolutions and completing the square
in their product.

\subsection{Local theory and linearization}
\subsubsection{Local estimates in the weighted spaces}\label{local-estimates}
We use the local $L^2_x$ theory of Cazenave and
Weissler~\cite[Theorem~1.2]{CWlocal} with $s=0$, see also Killip,
Tao and Vi\c{s}an~\cite[Theorem~1.4]{KTV}. A solution on $[t_0,T)$
with finite $L^4_{t,x}$ norm extends through $T$ if $T<\infty$
and scatters in $L^2_x$ if $T=\infty$. Conversely, if $u$ scatters
to $u_+$, the Strichartz estimate~\cite{Strichartz} gives
\[
 \|e^{i(t-S)\Delta}u(S)\|_{L^4_{t,x}([S,\infty))}
 \le C\|u(S)-e^{iS\Delta}u_+\|_{L^2_x}
       +\|e^{it\Delta}u_+\|_{L^4_{t,x}([S,\infty))}\longrightarrow0
\]
as $S\to\infty$. Take $S$ so large that the left side is at most $\eta$.
For $J=[S,R]$ Duhamel's formula gives
$\|u\|_{L^4_{t,x}(J)}\le\eta+C\|u\|_{L^4_{t,x}(J)}^3$.
If $8C\eta^2<1$, continuity in $R$ gives a bound of $2\eta$ for
all $R>S$. This proves finiteness of the full norm on $[t_0,\infty)$.

For the weighted estimate we use the local argument of
Carles~\cite[proof of Lemma~6.1]{Carles} for the cubic equation
in two dimensions with vanishing potential. Write $S_k(u;J)$ for the
sum in Section~\ref{sec:local} and $A_k(u;J)$ for its $L^4_{t,x}$
part. Let $\Phi(u)$ denote the cubic Duhamel term based at
$t_0\in J$. For $k\ge1$ and $|J|$ sufficiently small we have
\[
 S_k(e^{i(t-t_0)\Delta}f;J)\lesssim_k\|f\|_{X_k},\qquad
 S_k(\Phi(u);J)\lesssim_k A_{k-1}(u;J)^2 A_k(u;J).
\]
Indeed, apply the Strichartz estimates~\cite[Theorem~1.2]{KT}
with pairs $(\infty,2)$ and $(4,4)$ to $x^\alpha\p^\nu v$ for
$|\alpha|+|\nu|\le k$, where $v$ is the free evolution or $\Phi(u)$.
Since $[\Delta,x_j]=2\p_j$, we absorb the commutator contribution
$C_k|J|S_k(v;J)$ by taking $C_k|J|\le1/2$. In each cubic product
we put $x^\alpha$ on a factor of highest derivative order.
The other two carry at most $k-1$ derivatives, which gives the second
bound by H\"older's inequality.

Replacing one factor by $h$ gives
$A_k(\mathrm d\Phi(u)h;J)\le C_k A_k(u;J)^2 A_k(h;J)$.
Choose $\eta>0$ with $4C_k\eta^2\le1/2$. Shorten $J$ until the free evolution
has $A_k$ norm less than $\eta$, also for nearby data. On the
ball $A_k\le2\eta$ the map $u\mapsto e^{i(t-t_0)\Delta}f+\Phi(u)$
has Lipschitz constant at most $1/2$ in $A_k$ and maps the ball
into itself since $\Phi(0)=0$.
The cubic map is smooth. The implicit function theorem in this
norm and the $S_k$ estimate give smooth dependence in $C_tX_k(J)$.

On a compact interval of existence of the $L^2_x$ solution,
induction at order $k-1$ gives a finite partition into intervals $J$ with $C_k A_{k-1}(u;J)^2\le1/2$.
Absorption yields $S_k(u;J)\lesssim_k\|u(t_0)\|_{X_k}$.
On $[s,t]\subset J$ the same bound for the Duhamel term gives
$\|u(t)-e^{i(t-s)\Delta}u(s)\|_{X_k}\lesssim_k A_k(u;[s,t])^3$.
Thus the free profile is Cauchy in $X_k$ at each finite endpoint,
so the solution continues in $X_k$ throughout the interval.
Omitting the weights gives persistence in $H^k_x$.

\subsubsection{The linearized operator and the generalized kernel}
For a perturbation $h=p+iq$ write $\vct h:=(h,\bar h)^t$.
The linear terms in the expansion
\[
 |Q_\omega+h|^2(Q_\omega+h)
  =Q_\omega^3+Q_\omega^2(2h+\bar h)
       +Q_\omega(h^2+2|h|^2)+|h|^2h
\]
couple $h$ to $\bar h$. We therefore use
$\sigma:=\diag(1,-1)$, $I_1 f:=(f,0)^t$, $\pi_1:=\diag(1,0)$,
$\pi_2:=1-\pi_1$ and $\cJ(f,g):=(\bar g,\bar f)$.
For the pairing of vectors, see Section~\ref{sec:local}. Substitution of
$e^{it\omega}(Q_\omega+h)$ into \eqref{nls} gives the linearized
equation $i\p_t\vct h=H_\omega\vct h$ on $L^2(\R^2;\mathbb C^2)$
with domain $H^2(\R^2;\mathbb C^2)$, where
\[
 H_\omega:=\sigma(-\Delta+\omega)+V_\omega,\qquad
 V_\omega:=Q_\omega^2\begin{pmatrix}-2&-1\\1&2\end{pmatrix},
 \qquad L_{\pm,\omega}:=-\Delta+\omega-(2\pm1)Q_\omega^2.
\]
At unit scale we write $H:=H_1$, $V:=V_1$ and $L_\pm:=L_{\pm,1}$.
The generator in the variables $(p,q)$ is $(L_-q,-L_+p)$.
For all $\omega>0$ we have $H_\omega^*\sigma=\sigma H_\omega$
and $\cJ H_\omega=-H_\omega\cJ$.

The ground state is smooth, $Q'(r)<0$ for $r>0$, and all derivatives
decay exponentially, see Chang, Gustafson, Nakanishi and
Tsai~\cite[proof of Lemma~2.1]{CGNT} and Z.~Li~\cite[Lemma~2.2]{Li}.
By Weinstein's variational estimates~\cite{WeinsteinMod},
see also \cite[Lemma~2.2]{CGNT}, we have
\[
 L_-\ge0,\qquad \ker L_-=\operatorname{span}\{Q\},\qquad
 (L_+p,p)\ge0\quad\text{for }p\perp Q .
\]
The nondegeneracy result of \cite[Lemma~2.1]{CGNT} gives
$\ker L_+=\operatorname{span}\{\p_1Q,\p_2Q\}$. In particular
$L_+$ is invertible on radial functions since its essential
spectrum starts at one.

For general $\omega>0$ we suppress the index $\omega$ in $Q,L_\pm$
and denote differentiation with respect to $\omega$ by a dot.
Recall that $I=\|xQ_1\|_{L^2_x}^2$. Set
\[
 R:=|y|^2Q,\qquad \rho:=L_+^{-1}R,\qquad
 I_\omega:=\|yQ\|_{L^2_y}^2=\frac{I}{\omega},
\]
where the inverse is taken on radial functions. The exponential
decay of $\rho$ and its derivatives follows from
\cite[Lemma~2.2]{Li} by scaling. Since $2\omega\dot Q=\Lambda Q$
and the mass is independent of $\omega$, we have $(Q,\Lambda Q)=0$.
Differentiating the equation for $Q$ in $\omega$ and $y_j$ and
using $[-\Delta,|y|^2]=-4\Lambda$ gives
\begin{align}
 L_+ \Lambda Q=-2\omega Q,\qquad L_-R=-4\Lambda Q,\qquad
 L_-(y_jQ)=-2\p_jQ,\qquad L_+\p_jQ=0,\label{chain}\\
 (\Lambda Q,R)=-I_\omega,\quad (\dot Q,R)=-\frac{I_\omega}{2\omega},\quad
 (Q,\rho)=\frac{I_\omega}{2\omega},\quad
 (y_jQ,\p_kQ)=-\frac{1}{2} M\delta_{jk}.\label{pairing}
\end{align}
Indeed, $(\Lambda Q,R)=\int |y|^2(Q^2+\frac{1}{2} y\cdot\nabla Q^2)=-I_\omega$
and $2\omega(Q,\rho)=-(\Lambda Q,L_+\rho)=I_\omega$.

The generalized kernel has dimension eight, see
Weinstein~\cite[Appendix~B]{WeinsteinMod}, \cite[Section~2.1]{CGNT}
and \cite[(2.4)]{Li}. In our normalization the action of
$(p,q)\mapsto(L_-q,-L_+p)$ on a basis is given by
\[
 \begin{aligned}
 (\rho,0)&\longmapsto(0,-R)\longmapsto(4\Lambda Q,0)
 \longmapsto(0,8\omega Q)\longmapsto0,\\
 (0,y_jQ)&\longmapsto(-2\p_jQ,0)\longmapsto0 .
 \end{aligned}
\]

The complementary subspace is given by
\begin{equation}\label{perp}
 p\perp Q,R,y_jQ,\qquad q\perp\Lambda Q,\rho,\p_jQ .
\end{equation}

Invariance follows from \eqref{chain} and complementarity from
\eqref{pairing} and parity. On this subspace we have
\[
 (L_+p,p)+(L_-q,q)\sim\|p\|_{H^1_x}^2+\|q\|_{H^1_x}^2 .
\]
At unit scale this is \cite[Proposition~2.1, (2.8) and (2.10)]{Li}.
Scaling gives uniform constants for $\omega$ near one. For coercivity
it suffices to impose $q\perp\Lambda Q,\rho$ on the imaginary part.
The conditions $q\perp\p_jQ$ ensure that
$(L_-q,y_jQ)=-2(q,\p_jQ)=0$.

After complexification we denote the projections onto the
generalized kernel and \eqref{perp} by $P_{0,\omega}$ and
$P_{c,\omega}$, respectively. The integral kernel of $P_{0,\omega}$ is a
finite sum of products of smooth exponentially decaying functions
by \eqref{pairing} and \eqref{perp}.

\subsection{Exclusion of modes and bounded threshold states}

For a class of self-similar blow-up profiles of mass-supercritical
NLS, Z.~Li~\cite{LiStability} proved asymptotic stability under a
mode stability assumption. He verified this assumption for slightly
mass-supercritical NLS in dimensions one through ten, treating low
and high energies separately~\cite{LiLow,Li}. In the same dimensions
Li~\cite[Theorem~1.1]{Li} also excluded nonzero eigenvalues and
threshold resonances in the sense of \cite[Definition~3.1]{Li} for
the linearization at the mass-critical ground state.

In two dimensions the condition on threshold
solutions in \cite[(3.1)]{Li} is
$\la x\ra^{-\frac{1}{2}-\eta}v\in L^2(\R^2)$ for every $\eta>0$.
A bounded solution tending to a nonzero constant lies outside
this class. Indeed, for $0<\eta<\frac{1}{2}$ and $R$ large,
\[
 \int_{|x|>R}\la x\ra^{-1-2\eta}|v(x)|^2\dd x
 \gtrsim \int_R^\infty r^{-2\eta}\dd r=\infty .
\]
To verify the regularity hypothesis in \cite[Definition~4.3]{EG}, we must also
exclude these bounded solutions.

We follow the linear Liouville argument in \cite[Section~3.1]{Li},
originating in the work of Martel and Merle~\cite{MMliouville,MMasym}
on generalized KdV. We apply the virial identity to the stationary
equations, evaluate the boundary terms at infinity and use the
coercivity estimate of Appendix~\ref{virial}.

\begin{lemma}\label{spec}
For $\omega>0$ the spectrum of $H_\omega$ consists of the eigenvalue zero
and the purely continuous essential spectrum $(-\infty,-\omega]\cup[\omega,\infty)$.
For $\lambda=\pm\omega$, the only bounded solution of
$(H_\omega-\lambda)v=0$ is $v=0$. For each nonnegative integer $s$,
\[
 \sup_{t\in\R}\|e^{-itH_\omega}P_{c,\omega}f\|_{H^s_x}
 \lesssim_{s,\omega}\|f\|_{H^s_x}.
\]
The bound is uniform for $\omega$ near one.
\end{lemma}
\begin{proof}
By scaling we may take $\omega=1$. Along the linear flow
\[
 \frac{1}{2}\p_t\big((L_+p,p)+(L_-q,q)\big)
 =(L_+p,L_-q)-(L_-q,L_+p)=0 .
\]
Coercivity on \eqref{perp} gives the $H^1_x$ bound.
On complexifying, the complement in \eqref{perp} is the
$\sigma$-orthogonal complement of the generalized kernel. Hence
\[
 P_c^*=\sigma P_c\sigma,\qquad
 (e^{-itH}P_c)^*=\sigma e^{itH}P_c\sigma .
\]
Duality gives the $H^{-1}_x$ bound and interpolation the $L^2_x$ bound.
For $r=0,1$ and $k\ge0$ the graph norms satisfy
\[
 \|w\|_{H^{2k+r}_x}\sim_k\sum_{j=0}^k\|H^jw\|_{H^r_x}.
\]
Indeed, the upper estimate for the sum follows from the product rule.
For the converse, iterate
$\|w\|_{H^{s+2}_x}\lesssim_s\|Hw\|_{H^s_x}+\|w\|_{H^s_x}$
using the bounded derivatives of $V$. Commuting the powers of $H$
through the group proves the assertion for all integer orders.

For $\Ima z>0$ the resolvent on this complement is
$i\int_0^\infty e^{itz}e^{-itH}P_c\dd t$, with operator norm
at most $\frac{C}{|\Ima z|}$. Integrating over negative times gives the resolvent in the lower half-plane.
Multiplication by $V$ is compact from $H^2_x$ to $L^2_x$ by local
compactness and exponential decay. Outside the essential spectrum of the free operator the factorization
\[
 H-z=\big(1+V(\sigma(-\Delta+1)-z)^{-1}\big)
                         (\sigma(-\Delta+1)-z)
\]
reduces invertibility to injectivity by the Fredholm alternative.
Conversely, for $\lambda=\pm(1+|\xi|^2)$ let $e_\pm$ be the
corresponding unit coordinate vector and choose
$\psi\in C_c^\infty(\R^2)$ with $\|\psi\|_{L^2_x}=1$. The functions
\[
 w_R(x):=R^{-1}\psi(\frac{x}{R})e^{ix\cdot\xi}e_\pm
\]
satisfy $\|w_R\|_{L^2_x}=1$ and
$\|(H-\lambda)w_R\|_{L^2_x}\lesssim_\xi R^{-1}$.
Each derivative on the cutoff gains $R^{-1}$ and
$\|Vw_R\|_{L^2_x}\le R^{-1}\|\psi\|_{L^\infty_x}\|V\|_{L^2_x}$.
The bound $\|w_R\|_{L^\infty_x}\lesssim R^{-1}$ gives $w_R\rightharpoonup0$ in $L^2_x$ by density.
Thus both branches lie in the essential spectrum. Since
$H^*=\sigma H\sigma$, the absence of eigenvectors at a real
$\lambda$ also implies density of the range of $H-\lambda$.

For a different proof of the absence of nonthreshold embedded
eigenvalues, applicable in dimension two to every power $p>1$,
see T.~Kim~\cite[Theorem~1.1]{Kim}. Our virial argument treats the gap, the thresholds and the continuous spectrum together. Appendix~\ref{gap}
gives a second proof for the gap and the thresholds.

By symmetry we may take $\lambda>0$ and, since the coefficients
are real, work with real components. Their sum $f$ and difference
$g$ satisfy
\[
 L_+ f=\lambda g,\qquad L_- g=\lambda f.
\]
Adding and subtracting gives
\[
 (-\Delta+1-\lambda)(f+g)=Q^2(3f+g),\qquad
 (-\Delta+1+\lambda)(f-g)=Q^2(3f-g).
\]
For an $L^2_x$ solution elliptic regularity gives $f,g\in H^k_x$
for every $k$, so the right hand sides are Schwartz. If
$\lambda<1$ both free operators are invertible. For
$\lambda>1$ set $r_0:=\sqrt{\lambda-1}$ and
$F:=\widehat{Q^2(3f+g)}$. Square integrability of
$\frac{F(\xi)}{|\xi|^2-r_0^2}$ forces $F(r_0\theta)=0$ for every
$\theta\in\mathbb S^1$. Otherwise continuity gives a positive
lower bound for $|F|$ in a neighborhood of a point on the circle.
Near the circle we thus have
\[
 \frac{F(r\theta)}{r^2-r_0^2}
 =\frac{1}{r+r_0}\int_0^1
 \theta\cdot\nabla F\big((r_0+s(r-r_0))\theta\big)\dd s .
\]
It follows that $f,g$ are Schwartz off the threshold.
At $\lambda=1$ every $L^2_x$ solution is bounded by Sobolev embedding.

At $\lambda=1$ we decompose a bounded solution into angular harmonics.
Convolution with the kernel of $(-\Delta+2)^{-1}$ gives exponential
decay of $f-g$ and its derivatives. The sum $f+g$ solves Poisson's
equation with an exponentially decaying source. In the harmonic of
order $\ell$ this equation reads
$-u''-r^{-1}u'+\ell^2r^{-2}u=b(r)$. For $\ell\ge1$
the regular bounded solution is
\[
 u(r)=\frac{1}{2\ell}\left(
 r^{-\ell}\int_0^r s^{\ell+1}b(s)\dd s+
 r^\ell\int_r^\infty s^{1-\ell}b(s)\dd s\right).
\]
The difference from any other such solution would be a combination
of $r^\ell,r^{-\ell}$ regular at zero and bounded at infinity, hence zero. For
the radial component, the identity $ru'=-\int_0^r sb(s)\dd s$ and boundedness
force the full integral to vanish. Thus $ru'=\int_r^\infty sb(s)\dd s$.
It follows that $f+g$ tends to a constant with exponentially small error in the
radial mode and is $O(r^{-\ell})$ for $\ell\ge1$. Differentiating the
formulas gives $\nabla f,\nabla g\in L^2_x$ and the boundary estimates below.

Pairing the second equation with $Q$ and the first with
$\Lambda Q,\p_jQ$, and finally the second with $x_jQ$, gives
\begin{align*}
 \lambda(f,Q)&=0,&
 \lambda(g,\Lambda Q)&=-2(f,Q)=0,\\
 \lambda(g,\p_jQ)&=0,&
 \lambda(f,x_jQ)&=-2(g,\p_jQ)=0 .
\end{align*}
The tests decay exponentially, so these identities hold also
for bounded threshold states. As in \cite[(3.8)--(3.10)]{Li},
we subtract multiples of the scaling and phase directions before
applying the virial identity. Choose
\[
 F:=f-a\Lambda Q\perp\Lambda Q,\qquad G:=g-bQ\perp\Lambda^2Q.
\]
This is possible since $(Q,\Lambda^2Q)=-\|\Lambda Q\|_{L^2_x}^2$. The equations become
\[
 L_+F=\lambda G+(2a+\lambda b)Q,\qquad
 L_-G=\lambda F+\lambda a\Lambda Q.
\]

Test against $\Lambda F$ and $\Lambda G$, respectively, and add.
The two additional terms vanish on $\R^2$ since $\Lambda^*=-\Lambda$ gives
$(Q,\Lambda F)=-(\Lambda Q,F)=0$ and
$(\Lambda Q,\Lambda G)=-(\Lambda^2Q,G)=0$. Moreover, $F$ is
orthogonal to $Q,x_jQ$, and $G$ is orthogonal to
$\Lambda Q$.

For $(v,c)=(F,3),(G,1)$,
direct integration yields
\begin{align*}
 \int_{B_R}(-\Delta+1-cQ^2)v\,\Lambda v
 &=\int_{B_R}\big(|\nabla v|^2+c rQQ'v^2\big)\\
 &\quad+\frac{R}{2}\int_{\p B_R}\!\big((1-cQ^2)v^2+|\nabla v|^2\big)\\
 &\quad-\int_{\p B_R}\p_r v(v+R\p_r v).
\end{align*}
On the disk of radius $R$ the cross terms contribute $\lambda R\int_{\p
B_R}FG$. Integration by parts on the disk gives the virial form in
\eqref{virialbound} and the boundary term
\[
 \frac{R}{2}\int_{\p B_R}(F^2+G^2)+o(1).
\]
The remaining boundary terms are bounded by a constant times the integral over $\partial B_R$ of $R(|\nabla F|^2+|\nabla G|^2)+|F\p_r F|+|G\p_r G|+RQ^2(F^2+G^2)$, which
tends to zero by the decay estimates above. For Schwartz functions all boundary terms tend to zero. At
the threshold the difference is $\frac{R}{2}\int_{\p B_R}(F-G)^2+o(1)$, again tending to zero.

It follows that the virial form vanishes. To apply
Proposition~\ref{virialprop} to a bounded pair, take a radial
cutoff equal to one on $B_R$, zero outside $B_{R^2}$, with
gradient bounded by $\frac{C}{r\log R}$.

To restore orthogonality we subtract a linear combination of the
constraint functions cut off at a fixed large radius. The pairing matrix
is invertible since it converges to their positive definite Gram matrix. The coefficients
of the correction are $O(e^{-cR})$ by the original orthogonality
conditions. The term with a derivative on the cutoff has squared $L^2_x$ norm at most
\[
 C(\|F\|_{L^\infty_x}^2+\|G\|_{L^\infty_x}^2)
 (\log R)^{-2}\int_R^{R^2}\frac{\dd r}{r}=O(\frac{1}{\log R}).
\]
Passing to the limit by dominated convergence in the potential and
weighted terms and by $L^2_x$ convergence of the gradients, we obtain
$\int e^{-r}(|F|^2+|G|^2)\dd x=0$. The equations for $F,G$ now give
$\lambda a=2a+\lambda b=0$. Since $\lambda\ne0$, we have $a=b=0$ and hence $f=g=0$.
This excludes nonzero eigenvalues and bounded threshold states.
\end{proof}

\subsection{The positive and negative spectral projections}\label{branchprojections}
For the free operator $\sigma(-\Delta+\omega)$ the positive and
negative spectral projections are the coordinate projections
$\pi_1$ and $\pi_2$, respectively. We show that adding $V_\omega$
changes each projection by an exponentially localized operator,
see Lemma~\ref{loc}. Since $H_\omega$ is not self-adjoint with
respect to the usual $L^2_x$ inner product, we first specify the
functional calculus on $\Ran P_{c,\omega}$.
Write $U(t):=e^{-itH_\omega}|_{\Ran P_{c,\omega}}$.
Following the averaging argument of Sz.-Nagy~\cite{SzNagy}, take
a weak operator limit along a sequence $T\to\infty$ of
\[
 A_T:=(2T)^{-1}\int_{-T}^T U(t)^*U(t)\dd t .
\]
The bounds for $U(\pm t)$ give $C^{-2}\le A_T\le C^2$, and translation
of the interval gives $\|U(s)^* A_T U(s)-A_T\|_{L^2_x\to L^2_x}\le C^2 \frac{|s|}{T}$.
Every such limit $A$ satisfies $C^{-2}\le A\le C^2$ and
$U(s)^*AU(s)=A$ for every $s\in\R$. By Stone's theorem, $H_\omega$ is
self-adjoint on this subspace with respect to the inner product
$(A\,\cdot,\cdot)_{L^2_x}$. Define
\[
 S_\omega:=\sgn(H_\omega)P_{c,\omega},\qquad
 P_{\pm,\omega}:=\frac{1}{2}(P_{c,\omega}\pm S_\omega),\qquad P:=P_{+,1}.
\]
The sign vanishes on the generalized kernel. In particular
$\cJ P_{+,\omega}=P_{-,\omega}\cJ$. Since
$\int_{-A}^A(\lambda-i\tau)^{-1}\dd\tau
=2\sgn(\lambda)\arctan(\frac{A}{|\lambda|})$ for $\lambda\ne0$,
the spectral theorem yields the strong limit
\[
 S_\omega=\pi^{-1}\lim_{A\to\infty}
 \int_{-A}^A (H_\omega-i\tau)^{-1}P_{c,\omega}\dd\tau .
\]
The contour integral for the spectral projection $P_0:=P_{0,\omega}$ at zero and
$H_\omega^*=\sigma H_\omega\sigma$ give $P_0^*=\sigma P_0\sigma$. Thus
$\sigma S_\omega$ is self-adjoint in the original space.

For the linearizations considered by Cuccagna~\cite[Lemma~5.12(3)]{Cuccagna}
and Cuccagna and Tarulli~\cite[Lemma~3.5(2)]{CT}, the operator
$P_{+,\omega}-P_{-,\omega}-P_{c,\omega}\sigma$ gains polynomial
weights. We prove the corresponding estimate with exponential
weights for the mass-critical linearization.

For a center $a\in\R^2$ and a boost $\beta\in\R^2$ we write
\[
 G_a f(x):=f(x-a),\qquad Gf(x):=e^{i\sigma\beta\cdot(x-a)}G_a f(x).
\]

\begin{lemma}\label{loc}
Let $A:=P_{+,\omega}-\pi_1$ or $A:=P_{-,\omega}-\pi_2$.
For $s\in\R$ and each nonnegative integer $m$ there exists $c>0$
such that, uniformly for $(\omega,a,\beta)$ near $(1,0,0)$,
\[
 \big\|e^{c\la x\ra}\p_{(\omega,a,\beta)}^\alpha
 (GAG^{-1})e^{c\la x\ra}\big\|_{H^s_x\to H^s_x}
 \lesssim_{s,m}1,\qquad |\alpha|\le m .
\]
The same estimate holds with $A$ replaced by $[\p_j,A]$, $j=1,2$,
or $[x\cdot\nabla,A]$. We refer to this bound as exponential localization.
\end{lemma}
\begin{proof}
Since $\cJ P_{+,\omega}=P_{-,\omega}\cJ$, $\cJ\pi_1=\pi_2\cJ$
and $\cJ G=G\cJ$, it suffices to consider $A=P_{+,\omega}-\pi_1$.
We first take $\beta=0$, $|a|\le1$ and $\frac34\le\omega\le\frac54$.

\parahead{The difference of the projections.}
The line $\Rea z=\frac12$ separates the positive spectrum of $H_\omega$
from zero and the negative spectrum, see Lemma~\ref{spec}.
For $z=\frac12+i\tau$ we claim that, in the strong operator topology on $L^2_x$,
\[
 \frac{1}{2\pi}\lim_{T\to\infty}\int_{-T}^T
 (H_\omega-z)^{-1}\dd\tau=P_{+,\omega}-\frac12 .
\]
On $\Ran P_{c,\omega}$ this follows from the spectral theorem as above,
with $\lambda$ replaced by $\lambda-\frac12$ in the arctangent formula.
On the generalized kernel, $H_\omega^4P_0=0$ by \eqref{chain}, and hence
\[
 (H_\omega-z)^{-1}P_0=-\sum_{j=0}^3 z^{-1-j}H_\omega^jP_0 .
\]
The integral of $z^{-1}$ over $[-T,T]$ is $2\arctan(2T)$, whereas
for $j\ge1$ the integral of $z^{-1-j}$ is
$[-z^{-j}/(ij)]_{-T}^T=O(T^{-j})$. This gives $-\frac12 P_0$ as claimed.

For the free operator the same integral gives $\pi_1-\frac12$.
Set
\[
 W:=V_\omega(\cdot-a),\qquad R_0:=(\sigma(-\Delta+\omega)-z)^{-1},
 \qquad R:=(\sigma(-\Delta+\omega)+W-z)^{-1}.
\]
Since $G_a$ commutes with the free operator, subtraction and the
resolvent identity give
\[
 G_a A G_a^{-1}=-\frac{1}{2\pi}\int_\R R_0 W R\dd\tau .
\]
To prove absolute convergence in the weighted operator norm, we
commute the weights through the two resolvents and use the exponential
decay of $W$.

\parahead{Weighted resolvent estimates.}
We use exponential conjugation as in Combes and Thomas~\cite{CombesThomas}.
For exponential decay of generalized eigenfunctions of matrix
linearizations, see Hundertmark and Lee~\cite{HL}.
Let $s$ be a nonnegative integer. For $j=0,1,2$ we have
\[
 \|R_0\|_{H^s_x\to H^{s+j}_x}
 \le \sup_{\xi,\pm}\frac{\la\xi\ra^j}{|\pm(|\xi|^2+\omega)-z|}
 \lesssim \la\tau\ra^{-1+j/2}.
\]
For large $|\tau|$ we have $\|WR_0\|_{H^s_x\to H^s_x}\le\frac12$,
so $R=R_0(1+WR_0)^{-1}$ satisfies the same bounds.
For $|\tau|$ bounded, the operators $\sigma(-\Delta+\omega)+W-z$
belong to a compact set of isomorphisms from $H^2_x$ onto $L^2_x$,
see Lemma~\ref{spec}. Continuity of inversion gives
$\|R\|_{L^2_x\to H^2_x}\lesssim1$. From $Rf=R_0(f-WRf)$ we obtain
\[
 \|Rf\|_{H^{s+2}_x}\lesssim_s\|f\|_{H^s_x}+\|Rf\|_{H^s_x},
\]
which yields the remaining bounds by induction.

For $N\ge1$ set $\phi:=cN\la x\ra/(N+\la x\ra)$.
All derivatives of positive order of $\phi$ are $O(c)$ uniformly in $N$.
For either $L=\sigma(-\Delta+\omega)$ or $L=\sigma(-\Delta+\omega)+W$
and $B=(L-z)^{-1}$ we have
\[
 D_\pm:=e^{\pm\phi}Le^{\mp\phi}-L
 =\sigma\big(\pm2\nabla\phi\cdot\nabla\pm\Delta\phi-|\nabla\phi|^2\big).
\]
Thus $\|D_\pm B\|_{H^s_x\to H^s_x}\le C_s c\la\tau\ra^{-1/2}$
for $0<c\le1$. Fixing $c$ so that $C_s c\le\frac12$, we obtain
\[
 B_\pm:=e^{\pm\phi}Be^{\mp\phi}=B(1+D_\pm B)^{-1},\qquad
 \|B_\pm\|_{H^s_x\to H^{s+j}_x}\lesssim_s\la\tau\ra^{-1+j/2}.
\]

\parahead{Parameter derivatives and commutators.}
Since $Q_\omega(x)=\sqrt\omega Q(\sqrt\omega x)$, differentiating $W$
in $\omega$ and $a$ gives products of derivatives of $Q$ at
$\sqrt\omega(x-a)$ times polynomials in $x-a$ with bounded coefficients.
By exponential decay of $Q$ and its derivatives, decreasing $c$ if necessary,
\[
 \|e^{2\phi}\p_{(\omega,a)}^\alpha W\|_{W^{s,\infty}_x}
 \lesssim_{s,\alpha}1 .
\]
For $\p=\p_\omega$ or $\p_{a_j}$ we have
$\p B_\pm=-B_\pm(\p L)B_\pm$, since $\p D_\pm=0$.
Each differentiation inserts a bounded multiplier and a resolvent
or differentiates a multiplier already present. A term with $k$
multipliers thus contains $k+1$ resolvents and has norm
$O_{s,\alpha}(\la\tau\ra^{-1-k})$ on $H^s_x$.
By the product rule and the factorization
\[
 e^\phi R_0 W R e^\phi
 =(e^\phi R_0e^{-\phi})(e^{2\phi}W)(e^{-\phi}Re^\phi)
\]
we obtain the integrable bound
\[
 \big\|e^\phi\p_{(\omega,a)}^\alpha(R_0 W R)e^\phi
 \big\|_{H^s_x\to H^s_x}\lesssim_{s,\alpha}\la\tau\ra^{-2}.
\]
We may therefore differentiate under the integral. Since
$\phi\to c\la x\ra$ in $C^\infty_{\rm loc}$ as $N\to\infty$,
we can pass to the limit in the pairing with two test functions.
Density in $H^s_x$ and $H^{-s}_x$ gives the desired bound.
For $|\alpha|\le m$, the bounds at order $|\alpha|+2$ give a
Taylor remainder of order two in each parameter, uniformly in $N$.
Passing to the limit in this estimate justifies differentiation
in the weighted operator norm.

To obtain the commutators, recall that for
$\mathcal U_\lambda f(x):=\lambda f(\lambda x)$, $\lambda>0$, we have
\[
 H_\omega=\omega\mathcal U_{\sqrt\omega}H_1\mathcal U_{\sqrt\omega}^{-1},
 \qquad P_{+,\omega}=\mathcal U_{\sqrt\omega}P_{+,1}\mathcal U_{\sqrt\omega}^{-1}.
\]
Since $\lambda\p_\lambda\mathcal U_\lambda=\Lambda\mathcal U_\lambda$
and $\p_{a_j}G_a=-\p_j G_a$, differentiation on test functions gives
\[
\begin{aligned}
 G_a[x\cdot\nabla,A]G_a^{-1}&=2\omega\p_\omega(G_a A G_a^{-1}),\\
 G_a[\p_j,A]G_a^{-1}&=-\p_{a_j}(G_a A G_a^{-1}).
\end{aligned}
\]
The estimates just proved through order $m+1$ apply to both right-hand sides.

To include the boost, write $GAG^{-1}=e^{i\sigma\beta\cdot(x-a)}(G_a A G_a^{-1})
e^{-i\sigma\beta\cdot(x-a)}$ and use the same identity for the commutators.
Each derivative in $\beta_j$ introduces a factor $\pm i\sigma(x_j-a_j)$.
Hence for $|\beta|\le1$ we have
\[
 \big\|e^{-c\la x\ra/2}\p_{(a,\beta)}^\alpha
 e^{\pm i\sigma\beta\cdot(x-a)}\big\|_{W^{s,\infty}_x}
 \lesssim_{s,\alpha,c}\sup_x e^{-c\la x\ra/2}\la x\ra^{|\alpha|}<\infty .
\]
The product rule now gives the desired bounds with $c$ replaced by $c/2$.
Finally, $A^*=\sigma A\sigma$ and both $\p_j$ and $\Lambda$ are
skew-adjoint. Thus the same adjoint identity holds for the two
commutators. Since $G$ is unitary and commutes with $\sigma$, the conclusion follows
by duality and interpolation.
\end{proof}

For the positive spectral subspace in the moving frame we set
\[
 \Pi:=G P_{+,\omega}G^{-1},\qquad
 \Tr:=\Pi (P\Pi|_{\Ran P})^{-1}.
\]
By Lemma~\ref{loc}, if $|\omega-1|+|a|+|\beta|$ is sufficiently small,
\[
 (1+\|P\|_{L^2_x\to L^2_x})\|\Pi-P\|_{L^2_x\to L^2_x}
 \le\frac{1}{2}.
\]
Consequently $\|P(\Pi-P)\|_{L^2_x\to L^2_x}\le\frac{1}{2}$.
On $\Ran P$ we obtain
\[
 (P\Pi)^{-1}=\sum_{j\ge0}[-P(\Pi-P)]^j,\qquad
 \Tr-1=(1-P)(\Pi-P)(P\Pi)^{-1}.
\]
Thus $P\Tr=1$ on $\Ran P$. For $f=\Pi f$ and $Pf=0$ we have
\[
 \|f\|_{L^2_x}\le\|\Pi-P\|_{L^2_x\to L^2_x}\|f\|_{L^2_x}
 \le\frac{1}{2}\|f\|_{L^2_x}.
\]
Hence $P:\Ran\Pi\to\Ran P$ is bijective. We also need convergence of the Neumann series in the weighted norms. Write
$B:=P(\Pi-P)$ and $\phi:=c\la x\ra$. By Lemma~\ref{loc},
\[
 \|e^\phi B e^\phi\|_{H^s_x\to H^s_x}
 \lesssim_s |\omega-1|+|a|+|\beta|.
\]
Indeed $P=\pi_1+(P-\pi_1)$ is bounded on the one-sided weighted
space and $\Pi-P$ vanishes at $(1,0,0)$. Since multiplication by
$e^{-2\phi}$ is bounded on $H^s_x$, we can arrange
$\|e^{-\phi} B e^\phi\|_{H^s_x\to H^s_x}\le\frac{1}{2}$ at all
required orders by shrinking the parameter neighborhood. Now
\[
 e^\phi B^j e^\phi=(e^\phi B e^\phi)
                   (e^{-\phi} B e^\phi)^{j-1},\qquad j\ge1 .
\]
A fixed number of parameter derivatives introduces at most a
polynomial in $j$ multiplying the geometric bound. The formula
for $\Tr-1$ therefore gives the same localization for this
difference and its parameter derivatives. Finally
$\pi_2\Tr=\pi_2(\Tr-1)+\pi_2(P-\pi_1)$ on $\Ran P$.

\subsection{Dispersive estimates and local decay}
In dimension two Schlag~\cite{SchlagPlane} proved the scalar dispersive estimate when zero is regular. Murata~\cite{Murata}
obtained the additional factor $(\log t)^{-2}$ in weighted $L^2_x$.
For the weighted $L^1_x$ to $L^\infty_x$ estimate, see Erdo\u{g}an
and Green~\cite{EGscalar,EG} in the scalar and matrix cases,
respectively.

Let $C_m(f):=\sup_{\nu\in\mathbb Z^2}\|f\|_{H^m_x(\nu+[0,1]^2)}$,
$w(x):=\log^2(2+|x|)$, and
\[
 \|f\|_{\cB_m}:=\|f\|_{H^m_x}+\sum_{|\alpha|\le m}\|w\p^\alpha f\|_{L^1_x} .
\]
Write $E(t):=e^{-it(H-1)}P$ and $\chi:=e^{-c\la x\ra}$.
Recall from \hyperlink{decay-rates}{Section~\ref*{intro:localmass}}
that $d(t)=(1+t)^{-1}$ and $k(t)=d(t)/\log^2(2+t)$.
For every nonnegative even $m$,
\begin{equation}\label{disp}
 C_m(E(t)f)\lesssim d(t)\|f\|_{\cB_m},\qquad
 \|\chi E(t)f\|_{H^m_x}\lesssim k(t)\|f\|_{\cB_m},\quad t\ge0 .
\end{equation}
For $0\le t\le2$ use Lemma~\ref{spec}. For $t>2$ we apply
Erdo\u{g}an and Green~\cite[Theorem~1.1, (6)--(7)]{EG} with
$\mu=1$, $V_1=2Q^2$, $V_2=Q^2$. The matrix $-\sigma V$ has
eigenvalues $Q^2,3Q^2$, the scalar operator $L_-$ is nonnegative
and $V$ decays exponentially. This verifies assumptions A1--A3. Lemma~\ref{spec}
gives A4.

For A5, the compression in
\cite[Definition~4.3]{EG} is the identity plus a compact operator
on the compressed space. Indeed, the threshold kernel, with
exponentially decreasing multipliers on both sides, is
Hilbert--Schmidt since $\int_0^1r|\log r|^2\dd r<\infty$.
A nonzero kernel vector would yield a nonzero bounded threshold
solution by \cite[Lemma~4.4]{EG}, contrary to Lemma~\ref{spec}.
The symmetry $\cJ$ gives the assertion at the other threshold.

By \cite[Lemma~2.3]{EG} the continuous projection equals $P_c$,
so $P_cP=P$. We apply both estimates to $PH^j f$ for
$0\le j\le \frac{m}{2}$. By Lemma~\ref{loc},
\[
 \|w P H^j f\|_{L^1_x}\le
 \|w\pi_1 H^j f\|_{L^1_x}+
 \|w\chi\|_{L^2_x}\|\chi^{-1}(P-\pi_1)H^j f\|_{L^2_x}
 \lesssim \|f\|_{\cB_m}.
\]
Set $u:=E(t)f$. Since $H^ju=e^{it}e^{-itH}PH^jf$, we obtain
\[
 \|H^ju\|_{L^\infty_x}\lesssim d(t)\|f\|_{\cB_m},\qquad
 \|w^{-1}H^ju\|_{L^\infty_x}\lesssim k(t)\|f\|_{\cB_m}.
\]
Writing $C$ for a unit cube and $C^*$ for a fixed enlargement,
we apply the interior $H^2_x$ estimate \cite[Chapter~9]{GT} to each
component, on nested cubes between $C$ and $C^*$. Differentiating
the equation introduces only bounded derivatives of the potential.
Iteration gives
\[
 \|u\|_{H^m_x(C)}\lesssim\sum_{j=0}^{\frac{m}{2}}\|H^j u\|_{L^2_x(C^*)}
 \lesssim\|f\|_{\cB_m}\min\{d(t),\,k(t)\sup_{C^*}w\}.
\]
The enlargement depends only on $m$. The estimate is uniform in the center of the cube. The squares of $\sup_C\chi\,\sup_{C^*}w$ are
summable over the lattice. Ordinary complex conjugation preserves
$H$ and $P$ by the symmetric sign integral, yielding the
negative-time bounds with $|t|$ in place of $t$.

\subsection{Cancellation of the constant incoming wave}\label{rescancel}
On the soliton scale the leading term of the incoming wave in
Section~\ref{incoming} is constant in space. To compute its contribution
to \eqref{in:locest}, we apply the resolvent to the product of the potential
with this constant and pass to the limit at the threshold.

\begin{lemma}\label{zero-resolvent}
At unit scale let $e_1:=(1,0)^t$ denote the constant vector
function. Although $e_1\notin L^2_x$, Lemma~\ref{loc} gives
$(P-\pi_1)e_1\in H^4_x$. We set $Pe_1:=e_1+(P-\pi_1)e_1$.
For all sufficiently small $\lambda>0$,
\[
 \|\chi((H-1-i\lambda)^{-1}Ve_1-e_1)\|_{H^4_x}
 \lesssim |\log\lambda|^{-1}.
\]
In particular, with $E(v)=e^{-iv(H-1)}P$,
\begin{equation}\label{in:cancel}
 Pe_1-i\int_0^\infty E(v)Ve_1\dd v=0
 \quad\text{in }H^4_{\mathrm{loc}}(\R^2).
\end{equation}
\end{lemma}
\begin{proof}
Put $s:=i\lambda$, $W:=-\sigma V$ and $y:=(H-1-s)^{-1}Ve_1$. With
\[
 G(s):=\diag((-\Delta-s)^{-1},(-\Delta+2+s)^{-1}),
\]
multiplication of the resolvent equation by $\sigma$ gives
$y=G(s)W(y-e_1)$. We separate the constant term in the
logarithmic singularity. Denote Euler's constant by $\gamma_E$
and take $0<\arg s<\pi$. For $f=(f_1,f_2)^t$ write
\[
 g(s):=\frac{\log 2-\gamma_E-\frac{1}{2}\log s}{2\pi}+\frac{i}{4},
 \qquad G(s)f=D(s)f+g(s)e_1\int f_1 .
\]
Let $H_n:=\sum_{k=1}^n k^{-1}$ and $r:=|x-z|$. The expansion of
the Hankel function in \cite[\S 10.8]{DLMF} gives the first
diagonal entry of the kernel of $D(s)$,
\begin{align*}
 \frac{i}{4}H_0^{(1)}(\sqrt{s}r)-g(s)
 &=-\frac{\log r}{2\pi}
 +\sum_{n\ge1}\left(g(s)+\frac{H_n-\log r}{2\pi}\right)
        \frac{(-sr^2)^n}{4^n(n!)^2}.
\end{align*}
Using $H_n\le n$ and $(2m)!\le4^m(m!)^2$ with $m=n-1$,
we bound the sum in absolute value by
\[
 C|s|r^2(1+|\log s|+|\log r|)e^{\sqrt{|s|}r}.
\]
For $\sqrt{|s|}<\frac{c}{2}$, multiplication by $\chi(x)\chi(z)$
therefore gives
$\|\chi(D(s)-D(0))\chi\|_{\rm HS}\lesssim |s|(1+|\log s|)$.
For the second kernel we used the resolvent identity and the
Hilbert--Schmidt bound for $\chi(-\Delta+2)^{-1}$ by Plancherel.

For low-energy expansions in two dimensions with compactly
supported perturbations, see also Christiansen and Datchev~\cite{CD}.
Following Jensen and Nenciu~\cite{JN} and Erdo\u{g}an and Green~\cite{EG},
we separate the scalar equation at the threshold. After subtracting $e_1$, only
the scalar equation is inhomogeneous. Indeed,
for $u:=y-e_1$ and $a:=g(s)\int(Wu)_1-1$ we have
\begin{equation}\label{augmented}
 (1-D(s)W)u-a e_1=0,\qquad
 \int(Wu)_1-\frac{a}{g(s)}=\frac{1}{g(s)}.
\end{equation}
On radial pairs use the norm $\|\chi u\|_{L^2_x}+|a|$.
At $s=0$ set $g(s)^{-1}=0$. The resulting operator is Fredholm
of index zero since $\chi^{-2}W$ is bounded, $\chi D(0)\chi$ is
compact and the remaining blocks have finite rank.
For a vector $(v,d)$ in the kernel, write $v=(v_1,v_2)^t$. Then
$v=D(0)Wv+d e_1$ and $\int e_1^t Wv=0$. The second identity cancels the logarithmic term at infinity.
Indeed, integration in the angular variable gives
\[
 v_1(r)-d=-\int_r^\infty\log(\frac{\rho}{r})(Wv)_1(\rho)\rho\dd\rho
 \qquad (r\ge1).
\]
The right-hand side is exponentially small by Cauchy--Schwarz.
The resolvent $(-\Delta+2)^{-1}$ maps $L^2_x$ into $H^2_x$, and the logarithmic
kernel is locally square integrable. Hence $v$ is a bounded
solution of $(H-1)v=0$. Lemma~\ref{spec} gives $v=0$ and then
$d=0$.

The operator in \eqref{augmented} is therefore invertible at zero.
Since $\chi D(s)\chi\to\chi D(0)\chi$ in operator norm and
$g(s)^{-1}\to0$, the inverse is uniformly bounded for small $s$. Consequently
\[
 \|\chi(y-e_1)\|_{L^2_x}+|a|\lesssim |g(s)|^{-1}
 \lesssim |\log\lambda|^{-1}.
\]
The equation $(H-1-s)(y-e_1)=s e_1$ gives the corresponding estimate for
derivatives up to order four. Indeed, apply the interior elliptic estimate twice
on concentric disks with radii $1,2,3$ about $z\in\mathbb Z^2$.
All derivatives of the coefficients up to order two are uniformly
bounded. Thus
\[
 \|y-e_1\|_{H^4_x(B_1(z))}
 \lesssim \|y-e_1\|_{L^2_x(B_3(z))}+|s| .
\]
Multiply by $\chi(z)$ and sum the squares. The disks have bounded
overlap, and $\chi(x)\sim\chi(z)$ on $B_3(z)$. Finally,
\[
 -i\int_0^\infty e^{-\lambda v}E(v)Ve_1\dd v
 =-P(H-1-i\lambda)^{-1}Ve_1=-Py.
\]
By Lemma~\ref{loc}, $Py\to Pe_1$ locally in $H^4_x$.
Since $Ve_1\in\cB_4$, \eqref{disp} bounds the integrand in the
localized $H^4_x$ norm by $Ck(v)\in L^1_v$. Passing to the limit as
$\lambda\downarrow0$ by dominated convergence gives the cancellation.
\end{proof}

\subsection{Local decay for the cubic Duhamel term}\label{cubic}
Recall that $d(t)=(1+t)^{-1}$, $L_t=\log(2+t)$ and $k(t)=d(t)L_t^{-2}$, see
\hyperlink{decay-rates}{Section~\ref*{intro:localmass}}.
If $\|z(t)\|_{L^2_x}\lesssim1$ and $\|z(t)\|_{L^\infty_x}\lesssim d(t)$, then
\[
 \||z(t)|^2z(t)\|_{L^1_x}
 \le\|z(t)\|_{L^2_x}^2\|z(t)\|_{L^\infty_x}\lesssim d(t) .
\]
Convolving this bound with the first decay rate in \eqref{disp}
loses a logarithm even on the first half of the time interval,
\[
 \int_0^{t/2}d(t-s)d(s)\dd s
 =\frac{1}{2+t}\int_0^{t/2}
 \left(\frac{1}{1+s}+\frac{1}{1+t-s}\right)\dd s
 =\frac{\log(1+t)}{2+t}\sim d(t)L_t,\qquad t\ge2 .
\]
In the product $z_1\bar z_2z_3$ the phase of the second factor has the
opposite sign. For sources supported in $[0,s/4]$ all three propagation
times lie in $[3s/4,s]$. Completing the square then expresses the product
as a single free evolution with an integrable $L^1_x$ bound on its initial
datum. We first treat the contributions from $[s/4,s]$.

Fix an even integer $m\ge4$ and a constant $A>0$. For a scalar
function $z\in C_{\rm loc}([0,\infty),H^m_x)$ we assume
\begin{align}
 \|z(t)\|_{H^m_x}+T_t^{-1}\|x z(t)\|_{H^{m-2}_x}&\le A,&
 C_m(z(t))&\le A d(t),\label{znorm}\\
 \|\chi z(t)\|_{H^m_x}&\le A k(t),&
 \|z(0)\|_{\cB_m}&\le A.\nonumber
\end{align}
We also assume that $(i\p_t+\Delta)z=F+G$ with
\begin{align}
 \|\chi^{-1} F(t)\|_{H^m_x}&\le A k(t),\label{source}\\
 \|G(t)\|_{H^m_x}&\le A d(t)^2,\quad
 \sum_{|\alpha|\le m}\|w\p^\alpha G(t)\|_{L^1_x}\le A d(t)L_t^2,\quad
 \|xG(t)\|_{H^{m-2}_x}\le A d(t).\nonumber
\end{align}
In the local estimates below we may decrease the exponent in the exponential
weight. For multiplication by a decaying coefficient and for localized
operators we take $c$ much smaller than the decay rate of the coefficient or kernel.
The bound for $\chi$ in \eqref{znorm} implies the bound for any faster decaying weight
$\chi^a$, $a\ge1$.

For a more slowly decaying weight we repeat the proof of the local
estimate. For pairs the free operator is $i\p_t-\sigma(-\Delta+1)+1$.
The lower component of a vector in $\Ran P$ is localized.

\begin{lemma}\label{triple}
Let $m\ge4$ be even. Suppose that $z_j$, $1\le j\le3$, satisfy
\eqref{znorm}--\eqref{source} with constants $A_j$. The product
$\mathcal N:=z_1\overline{z_2}z_3$ satisfies the bounds for $G$ in
\eqref{source} with constant $CA_1A_2A_3$.

For all $s,\tau\ge0$,
\begin{align}
 C_m(E(\tau)I_1\mathcal N(s))&\lesssim A_1A_2A_3\,d(\tau)k(s),\label{tri}\\
 \|\chi E(\tau)I_1\mathcal N(s)\|_{H^m_x}
 &\lesssim A_1A_2A_3\,k(\tau)k(s).\nonumber
\end{align}
The bounds are uniform for a fixed center near zero, scale near
one and zero boost.
\end{lemma}

\begin{proof}
By multilinearity take $A_j=1$. Denote a unit lattice cube by $C$.
The product estimate on $C$ and summation of the squares give
\begin{align*}
 \|\mathcal N(s)\|_{H^m_x}^2
 &\lesssim\sum_C\prod_{j=1}^3\|z_j(s)\|_{H^m_x(C)}^2
 \lesssim d(s)^4\|z_1(s)\|_{H^m_x}^2,\\
 \|x\mathcal N(s)\|_{H^{m-2}_x}
 &\lesssim\|xz_1(s)\|_{H^{m-2}_x} C_m(z_2(s))C_m(z_3(s))
 \lesssim d(s).
\end{align*}
For $|\alpha_1|+|\alpha_2|+|\alpha_3|\le m$ at most one index
exceeds $m-2$. Relabel the factors so that
$|\alpha_2|,|\alpha_3|\le m-2$. Then, irrespective of conjugation,
\[
 \left\|w\prod_{j=1}^3\p^{\alpha_j}z_j\right\|_{L^1_x}
 \le \|\p^{\alpha_1}z_1\|_{L^2_x}\|w\p^{\alpha_2}z_2\|_{L^2_x}
                 \|\p^{\alpha_3}z_3\|_{L^\infty_x} .
\]
The last norm is $O(d(s))$ by Sobolev embedding on unit cubes.
For the middle factor we use
\begin{equation}\label{lowlog}
 \sum_{|\alpha|\le m-2}\|w\p^\alpha z_j(s)\|_{L^2_x}\lesssim L_s^2,
\end{equation}
by splitting at radius $T_s^2$ and using the first moment outside the disk.
More generally, for $|\alpha|\le m-2$,
\[
 \|w\p^\alpha f\|_{L^2_x}
 \lesssim L_s^2\left(\|f\|_{H^m_x}
                         +T_s^{-2}\|xf\|_{H^{m-2}_x}\right).
\]
Indeed $\frac{w(x)}{|x|}\lesssim \frac{L_s^2}{T_s^2}$ outside this radius, and
$x_j\p^\alpha f=\p^\alpha(x_j f)-\alpha_j\p^{\alpha-e_j}f$,
where the last term is omitted for $\alpha_j=0$. This proves the source bounds. For $s\le4$ they give
$\|\mathcal N(s)\|_{\cB_m}\lesssim1$, so \eqref{disp} implies \eqref{tri}.

For $s>4$ write $(i\p_t+\Delta)z_j=F_j+G_j$ as in \eqref{source}.
Split $z_j(s)=O_j+R_j$, where
\[
 O_j:=e^{is\Delta}z_j(0)-i\int_0^{s/4}e^{i(s-v)\Delta}(F_j+G_j)(v)\dd v .
\]
We estimate $R_j$ by the dual Strichartz inequality for the
pair $(4,4)$. For any source $F$ and $s\ge4$,
\begin{equation}\label{dual-late}
 \left\|\int_{s/4}^s e^{i(s-v)\Delta}F(v)\dd v\right\|_{L^2_x}
 \lesssim\|F\|_{L^{4/3}_{t,x}([s/4,s])}
 \le s^{3/4}\sup_{s/4\le v\le s}\|F(v)\|_{L^{4/3}_x}.
\end{equation}
Since $|\p^\beta\chi|\lesssim_\beta\chi$, the product rule and
H\"older's inequality give, for $|\alpha|\le m$,
$\|\p^\alpha F_j(v)\|_{L^{4/3}_x}\lesssim
\|\chi\|_{L^4_x}\|\chi^{-1}F_j(v)\|_{H^m_x}\lesssim k(s)$
on this interval. For $G_j$ we use unitarity. Commuting $x$
by $xe^{it\Delta}=e^{it\Delta}(x-2it\nabla)$ gives
\begin{align*}
 \|R_j\|_{H^m_x}
 &\lesssim s^{3/4}k(s)+\int_{s/4}^s d(v)^2\dd v\lesssim s^{-1/4},\\
 \|xR_j\|_{H^{m-2}_x}
 &\lesssim\int_{s/4}^s[k(v)+d(v)+(s-v)(k(v)+d(v)^2)]\dd v\lesssim s .
\end{align*}
Splitting at radius $T_s^2$ as in \eqref{lowlog} therefore gives
$\sum_{|\alpha|\le m-2}\|w\p^\alpha R_j\|_{L^2_x}
\lesssim L_s^2(s^{-1/4}+s/T_s^2)\lesssim s^{-1/4}L_s^2$.

For $O_j=z_j(s)-R_j$, \eqref{znorm} and \eqref{lowlog} now give
$\|O_j\|_{H^m_x}\lesssim1$ and
$\sum_{|\alpha|\le m-2}\|w\p^\alpha O_j\|_{L^2_x}\lesssim L_s^2$.
Free dispersion for $s-v\ge3s/4$ yields
$C_m(O_j)\lesssim s^{-1}(1+\int_0^{s/4}(k(v)+d(v)L_v^2)\dd v)
\lesssim s^{-1}L_s^3$.

We estimate the terms containing at least one $R_j$ by writing
\[
 \mathcal N-O_1\overline{O_2}O_3=R_1\bar z_2z_3+
 O_1\overline{R_2}z_3+O_1\overline{O_2}R_3.
\]
For the weighted $L^1_x$ bound put $R_j$ and the more highly
differentiated of the two other factors in $L^2_x$. At least one
of these two $L^2_x$ factors carries at most $m-2$ derivatives
and hence can take the weight $w$. The last factor has at most
$m-2$ derivatives and is $O(s^{-1}L_s^3)$ in $L^\infty_x$.
For the $H^m_x$ bound use the product estimate on unit cubes
and sum the squares of the local $H^m_x$ norms of $R_j$. We obtain
\[
 \|\mathcal N-O_1\overline{O_2}O_3\|_{\cB_m}
 \lesssim s^{-1/4}L_s^2\,s^{-1}L_s^3+s^{-1/4}(s^{-1}L_s^3)^2
 \lesssim k(s).
\]
This gives \eqref{tri} for these terms by \eqref{disp}.

For the remaining term it suffices to consider three free solutions $e^{ia_j\Delta}f_j$ with
$\frac{3s}{4}\le a_j\le s$. Put $(\delta_1,\delta_2,\delta_3):=(1,-1,1)$ and
\[
 \frac{1}{a}:=\sum_{j=1}^3\frac{\delta_j}{a_j},\qquad
 \theta_j:=\frac{a\delta_j}{a_j},\qquad y:=\sum_{j=1}^3\theta_j y_j .
\]
Then $\frac{2}{3s}\le a^{-1}\le\frac{5}{3s}$ and $\sum_j\theta_j=1$.
Completing the square in the product of the three free kernels gives
\[
 \sum_j\frac{\delta_j|x-y_j|^2}{4a_j}
 =\frac{|x-y|^2}{4a}+\phi,\qquad
 \phi:=\sum_j\frac{\delta_j|y_j|^2}{4a_j}-\frac{|y|^2}{4a}.
\]
Write $y_j=y+\eta_j$, so that
$\eta_1=-(\theta_2\eta_2+\theta_3\eta_3)/\theta_1$.
The change from
$(y_1,y_2,y_3)$ to $(y,\eta_2,\eta_3)$ gives
\[
 \dd y_1\dd y_2\dd y_3=|\theta_1|^{-2}\dd y\dd \eta_2\dd \eta_3,
 \qquad \phi=\sum_{j=1}^3\frac{\delta_j|\eta_j|^2}{4a_j}.
\]
Using the free kernel $(4\pi ia)^{-1}e^{i|x-y|^2/(4a)}$,
we conclude that
$(e^{ia_1\Delta}f_1)\overline{(e^{ia_2\Delta}f_2)}
(e^{ia_3\Delta}f_3)=e^{ia\Delta}g$, where
\[
 g(y):=\frac{a}{16\pi^2a_1a_2a_3|\theta_1|^2}
 \int_{\R^2\times\R^2}e^{i\phi}
 f_1(y+\eta_1)\overline{f_2(y+\eta_2)}f_3(y+\eta_3)\dd \eta_2\dd \eta_3 .
\]
The phase is independent of $y$, so all derivatives fall on the
three functions. Taking absolute values and changing back to $y_j$
bounds each differentiated term by $Cs^{-2}$ times the convolution of
$|\theta_j|^{-2}|\p^{\alpha_j}f_j(\cdot/\theta_j)|$, $1\le j\le3$,
with $\sum_j|\alpha_j|\le m$. Since $|\theta_j|\sim1$ and
$w(y)\lesssim\sum_j w(y_j)$, we may put the weight on each factor
in turn for the $L^1_x$ estimate. For the $L^2_x$ estimate we use
Young's inequality with one factor in $L^2_x$ and two in $L^1_x$. Thus
\[
 \|g\|_{\cB_m}\lesssim s^{-2}\prod_j\|f_j\|_{\cB_m}.
\]

The exact identity
\begin{equation}\label{transfer}
 E(\tau)I_1 e^{ia\Delta}g=E(\tau+a)I_1 g
 +i\int_0^a E(\tau+a-v)V I_1e^{iv\Delta}g\dd v
\end{equation}
follows by integrating the derivative of
$E(\tau+a-v)I_1 e^{iv\Delta}g$ in $v$. Indeed, the two terms combine to $iE(\tau+a-v)((H-1)I_1+I_1\Delta)e^{iv\Delta}g$
and $(H-1)I_1+I_1\Delta=VI_1$. The bound
\[
 \|V I_1e^{iv\Delta}g\|_{\cB_m}\lesssim d(v)\|g\|_{\cB_m}
\]
follows from free dispersion for $v\ge1$ and unitarity on $H^m_x$ for $v<1$.
Since $\tau+a-v\ge\tau$ for $0\le v\le a$, \eqref{disp} gives the factors
$d(\tau)$ and $k(\tau)$ in the two estimates of \eqref{tri}, respectively.
The remaining factor is bounded by $C(1+L_s)\|g\|_{\cB_m}$.
Integration in the three source times gives
$O(s^{-2}(1+L_s)^{10})=O(k(s))$, with one logarithm from
$\int_0^a d(v)\dd v$ and three from each bound
\[
 \|z_j(0)\|_{\cB_m}
 +\int_0^{\frac{s}{4}}\big(\|F_j(v)\|_{\cB_m}+\|G_j(v)\|_{\cB_m}\big)\dd v
 \lesssim 1+\int_0^{\frac{s}{4}}(k(v)+d(v)L_v^2)\dd v
 \lesssim(1+L_s)^3 .
\]
Truncation followed by mollification gives the identities for
the stated data. Indeed, the preceding estimates give continuity of the
localized trilinear expression in the norms of the three factors, and the integrable
majorant on every finite interval permits passage to the limit
in the source integrals.

Since the free upper component is $-\Delta$ after subtraction of $\omega$,
\eqref{transfer} holds for $V_\omega(x-a)$ and its projected group uniformly
near $(\omega,a)=(1,0)$.
\end{proof}

\pagebreak[3]
\begin{samepage}
\begin{lemma}\label{linmap}
Let $m\ge4$ be even. Suppose that $Y_0\in\Ran P\cap\cB_m$,
$xY_0\in H^{m-2}_x$ and $\|\chi^{-1}f(s)\|_{H^m_x}\le Ak(s)$
for $s\ge0$. Let $\mathcal N$ be a finite sum of products as in
Lemma~\ref{triple}, with bounds $A_{1,\nu},A_{2,\nu},A_{3,\nu}$ on the three factors
for the $\nu$th product. Then
\[
 Y(t)=E(t)Y_0-i\int_0^t E(t-s)\big(f(s)+I_1\mathcal N(s)\big)\dd s
\]
satisfies \eqref{znorm}--\eqref{source} with constant at most
\[
 C\left(\|Y_0\|_{\cB_m}+\|xY_0\|_{H^{m-2}_x}+A+
             \sum_\nu A_{1,\nu}A_{2,\nu}A_{3,\nu}\right).
\]
On each interval $[0,R]$ these estimates require only the bounds for the data
and sources on $[0,R]$, with $C$ independent of $R$.
\end{lemma}
\end{samepage}
\begin{proof}
Integrability of the $H^m_x$ norms of the sources and Lemma~\ref{spec}
give the uniform $H^m_x$ bound. For the local estimates we apply
\eqref{disp} and \eqref{tri} and split the time integral at $t/2$.
For $a=d,k$ we have
\[
 \int_0^t a(t-s)k(s)\dd s
 \lesssim a(t)\int_0^{\frac{t}{2}} k(s)\dd s
 +k(t)\int_0^{\frac{t}{2}}a(s)\dd s\lesssim a(t),
\]
where we used $k(t)L_t\lesssim d(t)$. Moving the potential term to the right-hand side, we obtain
\[
 (i\p_t-\sigma(-\Delta+1)+1)Y=VY+Pf+(P-\pi_1)I_1\mathcal N+I_1\mathcal N.
\]
The first three terms are localized as claimed by Lemma~\ref{loc} and the local
estimate already proved. In particular, choosing the exponential rate small enough at
the outset gives
\[
 \|\chi^{-1}(P-\pi_1)I_1 \mathcal N\|_{H^m_x}
 \lesssim\|\chi^3 \mathcal N\|_{H^m_x}
 \lesssim\prod_{\nu=1}^3\|\chi z_\nu\|_{H^m_x}.
\]
The free commutation formula gives the moment bound by integration of
$\|x(F+G)\|_{H^{m-2}_x}+2(t-s)\|(F+G)\|_{H^{m-1}_x}$.
Up to the constant in the statement, this integral is bounded by
\[
 C\int_0^t\big[k(s)+d(s)+(t-s)(k(s)+d(s)^2)\big]\dd s
 \lesssim T_t .
\]
The homogeneous term contributes at most
$C(\|xY_0\|_{H^{m-2}_x}+t\|Y_0\|_{H^{m-1}_x})$.
At time $s\le R$ the trilinear estimate uses the free evolution formulas
only up to $s$. The infimum over decompositions on $[0,R]$ therefore
gives both estimates uniformly in $R$.
\end{proof}

\par\endgroup
\section{Modulation and construction of the two manifolds}\label{sec:graphs}
We first construct $\cM$ for data with additional weights and
derivatives. We treat $X_3$ in Section~\ref{third}. In the frame
of zero limiting velocity we fix the initial scale, center and
phase of the soliton. As in the construction of stable manifolds
for the mass-supercritical equation~\cite{KSstable,Schlag}, we also
prescribe the initial radiation.

To identify the two components of the perturbation that govern
the evolution of the scale, we use the modulation method.
Of the eight orthogonality conditions in \eqref{perp}, we impose
six to determine the phase, scale, center and velocity of the
soliton, see Weinstein~\cite{WeinsteinMod} and, in the one-dimensional
mass-critical case, Krieger and Schlag~\cite{KS}. We retain the
other two pairings as coordinates for the amplitude $A$ and
the quadratic phase $B$.

We replace $A$ by the corrected mass $D$ of Section~\ref{intro:ideas}
so that $D'$ is at least cubic in the perturbation. We can then
determine $D(0)$ and $B(0)$ by integrating their equations
successively from $D(\infty)=B(\infty)=0$, while solving the radiation
equation forward from $t=0$ using Lemma~\ref{linmap}.
Galilean boosts give the full manifold $\cM$ of codimension two.
The union of $\mathcal L_b\cM$ for small $b$ gives the hypersurface
$\mathcal H$ near $Q$.

\subsection{Modulation and the continuous spectral subspace}\label{mod}
In the modulation equations we write $y:=x-a(t)$ and suppress
the index $\omega(t)$ in $Q_{\omega(t)},L_\pm,R$ and $\rho$.
Thus $R=|y|^2Q$ and $\rho=L_+^{-1}R$. We decompose the solution as
\[
 u(t,x)=e^{i\gamma+i\beta\cdot y}(Q+h)(t,y),\qquad h=p+iq,
\]
where the parameters are chosen so that
\[
 (p,R)=(q,\rho)=(p,y_jQ)=(q,\p_j Q)=0,\qquad j=1,2 .
\]
Set $A:=(p,Q)$ and $B:=(q,\Lambda Q)$.
With $\mathscr S_\omega:=\sigma S_\omega$ and
$K_\omega:=\mathscr S_\omega-1$, we define the corrected mass by
\[
 D:=\frac{1}{2}\left(\|u\|_{L^2_x}^2-M-\frac{1}{2}\pair{\mathscr S_\omega\vct h}{\vct h}\right).
\]
Since $\|\vct h\|_{L^2_x}^2=2\|h\|_{L^2_x}^2$ and
$\|u\|_{L^2_x}^2-M=2A+\|h\|_{L^2_x}^2$, the new coordinate satisfies
\begin{equation}\label{mcharge}
 A=D+\frac{1}{4}\pair{K_\omega\vct h}{\vct h}.
\end{equation}
Put $Z:=e^{i\gamma}G P_{+,\omega}\vct h$, $Y:=PZ$ and $Y_0:=Y(0)$.

To recover the formula for $D$ in Section~\ref{intro:ideas}, recall
that the two continuous spectral subspaces and the generalized kernel are mutually
$\sigma$-orthogonal. Moreover $P_{-,\omega}\vct h=\cJ P_{+,\omega}\vct h$,
$\pair{\sigma\cJ g}{\cJ g}=-\pair{\sigma g}{g}$ and $G^*\sigma G=\sigma$.
Consequently
\begin{align*}
 \frac{1}{2}\pair{\mathscr S_\omega\vct h}{\vct h}
 &=\pair{\sigma P_{+,\omega}\vct h}{P_{+,\omega}\vct h}\\
 &=\pair{\sigma Z}{Z}=\|Z_1\|_{L^2_x}^2-\|Z_2\|_{L^2_x}^2 .
\end{align*}

To recover the perturbation from $\gamma,\omega,a,\beta,B,D,Y$, we first set
$Z=\Tr Y$ and define
\[
 \Phi_A:=\frac{\rho-(\rho,R)\frac{\Lambda Q}{(\Lambda Q,R)}}{(Q,\rho)},
 \qquad
 \Phi_B:=i\,\frac{R-(R,\rho)\frac{Q}{(Q,\rho)}}{(R,\Lambda Q)} .
\]
Writing $\vct{\Phi}:=(\Phi,\bar\Phi)^t$ as above, we recover $h$ from
\begin{equation}\label{recon}
 \vct h=e^{-i\gamma}G^{-1}Z+e^{i\gamma}\cJ G^{-1}Z
       + A\vct{\Phi}_A+ B\vct{\Phi}_B .
\end{equation}
By \eqref{pairing} these vectors have the normalizations
\[
 (\Phi_A,Q)=1,\quad (\Phi_A,R)=0,\qquad
 (\Ima \Phi_B,\Lambda Q)=1,\quad (\Ima \Phi_B,\rho)=0 .
\]
The radiation in \eqref{recon} is orthogonal to all four test functions by \eqref{perp}. Thus $B$ is prescribed directly, while
$A$ is determined by the scalar equation \eqref{mcharge}.

By \eqref{recon}, $\vct w:=\vct h-A\vct{\Phi}_A$ is independent of $A$.
Set
\[
 a_2:=\frac{1}{4}\|\vct{\Phi}_A\|_{L^2_x}^2,\quad
 a_1:=1+\frac{1}{2}\pair{\vct w}{\vct{\Phi}_A},\quad
 a_0:=D+\frac{1}{4}\pair{K_\omega\vct w}{\vct w}.
\]
Since $K_\omega\vct{\Phi}_A=-\vct{\Phi}_A$ and $K_\omega$ is self-adjoint,
\[
 a_2 A^2+a_1 A=a_0,\qquad
 A=\frac{2a_0}{a_1+\sqrt{a_1^2+4a_2a_0}},\qquad
 a_1+2a_2 A=1+(p,\Phi_A) .
\]
The chosen root vanishes at the soliton. For small perturbations the
denominator and $a_1+2a_2 A$ stay bounded away from zero. Since the
coefficients involve only localized operators and test functions,
$z_*:=\|\chi Y\|_{H^m_x}+|B|+|D|\ll1$ implies $|A-D|\lesssim z_*^2$.
In particular, this reconstruction imposes no further condition on $Y\in\Ran P$.

\subsubsection{Evolution equations}
Write
\[
 c_0:=a'-2\beta,\qquad d_0:=\beta',\qquad
 \lambda:=\gamma'-\beta\cdot a'+|\beta|^2-\omega ,
\]
\[
 \mathcal N:=Q(3p^2+q^2+2ipq)+|h|^2h,\quad \vct n:=(\mathcal N,-\overline{\mathcal N})^t .
\]
Set
\[
 F:=-\Ima \mathcal N+(\lambda+d_0\cdot y)q+c_0\cdot\nabla p,\qquad
 J:=\Rea \mathcal N-(\lambda+d_0\cdot y)p+c_0\cdot\nabla q .
\]
The real equations obtained from \eqref{nls} are
\begin{align}
 p_t&=L_-q+F+c_0\cdot\nabla Q-\omega'\dot Q,\label{real-evolution}\\
 q_t&=-L_+p+J-(\lambda+d_0\cdot y)Q .\label{imag-evolution}
\end{align}

Differentiating the six orthogonality conditions and substituting
\eqref{real-evolution}--\eqref{imag-evolution}, we obtain by
\eqref{chain} the system
\begin{align}
 \omega'[(\dot Q,R)-(p,\dot R)]&=-4B+(F,R),\label{fin}\\
 \lambda(Q,\rho)&=(J,\rho)+\omega'(q,\dot\rho),\nonumber\\
 \frac{M}{2} c_{0,j}&=(F,y_jQ)+\omega'(p,y_j\dot Q),\nonumber\\
 -\frac{M}{2} d_{0,j}&=(J,\p_j Q)+\omega'(q,\p_j\dot Q).\nonumber
\end{align}
For the ordered unknowns $(\omega',\lambda,c_{0,1},c_{0,2},d_{0,1},d_{0,2})$
the matrix at $h=0$ is
\[
 A_0:=\diag\left(-\frac{I_\omega}{2\omega}, \frac{I_\omega}{2\omega}, \frac{M}{2},\frac{M}{2},-\frac{M}{2},-\frac{M}{2}\right),
 \quad \det A_0=-I_\omega^2\frac{M^4}{64\omega^2}.
\]
For example $\int (L_-q)R=-4B$, $\int (L_+p)\rho=(p,R)=0$,
$\int(L_-q)y_jQ=-2(q,\p_jQ)=0$ and
$\int(L_+p)\p_jQ=0$. All other entries multiplying a velocity
are bounded by $Cz_*$ after integration by parts against the fixed test functions.
Thus for $\mathsf A=A_0+A_1$ the inverse is
$\sum_{n\ge0}(-A_0^{-1}A_1)^n A_0^{-1}$ with
$\|A_0^{-1}A_1\|_{\R^6\to\R^6}<\frac{1}{2}$ on the chosen ball.
Only the first component of the forcing has a linear term, $-4B$. On the right-hand side of the modulation equations we always replace
the parameter derivatives by their expressions in
\eqref{fin}.

With $\kappa_\omega:=8\omega/I_\omega=8\omega^2/I$ we have
\begin{equation}\label{vel}
 \omega'=\kappa_\omega B+O(z_*^2),\qquad
 |\lambda|+|c_0|+|d_0|\lesssim z_*^2,\qquad
 \gamma'=\omega+|\beta|^2+\beta\cdot c_0+\lambda .
\end{equation}
Pairing the $q$ equation with $\Lambda Q$ gives
$-(L_+p,\Lambda Q)=2\omega A$. The terms containing
$(\lambda+d_0\cdot y)Q$ vanish by parity and $(Q,\Lambda Q)=0$.

To differentiate $D$, set $\mathcal W:=(\lambda+d_0\cdot y)\sigma+i c_0\cdot\nabla$
and combine the equations for $p,q$ to obtain
\[
 \begin{aligned}
 i\p_t\vct h={}& H_\omega\vct h+\mathcal W\vct h-\vct n\\
 &+(\lambda+d_0\cdot y)\sigma\vct Q
   +ic_0\cdot\nabla\vct Q-i\omega'\vct{\dot Q}.
 \end{aligned}
\]
The second line belongs to the generalized kernel, on which
$\mathscr S_\omega$ vanishes. Since $S_\omega$ commutes with
$H_\omega$ and $H_\omega^*\sigma=\sigma H_\omega$, we have
\[
 H_\omega^*\mathscr S_\omega=\mathscr S_\omega H_\omega,
 \qquad
 H_\omega^*K_\omega-K_\omega H_\omega=H_\omega-H_\omega^* .
\]
For fixed $\omega$ and $i\p_t U=H_\omega U$, $i\p_t W=H_\omega W$,
the second identity gives, in the Hermitian inner product,
\[
 \p_t(K_\omega U,W)_{L^2_y}
 =i\big((H_\omega-H_\omega^*)U,W\big)_{L^2_y}
 =-\p_t(U,W)_{L^2_y}.
\]
Taking $U=W=\vct h$ along this linear flow gives
\[
 -\tfrac14\p_t\pair{K_\omega\vct h}{\vct h}
 =\tfrac12\p_t\|h\|_{L^2_y}^2 .
\]
Thus $D-A$ in \eqref{mcharge} is the localized quadratic correction
obtained by integrating the amplitude equation by parts in time.

A related cancellation occurs in the modulation equation for the
velocity of the sine-Gordon kink. Chen and L\"uhrmann~\cite[Lemma~7.1
and Section~10]{CLkink} factor the difference of the linear phases
out of the mixed quadratic symbol. For the one-dimensional cubic NLS
this factor is $\xi_2^2-\xi_1^2$, see Li and L\"uhrmann~\cite[Lemma~6.3
and Section~8]{LiLuhrmann}. Here the identity for
$H_\omega^*K_\omega-K_\omega H_\omega$ gives the time derivative
without a distorted Fourier expansion.

When the parameters vary, $\mathscr S_\omega\vct h$ is orthogonal
to the generalized kernel. In particular, the term
$-i\omega'\vct{\dot Q}$ makes no contribution. We also have
$\pair{\mathscr S_\omega\vct h}{iH_\omega\vct h}=0$.
The product rule and conservation of mass now give
\begin{align}
 B'&=2\omega A+(J,\Lambda Q)+\omega'(q,\Lambda\dot Q),\label{brhs}\\
 D'&=-\frac{1}{4}\omega'\pair{\dot{\mathscr S}_\omega\vct h}{\vct h}
 -\frac{1}{2}\pair{\mathscr S_\omega\vct h}{i\vct n-i\mathcal W\vct h}.\label{drhs}
\end{align}

Since $i\mathcal W$ is skew-adjoint, the real pairing satisfies
\[
 \pair{\mathscr S_\omega\vct h}{i\mathcal W\vct h}
       =\frac{1}{2}\pair{\vct h}{[K_\omega,i\mathcal W]\vct h}.
\]
All three commutators are localized. More precisely,
\[
 [K_\omega,i\mathcal W]=i\lambda[K_\omega,\sigma]
 +i\sum_j d_{0,j}[K_\omega,y_j\sigma]
 -\sum_j c_{0,j}[K_\omega,\p_j].
\]
The factors $y_j$ are absorbed by a slight decrease of the
exponential weight in Lemma~\ref{loc}. Conjugating by the
translation and boost before taking differences places the
parameter derivatives on these localized operators. Thus no spatial derivative
falls on a variation in $L^2_x$.

We claim
\begin{equation}\label{sizes}
 |D'|\lesssim z_*^3,\qquad |B'-2\omega D|\lesssim z_*^2.
\end{equation}
To prove the first bound, decompose $\vct n=\vct n_2+\vct n_3$
into homogeneous terms in \eqref{drhs}. For a scalar perturbation $h$,
\[
 \pair{\vct h}{i\vct n_3}
 =\Rea\int\!\left(i|h|^4-i|h|^4\right)\dd y=0 .
\]
To estimate the remaining terms, use \eqref{recon} and
Lemma~\ref{loc}, decreasing the exponent in $\chi$ so that
\[
 \|\chi\vct h\|_{H^m_y}
 +\|\chi^{-3}K_\omega\vct h\|_{H^m_y}
 +\|\chi^{-1}\dot K_\omega\vct h\|_{H^m_y}\lesssim z_*.
\]
Since $\dot{\mathscr S}_\omega=\dot K_\omega$, the first term in
\eqref{drhs} is bounded by $C|\omega'|z_*^2\lesssim z_*^3$.
For the quadratic nonlinearity,
\[
 \big|\pair{\mathscr S_\omega\vct h}{i\vct n_2}\big|
 \lesssim \|\chi\mathscr S_\omega\vct h\|_{L^2_y}
       \|\chi^{-3}Q\|_{L^\infty_y}
       \|\chi h\|_{L^\infty_y}\|\chi h\|_{L^2_y}
 \lesssim z_*^3 .
\]
The remaining pairings have bounds
\[
 |\pair{K_\omega\vct h}{i\vct n_3}|\lesssim z_*^4,\qquad
 |\pair{\vct h}{[K_\omega,i\mathcal W]\vct h}|
 \lesssim (|\lambda|+|d_0|+|c_0|)z_*^2\lesssim z_*^4 .
\]

For the first estimate we put $\chi^{-3}$ on $K_\omega\vct h$
and $\chi$ on each factor of the cubic. Finally, integrating
$c_0\cdot\nabla q$ against $\Lambda Q$ by parts gives
\[
 \begin{aligned}
 |B'-2\omega D|
 &\lesssim |A-D|+z_*^2+
        (|\lambda|+|d_0|+|c_0|+|\omega'|)z_*\\
 &\lesssim z_*^2
 \end{aligned}
\]
by \eqref{mcharge} and \eqref{vel}. This proves \eqref{sizes}.

Suppose now that $D(\infty)=B(\infty)=0$ and
$z_*(t)\lesssim\eps k(t)$. Substituting
$D(s)=-\int_s^\infty D'(v)\dd v$ in the integral for $B$ gives
\[
 B(t)=2\int_t^\infty\!\left(\int_t^v\omega(s)\dd s\right)D'(v)\dd v
      -\int_t^\infty(B'-2\omega D)(s)\dd s .
\]
Both integrals converge absolutely by \eqref{sizes}. Since
$2\int_0^v(v-t)\dd t=v^2$, we obtain
\begin{align*}
 \|B\|_{L^1_t}
 &\le \|\omega\|_{L^\infty_t}\int_0^\infty v^2|D'(v)|\dd v
       +\int_0^\infty s|B'-2\omega D|(s)\dd s\\
 &\lesssim\eps^3\int_0^\infty v^2k(v)^3\dd v
       +\eps^2\int_0^\infty sk(s)^2\dd s\lesssim\eps^2 .
\end{align*}
It follows from \eqref{vel} that $\|\omega'\|_{L^1_t}\lesssim\eps^2$.

\subsubsection{The radiation equation in fixed coordinates}
The unbounded generators in $\mathcal W$ cancel when we pass to
$Z=e^{i\gamma}G P_{+,\omega}\vct h$ in the original coordinates.
Put $V_\pi:=GV_\omega G^{-1}$, $\pi:=(\omega,a,\beta)$. At fixed
$x$ we have $y=x-a(t)$ and $d_0=\beta'$, whence
\begin{align*}
 iG_tG^{-1}
 &=-\sigma(d_0\cdot y-\beta\cdot a')
       -ia'\cdot(\nabla_x-i\sigma\beta)\\
 &=-\sigma d_0\cdot y-ia'\cdot\nabla_x .
\end{align*}
In particular the two terms containing $\beta\cdot a'$ cancel.
Since $G\nabla G^{-1}=\nabla_x-i\sigma\beta$, we also have
\begin{align*}
 GH_\omega G^{-1}
 &=\sigma(-\Delta+\omega+|\beta|^2)+2i\beta\cdot\nabla_x+V_\pi,\\
 G(ic_0\cdot\nabla)G^{-1}
 &=ic_0\cdot\nabla_x+\sigma\beta\cdot c_0 .
\end{align*}
In $iG_tG^{-1}+GH_\omega G^{-1}+G\mathcal W G^{-1}$ the terms
$\pm\sigma d_0\cdot y$ cancel. The coefficients of $i\nabla_x$
and $\sigma$ are respectively
\[
 2\beta+c_0-a'=0,\qquad
 \omega+|\beta|^2+\lambda+\beta\cdot c_0=\gamma'.
\]

Writing $P_{+,\omega}\mathcal W=\mathcal W P_{+,\omega}+[P_{+,\omega},\mathcal W]$
and differentiating $e^{i\gamma}$, we obtain
\begin{align}
 i Z_t={}&[\sigma(-\Delta+\gamma')-\gamma'+V_\pi]Z\label{lab}\\
 &+e^{i\gamma}G\left(i\omega'\dot P_{+,\omega}+
 [P_{+,\omega},\mathcal W]\right)\vct h-e^{i\gamma}G P_{+,\omega}\vct n.\nonumber
\end{align}
Applying $P$ gives the equation on the fixed space $\Ran P$
\begin{equation}\label{rad}
 iY_t=(H-1)Y+P\{I_1 N_3(Y_1)+\mathfrak F\},\qquad N_3(z):=-|z|^2z .
\end{equation}
Explicitly $\mathfrak F$ is the second line of \eqref{lab} plus
\[
 (V_\pi-V)Z+(\gamma'-1)(\sigma-1)Z-I_1 N_3(Y_1).
\]

We verify the localization of $\mathfrak F$. In the nonlinear term
of \eqref{lab} split $P_{+,\omega}=\pi_1+(P_{+,\omega}-\pi_1)$.
The second operator is localized, and the quadratic terms contain
$Q$. In the remaining cubic term write
\[
 \begin{aligned}
 z&:=Y_1,\qquad w:=e^{i\gamma}(G\vct h)_1-Y_1\\
 &\hspace{11mm}=(\Tr Y-Y)_1+e^{2i\gamma}\overline{(\Tr Y)_2}
     +e^{i\gamma}(A G\vct{\Phi}_A+B G\vct{\Phi}_B)_1 .
 \end{aligned}
\]
By Lemma~\ref{loc} we have $\|\chi^{-3} w\|_{H^m_x}\lesssim z_*$.
Consequently
\[
 \begin{aligned}
 N_3(z+w)-N_3(z)
   &=-2|z|^2w-z^2\bar w-2|w|^2z-\bar z w^2-|w|^2w,\\
 \|\chi^{-1}[N_3(z+w)-N_3(z)]\|_{H^m_x}
   &\lesssim \|\chi^{-3}w\|_{H^m_x}
           (\|\chi z\|_{H^m_x}+\|\chi w\|_{H^m_x})^2 .
 \end{aligned}
\]
The term $(\sigma-1)Z$ equals $-2\pi_2\Tr Y$ and is also localized.

To compare two solutions we first write the operators in the $x$
variable. The factors $G G^{-1}$ in \eqref{recon} cancel. Differentiation in $a$
then gives commutators of the localized operators with $\nabla$, and
the exponential weights absorb the factors of $y$ in the commutators.
It follows from \eqref{vel} that for
$\delta_0:=|\omega-1|+|a|+|\beta|$,
\begin{equation}\label{fbound}
 \|\chi^{-1}\mathfrak F\|_{H^m_x}
 \lesssim \delta_0\|\chi Y\|_{H^m_x}+z_*^2 .
\end{equation}

We record the first variation needed at low regularity. Write
$\widetilde h:=G\vct h$, $\delta\pi:=(\delta\omega,\delta a,\delta\beta)$,
and let $b_h:=\|\chi\,\delta Y\|_{L^2_x}+|\delta B|+|\delta D|$. At regularity
$m\ge2$, with $z_*$ evaluated at the same order, we have
\begin{align}
 |\delta A|&\lesssim |\delta D|+z_* b_h
                    +z_*^2(|\delta\pi|+|\delta\gamma|),\nonumber\\
 \|\chi^{-1}\delta\mathfrak F\|_{L^2_x}
 &\lesssim \delta_0\|\chi\,\delta Y\|_{L^2_x}+
        z_*(b_h+|\delta\pi|)+z_*^2|\delta\gamma| .
 \label{dradlocal}
\end{align}
We compute the variations of the velocities by differentiating the finite-dimensional system.
Indeed, $G\cJ=\cJ G$, and
\[
 \widetilde h=e^{-i\gamma}\Tr Y+e^{i\gamma}\cJ\Tr Y
                  +A G\vct{\Phi}_A+B G\vct{\Phi}_B .
\]
In \eqref{mcharge} conjugate $K_\omega$ by $G$ and absorb the term
$O(z_*)|\delta A|$. In \eqref{fin} transfer the spatial derivatives to
the tests before differentiating. The inverse matrix is smooth and
bounded. In the radiation equation separate
\[
 \big[V_\pi-V+(\omega-1+|\beta|^2)(\sigma-1)\big]\Tr Y .
\]
This term is independent of the phase, and $\sigma-1$ acts only on the
localized lower component. The remaining terms are at least quadratic
in $Y,B,D$ and the perturbations in \eqref{recon}. In particular, the
difference of the two cubic nonlinearities contains the localized factor
$e^{i\gamma}\widetilde h_1-Y_1$ or its complex conjugate. Its variation is also localized.

When we vary another factor, we use stronger exponential decay of the localized
factor. We estimate the variation in local $L^2_x$ and the other factors in local
$H^2_x$. Thus neither $\delta a$ nor $\delta\beta$ requires a
derivative or a moment on the varying radiation. The same argument
in \eqref{drhs} uses the commutator displayed there.

\subsubsection{Recovery of the nonlinear Schr\"odinger equation}
For a solution of the projected equations let $R_h$ be $\p_t\vct h$ minus the right
side of the pair evolution before projection. Subtracting \eqref{rad} gives $P
e^{i\gamma}G P_{+,\omega} R_h=0$. Injectivity of $P$ on $\Ran\Pi$ yields
$P_{+,\omega}R_h=0$ and conjugation gives $P_{-,\omega}R_h=0$.

In the generalized kernel, the
derivatives of the six constraints
and \eqref{brhs} leave only $R_h=\alpha\vct{\Phi}_A$, $\alpha$ real.
In detail, the two odd systems are diagonal with entries
$-\frac{M}{2}$ by \eqref{pairing}. For the even imaginary part, the pairings of
$\rho,\Lambda Q$ with $Q,R$ give
\[
 \det\begin{pmatrix}(Q,\rho)&(R,\rho)\\0&(R,\Lambda Q)\end{pmatrix}
   =-\frac{I_\omega^2}{2\omega}=-\frac{I^2}{2\omega^3}.
\]
On the even real part the condition $(p,R)=0$ leaves precisely the
line spanned by $\Phi_A$.
The residual contributes
$2\alpha\pair{\mathscr S_\omega\vct h}{\vct{\Phi}_A}=0$
to the derivative of the quadratic form, so \eqref{drhs} and
the definition of $D$ imply conservation of mass. On the other
hand the scalar equation reconstructed in the original coordinates
has the added time derivative
$\alpha e^{i\gamma+i\beta\cdot y}\Phi_A(y)$. Hence
\[
 0=\frac{\dd}{\dd t}\|u(t)\|_{L^2_x}^2
   =2\alpha(Q+p,\Phi_A)=2\alpha(1+(p,\Phi_A)).
\]
The last factor equals $a_1+2a_2A$ in the calculation following
\eqref{recon} and is bounded below by $\frac{1}{2}$ on a sufficiently
small ball. Hence $\alpha=0$. On compact intervals the products
with $y$ belong to $H^{m-2}_x$ by \eqref{znorm}, and the Laplacian
has the same regularity by the $H^m_x$ bound. The identities
therefore hold in $H^{m-2}_x$ by approximation in the sum of the $H^m_x$ and first moment norms.

\begingroup
\addtolength{\abovedisplayskip}{-1.55pt}
\addtolength{\belowdisplayskip}{-1.55pt}
\subsection{The mixed initial and terminal problem}\label{selection}
In the frame of zero limiting velocity we prescribe
$Y(0)=Y_0\in\Ran P$, $\omega(0)=\omega_0$, $a(0)=a_0$ and
$\gamma(0)=\gamma_0$. The terminal conditions are
\begin{equation}\label{tails}
 D(t)=-\int_t^\infty D'(s)\dd s,\qquad
 B(t)=-\int_t^\infty B'(s)\dd s,\qquad
 \beta(t)=-\int_t^\infty d_0(s)\dd s .
\end{equation}
We integrate \eqref{rad} and the equations for $\omega,a,\gamma$
forward in time. The terms $2\omega D$ in $B'$ and $\kappa_\omega B$
in $\omega'$ have coefficients of order one. At each iteration we
therefore compute $D$ first, insert its new value in the integral
for $B$, and use the resulting $B$ to determine $\omega$.

Even with the same initial scale $\omega_0^{-1/2}$ the iterates
can have different limiting scales. To compensate for the linear
growth of the phase difference, we integrate by parts in
\eqref{tails}. The derivative falls on the amplitude of just one
iterate.

\subsubsection{The function spaces and the scaling derivative}
Fix an even $m\ge4$ and $K\ge m+4$. Since $\la x\ra^{-2} w\in L^2_x$,
data in $X_K$ give both initial norms of Lemma~\ref{linmap}, also
after applying $x\cdot\nabla$.

We denote by $\mathcal R_m$ the space
of pairs continuous in $H^m_x$ on bounded time intervals satisfying
\eqref{znorm}--\eqref{source} with the free operator specified there.
We take the infimum of the sum of the source norms over all
decompositions in \eqref{source}. The suprema in time are essential
suprema, and we require strong measurability in the indicated spatial spaces.

Convergence in either source norm implies convergence in distributions. Thus
$\{(F,G):F+G=0\}$ is closed, and the quotient norm defines the
source space. The graph of the free equation in the product of
this quotient and the trajectory space is closed by the same argument. The initial trace, including its $\cB_m$ bound, is
identified by local $C_t H^m_x$ convergence. The relation
$x_jY=\lim x_jY_n$ for a Cauchy sequence follows by testing
against $x_j$ times a compactly supported function.

Let $\cD:=t\p_t+\frac{1}{2}x\cdot\nabla$. Since
$[\Delta,x\cdot\nabla]=2\Delta$, we have
$[i\p_t+\Delta,\cD]=i\p_t+\Delta$. We estimate both $Y$ and
its projected scaling derivative $U:=P\cD Y$.
The part $(1-P)\cD Y=[\cD,P]Y$ is localized.
For the initial derivative the product rule gives
\[
 \|P(x\cdot\nabla Y_0)\|_{\cB_m}
 +\|xP(x\cdot\nabla Y_0)\|_{H^{m-2}_x}
 \lesssim \|Y_0\|_{X_{m+4}} .
\]
Before projection the first term involves at most
$\|\la x\ra^3\p^{m+1}Y_0\|_{L^2_x}$ at the top order,
with $\p^{m+1}$ denoting any derivative of that order.
The second uses at most two weights on $m-1$ derivatives.
For the localized difference $P-\pi_1$ we use Lemma~\ref{loc}.
Set $n(t):=T_t^{-2}L_t^{-6}$. The bounds on the iterates are
\begin{align}
 \|Y\|_{\mathcal R_m}+\|U\|_{\mathcal R_m}&\lesssim\eps,\qquad
 |\omega-1|+|a|\lesssim\eps,\label{it}\\
 |B|+|\beta|&\lesssim\eps^2 j,\quad
 |D|\lesssim\eps^3 n,\quad
 |\omega'|+|a'|\lesssim\eps^2 j,\nonumber\\
 |\gamma'-\omega|+|B'|+|\beta'|&\lesssim\eps^2 k^2,\qquad
 |D'|\lesssim\eps^3 k^3.\nonumber
\end{align}
For the preceding iterate the derivative bounds in \eqref{it} imply
\[
 \left|\gamma(t)-\gamma_0-\int_0^t\omega(s)\dd s\right|
 \lesssim\eps^2\int_0^t k(s)^2\dd s\lesssim\eps^2 .
\]
The constants in \eqref{it} will be fixed in the order of integration.

\pagebreak[3]
\begin{samepage}
\begin{proposition}\label{selection-prop}
Let $m\ge4$ be even and $K\ge m+4$. Fix $\eps>0$ sufficiently
small depending on $m,K$. Suppose $Y_0=PY_0$ and
\[
 \|Y_0\|_{X_K}+|\omega_0-1|+|a_0|+|\gamma_0|\le\eps .
\]
There is a solution of the modulation and radiation equations on
$[0,\infty)$ satisfying the bounds \eqref{it}, the initial conditions
$(Y,\omega,a,\gamma)(0)=(Y_0,\omega_0,a_0,\gamma_0)$ and the
terminal conditions \eqref{tails}, i.e.,
\[
              \lim_{t\to\infty}(D,B,\beta)(t)=0 .
\]
Among solutions satisfying \eqref{it}, the initial and terminal
conditions determine the solution uniquely, in particular the values
$D(0),B(0),\beta(0)$. Uniqueness still holds if the bound on $P\cD Y$
is omitted from \eqref{it}.
\end{proposition}
\end{samepage}

\begin{proof}
We first estimate the scaling derivative of the iterates. For $t\ge1$,
\[
 \|\chi^2 Y_t\|_{H^{m-1}_x}\lesssim
 t^{-1}\big(\|\chi U\|_{H^m_x}+\|\chi Y\|_{H^m_x}\big).
\]
For $0<t<1$ only the bound on $tY_t$ is needed. Put $\zeta:=\eps k(t)$.
Applying $t\p_t$ to a localized pairing with $e^{-i\gamma}G^{-1}Z$ gives
$O(\zeta+t\zeta)$.
The corresponding bound for $G^{-1}Z$ is $O(\zeta)$, since
$t(|a'|+|\beta'|+|\omega'|)\lesssim1$. Differentiation of the implicit relation
\eqref{mcharge} gives
$|t A_t|\lesssim t\eps^3 k^3+(1+t)\zeta^2$. Differentiating \eqref{fin}, we
find that the nonlinear remainders in \eqref{vel} have $t\p_t$ derivatives
bounded by $C(1+t)\zeta^2$.

Define $\mathfrak F$ with the algebraic velocities. With a fixed sufficiently small
weight, Lemma~\ref{loc} and the product rule give
\begin{equation}\label{sf}
 \|\chi^{-1}\cD\mathfrak F\|_{H^m_x}
 \lesssim\eps(\|\chi U\|_{H^m_x}+\|\chi Y\|_{H^m_x})
      +(1+t)\zeta^2 .
\end{equation}
To see \eqref{sf}, denote the linear part of $\mathfrak F$ by $A_\pi Y$,
where
\[
 A_\pi:=[V_\pi-V+(\omega-1+|\beta|^2)(\sigma-1)]\Tr .
\]
It is independent of $\gamma$. Using Lemma~\ref{loc} and
$t(|\omega'|+|a'|+|\beta'|)\lesssim\eps^2$, we have
\[
 \begin{aligned}
 \cD(A_\pi Y)&=A_\pi(U+[\cD,P]Y)
       +\left(t\p_t A_\pi+\frac{1}{2}[x\cdot\nabla,A_\pi]\right)Y,\\
 \|\chi^{-1}\cD(A_\pi Y)\|_{H^m_x}
 &\lesssim\eps\left(\|\chi U\|_{H^m_x}+\|\chi Y\|_{H^m_x}\right).
 \end{aligned}
\]
In the other terms at least two factors are of size $O(\zeta)$.
Differentiating $e^{ir\gamma}$ introduces the factor $irt\gamma'$,
while differentiation of $Y$ gives $\cD Y=U+[\cD,P]Y$. For $A$ separate off $D$ in
\eqref{mcharge} before differentiation. The terms with a derivative
on a profile or on a localized operator are bounded by the same
product estimate. This gives the remaining $O((1+t)\zeta^2)$
in \eqref{sf}.

The factor $t$ in \eqref{sf} is absorbed by the time decay, since
\[
 (1+t)\zeta^2=\eps^2 T_t k(t)^2=\eps^2 j(t)\lesssim\eps^2 k(t).
\]
Write $L:=H-1$ and $f:=I_1N_3+\mathfrak F$. Since
\[
 [i\p_t-L,\cD]=i\p_t-\sigma(-\Delta)+\frac{1}{2}x\cdot\nabla V
  =(i\p_t-L)+V+\frac{1}{2} x\cdot\nabla V-2\pi_2 ,
\]
applying $\cD$ to $(i\p_t-L)Y^+=Pf$ and projecting gives
\begin{equation}\label{scaleeq}
 (i\p_t-L)P\cD Y^+
 =P\big[(\cD+1)Pf+(V+\frac{1}{2} x\cdot\nabla V-2\pi_2)Y^+\big].
\end{equation}
In particular there is no additional term involving $x\cdot\nabla Y^+$
at order $m$. The last linear expression is localized with bound
$C\|\chi Y^+\|_{H^m_x}$, including its lower
component. The initial value is $P \frac{x\cdot\nabla Y_0}{2}$.

In $(\cD+1)Pf$ the commutator
is localized by Lemma~\ref{loc}. The nonlocalized terms are cubics with factors $Y_1$
and at most one $U_1$. The remainder $(1-P)\cD Y$ is localized.
More explicitly, with $z:=Y_1$ and $b:=([\cD,P]Y)_1$,
\[
 (\cD+1)N_3(z)
 =N_3(z)-2|z|^2 U_1-z^2\overline{U_1}
               -2|z|^2b-z^2\bar b .
\]
For example $\|\chi^{-1}|z|^2b\|_{H^m_x}\lesssim
\|\chi z\|_{H^m_x}^2\|\chi^{-3}b\|_{H^m_x}$ and
$\|\chi^{-3}b\|_{H^m_x}\lesssim\|\chi Y\|_{H^m_x}$
after choosing $c$ small. Lemma~\ref{linmap} now gives
\begin{align}
 \|Y^+\|_{\mathcal R_m}&\le C\|Y_0\|_{X_K}+O(\eps^2),\nonumber\\
 \|P\cD Y^+\|_{\mathcal R_m}&\le C\|Y_0\|_{X_K}+C\|Y^+\|_{\mathcal R_m}+O(\eps^2).\label{sy}
\end{align}

We first interpret these identities in distributions on finite time intervals. The
free moment formula makes $xY^+$ continuous in $H^{m-2}_x$ on compact time intervals.
There $\p_tY^+$ is bounded in $H^{m-2}_x$ and $t\p_tY^+$ has zero trace at zero.
Consequently the initial trace of $P\cD Y^+$ holds first in $H^{m-3}_x$. Uniqueness in
that space identifies the result with the $H^m_x$ mild solution of \eqref{scaleeq}.

\subsubsection{Integration by parts in the phase difference}
In what follows, use the algebraic expressions
\[
 \mathfrak d:=D',\quad \mathfrak b:=B'-2\omega D,\quad
 \mathfrak e:=d_0,\quad
 \mathfrak w:=\omega'-\kappa_\omega B,\quad
 \mathfrak g:=|\beta|^2+\beta\cdot c_0+\lambda .
\]
We isolate the terms which determine the leading asymptotics.
Put $\vct h_0:=\vct h-A\vct{\Phi}_A$ in \eqref{recon}, write
$h_0=p_0+iq_0$ and set $N_2(h):=Q(3p^2+q^2+2ipq)$.
By \eqref{it} and \eqref{mcharge}, $|D|+|A|\lesssim\zeta^2$.
Keeping the terms homogeneous in $(Y,B)$ of degree two in
$\mathfrak b,\mathfrak e$ and degree three in $\mathfrak d$ gives
\begin{align}
 \mathfrak b_2&=\frac{\omega}{2}\pair{K_\omega\vct h_0}{\vct h_0}
  +(\Rea N_2(h_0),\Lambda Q)
  +\kappa_\omega B(q_0,\Lambda\dot Q),\label{qpart}\\
 \mathfrak e_{2,j}&=-\frac{2}{M}\big((\Rea N_2(h_0),\p_jQ)
   +\kappa_\omega B(q_0,\p_j\dot Q)\big),\nonumber\\
 \mathfrak d_3&=-\frac{1}{4}\kappa_\omega B\pair{\dot{\mathscr S}_\omega\vct h_0}{\vct h_0}
 -\frac{1}{2}\pair{\mathscr S_\omega\vct h_0}{i\vct n_2(h_0)}.\nonumber
\end{align}
The remainders have order $O(\zeta^3)$ in the first two equations and $O(\zeta^4)$ in
the last since $D=O(\zeta^2)$.

Write $\delta$ for the difference of two iterates. On the space
$X$ of such differences we use the norm
\[
 \Delta_*:=\|\delta Y\|_{\mathcal R_m}
 +\sup_{t\ge0}\left(\frac{|\delta B|+|\delta\beta|}{j}
                    +\frac{|\delta D|}{n}\right)
 +\sup_{t\ge0}\left(|\delta\omega|+|\delta a|
              +\frac{|\delta\gamma|}{T_t}+|\delta\gamma'|\right).
\]
The radiation norm includes the source bounds in \eqref{source}.
We estimate $P\cD Y$ for each iterate separately.
The difference norm involves no scaling derivative.
The localized part of the radiation obeys
\begin{equation}\label{delf}
 \|\chi^{-1}\delta\mathfrak F\|_{H^m_x}\lesssim\eps\Delta_* k .
\end{equation}
In the linear terms the coefficients differ by $O(\Delta_*)$ and have size $O(\eps)$.
Nonlinear factors involving $e^{ik\gamma}$ contribute at most $C T_t\Delta_*$, and
$T_t k^2\lesssim k$. For the same reason
\[
 |\delta\mathfrak w|+|\delta c_0|+|\delta\mathfrak g|
 \lesssim\eps\Delta_*\,T_t k^2\lesssim\eps\Delta_*\,j .
\]

For the remainders after \eqref{qpart} we count $A,D$ as
quadratic, since $n(t)\lesssim k(t)^2$. A variation of $A$ obeys
\[
 |\delta A|\lesssim\Delta_*(n+\eps T_t k^2)
\]
by \eqref{mcharge}. Thus for $\ell=2,3$ the variation of a
remainder of order $\ell+1$ is bounded by
\[
 C\Delta_*\big(\zeta^\ell k+
       \zeta^{\ell-1}(n+\eps T_t k^2)+T_t\zeta^{\ell+1}\big)
 \lesssim \eps^{\ell-1}\Delta_* k^\ell .
\]
The three terms arise from varying a linear factor, a quadratic
factor and a coefficient, respectively. We used $T_t k\lesssim1$.
For terms involving the inverse matrix in \eqref{fin}, one
distributes the variation by the identity
$\delta(\mathsf A^{-1})=-\mathsf A_1^{-1}
(\delta\mathsf A)\mathsf A_2^{-1}$, where the subscripts here
refer to the two trajectories.

Expand each homogeneous polynomial of degree $\ell$ in \eqref{qpart}
as a finite sum of terms $e^{ir\gamma}C_r$, $r\in\mathbb Z$.
For a pair of iterates we write
\[
 \delta(e^{ir\gamma}C_r)=e^{ir\gamma_1}\delta C_r+
                  (e^{ir\gamma_1}-e^{ir\gamma_2})C_{r,2}.
\]
By the product estimates above,
$|\delta C_r|\lesssim\eps^{\ell-1}\Delta_* k^\ell$.
The first term is therefore integrable with the required weight.
For $r=0$ it is the only term. In particular the quadratic term
in $B$ leading to the Riccati equation in \eqref{tr:scaled} is
retained.

For $r\ne0$ we first estimate the amplitude $F:=C_r$ on one
trajectory. We have
\[
 |F|\lesssim\eps^\ell k^\ell,\qquad
 |F'|\lesssim\eps^\ell k^\ell/T_t,\qquad t\ge1.
\]
Indeed, by \eqref{it} and Lemma~\ref{loc},
\[
 t\|\chi\p_tY\|_{L^2_x}
 \le\|\chi U\|_{L^2_x}+\|\chi[\cD,P]Y\|_{L^2_x}
     +\tfrac12\|\chi x\cdot\nabla Y\|_{L^2_x}
 \lesssim\eps k ,
\]
where we use a slightly slower exponential decay in \eqref{it}.
For the other factors we use $|B'|\lesssim\eps^2 k^2$ and
$T_t(|a'|+|\omega'|+|\beta'|)\lesssim\eps^2$.

Let $r\ne0$ and $\Psi:=e^{ir\gamma_1}-e^{ir\gamma_2}$. Since
\[
 (\p_s-ir\omega_1)\Psi
 =ir(\gamma_1'-\omega_1)\Psi+ir e^{ir\gamma_2}\delta\gamma',
\]
integration by parts on $[a,b]$ gives
\begin{equation}\label{phaseparts}
 \begin{aligned}
 \int_a^b \Psi F\dd s
 &=\left[\frac{\Psi F}{ir\omega_1}\right]_a^b
   -\int_a^b \Psi\left\{\p_s\left(\frac{F}{ir\omega_1}\right)
                       +\frac{\gamma_1'-\omega_1}{\omega_1}F\right\}\dd s\\
 &\quad-\int_a^b e^{ir\gamma_2}\delta\gamma'\frac{F}{\omega_1}\dd s .
 \end{aligned}
\end{equation}
The denominator $\omega_1\sim1$ requires only a first derivative
of the scale. We use $|\Psi|\le\min(2,|r|\,|\delta\gamma|)$ and
\[
 \left|\p_s\left(\frac{F}{ir\omega_1}\right)\right|
 +|\gamma_1'-\omega_1|\,|F|\lesssim\eps^\ell k(s)^\ell/T_s
\]
by \eqref{it}. On a single trajectory the formula holds with
$\Psi=e^{ir\gamma_1}$ and the last integral omitted, since
$(\p_s-ir\omega_1)\Psi=ir(\gamma_1'-\omega_1)\Psi$. Thus for $t\ge1$,
\[
 \left|\int_t^\infty e^{ir\gamma}C_r\dd s\right|
 \lesssim\eps^\ell\left(k(t)^\ell+
                \int_t^\infty\frac{k(s)^\ell}{T_s}\dd s\right)
 \lesssim\eps^\ell k(t)^\ell .
\]
Taking absolute values before integrating would give only
$O(\eps^\ell T_t k(t)^\ell)$.

For the difference take $F=C_{r,2}$ in \eqref{phaseparts}.
Since $|\delta\gamma|\le T_s\Delta_*$ and
$|\delta\gamma'|\le\Delta_*$, the upper boundary term is
$O(\eps^\ell\Delta_*T_b k(b)^\ell)$ and tends to zero. We obtain
\[
 \left|\int_t^\infty \Psi F\dd s\right|
 \lesssim\eps^\ell\Delta_*
 \left(T_t k(t)^\ell+\int_t^\infty k(s)^\ell\dd s\right)
 \lesssim\eps^\ell\Delta_*T_t k(t)^\ell .
\]
For $t<1$ we estimate the integral up to time one in absolute value.
Combining the bounds for the two terms and the remainders gives
\begin{align}
 \left|\int_t^\infty\delta\mathfrak d\right|
 &\lesssim\eps^2\Delta_*\, n(t),&
 \left|\int_t^\infty\delta\mathfrak b\right|
 +\left|\int_t^\infty\delta\mathfrak e\right|
 &\lesssim\eps\Delta_*\,j(t).\label{delint}
\end{align}
These are the difference estimates needed for the three terminal
integrals.

\subsubsection{Contraction and differentiability with respect to the initial parameters}
For prescribed $Y_0,\omega_0,a_0,\gamma_0$, we first solve
\eqref{rad} with the source evaluated on the preceding iterate,
\[
 Y^+(t)=E(t)Y_0-i\int_0^t E(t-s)
       \big(I_1N_3(Y_1(s))+\mathfrak F(s)\big)\dd s .
\]
We then define the new parameters by
\begin{align}
 D^+&:=-\int_t^\infty\mathfrak d,\qquad
 \beta^+:=-\int_t^\infty\mathfrak e,\qquad
 B^+:=-\int_t^\infty(2\omega D^++\mathfrak b),\label{update}\\
 \omega^+&:=\omega_0+\int_0^t(\kappa_\omega B^++\mathfrak w),\qquad
 a^+:=a_0+\int_0^t(2\beta^++c_0),\nonumber\\
 \gamma^+&:=\gamma_0+\int_0^t(\omega^++\mathfrak g).\nonumber
\end{align}
On the right, functions without a superscript belong to the preceding
iterate. By \eqref{sizes} and \eqref{vel},
\[
 \int_t^\infty k(s)^\ell\dd s\lesssim T_t k(t)^\ell\quad (\ell=2,3),\qquad
 \int_t^\infty n(s)\dd s\lesssim j(t),\qquad
 \int_t^\infty j(s)\dd s\lesssim L_t^{-3}.
\]
We choose the constants in \eqref{it} successively for $Y$, for
$U$, for the terminal variables $D,\beta,B$ and finally for the
forward parameters. Divide each estimate by the corresponding power of $\eps$
and time weight.
For $Y,U$ we use \eqref{sy}, with
$\|Y_0\|_{X_K}+|\omega_0-1|+|a_0|+|\gamma_0|\le\eps$.
In particular the linear term in the estimate for $U$ involves
only the bound already chosen for $Y$.

By \eqref{qpart} and the three integral estimates above, the bounds
for $Y$ and $U$ alone control the leading terms in the terminal equations. For $\omega,a$ the only contributions
of order $\eps$ are the initial values. Differentiating the integrals in
\eqref{update} gives the derivative bounds. Thus for each group
in this order the normalized bound has the form
\[
 C_i(R_1,\ldots,R_{i-1})+\eps C(R_1,\ldots,R_4).
\]
Choose $R_i\ge 2(1+C_i)$ in this order and then
$\eps C(R_1,\ldots,R_4)\le1$. The corresponding norm of the next iterate is bounded by $\frac{R_i}{2}$.

For two iterates with the same prescribed data, \eqref{delint} yields
\[
 |\delta D^+|\lesssim\eps^2\Delta_* n,\qquad
 |\delta\beta^+|+|\delta B^+|\lesssim\eps\Delta_* j .
\]
Indeed, the linear term in the equation for $B^+$ satisfies
\[
 \int_t^\infty|\delta(\omega D^+)(s)|\dd s
 \lesssim(\eps^3+\eps^2)\Delta_*\int_t^\infty n(s)\dd s
 \lesssim\eps^2\Delta_* j(t).
\]
For the forward equations use
$|\delta\mathfrak w|+|\delta c_0|+|\delta\mathfrak g|
\lesssim\eps\Delta_*(k+T_t k^2)$, from the quadratic remainders
in \eqref{vel}. The term $T_t k^2=j$ accounts for a variation of
the phase. Thus
\begin{align*}
 |\delta\omega^+(t)|+|\delta a^+(t)|
 &\lesssim\eps\Delta_*\int_0^t(j(s)+k(s))\dd s\lesssim\eps\Delta_*,\\
 |(\delta\gamma^+)'(t)|+T_t^{-1}|\delta\gamma^+(t)|
 &\lesssim \sup_{s\le t}(|\delta\omega^+(s)|+|\delta\mathfrak g(s)|)
 \lesssim\eps\Delta_* .
\end{align*}
For the radiation we apply Lemma~\ref{linmap} to \eqref{rad}
with zero initial difference and localized source $\delta\mathfrak F$.
Each term of $\delta N_3$ contains one difference and two factors
of size $O(\eps)$ in $\mathcal R_m$. Thus \eqref{delf} and
Lemma~\ref{triple} give
\[
 \|\delta Y^+\|_{\mathcal R_m}\lesssim
 \sup_{t\ge0}\frac{\|\chi^{-1}\delta\mathfrak F(t)\|_{H^m_x}}{k(t)}
 +\eps^2\|\delta Y\|_{\mathcal R_m}\lesssim\eps\Delta_* .
\]
A change in $p:=(Y_0,\omega_0,a_0,\gamma_0)$ adds the terms
$E(t)\delta Y_0$, $\delta\omega_0$, $\delta a_0$ and
$\delta\gamma_0+t\delta\omega_0$ to the respective differences.
Since $T_t^{-1}|\delta\gamma_0+t\delta\omega_0|
\le|\delta\gamma_0|+|\delta\omega_0|$, we obtain
\[
 \Delta_*^+\le C(\|\delta Y_0\|_{X_K}+|\delta\omega_0|+|\delta a_0|+|\delta\gamma_0|)+C\eps\Delta_* .
\]
With the radii fixed, decrease $\eps$ so that $C\eps\le\frac{1}{2}$.
For equal data this gives $\Delta_*^+\le\Delta_*/2$. Starting from
$Y=E(t)Y_0$, $B=D=\beta=0$, $\omega=\omega_0$, $a=a_0$ and
$\gamma=\gamma_0+\omega_0t$, the successive differences for fixed
$p$ are bounded by $2^{-n}$ times the first one. The scaling
identity gives the bound on the initial iterate. The ambient
space for $\Delta_*$ is complete by the quotient construction
above and local uniform convergence of the scalar entries and
the phase derivative. In particular the limit is Lipschitz in
$p$ with constant $2C$.

The bounds on $U$ and the derivatives of the other scalar variables
were imposed on the iterates separately. On compact intervals
take weak limits of the scaling derivatives and their source
decompositions in local $L^2_{t,x}$ through order $m$. Testing
against smooth functions of compact support identifies
$U=P\cD Y$ in distributions. For a weighted $L^1_x$ bound with
right side $a(t)$, the estimate
\[
 \left|\iint w(x)\p^\alpha G_n(t,x)\psi(t,x)\dd x\dd t\right|
 \le\int a(t)\|\psi(t,\cdot)\|_{L^\infty_x}\dd t
\]
passes to the weak limit. Taking the supremum over compactly
supported tests and using time localization recovers the bound
almost everywhere. Weak lower semicontinuity gives the moment
and cube estimates. In \eqref{update} local convergence suffices
on finite intervals, and \eqref{sizes} gives integrable majorants
at infinity. Thus the scalar equations and their derivative bounds
hold for the limit.

Differentiation of the limiting equation in distributions gives
\eqref{scaleeq} with source in $L^1_{\rm loc}H^m_x$, since
$U\in L^\infty_{\rm loc}H^m_x$. The initial trace argument in
$H^{m-3}_x$ following \eqref{sy} identifies $U$ with the continuous
$H^m_x$ solution. The reconstruction in Section~\ref{mod} now gives a solution of \eqref{nls}.
The uniform $H^m_x$ bound implies
$\int_0^T\|u(t)\|_{L^4_x}^4\dd t\lesssim T\sup_{[0,T]}\|u(t)\|_{H^m_x}^4$
for every finite $T$. The continuation criterion and persistence of $X_K$
regularity give global existence. Since $j$ is integrable, $\omega,a$ have limits and
\[
 |\omega(t)-\omega_\infty|+|a(t)-a_\infty|
 \lesssim\eps^2\int_t^\infty j(s)\dd s\lesssim\eps^2 L_t^{-3}.
\]
In the frame of zero limiting velocity, \eqref{res} gives $r=Y_1+w$, with $w$ as in the proof of \eqref{fbound}.
Thus the cube estimate and the localized bound on $w$ give
\[
 \|r(t)\|_{L^\infty_x}\lesssim C_m(Y(t))+
 \|\chi^{-3}w(t)\|_{H^m_x}\lesssim\eps d(t).
\]
Together with \eqref{it} these are \eqref{par}--\eqref{par2}.

For uniqueness take the constructed solution as the second
trajectory and any solution with the same prescribed data, terminal
conditions and smallness bounds as the first. In \eqref{phaseparts}
only $C_{r,2}$ is differentiated. Thus we only need the scaling
derivative of the constructed solution. The difference estimate
$\Delta_*\le C\eps\Delta_*\le\Delta_*/2$ gives uniqueness.
\end{proof}
\begin{proposition}\label{C1}
Under the assumptions of Proposition~\ref{selection-prop},
the selected coordinates at each fixed time $t\ge0$ are $C^1$
functions of
$(Y_0,\omega_0,a_0,\gamma_0)$, with the $X_K$ topology on $Y_0$.
In particular, the selected initial values $D(0),B(0),\beta(0)$
are $C^1$ functions of these data. The same holds for
$\omega_\infty:=\lim_{t\to\infty}\omega(t)$ and
$a_\infty:=\lim_{t\to\infty}a(t)$.
\end{proposition}
\begin{proof}
The difficulty in differentiating the terminal integrals is
that $|\delta\gamma(t)|$ can grow linearly in time. Let
$\mathscr L$ denote the linearization of \eqref{update} and
the radiation equation along the selected trajectory, with
the prescribed data held fixed. For a phase harmonic we use
\[
 \delta(e^{ir\gamma}C_r)
 =e^{ir\gamma}\delta C_r+ir e^{ir\gamma}\delta\gamma\,C_r.
\]
The first term satisfies the product bounds preceding
\eqref{delint}. For the second term put $\Psi:=ir e^{ir\gamma}\delta\gamma$.
Then
\[
 (\p_t-ir\omega)\Psi=ir(\gamma'-\omega)\Psi+ir e^{ir\gamma}\delta\gamma' .
\]
Thus \eqref{phaseparts} holds with both trajectories replaced by the
base trajectory and with this choice of $\Psi$. Only the unvaried
amplitude is differentiated in time. The difference bounds give an operator norm
at most $C\eps<\frac{1}{2}$ for $\mathscr L$ on the difference
space $X$. Denote the derivative in the prescribed data by $\mathscr I$. For $q=(q_Y,q_\omega,q_a,q_\gamma)$, \eqref{rad} and
\eqref{update} give the entries of $\mathscr I q$ directly,
\[
 (E(t)q_Y,q_\omega,q_a,q_\gamma+tq_\omega,0,0,0)
 \quad\text{in the order }(Y,\omega,a,\gamma,D,\beta,B).
\]
The Neumann series for the linearized equation therefore satisfies
\[
 \left\|\sum_{\ell\ge0}\mathscr L^\ell\mathscr I q\right\|_{X}
 \le 2\|\mathscr I q\|_{X}\lesssim |q|,
\]
where $|q|$ is the norm of the increment in the prescribed data.

We verify the local convergence needed to use this series.
Denote the norm restricted to $[0,T]$ by $\rho_T$, taking the
infimum over source
decompositions on the restricted interval. For $2\le T\le R\le S$
put
\[
 \eta(R):=\int_R^\infty(T_s k(s)^2+n(s))\dd s
 \lesssim L_R^{-3}.
\]
For a variation $v\in X$ we have
\begin{equation*}
 \rho_T(\mathscr Lv)
 \le C_{T,R,S}\rho_S(v)
       +\big(C_T\eta(R)+C_{T,R}\eta(S)\big)\|v\|_{X} .
\end{equation*}
Indeed, in the outer integrals over $s\ge R$,
the variations of $\mathfrak b,\mathfrak e,\mathfrak d$
are bounded absolutely by $C T_s k(s)^2\|v\|_{X}$.
Use \eqref{delint} for the full inner integral first. Then
$|\delta(\omega D^+)(s)|\lesssim n(s)\|v\|_{X}$ and the omitted
outer tails contribute $C\eta(R)\|v\|_{X}$.

In the equation for $B^+$, truncating the inner integral for
$\delta D^+$ at $S$ introduces a further error bounded by $CR\eta(S)\|v\|_{X}$.
The forward integrations for $t\le T$ only multiply these bounds
by constants depending on $T$. The remaining integrals are
bounded by $C_{T,R,S}\rho_S(v)$ by the product estimates and
the restricted version of Lemma~\ref{linmap}. The same argument applies to the
difference of two iterates with the same prescribed data, since the difference
of the inner integrals satisfies the same bound with weight $n$.

Write $x_p$ for the selected trajectory at data $p$, use $|h|$
for the norm of an increment in the prescribed data, and set
\[
 v_h:=\frac{x_{p+h}-x_p}{|h|},\qquad
 e_h:=(1-\mathscr L)v_h-\mathscr I(\frac{h}{|h|}).
\]
Both are bounded in $X$ by contraction and the linearized bounds.
For the two finite cutoffs just used, Taylor expansion gives
\[
 \rho_T(e_h)\le C_{T,R,S}|h|+C_T\eta(R)+C_{T,R}\eta(S).
\]
To justify the first term, on a fixed interval the scalar parameters are
bounded, all algebraic inverses have bounded first
and second derivatives, and the localized expressions are smooth
maps of the fields in the original coordinates. For the nonlocalized cubic, the
second-order remainder at $z$ with increment $w$ is exactly
$-2z|w|^2-\bar z w^2-|w|^2w$. The restricted trilinear estimate
bounds its contribution to the forward trajectory, including the
source, by $C_{T,R,S}|h|^2$ before normalization.

For the tails we estimate the difference quotient and the linearization
separately, using the bound with weight $n$ before truncating the outer
integral. First choose $R$ for given $T$, next $S$ for
$T,R$, and finally let $h\to0$. Thus $\rho_T(e_h)\to0$.

By the first estimate, $\mathscr L$ maps bounded sequences converging to zero
on compact time intervals to sequences with the same property.
For each $J$ the first $J$ terms of
$(1-\mathscr L)^{-1}e_h$ therefore vanish locally in the limit.
The remaining $X$ norm is at most $2^{1-J}\|e_h\|_{X}$.
This proves Fr\'echet differentiability of the parameters at each fixed time.

For $p'\to p$ we apply the same argument to
$(\mathscr L_{p'}-\mathscr L_p)(1-\mathscr L_p)^{-1}\mathscr I q$,
uniformly for $|q|\le1$. On $[0,S]$ the difference of coefficients
contributes $C_{T,R,S}|p'-p|$ by the same product bounds, and both tails
satisfy the common estimates. The derivative $\mathscr I$ with respect to the
prescribed data is independent of the base point by \eqref{update} and \eqref{rad}.
Inverting $1-\mathscr L_{p'}$ as above proves continuity of the differential in
operator norm at each fixed time.

Finally the linearized forward
velocities satisfy
$|\delta a'|+|\delta\omega'|\le Cj(t)$ on this unit ball.
Their integral tails have norm at most $CL_T^{-3}$, so the
finite-time maps and derivatives converge uniformly for the two
limiting parameters. This proves the proposition.
\end{proof}

\subsection{The two manifolds and the scattering state}\label{graphs}
By Propositions~\ref{selection-prop} and~\ref{C1}, prescribing
zero terminal velocity determines the initial values of $D,B$
and the two components of $\beta$ as $C^1$ functions of the
remaining data. We now allow the limiting velocity to vary and
then apply the conformal symmetry. We compute the
differentials of both actions at $Q$ to determine the codimensions.
\subsubsection{Initial coordinates}\label{graph-coordinates}
For $f$ close to $Q$ in $X_K$, impose the six orthogonality
conditions of Section~\ref{mod} on the perturbation
$e^{-i\gamma-i\beta\cdot y}f(y+a)-Q_\omega(y)$.
At $f=Q_1$, with group variables ordered as
$(\omega,\gamma,a_1,a_2,\beta_1,\beta_2)$, the four types of
derivative are $-\dot Q,-iQ,\p_j Q,-iy_j Q$.
The Jacobian in the stated order of the tests is
\[
 \diag(\frac{I}{2},-\frac{I}{2},-\frac{M}{2},-\frac{M}{2},\frac{M}{2},\frac{M}{2}).
\]
The sign is the opposite of the velocity matrix at the soliton,
because these derivatives are taken at fixed $f$.
For the radiation coordinate and its inverse one has
\begin{align*}
 Y&=e^{i\gamma}P\Pi\big(e^{-i\sigma\gamma}\vct f-G\vct Q\big),\\
 \vct f&=e^{i\sigma\gamma}
 \big(G\vct Q+e^{-i\gamma}\Tr Y+e^{i\gamma}\cJ\Tr Y
                  +A G\vct{\Phi}_A+ B G\vct{\Phi}_B\big).
\end{align*}
Here $e^{i\gamma}$ acts by scalar multiplication after projection, whereas
$e^{i\sigma\gamma}$ rotates the two physical components in
opposite directions. The maps in the two displays have bounded
derivatives of all fixed finite orders near the base point in
$X_K$. In the integrals defining the scalar coordinates we change variables
from $y$ to $x$ before differentiating.
In particular the implicit function theorem and \eqref{mcharge}
give a smooth local chart with coordinates $(\gamma,\omega,a,\beta,
B,D,Y)$. At $Q$ the radiation directions form the subspace in \eqref{perp}.

First impose the four equations
\[
 (B,D,\beta)=(B(0),D(0),\beta(0))_{\rm selected}
                  (\gamma,\omega,a,Y).
\]
In the frame of zero limiting velocity these equations define a graph
of codimension four. By \eqref{it} the right hand side is $O(\eps^2)$. Denote by
$(F_B,F_D,F_\beta)$ the left side minus the right side. For a real
vector $v$ the variation $i(v\cdot x)Q$ is the tangent to the boost
orbit. Hence
\[
 \mathrm{d}F_\beta(Q)[i(v\cdot x)Q]=v,\qquad
 \mathrm{d}F_B(Q)[i(v\cdot x)Q]=\mathrm{d}F_D(Q)[i(v\cdot x)Q]=0 .
\]
On $X_{K+1}$ we solve $F_\beta(\mathcal G_{-v}f)=0$ for $v$ by the implicit
function theorem, since at $(Q,0)$ the derivative in $v$ is
\[
 \left.\frac{\dd}{\dd s}F_\beta(\mathcal G_{-sw}Q)\right|_{s=0}
 =\mathrm{d}F_\beta(Q)[-i(w\cdot x)Q]=-w,\qquad w\in\R^2 .
\]
Denote this boost by $v_0(f)$. Set
\[
 (\mathfrak B,\mathfrak D)(f):=(F_B,F_D)(\mathcal G_{-v_0(f)}f).
\]
The two remaining conditions are $\mathfrak B(f)=\mathfrak D(f)=0$.
The boost directions lie in the kernels of $\mathrm{d}F_B(Q)$ and
$\mathrm{d}F_D(Q)$. Hence the differential of $(\mathfrak B,\mathfrak D)$
at $Q$ sends $h$ to $((\Ima h,\Lambda Q),(\Rea h,Q))$. This map has
rank two, which gives $\cM$ and \eqref{tangent}.

To obtain $\mathcal H$ we vary the quadratic phase. Since
$\p_b\mathcal L_{-b}Q|_{b=0}=\frac{iR}{4}$,
\[
 \mathrm{d}\mathfrak B(Q)[\frac{iR}{4}]=\frac{1}{4}(R,\Lambda Q)=-\frac{I}{4},\qquad
 \mathrm{d}\mathfrak D(Q)[\frac{iR}{4}]=0.
\]
For $f\in X_{K+3}$ the equation $\mathfrak B(\mathcal L_{-b}f)=0$
therefore determines $b=b(f)$ with $\mathrm{d}b(Q)[\frac{iR}{4}]=-1$.
After removal of this quadratic phase the boost and the mass
coordinate of Section~\ref{intro:sides} are given by
\begin{equation}\label{hyper}
 v(f):=v_0(\mathcal L_{-b(f)}f),\qquad
 \delta(f):=\mathfrak D(\mathcal L_{-b(f)}f).
\end{equation}
Since $\mathrm{d}\mathfrak D(Q)[iR/4]=0$, we have
$\mathrm{d}\delta(Q)[h]=(\Rea h,Q)$. Thus $\mathcal H=\{\delta=0\}$
is a hypersurface. The vector $iR/4$ is tangent to $\mathcal H$ at
$Q$ and $\mathrm{d}b(Q)[iR/4]=-1$, so $b$ is a submersion on $\mathcal H$
near $Q$.

We justify the regularity in the two applications of the implicit
function theorem. For $A(\theta)=\mathcal G_\theta$ or
$\mathcal L_\theta$ write $A(\theta)f=e^{i\theta\cdot p(x)}f$ with
$p=x$ or $p=-\frac{|x|^2}{4}$, respectively, and $r:=\deg p$. The product
rule bounds $A(\theta)$ on $X_j$ locally uniformly in $\theta$.
Approximation by Schwartz functions gives strong continuity there.
Since $p$ maps $X_{j+r}$ boundedly to $X_j$, we have
\[
 \|(A(\theta+h)-A(\theta))g\|_{X_j}
 \le C|h|\|g\|_{X_{j+r}} .
\]
For fixed $f\in X_{j+r}$ the remainder in the parameter derivative is
\[
 A(\theta+h)f-A(\theta)f-iA(\theta)(h\cdot p)f
 =i\int_0^1 [A(\theta+sh)-A(\theta)](h\cdot p)f\dd s .
\]
Its $X_j$ norm is $o(|h|)$ by strong continuity on each $p_k f$.
These two estimates give joint $C^1$ dependence on
$(\theta,f)$ with $f\in X_{j+r}$ into $X_j$.
For $m=4$ take $K=8$ in Proposition~\ref{selection-prop}. Differentiating
the boost requires one moment and differentiating the quadratic
phase requires two. Thus $K+3\le N$ for $N\ge12$ as in
Sections~\ref{sec:radial}--\ref{generalentry}. The defining functions are
$C^1$ on $X_N$ with differentials of full rank since the test directions
are Schwartz. Uniqueness in the lower-order space identifies the graphs locally.

\subsubsection{The first moment of the scattering state}
Let $z:=Y_1$. In the first component of the radiation equation
we separate the terms linear in $Y$ at fixed parameters, retaining
only $\omega-1$ in the coefficient $\gamma'-1$. Set
\[
 g_0:=\Big(VY+P\big[V_\pi-V+(\omega-1)(\sigma-1)\big]\Tr Y\Big)_1 .
\]
Denote the remaining terms, apart from the free cubic term, by
$g_1$. Thus
\[
 (i\p_t+\Delta)z=g_0+g_1-|z|^2z .
\]
In the localized source norm the contributions of
$|\beta|^2(\sigma-1)\Tr Y$ and $(P-\pi_1)I_1N_3$ to $g_1$ are bounded by
$C\eps^5 j^2 k$ and $C\eps^3 k^3$, respectively. For the remaining
terms use the quadratic bound in \eqref{fbound} after subtracting $g_0$.
The operator on $Y$ defining $g_0$ is localized, and so is its
time derivative with bound
$C(|a'|+|\beta'|+|\omega'|)$. For $tY_t=U+[\cD,P]Y-\frac{1}{2} x\cdot\nabla Y$
we need only the local estimate of order $m-1$. By Lemma~\ref{loc}, \eqref{sf} and the bound on $U$,
\begin{equation}\label{slow}
 \|\chi^{-1}g_0\|_{H^m_x}
 +t\|\chi^{-1}\p_t g_0\|_{H^{m-1}_x}\lesssim\eps k(t),
 \qquad \|\chi^{-1}g_1\|_{H^m_x}\lesssim\eps^2 k(t)^2.
\end{equation}
The exponent on the weights may be decreased. The right side of the free equation is
integrable in $H^m_x$, so $e^{-it\Delta}z(t)$ converges there.

To estimate the first moment we use the Galilean vector field
$\mathcal J_t:=x+2it\nabla$, see Hayashi and Ozawa~\cite{HO}. The term $t\nabla g_0$
requires a separate estimate. Indeed, \eqref{slow} gives only
\[
 \int_T^{2T}t\|\nabla g_0(t)\|_{L^2_x}\dd t
 \lesssim\eps T L_T^{-2},\qquad T\ge2 .
\]
We use the oscillation $e^{it|\xi|^2}$ instead. In polar coordinates
$\lambda=|\xi|^2$ we have $|\xi|\dd|\xi|=\dd\lambda/2$, and the
gradient contributes one power of $\lambda$ to the squared norm.
For $\lambda\le1$ we estimate this factor by differences in time.
For $\lambda>1$ we integrate by parts once. We give the argument
under the weaker bound on $\p_t g_0$ available for data in $X_3$.

\begin{lemma}\label{moment-tail}
Suppose $\chi^{-1}g_0$ is locally absolutely continuous in $L^2_x$
on $[2,\infty)$ and
\[
 \|\chi^{-1}g_0(t)\|_{L^2_x}\lesssim\eps k(t),\qquad
 t\|\chi^{-1}\p_tg_0(t)\|_{L^2_x}\lesssim\eps T_t^{-1} L_t^{1/2}.
\]
Then for $2\le a<b$,
\[
 \left\||\xi|\int_a^b e^{it|\xi|^2}t\widehat g_0(t,\xi)\dd t
 \right\|_{L^2_\xi}\lesssim\eps L_a^{-1/4}.
\]
\end{lemma}
\begin{proof}
Put $F(t):=t\chi^{-1}g_0(t)$ on $[a,b]$. We have
\[
 \|F(t)\|_{L^2_x}\lesssim\eps L_t^{-2},\qquad
 \|F'(t)\|_{L^2_x}\lesssim\eps T_t^{-1}L_t^{1/2}.
\]
For $H\in L^2_{t,x}([a,b]\times\R^2)$ set
$\widetilde H(\lambda):=\int_a^b e^{it\lambda}H(t)\dd t$.
By Cauchy--Schwarz in $x$,
\[
 \left|\int_a^b e^{it\lambda}\widehat{\chi H}(t,\xi)\dd t\right|
 \le (2\pi)^{-1}\|\chi\|_{L^2_x}\|\widetilde H(\lambda)\|_{L^2_x}.
\]
Taking $\lambda=|\xi|^2$ and integrating in polar coordinates gives,
for every nonnegative weight $w$,
\begin{equation}\label{polar-time}
 \int_{\R^2}w(|\xi|^2)
 \left|\int_a^b e^{it|\xi|^2}\widehat{\chi H}(t,\xi)\dd t\right|^2\dd\xi
 \lesssim\int_0^\infty w(\lambda)\|\widetilde H(\lambda)\|_{L^2_x}^2\dd\lambda .
\end{equation}

For $0<\lambda\le1$ we have
\[
 \int_1^\infty\frac{|e^{iv\lambda}-1|^2}{v^2}\dd v
 =\lambda\int_\lambda^\infty\frac{|e^{iu}-1|^2}{u^2}\dd u
 \ge c\lambda
\]
by restricting the last integral to $[1,2]$. Apply \eqref{polar-time}
with $H=F$ and $w(\lambda)=\lambda\mathbf 1_{[0,1]}(\lambda)$.
Writing $F_{a,b}$ for the zero extension of $F$ and using Plancherel
in time, we bound the square of the norm on $|\xi|\le1$ by
\[
 C\int_1^\infty\int_\R
 \|F_{a,b}(t+v)-F_{a,b}(t)\|_{L^2_x}^2\dd t\,\frac{\dd v}{v^2}.
\]
For $a\le t<t+v\le b$ the bounds on $F,F'$ give
$C\eps\min(L_t^{-2},vT_t^{-1}L_t^{1/2})$ for the difference.
Since $\int_0^\infty\min(A^2/v^2,B^2)\dd v=2AB$ for $A,B>0$,
this part is bounded by
\[
 C\eps^2\int_a^b T_t^{-1}L_t^{-3/2}\dd t\lesssim\eps^2 L_a^{-1/2}.
\]
If only one time lies in $[a,b]$, integrating in $v$ first gives
the bound
\[
 C\eps^2\int_a^b L_t^{-4}
 \left(\frac1{1+t-a}+\frac1{1+b-t}\right)\dd t
 \lesssim\eps^2 L_a^{-3}.
\]
For the first integral split at $2a$ and use $t-a\ge t/2$ above $2a$.
For the second, $b-t\ge b/2$ below $b/2$ and $L_t\sim L_b$ above $b/2$.

For $|\xi|>1$ we use
\[
 i|\xi|^2\int_a^b e^{it|\xi|^2}\widehat{\chi F}(t,\xi)\dd t
 =\left[e^{it|\xi|^2}\widehat{\chi F}(t,\xi)\right]_a^b
       -\int_a^b e^{it|\xi|^2}\widehat{\chi F'}(t,\xi)\dd t .
\]
Divide by $|\xi|$ and apply Plancherel in $x$ to the boundary terms.
For the integral use \eqref{polar-time} with $H=F'$, $w=1$, and
Plancherel in time. The resulting $L^2_\xi$ bound is
\[
 C\big(\|F(a)\|_{L^2_x}+\|F(b)\|_{L^2_x}+\|F'\|_{L^2_{t,x}([a,b])}\big)
 \lesssim\eps\big(L_a^{-2}+T_a^{-1/2}L_a^{1/2}\big).
\]
Combining the two estimates proves the lemma.
\end{proof}

Returning to $z$, the terms $xg_0$ and $\mathcal J_t g_1$ have
$L^2_x$ norms bounded by $C\eps k$ and $C\eps^2 T_tk^2$,
respectively. For the cubic we have
\[
 \|\mathcal J_t(|z|^2z)\|_{L^2_x}\le 3\|z\|_{L^\infty_x}^2\|\mathcal J_t z\|_{L^2_x}
\]
because $\mathcal J_t(|z|^2z)=
2|z|^2\mathcal J_tz-z^2\overline{\mathcal J_tz}$.
Since $x e^{-it\Delta}=e^{-it\Delta}\mathcal J_t$, the remaining
term in the Fourier transform of the Duhamel integral is, up to
a constant, $\xi\int_0^t e^{is|\xi|^2}s\widehat g_0(s,\xi)\dd s$.
Use \eqref{slow} up to time two and Lemma~\ref{moment-tail}
thereafter. We obtain
\[
 \|\mathcal J_t z(t)\|_{L^2_x}
 \le C\eps+C\eps^2\int_0^t d(s)^2\|\mathcal J_s z(s)\|_{L^2_x}\dd s .
\]
Since $\int_0^\infty d(s)^2\dd s=1$, Gronwall's inequality gives
$\sup_t\|\mathcal J_t z(t)\|_{L^2_x}\lesssim\eps$.
For $b>a\ge2$ use the same estimates on $[a,b]$ to obtain
\begin{align*}
 \|x(e^{-ib\Delta}z(b)-e^{-ia\Delta}z(a))\|_{L^2_x}
 &\lesssim\eps L_a^{-1/4}+
 \int_a^\infty(\eps k(s)+\eps^2T_s k(s)^2+\eps^3d(s)^2)\dd s\\
 &\lesssim\eps L_a^{-1/4}.
\end{align*}
Together with convergence in $H^1_x$ this proves convergence
in $\Sigma$. The localized terms in $r-z$ satisfy
\[
 \|e^{-it\Delta}(r-z)\|_{\Sigma}
 \lesssim (1+t)\|r-z\|_{H^1_x}+\|x(r-z)\|_{L^2_x}
 \lesssim \eps T_t k(t)\longrightarrow0 .
\]
This proves \eqref{scatter}.

\subsubsection{The conformal action}
Here $\ell:=1-bt$ denotes the dilation in the conformal transformation.
For $t\ge0$ with $\ell>0$ put $s:=t/\ell$ and
\[
 (\mathcal C_b u)(t,x)=(1-bt)^{-1}
 e^{-\frac{ib|x|^2}{4(1-bt)}} u(s,\frac{x}{1-bt}).
\]
Write $y:=\frac{x}{\ell}$, $\varphi:=-\frac{b|x|^2}{4\ell}$. Then
\[
 s'=\ell^{-2},\quad y_t+2\ell^{-1}\nabla\varphi=0,\quad
 \varphi_t+|\nabla\varphi|^2=0,\quad \Delta\varphi=\frac{\ell'}{\ell}.
\]
The product rule gives
\[
 (i\p_t+\Delta_x)\mathcal C_b u
 =\ell^{-3}e^{i\varphi}[(i\p_s+\Delta_y)u](s,y),\qquad
 |\mathcal C_b u|^2\mathcal C_b u
 =\ell^{-3}e^{i\varphi}(|u|^2u)(s,y).
\]
Thus both \eqref{nls} and the free equation are invariant.

The relation between wave operators and the Fourier transform
under this symmetry was studied by Carles and Ozawa~\cite{CO}.
For fixed $t$ and $s=t/\ell$, apply the symmetry to the free solution
with initial datum $e^{-is\Delta}F$. At time $t$ this gives
\begin{equation}\label{free-conformal}
 \ell^{-1}e^{i\varphi}F(x/\ell)
   =\big(e^{it\Delta}\mathcal L_b e^{-is\Delta}F\big)(x).
\end{equation}
The identity extends from Schwartz functions to all $F\in L^2_x$
by density, since $\|\ell^{-1}F(\cdot/\ell)\|_{L^2_x}=\|F\|_{L^2_x}$
and both the free group and $\mathcal L_b$ are unitary on $L^2_x$. For $F=r(s)$ and $b>0$,
$s\to\infty$ as $t\uparrow 1/b$. Thus \eqref{scatter} and strong
continuity on $\Sigma$ give the limit $e^{i\Delta/b}\mathcal L_b r_+$
in $\Sigma$.
In the presence of a constant boost replace $r_+$ by $\mathcal G_v r_+$.

For the transformed modulated core $S_{\rm mod}$ put
$y:=\frac{x}{\ell}-a(s)-2vs$. In the variable $y$, multiplying the gradient by
$\ell$ and removing the phase gives the gradient of the real profile plus the
imaginary factor
\[
 i\left(\beta(s)+v-\frac{b\ell}{2}(y+a(s)+2vs)\right)
 =i\left(\beta(s)+\ell v-\frac{b\ell}{2}(y+a(s))\right)
\]
times that profile. The real and imaginary parts have zero cross
term, and $\int y Q_{\omega(s)}^2\dd y=0$. Thus
\begin{align*}
 \ell^2\|\nabla S_{\rm mod}(t)\|_{L^2_x}^2
 &=\|\nabla Q_{\omega(s)}\|_{L^2_x}^2
 +M\left|\beta(s)+\ell v-\frac{b\ell}{2}a(s)\right|^2\\
 &\quad+\frac{b^2\ell^2}{4}\|yQ_{\omega(s)}\|_{L^2_y}^2 .
\end{align*}
By \eqref{par}--\eqref{par2} the last two terms vanish as
$t\uparrow\frac{1}{b}$. The radiation has bounded gradient by its
$\Sigma$ limit. This proves the asserted limit and excludes
continuation in $X_N$. It also excludes continuation in the local
$L^2_x$ solution class since finite $L^4_{t,x}$ norm across the
endpoint would imply persistence of $H^1_x$ by Section~\ref{sec:local}.

For $b<0$ we have $s\uparrow1/|b|$ as $t\to\infty$. This is a
regular time for the solution $u$ on $\cM$, including any boost.
Applying \eqref{free-conformal} with $F=u(s)$ gives
\[
 e^{-it\Delta}(\mathcal C_b u)(t)=\mathcal L_b e^{-is\Delta}u(s)
 \longrightarrow\mathcal L_b e^{-\frac{i\Delta}{|b|}}u(\tfrac{1}{|b|})
 \quad\text{in }X_N
\]
by persistence of $X_N$ regularity on compact time intervals.

It remains to identify the leaf containing a time translate.
For a small time shift $\tau$ of the solution with initial datum $\mathcal L_b\mathcal
G_v u(0)$ put $c:=1-b\tau$. The shifted datum equals
\[
 \mathcal L_{\frac{b}{c}}\mathcal G_{\frac{v}{c}}\tilde u(0),\qquad
 \tilde u(t,x)=c^{-1}e^{-i|v|^2\frac{\tau}{c}}
 u\left(\frac{\tau}{c}+\frac{t}{c^2},\frac{x-2v\tau}{c}\right).
\]
Indeed, at time $\tau$ the phase is
\[
 -\frac{b}{4c}|x|^2+\frac{v\cdot x}{c}
             -\frac{|v|^2\tau}{c},
 \qquad
 \frac{x}{c}-\frac{2v\tau}{c}=\frac{x-2v\tau}{c}.
\]
The rescaling preserves the condition of zero limiting velocity. The transformed parameters
are $\frac{\omega}{c^2},\frac{\beta}{c},ca+2v\tau$ and $\gamma-|v|^2\frac{\tau}{c}$ evaluated at the new time.
Writing $s:=\frac{\tau}{c}+\frac{t}{c^2}$ and $T f(x):=c^{-1}f(\frac{x-2v\tau}{c})$, the new $B,D$ are
$B(s),D(s)$, and the new $Z$ is
$e^{-i|v|^2\frac{\tau}{c}}T Z(s)$. Indeed, in the translated
coordinates the perturbation is $\mathcal U_{\frac{1}{c}}h(s)$.
The identities
\[
 \Lambda Q_{\frac{\omega}{c^2}}=\mathcal U_{\frac{1}{c}}\Lambda Q_\omega,
 \qquad
 P_{\pm,\frac{\omega}{c^2}}\mathcal U_{\frac{1}{c}}
     =\mathcal U_{\frac{1}{c}}P_{\pm,\omega}
\]
and unitarity on $L^2_y$ preserve the pairing defining $B$
and both quadratic forms in $D$.

We check that $\tilde u$ belongs to the uniqueness class of
Proposition~\ref{selection-prop}. Write $\chi_\rho(x):=e^{-\rho\la x\ra}$ for the
localizing weight. With $\frac{1}{2}<c<2$ we have
\[
 \chi_\rho(cy+2v\tau)\le e^{2\rho|v\tau|}\chi_{\frac{\rho}{2}}(y),
 \qquad \la cy+2v\tau\ra\lesssim\la y\ra .
\]
We can use $\chi_{\rho/2}$ in \eqref{disp} and Lemma~\ref{linmap}
since its product with any polynomial is square summable on unit cubes.
The inverse image of a unit cube meets only a bounded number of unit cubes,
so $T$ preserves the cube and moment bounds. Lemma~\ref{loc} gives
these bounds after projection and \eqref{rad} gives the source estimates.

If $\tau<0$, local well-posedness gives deviations of size $O(\eps)$
on the added bounded interval. Integrating \eqref{sizes} and
\eqref{vel} backwards from zero gives first $D=O(\eps^3)$ and
then $B,\beta=O(\eps^2)$. The terminal conditions are unchanged,
so uniqueness identifies $\tilde u$ with the selected solution at
its initial coordinates. In particular the leaf parameters satisfy
\[
 b(\tau)=\frac{b}{1-b\tau},\qquad b(0)=b .
\]
This proves local invariance at the regularity of the initial
coordinates in Section~\ref{graph-coordinates}. We return to the
loss of two weights in the quadratic phase in Section~\ref{third}.
\endgroup
\section{Transverse dynamics for radial data}\label{sec:radial}
We turn to the evolution on either side of $\mathcal H$, starting
with radial data so that the center and velocity vanish. For the
critical gKdV equation, Martel, Merle, Nakanishi and
Rapha\"el~\cite[Theorem~1.5]{MMNR} vary the amplitude at fixed
remainder to distinguish blow-up from exit. Here we vary the mass
at fixed initial radiation.

The linearized equations at $Q$ indicate when the two scales separate.
Indeed, we have
\[
 D'=0,\qquad B'=2D,\qquad \omega'=8B/I,\qquad I:=\|xQ\|_{L^2_x}^2 .
\]
Changing only $D(0)$ by $\delta$ changes $B(t)$ by $2t\delta$
and $\omega(t)$ by $8t^2\delta/I$ to first order. Thus we expect
a change of order one in the scale $\ell=\omega^{-1/2}$ at times
of order $h^{-1}$, where $h:=\sqrt{|\delta|}$.

For $\delta=h^2$ and $b=0$ we follow the contraction up to the
first time $t_e$ at which $\ell(t_e)=h$. The solution is still
regular and $B(t_e)\sim h$, see Proposition~\ref{tr:theorem}.
These estimates will enter the blow-up argument in
Section~\ref{nonradialexit}. For $\delta=-h^2$ we use a second
conformal change of variables to prove forward scattering for
every $b\in\R$, see Theorem~\ref{outward}.

\subsection{Comparison on the two sides of the hypersurface}\label{tr:main}
Fix $f_*$ on the radial manifold of Section~\ref{graphs}.
In the coordinates of \eqref{recon} let $f_\delta$ have the same
$(Y_0,\omega_0,\gamma_0,B(0))$ as $f_*$ and increase $D(0)$ by
$\delta$. In the initial frame only the coefficient of the real generalized
eigenvector $\Phi_A$ changes. Since $\mathscr S_\omega$ annihilates the generalized kernel, the
definition of $D$ gives the exact identity
\[
 \|f_\delta\|_{L^2_x}^2=\|f_*\|_{L^2_x}^2+2\delta .
\]
As $f_*$ varies, these curves parametrize the radial slice $F_B=0$.
Multiplication by $\mathcal L_b$ gives the remaining coordinate.
For $\delta<0$ we first take $b=Kh$. The time $1/(Kh)$ at which
the conformal change becomes singular must lie strictly inside
the interval on which we control the soliton scale.

\begin{proposition}\label{tr:theorem}
Fix $N\ge12$ and $K>3$. Let $f_*\in\cM$ be radial with
$\|f_*-Q\|_{X_N}\le\eps$. For $\eps$ and then $h>0$ sufficiently
small the following assertions hold.
\begin{enumerate}
\item The solution with initial datum $\mathcal L_{Kh} f_{-h^2}$ exists up to
time $3/(Kh)$. On this interval $\ell\sim_K1$.
\item For the solution $u$ with initial datum $f_{h^2}$, the scale first reaches
$h$ at a time $t_e\sim h^{-1}$. We have $B(t_e)\sim h$ and
\[
 \|h e^{-i\gamma(t_e)}u(t_e,h\,\cdot)-Q\|_{H^1_x}
 \lesssim\eps+o_h(1).
\]
\end{enumerate}
\end{proposition}

\subsubsection{Comparison with the reference solution}
For $\delta=-h^2$ fix $K>3$ as above and for $\delta=h^2$ set
$K=0$. Let $u_*$ and $u_{\delta,Kh}$ be the solutions with initial data $f_*$
and $\mathcal L_{Kh}f_\delta$, respectively. For $1-Kht>0$ we compare
$u_{\delta,Kh}$ with $\mathcal C_{Kh}u_*$. We denote differences in this order by $\Delta$.
In the evolution equations $\Delta$ still denotes the Laplacian.

We first compare the two solutions up to a small fixed value
$r_1$ of $r:=ht$. Set
\[
 \ell:=\omega^{-1/2},\quad t_1:=r_1/h,\quad W(t):=\eps k(t)+h,
 \quad T:=1+t,\quad L:=\log(1/h).
\]
For fixed $K$ we choose $r_1>0$ small with $Kr_1<1/4$, then
$\eps$ and finally $h$ small. In the next lemma the implicit
constants are uniform for small $r_1$. The terms $o_h(1)$ tend to
zero as $h\downarrow0$ with the other parameters fixed.

\begin{lemma}\label{tr:early}
Take $m=4$. The solution $u_{\delta,Kh}$ exists on $[0,t_1]$.
For $0\le t\le t_1$ it satisfies
\begin{equation}\label{tr:earlybasic}
 \|Y\|_{\mathcal R_m[0,t]}\lesssim\eps+o_h(1),\quad
 |\omega-1|\lesssim\eps+r_1,\quad
 |B|\lesssim W,\quad |D|\lesssim W^2.
\end{equation}
The differences from the corresponding coordinates of
$\mathcal C_{Kh}u_*$ satisfy
\begin{gather}
 \|\Delta Y\|_{\mathcal R_m[0,t]}+|\Delta\omega|+
 |\Delta\gamma'|+T^{-1}|\Delta\gamma|
 \lesssim h^2T^2,\label{tr:diff0}\\*
 |\Delta D-\delta|+T^{-1}|\Delta B-2t\delta|
 \lesssim(\eps+r_1+o_h(1))h^2 .\label{tr:diff1}
\end{gather}
\end{lemma}
\begin{proof}
\parahead{The reference solution.}
Denote the parameters of $\mathcal C_{Kh}u_*$ by a subscript $c$. Set $d_c:=1-Kht$,
$\theta:=K\frac{h}{d_c}$, $\tau:=\frac{t}{d_c}$, $\Omega_c:=\frac{\omega_*(\tau)}{d_c^2}$. The rescaled reference
solution before multiplication by the quadratic phase has scale
$\Omega_c^{-1/2}=d_c\,\omega_*(\tau)^{-1/2}$ and phase $\gamma_*(\tau)$.
The mass-preserving dilation leaves $B_*(\tau)$ and $D_*(\tau)$ unchanged. The local perturbation is
$O(\eps k(t))$ and multiplication by $\exp(-i\theta \frac{|x|^2}{4})$ adds $-i\theta
|x|^2\frac{Q_{\Omega_c}}{4}$ to first order near the solitary wave.

To see the effect on the modulation
parameters, write $w$ for
the dilated perturbation, $z:=\eps k(t)$, and put
$\sigma_0:=\omega_c-\Omega_c$, $\varphi:=\gamma_c-\gamma_*(\tau)$.
In the localized norms of Section~\ref{mod},
\begin{align*}
 e^{-i\varphi}\mathcal L_\theta(Q_{\Omega_c}+w)-Q_{\omega_c}
 &= w-\sigma_0\dot Q_{\Omega_c}-i(\varphi+\theta \frac{|x|^2}{4})Q_{\Omega_c}
                  +\mathcal E,\\
 \|\chi\mathcal E\|_{H^m_x}
 &\lesssim (h+|\varphi|+|\sigma_0|)^2+(h+|\varphi|)z .
\end{align*}
In the linearized equations for $(\sigma_0,\varphi)$, testing the real part
against $R$ and the imaginary part against $\rho$ gives the diagonal
coefficients
$-(\dot Q_{\Omega_c},R)$ and $-(Q_{\Omega_c},\rho)$. They are nonzero by
\eqref{pairing}. The perturbation of their matrix is $O(h+z)$.
The implicit function theorem gives $|\sigma_0|+|\varphi|\lesssim h$.
Using the real equation once more and then testing the imaginary
part against $\Lambda Q_{\Omega_c}$, we obtain the first three estimates
below.

For $D$ we use the quadratic form directly.
\begin{align*}
 \omega_c-\Omega_c &=O(h^2+h\eps k),\qquad
 \gamma_c-\gamma_*(\tau)=O(h),\\
 B_c &=B_*(\tau)+\theta \frac{I}{4\Omega_c}+O(h^2+h\eps k),\\
 D_c &=D_*(\tau)+O(h\eps^2 k^2+h^2\eps k+h^4).
\end{align*}
Indeed, keep $T_0w:=e^{-i\varphi}\mathcal L_\theta w$ unexpanded.
Write the new perturbation as $T_0w+r+e$ with $r=O(h)$ and
$e=O(h^2+hz)$ exponentially localized,
where $r$ lies in the generalized kernel of $H_{\omega_c}$. Replacing
$\Omega_c$ by $\omega_c$ in the generalized eigenvectors gives an error
$O(h|\omega_c-\Omega_c|)$, which we include in $e$. With subscripts $n,o$ for the new and
old forms, the difference of the two $\mathscr S$ quadratic forms,
equal to $-4(D_c-D_*(\tau))$ by mass invariance, is
\[
 \pair{(T_0^* K_nT_0-K_o)w}{w}
   +2\pair{\mathscr S_n T_0 w}{e}+\pair{\mathscr S_n e}{e}.
\]
Its absolute value is bounded, with $z=\eps k$, by
$C[h z^2+z(h^2+h z)+(h^2+h z)^2]$.

The unitary phase change cancels from the identity part, and
$\mathscr S_n r=0$. The dilation $\mathcal U_\mu$ preserves mass and
\[
 w=\mathcal U_{\frac{1}{d_c}} w_*(\tau),\qquad
 \mathscr S_{\Omega_c}
 =\mathcal U_{\frac{1}{d_c}}\mathscr S_{\omega_*(\tau)}\mathcal U_{d_c}.
\]
Thus the dilation cancels in the quadratic form. In the first pairing,
the bound on $\p_\omega K_\omega$ and $|e^{-i\theta|x|^2/4}-1|\le |\theta||x|^2/4$
give $T_0^*K_nT_0-K_o=O(h)$ between exponential weights. The same argument with the
positive projection shows that locally $Z_c$ differs from the spatial dilation of
$Z_*(\tau)$ by $O(h^2+h\eps k)$. Decreasing the exponential weight allows any
fixed polynomial factor in these local estimates.

For the dilated radiation we use \eqref{disp} and \eqref{tri} with
the weaker weight $\chi^{1/2}$ on the left to estimate both
$\chi^{1/2}Y_*$ and $\chi^{1/2}U_*$.

For $t\ge1$, in a fixed stronger local weight, the time derivative of $Y_c$ in $H^{m-1}_x$ is
\[
 O\big(\eps \frac{k}{T}+h^2+h\eps k\big)=O(\frac{W}{T}).
\]
Indeed
\[
 \p_t\big(\mathcal U_{\frac{1}{d_c}} Z_*(\tau)\big)
 =\mathcal U_{\frac{1}{d_c}}\left(d_c^{-2}\p_\tau Z_*(\tau)
                +\theta\Lambda Z_*(\tau)\right).
\]
Use the scaling derivative estimate on $Y_*$ and
$Z_*=\Tr Y_*$, transferring polynomial factors to a slower exponential
weight. We subtract the first-order term in the generalized kernel before
differentiating. The phase correction for the solitary wave is a smooth function of
$\Omega_c$ times $\theta$, with error $O(h^2+h\eps k)$. Differentiating
the two test pairings bounds the time derivatives of this error and of
$\omega_c-\Omega_c$ by $C(h^2+h\eps k)$.

The perturbation with its phase included has local derivative $O(\eps k)$, and every
term involving this derivative in the difference of projections or the changed test
pairings has a factor $h$. Differentiating the scalar phase on a remaining core error
introduces a bounded factor. These estimates require only one spatial
derivative of the rescaled perturbation.

The algebraic equations give $|B_c'|\lesssim W^2$ and $|\omega_c'|\lesssim W$. The
local bound on $\chi Y_c$ at order $m$ is $O(\eps k+h^2)$. In \eqref{rad} this
controls the localized source and the initial data have size $O(\eps+h)$.
Let $R_c(t)$ denote the $\mathcal R_m[0,t]$ bound for $Y_c$,
using the source decomposition of Lemma~\ref{linmap}. From
\eqref{fbound} and Lemmas~\ref{triple} and~\ref{linmap},
\[
 R_c(t)\le C_K\left(\eps+h+\frac{h^2}{k(t_1)}\right)+C_K R_c(t)^3,
 \qquad \frac{h^2}{k(t_1)}\lesssim_{r_1} h L^2 .
\]
The first term on the right, denoted by $a_c$, also bounds the
initial norm after increasing $C_K$. At $R_c(t)=2a_c$ the right
side is at most $\frac{3}{2}a_c$ provided $16 C_K a_c^2\le1$.
Continuity therefore gives $R_c(t_1)\lesssim_K\eps+o_h(1)$.

\parahead{Initial values and continuity argument.}
On the interval of existence of the perturbed trajectory we bound
\[
 \frac{|\Delta D|}{h^2},\quad
 \frac{|\Delta B|}{h^2T},\quad
 \frac{\|\Delta Y\|_{\mathcal R_m[0,t]}+|\Delta\omega|+
 |\Delta\gamma'|+\frac{|\Delta\gamma|}{T}}{h^2T^2}
\]
by fixed large constants. Initially the difference in $D$ is $\delta+O_K(h^3)$ and the
differences of the other prescribed coordinates are $O_K(h^3)$.
We check these estimates also in $X_3$ for use in Section~\ref{third-early}.
For initial data $f$, the radiation coordinates are
\[
 Y(f)=P I_1 f+\mathcal K(f),\qquad
 Z(f)=e^{i\gamma}\Pi e^{-i\sigma\gamma}\vct f
       -e^{i\gamma}G P_{+,\omega}\vct Q_\omega .
\]
In the second formula the contribution of $\pi_1$ in $\Pi$
is $I_1 f$. All remaining terms, including $\mathcal K$, depend smoothly on the
datum in the norm $\|\chi f\|_{H^j_x}$ and are exponentially localized at the
same Sobolev order by Lemma~\ref{loc}. For the scalar coordinates the same argument requires no
derivatives of the datum, using \eqref{mcharge} for $D$ and conjugating the
kernels before varying the parameters. On a bounded set in $H^j_x$,
$\|\chi(\mathcal L_{Kh}-1) f\|_{H^j_x}\lesssim_K h$ by the
product rule.

We integrate the differential of each coordinate along the curve $f_r$ with all initial coordinates except $D$ fixed
and $D=D_*+r$, $0\le \frac{r}{\delta}\le1$. Its tangent $u:=\p_r f_r$
is a scalar multiple of the translated, boosted and phase-rotated
$\Phi_A$, uniformly smooth and localized by the implicit equation
for $A$. For each coordinate, multiplication by $\mathcal L_{Kh}$ changes the
derivative along this curve by $O_K(h)$.
For the nonlocalized term this follows from
\[
 \|P I_1(\mathcal L_{Kh}-1)u\|_{X_j}
 \lesssim_{K,j} h\|u\|_{X_{j+2}}\lesssim_{K,j}h ,
\]
by integrating $\p_b\mathcal L_b u=-\frac{i}{4}|x|^2\mathcal L_b u$
from $0$ to $Kh$. At $b=0$ the differential along this curve
is the unit $D$ direction. Integration in $r$ gives an error
$O_K(h|\delta|)=O_K(h^3)$, also in $X_j$ for the radiation.
Thus the bootstrap assumptions give the radiation bound in
\eqref{tr:earlybasic} with $\eps+O(r_1^2)+o_h(1)$ in place of $\eps+o_h(1)$.
To improve it we use \eqref{fbound},
\[
 \begin{aligned}
 \|Y\|_{\mathcal R_m[0,t]}
 &\lesssim \eps+h+(\eps+r_1)\|Y\|_{\mathcal R_m[0,t]}
       +\eps^2+\sup_{v\le t}\frac{h^2}{k(v)}\\
 &\quad+\|Y\|_{\mathcal R_m[0,t]}^2+\|Y\|_{\mathcal R_m[0,t]}^3 .
 \end{aligned}
\]
Here the square of the local radiation norm divided by $k$ is bounded by
$C\|Y\|_{\mathcal R_m[0,t]}^2$ since $k$ is bounded.
By the preceding bound, $C(\eps+r_1+\|Y\|_{\mathcal R_m[0,t]}
+\|Y\|_{\mathcal R_m[0,t]}^2)<\frac12$ for $r_1,\eps,h$ small.
Since $h^2/k(t_1)=O(h\log^2(1/h))$, absorption gives the first
estimate in \eqref{tr:earlybasic}.

\parahead{Differences of the radiation and modulation parameters.}
With the bootstrap constants fixed, let $o_*(1)$ denote a quantity tending to
zero as we decrease $r_1,\eps,h$ in this order. The product rule as in \eqref{delf} gives
\[
 \|\chi^{-1}\Delta\mathfrak F\|_{H^m_x}
 \le o_*(1)h^2T^2 k .
\]
Indeed, the linear terms contribute $O((\eps+r_1)h^2T^2k)$ up to the fixed bootstrap
factors. Varying the nonlinear terms at fixed phase gives $O(h^2(T+T^2 k)W+h^2T^2W^2)$.
Phase variations contribute $O(\min(h^2T^3,1) W^2)$. After division by $h^2T^2
k$ we estimate the term containing only $h^2$ by
\[
 \sup_{T\le1+\frac{r_1}{h}}
 \min(h^2T^3,1)\frac{\log^2(1+T)}{T}=o_h(1).
\]
In fact the supremum is $O(h^{\frac{2}{3}}(1+|\log h|)^2)$,
using $h^2T^2$ for $T\le h^{-\frac{2}{3}}$ and $\frac{1}{T}$ thereafter.
With $M_T:=\min(h^2T^3,1)$ the other two contributions satisfy
\[
 \frac{M_T\eps^2 k^2}{h^2 T^2 k}\le\eps^2 T k,\qquad
 \frac{M_T\,2\eps hk}{h^2 T^2 k}\le2\eps hT .
\]
For the variations without a phase derivative,
\[
 \frac{(T+T^2k)W+T^2W^2}{T^2k}
 \lesssim \frac{W}{Tk}+W+\frac{W^2}{k}
 \lesssim\eps+h(1+L)^2.
\]
Indeed $W=\eps k+h$, $T\le 1+\frac{r_1}{h}$ and
$L_t\lesssim 1+L$ on this interval. Polarizing the cubic in
Lemma~\ref{linmap} now gives
\[
 \|\Delta Y\|_{\mathcal R_m[0,t]}
 \le C_K h^3+o_*(1)h^2T^2+
 C(\eps+o_h(1))^2\|\Delta Y\|_{\mathcal R_m[0,t]}.
\]
After absorption the radiation difference is $o_*(1)h^2T^2$. For the scalar velocities we use
$|\Delta\gamma|\lesssim h^2T^3$ without the cutoff. This gives
\[
 |\Delta\mathfrak w|+|\Delta\mathfrak g|
 \lesssim h^2(TW+T^2W^2+T^3W^2)=o_*(1)h^2 T,
\]
since $TW\lesssim\eps+r_1+h$.

For the equations of $B,D$ we now integrate \eqref{qpart}
forward, counting $D$ as quadratic. For degree $j=2,3$ the difference of the
leading amplitudes with the oscillatory factors removed is bounded by
\[
 C h^2(T W^{j-1}+T^2 W^j).
\]
The difference of the higher order terms, including their phases, is bounded by
\[
 C h^2\big(T W^j+T^2 W^{j+1}+W^{j-1}+T^3 W^{j+1}\big).
\]
These follow by varying one localized radiation factor by $O(h^2T^2k)$, one $B$ by
$O(h^2T)$, one $D$ by $O(h^2)$, and a bounded smooth parameter by $O(h^2T^2)$. The
scalar implicit equation has the same estimates by its uniformly bounded inverse.

For the phase difference take the reference trajectory as the
second one in \eqref{phaseparts}. Its amplitude of degree $j$
has size $O(W^j)$ and derivative $O(W^j/T)$ for $t\ge1$.
We use
\[
 |\Psi|\lesssim h^2T^3,\qquad |\Delta\gamma'|\lesssim h^2T^2,\qquad
 T(|\omega'|+|\gamma'-\omega|)\lesssim1 .
\]
Estimating the integral up to time one directly, we thus bound the
phase contribution by
\[
 Ch^2\left(T^3 W(t)^j+\int_0^t(1+v)^2 W(v)^j\dd v\right).
\]
For $j=3$ this is $O(h^2(\eps^3+r_1^3+o_h(1)))$. For $j=2$ it is
$O(h^2T(\eps^2+r_1^2+o_h(1)))$. For the remaining terms we also use $\int_0^{t_1}T W^2\dd t\lesssim\eps^2+r_1^2$. For instance
\[
 \int_0^t T_v^{j-1}W(v)^j\dd v
 \lesssim\eps^j\int_0^\infty T_v^{-1}L_v^{-2j}\dd v
           +h^j T^j,\qquad j\ge2 .
\]
For $j=3$ the endpoint $T^3 W^3$ is bounded by
$C(\eps^3 L_t^{-6}+(hT)^3)$. For $j=2$ divide the endpoint
by $T$ and use $T_v^2\le T T_v$ in the integral.
The variation at fixed phase for $j=2$ is estimated using $\int_0^t T_v W(v)\dd v
\lesssim(\eps+hT)T$.

In particular $\Delta D=\delta+o_*(1)h^2$. For the remaining linear term
in $\Delta B'$ we have
\begin{align*}
 |2\omega\Delta D+2D_c\Delta\omega-2\delta|
 &\lesssim|\Delta D-\delta|+h^2|\omega-1|+h^2 T^2 W^2\\
 &\lesssim h^2\big(\eps+r_1+o_h(1)\big).
\end{align*}
Here $TW\lesssim\eps+r_1+h$ and $\Delta D-\delta=O((\eps+r_1+o_h(1))h^2)$.
Integration proves \eqref{tr:diff1}. Since
$|\kappa_\omega-\kappa_{\omega_c}|\lesssim|\Delta\omega|$,
the equation for $\omega$ gives
\[
 \begin{aligned}
 |\Delta\omega(t)|
 &\lesssim_K h^3+\int_0^t
   \big(|\Delta B|+|\Delta\mathfrak w|+|B_c||\Delta\omega|\big)\dd v\\
 &\lesssim_K h^2 T^2+\int_0^t W(v)|\Delta\omega(v)|\dd v .
 \end{aligned}
\]
Since $\int_0^{t_1}W(v)\dd v\lesssim\eps+r_1$, this gives
$|\Delta\omega|\lesssim_K h^2 T^2$. By \eqref{vel},
\[
 |\Delta\gamma'|\le|\Delta\omega|+|\Delta\mathfrak g|
 \lesssim h^2 T^2,\qquad
 |\Delta\gamma|\lesssim h^3+h^2\int_0^t T_v^2\dd v\lesssim h^2 T^3 .
\]
Choose the constants for $D,B,\omega,\gamma,Y$ in this order.
In the first two bounds the leading coefficients after division
by $h^2$ and $h^2T$ are at most $1$ and $2$, respectively.
Take each constant larger than twice the corresponding leading
bound. With these constants fixed, choose $r_1$, then $\eps$,
then $h$ so that the terms denoted by $o_*(1)$ are less than a
quarter of the respective constants. This gives strict improvement
on every initial subinterval.

For continuity we use the explicit
source decomposition from \eqref{rad} estimated in
Lemma~\ref{linmap}. The bounds on $\omega$ and the radiation
give a uniform $H^1_x$ bound by \eqref{recon}.

On any finite interval $J$ of the comparison,
\postdisplaypenalty=10000
\[
 \|u\|_{L^4_{t,x}(J)}^4
 \lesssim |J|\sup_{t\in J}\|u(t)\|_{H^1_x}^4<\infty .
\]
By the continuation criterion and persistence in
Section~\ref{sec:local}, the solution extends to $t_1$ with
the asserted bounds.
\end{proof}

\subsubsection{Radiation estimates under a change of scale}

Once the scale has changed by a fixed factor, the difference between the two
linearized operators need no longer be small. We therefore fix the scale at the
left endpoint of each successive interval and estimate the radiation there.

At a fixed scale $\mu$ the
transformation $(t,f)\mapsto(\frac{t}{\mu^2},\mathcal U_\mu f)$ leaves
the free equation for the first component invariant. In the next two estimates
we take $E$ at unit scale. The localizing weight $\chi$ on the left may be
replaced by $\chi^{\frac{1}{2}}$.

First, for $a,\tau\ge0$ and $S:=a+\tau$, \eqref{transfer} gives
\begin{equation}\label{tr:transfer}
 \|\chi E(\tau) I_1 e^{ia\Delta}g\|_{H^m_x}
 \lesssim k(S)\|g\|_{\cB_m}
 +d(S)(L_S^{-1}+L_\tau^{-1})
       \big(\|g\|_{H^m_x}+\|g\|_{W^{m,1}_x}\big).
\end{equation}
To estimate $V I_1e^{iv\Delta}g$ we need only the two unweighted norms of $g$ in the second term. In fact,
\begin{align*}
 \int_0^a k(S-v)d(v)\dd v
 &\lesssim k(S)\int_0^{\frac{S}{2}}d(v)\dd v
       +d(S)\int_\tau^\infty k(v)\dd v\\
 &\lesssim d(S)(L_S^{-1}+L_\tau^{-1}).
\end{align*}
In particular, only the term with faster decay in \eqref{tr:transfer}
requires the logarithmic spatial weight.

Second, we need local smoothing for the matrix evolution. For the
scalar Schr\"odinger operator in two dimensions, see
Mizumachi~\cite[Lemmas~2.2 and~2.3]{Miz}. For the linearization
about a ground state, see Cuccagna and Tarulli~\cite[Lemmas~3.2
and~3.3]{CT}. We give the argument for the present operator since
we will also need an estimate in the homogeneous energy at the
edge of the spectrum, see \eqref{exitavg}.

For every nonnegative even $m$ we have
\begin{equation}\label{tr:smoothing}
 \|\chi E(\cdot)g\|_{L^2_t H^m_x(\R)}\lesssim\|g\|_{H^m_x},\qquad
 \left\|\int_J E(-s)F(s)\dd s\right\|_{H^m_x}
 \lesssim\|\chi^{-1}F\|_{L^2_t H^m_x(J)}
\end{equation}
on every interval $J$. If $J$ has finite left endpoint $t_0$, put
$U(t):=\int_{t_0}^t E(t-s)(F+G)(s)\dd s$. Then
\begin{equation}\label{endpointdual}
 \|U\|_{L^\infty_t H^m_x(J)}+\|\chi U\|_{L^2_t H^m_x(J)}
 \lesssim\|\chi^{-1}F\|_{L^2_t H^m_x(J)}+\|G\|_{L^1_t H^m_x(J)}.
\end{equation}
We use $F$ for the terms localized near the soliton and $G$ for
the cubic term in the radiation.

Since $P$ is an oblique projection, we first identify the inner
product on $\Ran P$ in which the group is unitary. For $f=P\varphi$,
$\varphi\in\mathcal S$, Lemma~\ref{loc} and \eqref{disp} give
\[
 \|\pi_2E(t)f\|_{L^2_x}
 =\|(P-\pi_1)E(t)f\|_{L^2_x}
 \lesssim\|\chi E(t)\varphi\|_{L^2_x}
 \lesssim k(t)\|\varphi\|_{\cB_0}.
\]
By density and the uniform bound of Lemma~\ref{spec}, the second
component tends to zero in $L^2_x$ for every $f\in\Ran P$.
Since $H^*\sigma=\sigma H$ and $E(-t)E(t)f=f$, we obtain
\[
 \pair{\sigma f}{f}
 =\|E(t)f\|_{L^2_x}^2-2\|\pi_2E(t)f\|_{L^2_x}^2
 =\lim_{\tau\to\infty}\|E(\tau)f\|_{L^2_x}^2
 \sim\|f\|_{L^2_x}^2 .
\]
In the Hermitian inner product $(f,g)_\sigma:=(\sigma f,g)_{L^2_x}$
on $\Ran P$, the group is therefore unitary. Since $P^*\sigma=\sigma P$,
the adjoint of multiplication by $\chi$ from this space to the usual
$L^2_x$ space is $P\sigma\chi$. Thus the $TT^*$ argument for Kato
smoothing~\cite{Kato} with $Tf(t):=\chi E(t)f$ reduces to
\begin{equation}\label{local-propagator}
 \|\chi E(v)\sigma\chi\|_{L^2_x\to L^2_x}\lesssim k(|v|),\qquad v\in\R .
\end{equation}
Indeed, for $v\ge0$ this follows from \eqref{disp} and
$\|\sigma\chi f\|_{\cB_0}\lesssim\|f\|_{L^2_x}$. The kernel at $-v$
is the adjoint of the kernel at $v$. On any finite time interval
Young's inequality gives $\|TT^*\|\lesssim\|k\|_{L^1_t(\R_+)}$
uniformly in its length. Applying $T$ to $Pg$ and $T^*$ to
$\mathbf1_J\sigma\chi^{-1}F$ proves \eqref{tr:smoothing} for $m=0$,
first on bounded intervals and then by passage to the limit.

For the $L^\infty_t L^2_x$ bound on the integral of $F$, factor out
$E(t)$ and use the dual bound on $[t_0,t]$. For the local bound retain
the restriction $s\le t$ in \eqref{local-propagator} and use
\[
 \left\|\chi\int_{t_0}^t E(t-s)F(s)\dd s\right\|_{L^2_x}
 \lesssim\int_{t_0}^t k(t-s)\|\chi^{-1}F(s)\|_{L^2_x}\dd s .
\]
Young's inequality gives the required $L^2_t$ bound. For $G$, integrate
the homogeneous bounds in $s$ by Minkowski's inequality.

For $m=2j$, commute $H^a$, $0\le a\le j$, through $E(t)$.
The elliptic estimates
\[
 \|\chi^{\pm1}f\|_{H^{2j}_x}\sim
 \sum_{a=0}^j\|\chi^{\pm1}H^af\|_{L^2_x}
\]
follow by conjugation since the coefficients of order at most one
in $\chi^{\pm1}H\chi^{\mp1}$ have bounded derivatives of every order.
Together with the unweighted estimates this proves both assertions.

Both \eqref{tr:smoothing} and \eqref{endpointdual} hold with $\chi$ replaced by
$\la x\ra^{-s}$ for any $s>1$. Indeed, for $v\ge2$ the weighted
$L^\infty_x$ estimate in the proof of \eqref{disp} gives
\[
 \|\la x\ra^{-s} E(v)\la x\ra^{-s} f\|_{L^2_x}
 \lesssim k(v)\|w\la x\ra^{-s}\|_{L^2_x}
                 \|\la x\ra^{-s}f\|_{\cB_0}
 \lesssim_s k(v)\|f\|_{L^2_x},
\]
since $w(x)=\log^2(2+|x|)$. For $|v|\le2$ use Lemma~\ref{spec},
and for $v\le-2$ take adjoints as above. The argument for derivatives
is unchanged. Finally, $\cJ E(t)\cJ=e^{-it(H+1)}P_{-,1}$, so adding
the estimates for the two branches gives
\eqref{tr:smoothing}--\eqref{endpointdual} for $e^{-itH}P_{c,1}$.
The scalar phases $e^{\pm i(t-s)}$ do not affect the time norms.

\subsubsection{Modulation equations at the instantaneous scale}

Keep $Z=e^{i\gamma}P_{+,\omega}\vct h$ in the original coordinates, writing $\vct h$
here for the perturbation pair as in Section~\ref{mod}. Once $\ell$ leaves its
initial neighborhood, we use the spectral projection at the instantaneous scale. In the
rescaled time $s:=\int_{t_1}^t\ell(v)^{-2}\dd v$ we use the norms
\[
 \mathcal A_m(t):=\|\chi \mathcal U_{\ell(t)} Z(t)\|_{H^m_x},
 \qquad H_*(t):=\|\mathcal U_{\ell(t)} Z(t)\|_{H^m_x}.
\]
We use $C_m$ from \eqref{disp} for the uniformly local norm of
the upper component and recover $A=(p,Q)$ from \eqref{mcharge}.
Suppose $|B|\lesssim h$, $|D|\lesssim h^2$ and
$\mathcal A_m\lesssim h$. The equations take the form
\begin{align}
 (\log \ell)_s&=-\frac{4B}{I}+O(h^2+\mathcal A_m^2),\nonumber\\
 B_s&=2D-\frac{4B^2}{I}+O(h^3+h\mathcal A_m+\mathcal A_m^2),\label{tr:scaled}\\
 D_s&=O((h+\mathcal A_m)^2 \mathcal A_m).\nonumber
\end{align}

At a given time apply a \emph{constant} dilation by the instantaneous scale before
using \eqref{vel} and \eqref{qpart}. The two scalar coordinates are invariant under
this dilation. To compute the coefficient of $B^2$ we use the explicit solution with datum $\mathcal L_bQ$. After imposing orthogonality at $t=0$ we have
$\gamma(0)=O(b)$, $\ell(0)=1+O(b^2)$ and a radiation term of size $O(b^2)$. Thus
$D=O(b^4)$. Let $F(b):=B(\mathcal L_b Q)$. Since
$\mathcal C_b(e^{it}Q)$ has quadratic phase parameter $b(1-bt)$ after rescaling
to unit scale,
\[
 B(t)=F(b(1-bt)),\qquad F(b)=I\frac{b}{4}+O(b^2).
\]
In particular
\[
 B_s(0)=-\ell(0)^2 b^2F'(b)=-I\frac{b^2}{4}+O(b^3)
                =-\frac{4B(0)^2}{I}+O(b^3).
\]

For the last equation, if $r$ lies in the generalized kernel then $\mathscr S_\omega r=0$ and
$\pair{\dot{\mathscr S}_\omega r}{r}=0$ by differentiating the vanishing quadratic
form along a smooth family of vectors in the generalized kernel. As in Section~\ref{mod}, cancel the pure cubic
against the identity
part of $\mathscr S_\omega$ in \eqref{drhs}. Write $\mathcal F$ for the resulting
localized right hand side
at unit scale. For $r$ in the generalized kernel and $g$ in the
continuous spectral subspace we have $\mathcal F(r)=0$ and
\[
 |D_s|=\left|\int_0^1 D\mathcal F(r+\tau g)[g]\dd\tau\right|
 \lesssim (h+\mathcal A_m)^2\|\chi g\|_{H^m_x}\lesssim (h+\mathcal A_m)^2\mathcal A_m ,
\]
since the right side of \eqref{drhs} vanishes to third order.

For the scalar $z:=Z_1$ write
\begin{equation}\label{tr:free}
 (i\partial_t+\Delta)z=F+N_3(z).
\end{equation}
If $\ell\sim\nu$ and $v:=\frac{t}{\nu^2}$, put $z_\nu:=\mathcal U_\nu z$, $F_\nu:=\nu^2\mathcal
U_\nu F$. The localized estimates from \eqref{lab} show, with a sufficiently
small exponent in the localizing weight,
\begin{equation}\label{tr:F}
 \|\chi^{-1} F_\nu\|_{H^m_x}\lesssim \mathcal A_m+h^2.
\end{equation}
In the first row the $\gamma'$ terms cancel since $\pi_1(\sigma-1)=0$.
The potential contributes $(V_\omega Z)_1$, and
replacing the argument of the pure cubic by $Z_1$ produces only localized terms. The
same identity holds on $[0,t_1]$ with $\nu=1$ and bound $O(k(t))$, by
Lemma~\ref{tr:early} and the uniform bound $\frac{h^2}{k(t)}=o_h(1)$. In particular $z$ has
the scalar bounds of Lemma~\ref{triple} up to $t_1$, with constant $O(\eps+o_h(1))$.

On an interval of $s$-length at most $2\theta/h$ we freeze the
scale at $\mu:=\ell(t_j)$ for a point $t_j$ of the interval. With
$v:=(t-t_{\rm start})/\mu^2$, where $t_{\rm start}$ is its left
endpoint, set $\widetilde Y:=P\mathcal U_\mu Z$. Under the hypotheses of
the next lemma the projected equation takes the form
\begin{align}
 (i\partial_v-(H-1))\widetilde Y
 &=P\big(I_1N_3(z_\mu)+f_\mu\big),\nonumber\\
 \|\chi^{-1} f_\mu\|_{H^m_x}
 &\lesssim \theta \mathcal A_m+\mathcal A_m^2+h^2,\qquad
 \mathcal A_m\lesssim\|\chi^{\frac{1}{2}}\widetilde Y\|_{H^m_x}.\label{tr:frozen}
\end{align}

\begin{samepage}
\begin{lemma}\label{tr:windows}
On a continuation interval starting at $t_1$, suppose that
\[
 |B|\le C_0 h,\qquad |D|\le C_0 h^2,\qquad h\le\ell\le C_0.
\]
Assume that one of the following conditions holds for some $c_0>0$.
\begin{enumerate}
\item $\ell\ge c_0$, $hs$ stays bounded and $|(\log\ell)_s|\le C_0h$.
\item $-C_0h\le(\log\ell)_s\le-c_0h$.
\end{enumerate}
Fix $0<\alpha<\frac12$. Divide the interval in $s$ into consecutive
intervals $J_j$ of length $\theta/h$, shortening the last one if
necessary. Let $\mu_j$ be the value of $\ell$ at the left endpoint
of $J_j$.

Choose $\theta$ sufficiently small and then $\eps,h$ sufficiently
small. Uniformly in the right endpoint we have
\begin{equation}\label{tr:windowbounds}
\begin{aligned}
 \sup H_*&\lesssim\eps+o_h(1),&
 \sup\mathcal A_m&\lesssim h,\\
 \|\mathcal A_m\|_{L^2_s(J_j)}&\lesssim \sqrt h\,\frac{\mu_j^\alpha}{L},&
 \|C_m(\mathcal U_\ell Z_1)\|_{L^2_s(J_j)}&\lesssim\sqrt h\,\mu_j^\alpha .
\end{aligned}
\end{equation}
The constants may depend on $\alpha,r_1,\theta$ and the bounds
in the hypotheses.
\end{lemma}
\end{samepage}

\begin{proof}
We first derive \eqref{tr:frozen}. In either case
$|(\log\ell)_s|\le C_0 h$. On the interval used to define
$\widetilde Y$, integration gives
\[
 \left|\log\frac{\ell(t)}{\mu}\right|\le 2C_0\theta,\qquad
 \left(\frac{\mu}{\ell(t)}\right)^2=1+O(\theta).
\]
Since $\mathcal U_\mu Q_\omega=Q_{\mu^2\omega}$, the scale after dilation is $\ell(t)/\mu$.
Thus $\mu^2\omega(t)=1+O(\theta)$ and the inverse in Section~\ref{linear} applies. The weaker weight
$\chi^{1/2}$ in \eqref{tr:frozen} allows for the change of scale.

In \eqref{lab} we retain $z_\mu$ in the cubic term.
Write $\mu^2\gamma'-1=(\mu^2\omega-1)+\mu^2(\gamma'-\omega)$. The terms
$(V_{\mu^2\omega}-V)\mathcal U_\mu Z$ and
$(\mu^2\omega-1)(\sigma-1)\mathcal U_\mu Z$ contribute $O(\theta\mathcal A_m)$
by localization of the potential and the lower component. The remaining linear
terms contain a velocity of size $O(h+\mathcal A_m)$ and hence
contribute at most $C(h^2+\mathcal A_m^2)$. In \eqref{tr:F} and
\eqref{tr:frozen} we may decrease the exponent of the weight on
the source since the coefficients and kernels decay exponentially
at a strictly faster rate.

The gain $L^{-1}$ in \eqref{tr:windowbounds} compensates for
the $L^1_v$ norm of the free decay kernel on an interval of
length $O(h^{-1})$. For sources on earlier intervals we obtain this gain from
the lower bound on the propagation time in \eqref{tr:transfer}.

\parahead{Summation over scales.} Each interval, in its own coordinates $v=\frac{t}{\mu_j^2}$, has
length $O(\frac{\theta}{h})$ and the time measures $\mathrm{d}s,\mathrm{d}v$ are comparable. Each
dyadic range of scales contains a bounded number of intervals, and there are
$O(1+L)$ intervals in all. In the decreasing case
each earlier scale $\nu$ satisfies $\nu\gtrsim\mu$, where $\mu$ is
the current scale. Thus
\[
 \sum_{\nu\ {\rm earlier}}\frac{\mu}{\nu}
       (1+|\log(\frac{\nu}{\mu})|^2)\nu^\alpha\lesssim\mu^\alpha,
 \qquad \sum_\nu\nu^\alpha\lesssim1 .
\]
Both sums are over intervals. Group the earlier intervals according to
$2^p\le\frac{\nu}{\mu}<2^{p+1}$. In the contracting regime there are
at most $2+\frac{\log 2}{c_0\theta}$ intervals per group.
The first sum divided by $\mu^\alpha$ is bounded by a constant
times $\sum_{p\ge0}(1+p^2)2^{-p(1-\alpha)}$.
The upper bound $C_0$ on the initial scale gives the second sum.

When the scale stays bounded away from zero, the constants depend on its lower
and upper bounds and the bound for $hs$. For the
first interval we also use the preceding interval of length $\frac{\theta}{h}$ in $s$ ending at
$t_1$, contained in $[\frac{t_1}{2},t_1]$ by choosing $\theta$ small compared to $r_1$ and
the scale bounds. On this interval Lemma~\ref{tr:early} gives
\[
 L^2\mathcal A_m+C_m(\mathcal U_\ell Z_1)
 \lesssim_{r_1}(\eps+o_h(1))h .
\]

On this preceding interval we need a slightly weaker localizing weight. For
both solutions we apply the linear estimate and \eqref{tri} with
$\chi^{\frac{1}{2}}$ on the left only. This leaves the source bounds unchanged
and allows a dilation by $\ell$ close to one. Moreover
$|(\log \ell)_s|\lesssim h$ on $[\frac{t_1}{2},t_1]$ by \eqref{tr:earlybasic} and
$k(t)\lesssim_{r_1} \frac{h}{L^2}$ there. Hence $|\mu^2\omega(t)-1|\lesssim\theta$
on the union of the first two intervals, as required in \eqref{tr:frozen}.

Denote the suprema of $H_*$ and $\frac{\mathcal A_m}{h}$ by $M_0,M_\infty$, and the suprema of the ratios
in the second line of \eqref{tr:windowbounds} by $M_A,M_C$. Include the preceding
interval and the remaining part of $[\frac{t_1}{2},t_1]$ as additional intervals at scale
one. The same estimates up to $t_1$ apply on these intervals.

In the continuity argument we bound these four quantities by fixed constants,
with a small bound for $M_0$. In the following inequalities
$o_h(1)$ is uniform for those fixed constants. The source bounds on an interval of
scale $\nu$ in its own coordinates $v\in J$ are
\begin{align}
 \|F_\nu\|_{L^1_v\cB_m(J)}
    &\lesssim M_A\frac{\nu^\alpha}{L}+h,\nonumber\\
 \|N_3(z_\nu)\|_{L^1_v H^m_x(J)}
    &\lesssim M_0 M_C^2 h\nu^{2\alpha},&
 \|N_3(z_\nu)\|_{L^1_v W^{m,1}_x(J)}
    &\lesssim M_0^2 M_C\nu^\alpha .\label{tr:sourcewindows}
\end{align}
Indeed, on such an interval $J$, Cauchy--Schwarz gives
\[
 \int_J(\mathcal A_m+h^2)\dd v\lesssim h^{-\frac{1}{2}}\|\mathcal A_m\|_{L^2_v(J)}+h .
\]
Writing $C_\nu:=C_m(z_\nu)$, the product estimates on unit cubes
give respectively
\[
 \|N_3(z_\nu)\|_{H^m_x}\lesssim M_0 C_\nu^2,\qquad
 \|N_3(z_\nu)\|_{W^{m,1}_x}\lesssim M_0^2 C_\nu .
\]
Now $\int_J C_\nu^2\dd v\lesssim M_C^2 h\nu^{2\alpha}$ and
$\int_J C_\nu\dd v\lesssim M_C\nu^\alpha$. On this interval the norms of
$\mathcal U_\nu Z$ are comparable to those at scale $\ell(t)$, with the
adjustment of exponential weights in \eqref{tr:F}.

To pass from scale $\nu$ to scale $\mu$ we apply $\mathcal U_{\frac{\mu}{\nu}}$
to the time integral of the free evolution. Its
$H^m_x$ operator norm is bounded, its $W^{m,1}_x$ norm contributes $O(\frac{\nu}{\mu})$, and the
weighted $L^1_x$ derivatives contribute $O((\frac{\nu}{\mu})(1+|\log(\frac{\nu}{\mu})|^2))$. These
statements follow directly by change of variables. The factor $\nu^2$ from the
change of time is included in the rescaled source.

The free Duhamel formula for $z$ and the first two bounds of \eqref{tr:sourcewindows},
summed over the intervals, give
\[
 \sup\|\mathcal U_\ell z\|_{H^m_x}
 \lesssim \eps+o_h(1)+\frac{M_A}{L}+h(1+L)+M_0 M_C^2 h .
\]
The lower component has norm $O(\mathcal A_m)$ by localization. This proves the bound for $M_0$.
In particular the sum of the localized source bounds is at most
\[
 C\left(h(1+L)+\frac{M_A}{L}\sum_j\mu_j^\alpha\right)
 \lesssim_{\theta,\alpha} h(1+L)+\frac{M_A}{L} .
\]
Indeed, in the contracting case $\frac{\mu_{j+1}}{\mu_j}\le e^{-c_0\theta}$
at each full step. At order $i$ a rescaled spatial derivative in
$L^2_x$ contributes $(\frac{\mu}{\nu})^i$ and one in $L^1_x$ contributes
$(\frac{\mu}{\nu})^{i-1}$. The logarithmic factor above follows from
$\log(2+\frac{|x|}{a})\le\log(2+|x|)+|\log a|$ for $0<a\le1$.

\parahead{Local estimate for the projected equation.}
We estimate $\mathcal A_m$ on $J_j$ using \eqref{tr:frozen} on the union with the preceding
interval, starting at its left endpoint $t_{\rm start}$. For $t\in
J_j$ put $\tau:=\frac{t-t_{\rm start}}{\mu^2}\gtrsim\frac{\theta}{h}$.

The initial lower component is
localized of size $O(M_\infty h)$ and hence contributes $O_\theta(M_\infty h^2)$
pointwise on $J_j$ by \eqref{disp}. Using the full decay of $k$ gives a
normalized local $L^2_s$ bound of at most $C_\theta M_\infty \frac{h^{1-\alpha}}{L}$. For
the upper component we substitute the free Duhamel formula \eqref{tr:free} up to
$t_{\rm start}$ before applying the group at the fixed scale.

First consider the contribution from $0\le t'\le \frac{t_1}{2}$, including the initial datum.
Writing $g$ for a localized source or the datum in the free representation of the cubic term, we obtain at time $t$
\[
 E(\tau) I_1 e^{ia\Delta} \mathcal U_\mu g,\qquad
 a:=\frac{t_{\rm start}-t'+a'}{\mu^2},
\]
where $a'=0$ for the localized sources. For the cubic, the proof of Lemma~\ref{triple}
gives a superposition with $0\le a'\lesssim 1+t'$ and the integral of the $\cB_m$ norms bounded
by $C k(t')$ times the cube of the early radiation bound. For the terms with
a factor from the later time interval we take $a'=0$. After integration in $t'$
the sum of these contributions is $O(\eps+o_h(1))$ in $\cB_m$. Here $\tau+a\gtrsim_{r_1} (h\mu^2)^{-1}$,
and \eqref{tr:transfer} gives the pointwise bound
\[
 C_{r_1,\theta}(\eps+o_h(1))h\mu
 \left(\frac{1+|\log\mu|^2}{L^2}+\frac{1}{L}\right)
 \lesssim_{r_1,\theta}(\eps+o_h(1))\frac{h\mu^\alpha}{L} .
\]
We divide the remaining interval from $\frac{t_1}{2}$ to the start of the
interval preceding $t_1$ into a bounded number of intervals at unit scale. On each
of them the bounds \eqref{tr:sourcewindows} hold directly, with
$M_A=O_{r_1}(\frac{\eps+o_h(1)}{L})$ and $M_C=O_{r_1}(\eps+o_h(1))$. 

For a localized source supported before $t_{\rm start}$ at scale $\nu$, the elapsed time satisfies
\[
 \tau+a=\frac{t-t'}{\mu^2}\gtrsim_{\theta,c_0,C_0}
                 \frac{(\frac{\nu}{\mu})^2}{h} .
\]
Indeed, for separated scales use
\[
 t-t'=\int_{s(t')}^{s(t)}\ell^2\dd s
 \ge\frac{\ell(t')^2-\ell(t)^2}{2C_0 h}.
\]
For comparable scales there is a full interval between the source time and the
time of evaluation. In the decreasing case a decrease by a fixed factor takes physical time at
least a constant times $\frac{\nu^2}{h}$ by the bound on the logarithmic derivative. Thus by
\eqref{tr:transfer} its interval contributes at most
\[
 C_\theta h\frac{\mu}{\nu}
 \left(\frac{1+|\log(\frac{\nu}{\mu})|^2}{L^2}+\frac{1}{L}\right)
 (M_A\frac{\nu^\alpha}{L}+h)
\]
pointwise. After division by $\frac{h\mu^\alpha}{L}$, summation gives
\[
 C_\theta\sum_\nu\left(\frac{\mu}{\nu}\right)^{1-\alpha}
 \left(1+\left|\log\frac{\nu}{\mu}\right|^2\right)
 \left(\frac{M_A}{L}+h\nu^{-\alpha}\right)
 \lesssim_\theta \frac{M_A}{L}+h^{1-\alpha}=o_h(1)
\]
by the dyadic sum above and $\nu\ge h$. For the cubic terms between
$\frac{t_1}{2}$ and $t_{\rm start}$, the free evolution at $t_{\rm start}$ has
rescaled $H^m_x$ norm $O(M_0M_C^2 h)$ by \eqref{tr:sourcewindows}. The homogeneous estimate
\eqref{tr:smoothing} gives that same bound for their local $L^2_v H^m_x$ norm. After
normalization this contributes at most $C_{r_1,\theta}M_0M_C^2 h^{\frac{1}{2}-\alpha}
L=o_h(1)$ since $\mu\ge h$ and $\alpha<\frac{1}{2}$. The pointwise bound from uniform
$H^m_x$ boundedness is $O(M_0 M_C^2 h)$.

On the current and preceding intervals Minkowski's inequality gives the same
bounds for the cubic Duhamel term in \eqref{tr:frozen}. Convolution with $k$ gives the following
contributions from the localized source to the normalized local $L^2_s$ and supremum
bounds, respectively,
\[
 C(\theta+M_\infty h)M_A+O_\theta(h^{1-\alpha}L),
 \qquad C(\theta+M_\infty h)M_\infty+O(h).
\]
The constant $C$ is independent of $\theta$. Indeed, the convolution
uses only two adjacent intervals and $\|k\|_{L^1_s}$ is fixed.
We have $e^{-C_0\theta}\le\mu_{j+1}/\mu_j\le e^{C_0\theta}$,
and the change of time in $L^2_s$ introduces a factor of at most
$e^{2C_0\theta}$. Since $\mu\ge h$, the error
$h^2$ in \eqref{tr:frozen} contributes at most
\[
 C h^2\sqrt{\frac{\theta}{h}}\,\frac{L}{\sqrt h\,\mu^\alpha}
 \le C\sqrt{\theta}\,h^{1-\alpha}L=o_h(1)
\]
in the normalized local space-time norm, independently of the number of
earlier intervals. Combining the bounds, we obtain
\begin{align}
 M_A&\le C_{r_1,\theta}\eps+C\theta M_A+o_h(1),\nonumber\\
 M_\infty&\le C\theta M_\infty+C_{r_1,\theta} M_0 M_C^2+o_h(1).\label{tr:closeA}
\end{align}

\parahead{Uniformly local estimate for the free equation.}
To bound $M_C$ we use \eqref{tr:free}. For the contribution up to
$\frac{t_1}{2}$ the free dispersive estimate gives the pointwise bound
$C_{r_1}(\eps+o_h(1))h\mu$. For earlier intervals separated by a full interval, use the same time gap and
the unweighted $L^1_x$ derivatives in \eqref{tr:sourcewindows}. The pointwise
contribution is at most
\[
 C_\theta h\sum_\nu \frac{\mu}{\nu}
    \left(M_A\frac{\nu^\alpha}{L}+h+M_0^2 M_C\nu^\alpha\right).
\]
On the current and preceding intervals we convolve the local $L^2_v$ bound in
\eqref{tr:F} with $d$. Its $L^1_v$ norm on these intervals contributes a factor
$O_\theta(L)$. For the cubic term we use the $L^1_v H^m_x$ estimate and
unitarity, then multiply by $O_\theta(h^{-\frac{1}{2}})$ to take the $L^2_v$
norm in time. This gives
\[
 M_C\le C_{r_1,\theta}\big(\eps+M_A+
                M_0^2M_C+M_0 M_C^2\big)+o_h(1).
\]
If there is no full intervening interval, we include the initial segment with
the adjacent intervals and use the estimates at unit scale.

Fix $\theta$ so that $C\theta<\frac{1}{4}$ in
\eqref{tr:closeA}. With $r_1,\theta$ fixed, take $C_1\ge1$ larger
than the remaining constants in the four estimates. Impose
\[
 M_C\le1,\qquad M_\infty\le1,\qquad M_A,M_0\le\rho,
 \qquad 0<\rho\le\frac{1}{16C_1}.
\]
Taking $C_1\eps\le\frac{\rho}{8}$ and then making each $o_h(1)$
at most $\frac{\rho}{8}$, the estimates give
\[
 \begin{aligned}
 M_0&\le\frac{\rho}{4},&
 M_A&\le\frac{\rho}{4}+\frac{\rho}{4},\\
 M_\infty&\le\frac{1}{4}+C_1\rho+\frac{\rho}{8},&
 M_C&\le\frac{\rho}{4}+C_1(2\rho+\rho^2).
 \end{aligned}
\]
These bounds strictly improve the bootstrap assumptions. Lemma~\ref{tr:early}
gives the same improvement on the initial interval for small $\eps,h$.
Since we may shorten the last interval arbitrarily, \eqref{tr:windowbounds} follows
by continuity.
\end{proof}

\subsubsection{Expansion and contraction of the soliton}

We complete the proof of Proposition~\ref{tr:theorem}. Put $\xi:=hs$, $p:=B/h$,
$\widehat D:=\frac{D}{h^2}$, $r:=ht$. At $t=t_1$ the bounds
\eqref{tr:diff0}--\eqref{tr:diff1} and the reference formulas give
\begin{equation}\label{tr:entry}
 \ell=1+O_K(\eps+r_1)+o_h(1),\quad
 \widehat D=\sgn(\delta)+O_K(\eps+r_1)+o_h(1),
\end{equation}
and
\[
 p=
 \begin{cases}
  2r_1(1+O(\eps+r_1))+o_h(1),&\delta>0,\\
  \frac{KI}{4}+O_K(\eps+r_1)+o_h(1),&\delta<0 .
 \end{cases}
\]
Here $d_c=1-Kr_1$. The bounds \eqref{it} give
$B_*(t_1/d_c)=o_h(h)$ and $D_*(t_1/d_c)=o_h(h^2)$.
For $\delta>0$ the initial quadratic phase vanishes, so the
error in $p$ from \eqref{tr:diff1} has the extra factor $ht_1=r_1$.

On either of the continuation regions in Lemma~\ref{tr:windows}, \eqref{tr:scaled} becomes
\begin{align}
 (\log \ell)_\xi&=-\frac{4p}{I}+O(h),& r_\xi&=\ell^2,\nonumber\\
 p_\xi&=2\widehat D-\frac{4p^2}{I}+e_1,&\widehat D_\xi&=e_2,\label{tr:reduced}
\end{align}
where \eqref{tr:scaled} and $\sup \mathcal A_4\lesssim h$ give
\[
 |e_1|\lesssim h+\frac{\mathcal A_4}{h}+\frac{\mathcal A_4^2}{h^2},\qquad
 |e_2|\lesssim\left(1+\frac{\mathcal A_4}{h}\right)^2\frac{\mathcal A_4}{h}.
\]
Hence the accumulated error up to any endpoint satisfies
\[
 \begin{aligned}
 \int(|e_1|+|e_2|)\dd\xi
 &\lesssim\sum_j\big(h^2|J_j|+|J_j|^{\frac{1}{2}}
                              \|\mathcal A_4\|_{L^2_s(J_j)}\big)\\
 &\lesssim h(1+L)+L^{-1}\sum_j\mu_j^\alpha=o_h(1).
 \end{aligned}
\]
Here we used $\dd\xi=h\dd s$ and $\sum_j\mu_j^\alpha\lesssim1$ from the
proof of Lemma~\ref{tr:windows}.

\parahead{The equation for the scale.}
On any interval where the scale stays bounded away from zero we
can integrate the equations in $r$. Write $m:=\ell^2$, so
$r_\xi=m$. Denote the errors in this variable by $f_m,f_p,f_d$,
\begin{equation}\label{scale-system}
 m'=-8p/I+f_m,\qquad
 p'=\frac{2\widehat D-4p^2/I}{m}+f_p,\qquad
 \widehat D'=f_d .
\end{equation}
In \eqref{tr:reduced} we have $f_m=O(h)$, $mf_p=e_1$ and $mf_d=e_2$.
The quotient in the second equation is constant in the absence of
errors. Indeed, setting $G:=(2\widehat D-4p^2/I)/m$, we obtain
\[
 mG'=2f_d-\frac8I p(G+f_p)-G\left(-\frac8I p+f_m\right)
     =2f_d-\frac8I p f_p-G f_m .
\]
Integrating $p'=G+f_p$ and then the first equation gives, for $x\ge a$,
\begin{equation}\label{scale-primitive}
\begin{aligned}
 m(x)={}&m(a)-\frac8I p(a)(x-a)-\frac4I G(a)(x-a)^2\\
 &+\int_a^x\left(f_m(y)-\frac8I(x-y)f_p(y)
                    -\frac4I(x-y)^2G'(y)\right)\dd y .
\end{aligned}
\end{equation}
Here $x,y$ denote rescaled times. The first line gives the quadratic
polynomial of Section~\ref{intro:ideas} when the errors vanish.
After the second conformal change of variables we use the factor
$(x-y)^2$ to estimate the contribution of $G'$.

\parahead{Expansion.}
For $\delta<0$ the solution of \eqref{scale-system} with zero errors
and initial values $(1,KI/4,-1)$ at $r=0$ is given by
\[
 m_{\rm app}(r)=(1-Kr)^2+\frac8I r^2,\qquad
 p_{\rm app}(r)=-\frac I8 m_{\rm app}'(r),\qquad
 \widehat D_{\rm app}=-1 .
\]
This is the polynomial in \eqref{comparison-scale} for $f_*=Q$,
$b=Kh$, $\delta=-h^2$ and $t=r/h$. Its minimum is $8/(IK^2+8)>0$.
Here we only need a positive lower bound for $m$. To compute the
scattering size we keep the dependence on $f_*$ in Section~\ref{scale-rates}.

Fix $0<\rho<\frac12\min m_{\rm app}$. Starting at $r_1$, assume
that $(m,p,\widehat D)$ stays within $\rho$ of the comparison
solution and $|(\log\ell)_\xi|\le C_K$ up to some $r\le3/K$,
where $C_K$ is large. Both bounds hold strictly at $r_1$ by
\eqref{tr:entry} and \eqref{tr:scaled}.
Since $\dd\xi=\dd r/m$, the length in $\xi$ is bounded in terms of $K$.
Lemma~\ref{tr:windows} and the error estimate following
\eqref{tr:reduced} yield
\[
 \int_{r_1}^r(|f_m|+|f_p|+|f_d|+|G'|)\dd y
 \lesssim_K h+\int(|e_1|+|e_2|)\dd\xi=o_h(1).
\]
At $r=r_1$ the errors in $m,p,\widehat D$ and hence in $G$ are
$O_K(\eps+r_1)+o_h(1)$. Integrating $\widehat D'$ and $p'$
and using \eqref{scale-primitive}, we obtain
\[
 |m-m_{\rm app}|+|p-p_{\rm app}|+|\widehat D+1|
 \le C_K(\eps+r_1)+o_h(1)<\rho/2 .
\]
We first take $r_1,\eps$ small in terms of $K,\rho$ and then
$h$ small. The first equation of \eqref{tr:reduced} improves the
bound on $|(\log\ell)_\xi|$ for $C_K$ sufficiently large.
Thus there is no first exit. The lower bound for $\ell$ and
the bound on $H_*$ give continuation through $3/(Kh)$ by
Section~\ref{sec:local}. This proves the first assertion.

\parahead{Contraction.}
For $\delta>0$ we impose the bounds
\[
 h\le \ell\le 2,\quad \frac{1}{2}\le \widehat D\le\frac{3}{2},\quad
 \frac{r_1}{2}\le p\le P_0,\qquad
 -C_0\le(\log \ell)_\xi\le-c_0
\]
with $P_0$ large, $C_0>4P_0/I+1$ and $0<c_0<r_1/I$.
At $t_1$ the bounds are strict and $r_1<p<P_0/2$.
By \eqref{tr:entry} and $\int |e_2|\dd\xi=o_h(1)$ we have
$3/4\le\widehat D\le5/4$ for $r_1,\eps,h$ sufficiently small.
Thus $2\widehat D-4p^2/I$ is positive on $[r_1/2,r_1]$ and
negative on $[P_0/2,P_0]$. Integrating the equation for $p$ from
the last time $p=r_1$ to a first time $p=r_1/2$ would give
$r_1/2\le\int|e_1|\dd\xi=o_h(1)$. An exit at $P_0$ would likewise
give $P_0/2\le\int|e_1|\dd\xi$. This excludes both exits.

By \eqref{tr:reduced} the bounds for $(\log\ell)_\xi$ now
hold strictly. Hence $\ell\le 2e^{-c_0\xi}$. For fixed $h>0$
the $H^4_x$ norm stays bounded while $\ell\ge h$ by
\eqref{tr:windowbounds} and reconstruction. The solution therefore
reaches $\ell=h$ at some $t_e$ with $\xi(t_e)\le c_0^{-1}\log(2/h)$.
Integrating $r_\xi=\ell^2$ gives
\[
 \frac{r_1}{h}\le t_e\le \frac{r_1}{h}+h^{-1}\int_0^\infty 4e^{-2c_0\xi}\dd\xi
 \lesssim_{r_1} h^{-1}.
\]
In particular $B(t_e)\ge r_1 h/2$. At unit scale the contribution
of the continuous spectral part is bounded in $H^1_x$ by $C H_*$
by Lemma~\ref{loc}. The localized part in \eqref{recon} has size
$O(|A|+|B|)$, and \eqref{mcharge} gives
\[
 |A|\lesssim |D|+(|A|+|B|+\mathcal A_4)^2
 \lesssim h^2+|A|^2 .
\]
Absorbing the last term and applying \eqref{tr:windowbounds}
proves the second assertion of Proposition~\ref{tr:theorem}.
\subsection{Scattering for arbitrary quadratic phases}\label{incoming}
For $b>0$ the change of time $t\mapsto t/(1-bt)$ is singular at
$t=1/b$. To continue the solution through this time we first remove
only the phase with parameter $b-a$, where $a=Kh>0$. The new time
$s=t/(1+(a-b)t)$ satisfies $s(1/b)=1/a$, within the interval
$[0,3/a]$ of Proposition~\ref{tr:theorem}.

\begin{theorem}\label{outward}
Let $N\ge12$. There exist $\eps_0,\delta_0>0$ such that for every
radial $f_*\in\cM$ with $\|f_*-Q\|_{X_N}\le\eps_0$ and every
$-\delta_0<\delta<0$, the solution with initial datum
$\mathcal L_b f_\delta$ scatters forward in $X_N$ for all $b\in\R$.
In particular, $\eps_0$ and $\delta_0$ are independent of $b$.
\end{theorem}

\subsubsection{The second conformal change of variables}
We apply Proposition~\ref{tr:theorem} with $K>3$ fixed and large. Denote the
solution with data $\mathcal L_{Kh} f_\delta$ by $v$. Define
\[
 a:=Kh,\qquad \tau:=\frac{2}{a},\qquad t_1:=\frac{r_1}{h},\qquad
 d_q:=1+aq,\quad
 U(q,x):=d_q^{-1}\exp\left(\frac{ia|x|^2}{4d_q}\right)
                   v\left(\frac{q}{d_q},\frac{x}{d_q}\right)
\]
initially at $q=-\tau$. Then $U(-\tau)=-\mathcal L_a v(\tau)$ by radial symmetry. The
formula continues to define $U$ on $[-\tau,-\frac{3\tau}{4}]$, since there $-1\le
d_q\le-\frac{1}{2}$ and the time in $v$ lies between $\frac{2}{a}$ and $\frac{3}{a}$. For either sign
of $d_q$, differentiation gives
\[
 (i\p_q+\Delta)U+|U|^2U
 =d_q^{-3}e^{\frac{ia|x|^2}{4d_q}}
 \big((i\p_t+\Delta)v+|v|^2v\big)(\frac{q}{d_q},\frac{x}{d_q}).
\]
Here $\p_q(\frac{q}{d_q})=d_q^{-2}$ and the mixed derivatives cancel because
$2\nabla_x(\frac{a|x|^2}{4d_q})=a\frac{x}{d_q}$. We shall continue $U$ by the equation to $q=0$
without using the formula near $d_q=0$. The two intervals are shown in
Figure~\ref{fig:join}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=latex]
 \fill[deep!7] (4.6,-.56) rectangle (6.4,2.82);
 \node[anchor=east] at (.46,2.03) {$v$};
 \node[anchor=east] at (.46,.15) {$U$};
 \draw[thin,->] (.85,2.03)--(12.15,2.03) node[right] {$t$};
 \draw[thin,->] (.85,.15)--(12.15,.15) node[right] {$q$};
 \draw[deep,very thick,->] (1,2.03)--(6.4,2.03);
 \draw[cold,very thick,->] (4.6,.15)--(11.8,.15);
 \foreach \x/\y in {1/2.03,4.6/2.03,6.4/2.03,4.6/.15,6.4/.15,8.2/.15,11.8/.15}
    \draw (\x,{\y-.095})--(\x,{\y+.095});
 \node[above] at (1,2.1) {$0$};
 \node[above] at (4.6,2.1) {$\frac{2}{a}$};
 \node[above] at (6.4,2.1) {$\frac{3}{a}$};
 \node[below] at (4.6,.08) {$-\frac{2}{a}$};
 \node[below] at (6.4,.08) {$-\frac{3}{2a}$};
 \node[above,hot] at (8.2,.22) {$-\frac{1}{a}$};
 \node[below] at (11.8,.08) {$0$};
 \draw[hot,dashed] (8.2,-.37)--(8.2,.21);
 \draw[->,deep] (4.6,1.94)--(4.6,.27);
 \draw[->,deep] (6.4,1.94)--(6.4,.27);
 \node[deep] at (5.5,1.14) {overlap};
 \node[align=center,deep] at (2.74,1.19) {$t=\frac{q}{1+aq}$};
 \node[align=center,cold] at (10,1.26) {NLS evolution};
\end{tikzpicture}
\caption{Continuation in the second time variable for $a=Kh>0$.
The explicit transformation is used only on the shaded interval.
The transformation is singular at $q=-\frac{1}{a}$. We solve \eqref{nls} for $U$
across this time up to $q=0$. In the integral of $|u|^4$ we pass from
$v$ to $U$ at the corresponding times $t=\frac{2}{a}$ and $q=-\frac{2}{a}$.}
\label{fig:join}
\end{figure}

Fix $K$ large and then $r_1$ small depending on $K$.
We use $\zeta$ for a common bound on finitely many errors tending
to zero as we decrease first $\eps$ and then $h$ at fixed $K,r_1$,
see Section~\ref{tr:main}. Constants may depend on $K,r_1$ until
the continuation argument, where they are absolute unless specified.

Denote the quantities in \eqref{tr:free} for $v$ by $Z_v,z_v:=(Z_v)_1,F_v$
and those for $U$ by $Z,z,F$. While the scale stays bounded above
and away from zero the preceding comparison gives
\begin{align}
 \sup_{t_1\le t\le \frac{3}{a}}\|Z_v(t)\|_{H^4_x}&\le\zeta,
 &\sup_{t_1\le t\le \frac{3}{a}}\|\chi Z_v(t)\|_{H^4_x}&\le\zeta h,\nonumber\\
 \|\chi Z_v\|_{L^2_t H^4_x([t_1,\frac{3}{a}])}
 &\le\zeta\frac{\sqrt h}{L},&
 \|C_4(z_v)\|_{L^2_t([t_1,\frac{3}{a}])}&\le\zeta\sqrt h,\label{in:v}\\
 \int_{t_1}^{\frac{3}{a}}\|\chi^{-1}F_v(t)\|_{H^4_x}\dd t&\le\frac{\zeta}{L} .
 \nonumber
\end{align}
Here we take the same sufficiently small exponent in all the localizing
weights. The scale stays in a compact subset of $(0,\infty)$ depending on $K$.
Hence the number of intervals is bounded, and the estimates in the proof of
\eqref{tr:windowbounds} give $M_0,M_A,M_C,M_\infty\le C_{K,r_1}\eps+o_h(1)$. To see
the latter assertion insert the fixed bootstrap constants first in the bound for $M_0$
and the first inequality of \eqref{tr:closeA}. Next use these two improved bounds in
the estimate for $M_C$ and then in the second inequality of \eqref{tr:closeA}.

The estimate for $F_v$ follows from \eqref{tr:F} and Cauchy--Schwarz. Since the
scales are comparable, we may decrease the exponent in the localizing weight on
the left of \eqref{tr:transfer} and \eqref{tr:smoothing} and repeat the last
step in the proof of \eqref{tr:windowbounds} with the bounds just obtained.

For $U$ near $q=-\tau$ we obtain
\begin{align}
 |\omega(-\tau)-1|&\le \frac{C}{K^2},&
 |B(-\tau)|&\le C\frac{h}{K},& |D(-\tau)|&\le 2h^2,\label{in:entry}\\
 \sup_{[-\tau,-\frac{3\tau}{4}]}\|\chi Z\|_{H^4_x}&\le\zeta h,&
 \|\chi Z\|_{L^2_q H^4_x([-\tau,-\frac{3\tau}{4}])}
 &\le \zeta\frac{\sqrt h}{L}.\nonumber
\end{align}
Indeed, at $r=h\tau=\frac{2}{K}$ we have
$m_{\rm app}=1+\frac{32}{IK^2}$ and $p_{\rm app}=-\frac{IK}{4}-\frac{4}{K}$.
By the comparison for $\delta<0$, choosing $r_1,\eps,h$ successively small
gives $|\ell_v^2-m_{\rm app}|+|B_v/h-p_{\rm app}|\le K^{-3}$. The quadratic phase
at $q=-\tau$ adds $a I \frac{\ell_v^2}{4}$ to $B_v$ up to $O_K(h^2)$ by the reference
calculation in Lemma~\ref{tr:early}. The terms of order $Kh$ cancel since
$-\frac{IK}{4}-\frac{4}{K}+(\frac{KI}{4})(1+\frac{32}{IK^2})=\frac{4}{K}$.
The errors of size $K^{-3}$ in $\ell_v^2$ and $\frac{B_v}{h}$ contribute
$O(K^{-2})$ in this identity.

Before the phase change with $a=Kh$ the local size of the perturbation
is $z\lesssim_K h$. The quadratic form estimate in the proof of
Lemma~\ref{tr:early} therefore gives
\[
 |D(-\tau)-D_v(\tau)|
 \lesssim_K h z^2+z(h^2+hz)+(h^2+hz)^2\lesssim_K h^3 .
\]

On the whole first portion put $r':=hq$, $r:=\frac{r'}{d_q}$.
Before we impose orthogonality, the dilation changes the scale
from $\ell_v$ to $d_q\ell_v$. For the reference curve,
\[
 d_q^2\big((1-Kr)^2+\frac{8r^2}{I}\big)=1+\frac{8(r')^2}{I}
\]
since $d_q=1+Kr'$. Thus the scale stays close to one.

The residual quadratic phase has parameter $-\frac{a}{d_q}=O_K(h)$.
Its first variation belongs to the generalized kernel. The resulting change in
the local radiation is $O_K(h^2)$ since the initial local perturbation is
$O_K(h)$.
The time Jacobian is $\frac{\mathrm{d}(\frac{q}{d_q})}{\mathrm{d} q}=d_q^{-2}\in[1,4]$.
The error therefore contributes $O_K(h^{\frac{3}{2}})=o_h(\frac{\sqrt h}{L})$
in the local time norm. This gives the second line by \eqref{in:v}. In particular at
the initial time we have
\begin{equation}\label{in:zt}
 z(-\tau)=-\mathcal L_a z_v(\tau)+e,\qquad
 \|\chi^{-1}e\|_{H^4_x}\le C_K h^2,\qquad
 \|\chi^{-1}Z_2(-\tau)\|_{H^4_x}\le\zeta h .
\end{equation}

To estimate $e$, we subtract the first component after applying $\mathcal
L_a$. Only differences of localized projection kernels and the projection of the solitary wave remain.
Conjugation of the localized kernels changes their action on localized functions by $O_K(h)$,
while the change in scale is $O_K(h^2)$. For the solitary wave the first
variations in both phases belong to the generalized kernel. The projection thus
leaves a quadratic error. The last estimate uses localization of the lower component.

\subsubsection{Free evolution across the change of variables}
The quadratic phase in \eqref{in:zt} turns spatial derivatives
into moments of $z_v(\tau)$. To bound four derivatives in
$L^\infty_x$ on unit cubes we first estimate the radiation
in $H^6_x$ up to $t_1=r_1/h$. Put $Y:=PZ_v$. Integrating $\p_b\mathcal L_b f=-i|x|^2\mathcal L_b f/4$
and using $\|f_\delta-f_*\|_{X_{12}}\lesssim|\delta|$ from
Section~\ref{tr:main} gives
\[
 \|v(0)-Q\|_{X_{10}}
 \le \|f_\delta-Q\|_{X_{10}}+C_K h\|f_\delta\|_{X_{12}}
 \lesssim_K\eps+h .
\]
Thus $\|Y(0)\|_{\cB_6}+\|xY(0)\|_{H^4_x}\lesssim_K\eps+h$
by Section~\ref{graph-coordinates} and Cauchy--Schwarz with
$w\la x\ra^{-2}\in L^2_x$, where $w(x)=\log^2(2+|x|)$.

Write $R(t)$ for the $\mathcal R_6[0,t]$ norm of $Y$ computed
with the source decomposition of Lemma~\ref{linmap}. For $s\le t\le t_1$
we use only the scalar estimates of Lemma~\ref{tr:early},
namely $|\omega-1|\lesssim\eps+r_1$ and
$|B|+|D|\lesssim\eps k(s)+h$. By \eqref{fbound},
\[
 \frac{\|\chi^{-1}\mathfrak F(s)\|_{H^6_x}}{k(s)}
 \lesssim(\eps+r_1)R(t)+R(t)^2+\eps^2+\frac{h^2}{k(t_1)} .
\]
Lemmas~\ref{triple} and~\ref{linmap} with $m=6$ bound the contribution
of $N_3(Y_1)$ in \eqref{rad} by $CR(t)^3$. Since $h^2/k(t_1)\lesssim_{r_1} hL^2$,
we obtain
\[
 R(t)\le A_6+C\big(\eps+r_1+R(t)+R(t)^2\big)R(t),\qquad
 A_6:=C_{K,r_1}(\eps+hL^2).
\]
Here $C$ is independent of $r_1$. First take $r_1$ so that $Cr_1\le1/8$
and fix $C_{K,r_1}$ large enough that $R(0)\le A_6$. Taking
$\eps$ and then $h$ small gives $C(\eps+2A_6+4A_6^2)\le1/8$.
Thus $R(t)\le2A_6$ implies $R(t)\le3A_6/2$, and continuity gives
$R(t_1)\le2A_6$.

Since $Z_v=\Tr Y$, the exponential localization of $\Tr-1$ in
Section~\ref{branchprojections} gives
$\|Z_v-Y\|_{H^6_x}\lesssim\|\chi Y\|_{H^6_x}\lesssim A_6 k(t)$.
Using $k(t)\lesssim d(t)$, we obtain
\[
 \|z_v(t)\|_{H^6_x}+T_t C_6(z_v(t))
   + k(t)^{-1}\|\chi z_v(t)\|_{H^6_x}\lesssim A_6,\qquad 0\le t\le t_1 .
\]
We include a fixed multiple of $A_6$ in $\zeta$. For
$0\le j\le4$ and $0\le t\le t_1$ we claim that
\begin{equation}\label{in:pol}
 \|\la x\ra^j z_v(t)\|_{H^{6-j}_x}\le \zeta T_t^j .
\end{equation}
Indeed, for $1\le j\le4$ set
$M_j(t):=\sum_{|\beta|\le j}\|x^\beta z_v(t)\|_{H^{6-j}_x}$.
The commutator $[\Delta,x^\beta]$ consists of terms of order
$(j-1,1)$ or lower in moments and derivatives. In the cubic term put
$x^\beta$ on one factor and bound the other two by the $H^6_x$ norm on
enlarged unit cubes. Unitarity in \eqref{tr:free} yields
\[
 M_j(t)\lesssim M_j(0)+
 \int_0^t \left(M_{j-1}(s)+\zeta k(s)+C_6(z_v(s))^2 M_j(s)\right)\dd s .
\]
Since $M_0\lesssim\zeta$ and $\int_0^{t_1} C_6(z_v(s))^2\dd s\lesssim\zeta^2$,
Gronwall's inequality and induction on $j$ prove \eqref{in:pol}. For $t_1\le t\le\tau$ the
corresponding assertion with $6$ replaced by $4$ follows from \eqref{in:v}, using
$\int C_4(z_v)^2\lesssim\zeta^2 h$. In particular
\begin{equation}\label{in:lateN}
 \int_{t_1}^\tau \sum_{j=0}^4
 \| (h\la x\ra)^j N_3(z_v(s))\|_{H^{4-j}_x}\dd s\le\zeta h .
\end{equation}
In the lower order product estimates we put the monomial on one factor and
bound the other two in the uniformly local $H^4_x$ norm. On each unit cube the
product estimate $H^4_x\times H^\ell_x\to H^\ell_x$ holds for $0\le \ell\le4$.

Write $Z^0_{\rm free}(u):=e^{iu\Delta}\mathcal L_a z_v(\tau)$ for $0\le u\le\tau$. At
every $u$ this has $H^4_x$ norm $\le\zeta$ by \eqref{in:pol} and the formula for
$\nabla\mathcal L_a$. We substitute the free Duhamel formula up to $\tau$. A
source $g$ at time $s$ contributes through the operator
\[
 \mathcal K(u,d)g:=e^{iu\Delta}\mathcal L_a e^{id\Delta}g,\qquad d:=\tau-s .
\]
For a term already propagated freely for time $\alpha$, we replace $d$ by $d+\alpha$.

Put $d_a=d_a(u):=d+u(1-ad)$. The kernel is given by
\begin{equation}\label{in:kernel}
 \mathcal K(u,d)g(x)=\frac{1}{4\pi i d_a}
 \int\exp\left(\frac{i}{4d_a}\big((1-ad)|x|^2-2x\cdot y+(1-au)|y|^2\big)\right)g(y)\dd y ,
\end{equation}
when $d_a>0$. Indeed, for $u,d>0$ and the intermediate spatial
variable $z$ the phase equals
\[
 \frac{|x-z|^2}{4u}-\frac{a}{4}|z|^2+\frac{|z-y|^2}{4d}
 =\frac{d_a}{4ud}\left|z-\frac{dx+uy}{d_a}\right|^2
 +\frac{(1-ad)|x|^2-2x\cdot y+(1-au)|y|^2}{4d_a}.
\]
The oscillatory Gaussian integral contributes $4\pi iu\frac{d}{d_a}$,
as follows by inserting $e^{-\varepsilon|z-\frac{d x+u y}{d_a}|^2}$
and taking $\varepsilon\downarrow0$. The cases $u=0$ or $d=0$
follow from the free kernel directly.

For the energy estimate we use the identity, valid also at $d_a=0$,
\[
 \p_{x_j}\mathcal K(u,d)g
 =\mathcal K(u,d)\big((1-ad)\p_{y_j}-ia \frac{y_j}{2}\big)g .
\]
Indeed $\p_j\mathcal L_a=\mathcal L_a(\p_j-ia \frac{x_j}{2})$ and
$x_j e^{id\Delta}=e^{id\Delta}(x_j-2id\p_j)$. Iteration
and unitarity give, for $|d|\lesssim\tau$,
\[
 \|\mathcal K(u,d)g\|_{H^4_x}
 \lesssim_K \sum_{|\beta|+|\nu|\le4}
        h^{|\beta|}\|x^\beta\p^\nu g\|_{L^2_x} .
\]
Each commutation $[\p_j,y_k]=\delta_{jk}$ produces an additional bounded factor
$a$. This sum is controlled
by the norm in \eqref{in:lateN} at a fixed time. When $d_a\gtrsim1$, the $C_4$
norm of $\mathcal K(u,d)g$ is bounded by $C_K d_a^{-1}$ times the corresponding
$W^{4-j,1}_x$ sum. In particular,
the contribution in \eqref{in:lateN} is bounded by $\zeta h$ in $H^4_x$ uniformly
in time. The same bound holds up to a constant after applying the projected
group.

For $0\le s\le t_1$ we separate the initial datum and write the remaining terms as a superposition of $\mathcal
K(u,\tau-s+\alpha)g$ with $0\le\alpha\le C T_s$. At each $s$ the sum of the norms
\[
 \mathcal P_s(g):=\sum_{|\beta|+|\nu|\le4} T_s^{-|\beta|}
 \|x^\beta\p^\nu g\|_{L^1_x\cap L^2_x}
\]
is at most $C\zeta k(s)$. The initial datum has norm at most
$\zeta$ at $s=0$. This
combined order suffices because the operators $(1-ad)\p_{y_j}-ia \frac{y_j}{2}$ at order four
have total degree at most four in derivatives and moments, with each power of $y$
accompanied by a factor $O_K(h)$. To estimate the local variation in space we
need only the moments of $g$ itself.

For the localized source, the estimate follows from
\[
 \mathcal P_s(g)\lesssim\|\chi^{-1}g\|_{H^4_x}
\]
by Cauchy--Schwarz, since $\chi\la x\ra^4\in L^2_x\cap L^\infty_x$. For the cubic apply
the proof of Lemma~\ref{triple}. For $0\le v\le s$ the $T_s$-normalized weighted
derivatives of $N_3(z_v(v))$ in the displayed norm are bounded by $C\zeta^3 d(v)^2$ in
$L^2_x$ and $C\zeta^3 d(v)$ in $L^1_x$. We place the entire monomial on one factor in $L^2_x$ by \eqref{in:pol}.
For factors in $L^\infty_x$ we use the uniformly local $H^6_x$ bound
to control up to four derivatives. Thus up to $\frac{s}{4}$ the sum of the
$\mathcal P_s$ norms, including that of the initial datum, is at most
$C\zeta(1+L_s)$.

For the product of three earlier waves, simultaneous translation of the three
factors commutes with the integral in Lemma~\ref{triple}. We thus distribute the
derivatives by the Leibniz rule and the moments by the linear formula for the
center. The total order of moments and derivatives on each factor is at most four. Young's inequality proves
the desired $O(\zeta^3 s^{-2}(1+L_s)^3)$ bound for this product when $s\ge4$.

For a contribution $R$ from $[s/4,s]$, $s\ge4$, commuting each
normalized moment through the free group replaces $x/T_s$ by
$(x-2i(s-v)\nabla)/T_s$. Since $(s-v)/T_s\le1$, each term has
combined order at most four with bounded coefficients. For the
localized source its $L^{4/3}_x$ norm is $O(\zeta k(v))$ by
H\"older's inequality with the exponential weight. Applying
\eqref{dual-late} to these terms and unitarity to the cubic gives
\[
 \sum_{|\beta|+|\nu|\le4} T_s^{-|\beta|}\|x^\beta\p^\nu R(s)\|_{L^2_x}
 \lesssim \zeta s^{3/4} k(s)+\zeta^3\int_{s/4}^s d(v)^2\dd v
 \lesssim \zeta s^{-1/4}.
\]
Put all moments on $R$ and estimate it in $L^2_x$.
Through four derivatives the other two factors are bounded by
$C\zeta$ in $L^2_x$ and $C\zeta d(s)(1+L_s)$ in $L^\infty_x$
by the local $H^6_x$ bound or free dispersion. Using one or
both $L^\infty_x$ bounds gives a contribution to $\mathcal P_s$
of at most $C\zeta^3s^{-5/4}(1+L_s)\lesssim\zeta^3 k(s)$
with $\alpha=0$.

For $0\le s\le4$ one may place the whole polynomial on a
single factor in $L^2_x$ by \eqref{in:pol}, the second in $L^2_x$ or
$L^\infty_x$, and the third in $L^\infty_x$. The resulting bound is
$C\zeta^3$ since $H^6_x\subset W^{4,\infty}_x$ and $T_s\le5$.

We also estimate the early cubic term directly,
\begin{equation}\label{in:earlyN}
 \sum_{j=0}^4\|(h\la x\ra)^j N_3(z_v(s))\|_{H^{4-j}_x}
       \le\zeta d(s)^2,\qquad 0\le s\le t_1 .
\end{equation}
Indeed, place the entire weight on one factor and estimate the
other two in $W^{4,\infty}$ on each unit cube. By \eqref{in:pol}
and the bound $C_6(z_v(s))\lesssim\zeta d(s)$ proved above,
\begin{align*}
 \|(h\la x\ra)^j N_3(z_v(s))\|_{H^{4-j}_x}
 &\lesssim h^j\|\la x\ra^j z_v(s)\|_{H^{4-j}_x} C_6(z_v(s))^2\\
 &\lesssim \zeta^3(hT_s)^j d(s)^2 .
\end{align*}
Since $hT_s\le h+r_1$, summation gives \eqref{in:earlyN} for
small $\zeta$. We use this estimate when the additional propagation time
$\alpha$ may cause the denominator in \eqref{in:kernel} to vanish.

\subsubsection{Estimates for the incoming wave}
For $q=-\tau+u\in[-\tau,0]$ let
\[
 T:=1-q=1+\tau-u,\qquad L_T:=\log(2+T).
\]
Here $T$ is one plus the time remaining until $q=0$ and $T^{-1}=1/T$.
Denote the homogeneous projected solution for $U$ by
$Y_{\rm in}(u):=E(u)Z(-\tau)$. For dyadic $R\ge1$ put $J_R:=\{u\in[0,\tau]:R\le T<2R\}$
and $J_R':=J_R\cap[\frac{\tau}{4},\tau]$.

\pagebreak[3]
\begin{samepage}
\begin{lemma}\label{incident}
Let $z(-\tau)$ be given by \eqref{in:zt}. Fix $K$ sufficiently
large and then $r_1>0$ sufficiently small depending on $K$.
For every $\zeta>0$, if $\eps$ and then $h$ are sufficiently
small, the free evolution satisfies
\begin{equation}\label{in:freeest}
\begin{aligned}
 \|C_4(e^{iu\Delta}z(-\tau))\|_{L^2_u([0,\frac{\tau}{4}])}
     &\le\frac{\zeta}{\sqrt{\tau}},\\
 C_4(e^{iu\Delta}z(-\tau))&\le\zeta T^{-1}
       &&(\tfrac{\tau}{4}\le u\le\tau).
\end{aligned}
\end{equation}
For the projected evolution $Y_{\rm in}(u)=E(u)Z(-\tau)$ we have
\begin{equation}\label{in:locest}
\begin{aligned}
 \|\chi Y_{\rm in}(u)\|_{H^4_x}&\le\zeta T^{-1}
       &&(\tfrac{\tau}{4}\le u\le\tau),\\
 \|\chi Y_{\rm in}\|_{L^2_u H^4_x(J_R')}
       &\le\zeta R^{-\frac{1}{2}}L_R^{-1}
       &&(R\ge1\ \text{dyadic}).
\end{aligned}
\end{equation}
\end{lemma}
\end{samepage}
\begin{proof}
The quadratic forcing in the equation for $B$ must be integrated twice to
estimate the soliton scale. For
$\mathcal A_4(w):=\|\chi Y_{\rm in}(w)\|_{H^4_x}$ the gain in
\eqref{in:locest} will yield
\[
 \int_0^\tau\int_{J_R'\cap[0,u]} \mathcal A_4(w)^2\dd w\dd u
 =\int_{J_R'}(\tau-w) \mathcal A_4(w)^2\dd w
 \lesssim R\int_{J_R'} \mathcal A_4(w)^2\dd w
 \lesssim \zeta^2 L_R^{-2}.
\]
With only $\mathcal A_4\lesssim\frac{\zeta}{R}$ the same computation would give
$O(\zeta^2)$ on each interval. The improved bounds sum to
$O(\zeta^2)$ since $\sum_{j\ge0} L_{2^j}^{-2}<\infty$.

We estimate the error $e$ by unitarity and the lower component
of \eqref{in:zt} by \eqref{disp}. For the remaining term we use
$Z^0_{\rm free}$, up to sign, and Duhamel's formula
\[
 E(u) I_1\mathcal L_a z_v(\tau)
 =P I_1 Z^0_{\rm free}(u)-i\int_0^u E(u-w)V I_1 Z^0_{\rm free}(w)\dd w .
\]
Indeed, the derivative in $w$ of $E(u-w)I_1 Z^0_{\rm free}(w)$
equals $iE(u-w)V I_1 Z^0_{\rm free}(w)$, as the upper free
terms cancel. If the incoming wave is constant in space, Lemma~\ref{zero-resolvent}
gives exact cancellation when the integral extends to infinity.
We apply \eqref{in:cancel} to the value of the wave at the origin
and estimate its spatial variation with an exponential weight.

We first consider the sources at times $s\ge t_1$. The cubic contribution is
$O(\zeta h)$ in $H^4_x$ by \eqref{in:lateN}. The projected group is uniformly
bounded in this norm.
The local smoothing estimate \eqref{tr:smoothing} gives its projected local $L^2_u$
norm at most $C\zeta h\le \zeta \frac{R^{-\frac{1}{2}}}{L_R}$ after adjusting $\zeta$, since
$R\le1+\tau$. For the localized part in \eqref{in:kernel}, $d=\tau-s$ and
\[
 d_a=d(1-\frac{w}{\tau})+s \frac{w}{\tau}\qquad (u\text{ replaced by }w).
\]
For $w\ge\frac{\tau}{8}$ we have $d_a\ge \frac{t_1}{8}\gtrsim_{K,r_1}\tau$.
For $w\le\frac{\tau}{4}$ we have $d_a=w+d(1-aw)\ge w+\frac{d}{2}$.
Put $f(s):=\|\chi^{-1}F_v(s)\|_{H^4_x}$. By \eqref{tr:F} and
\eqref{in:v},
\[
 \|f\|_{L^2_s([t_1,\tau])}\lesssim_{K,r_1}
       \zeta\frac{\sqrt h}{L}+h^2\sqrt{\tau},
 \qquad \|f\|_{L^1_s([t_1,\tau])}\le\frac{\zeta}{L}.
\]
Using the energy estimate when $d_a<1$, we bound the cube norm
of this contribution for $w\le\frac{\tau}{4}$ by
$C_K\int_{t_1}^\tau\frac{f(s)}{1+w+\tau-s}\dd s$. Translating
$s$ by $\tau$ and applying Young's inequality gives
\[
 \left\|\int_{t_1}^\tau\frac{f(s)}{1+w+\tau-s}\dd s
       \right\|_{L^2_w([0,\frac{\tau}{4}])}
 \lesssim \log(2+\tau)\|f\|_{L^2_s([t_1,\tau])}
 \lesssim_{K,r_1}\frac{\zeta}{\sqrt{\tau}},
\]
after increasing $\zeta$ to include the vanishing term $hL$.
For $w\ge\frac{\tau}{8}$ the pointwise bound is
$C_{K,r_1}\frac{\zeta}{\tau L}$ by the $L^1_s$ estimate.
In the transfer integral for $u\ge\frac{\tau}{4}$ the two
regions $w<\frac{\tau}{8}$ and $w\ge\frac{\tau}{8}$ therefore
contribute at most
\[
 C_{K,r_1}\left(
 \frac{\sqrt{\tau}}{\tau L^2}\frac{\zeta}{\sqrt{\tau}}
 +\frac{\zeta}{\tau L}\int_0^\infty k(v)\dd v\right)
 \lesssim_{K,r_1}\frac{\zeta}{\tau L}.
\]
Here the first term uses $u-w\ge\frac{\tau}{8}$ and
Cauchy--Schwarz. The $L^2_u$ bound on $J_R'$ follows since
$|J_R'|\le R$ and $R\le1+\tau$.

Next fix a dyadic interval $J_R$ with $R$ sufficiently large. For $cR\le s\le
t_1$, with $c>0$ a small absolute constant, we estimate the cubic term directly.
Its contribution at $q=-\tau$ has $H^4_x$ norm at most $C\frac{\zeta}{R}$ by
\eqref{in:earlyN} and the commutation formulas for the two free propagators. By unitarity this gives the pointwise bound in \eqref{in:freeest}.

For the localized norm \eqref{tr:smoothing} gives
$C\frac{\zeta}{R}\lesssim\zeta \frac{R^{-\frac{1}{2}}}{L_R}$, as required in
\eqref{in:locest}. The cutoff is fixed on $J_R$.

For the earlier localized source and for the cubic terms with $s<cR$ the
denominator in the kernel at $0\le w\le u$, $u\in J_R$, satisfies
\[
 d_a(w)=\tau-w+(\frac{2w}{\tau}-1)(s-\alpha)\gtrsim R .
\]
Indeed, the additional propagation time $\alpha$ is zero or belongs to
$[\frac{3s}{5},\frac{3s}{2}]$, so $|s-\alpha|\le s$. With $c=\frac{1}{4}$ and
$R\ge4$ we get $d_a(w)\ge R-1-s\ge \frac{R}{2}$ for $s<cR$. Without this
restriction $d_a(\tau)=s-\alpha$ could vanish. For the localized source $\alpha=0$ and $t_1<\frac{\tau}{8}$. On
$w\le\frac{\tau}{2}$ one gets $d_a(w)\ge\frac{3\tau}{8}$, and on
$w\ge\frac{\tau}{2}$ one gets $d_a(w)\ge\tau-w\ge R-1$.

The initial datum is included at $s=0$. After commuting derivatives as in \eqref{in:kernel}, the source norm is bounded by $C_K\mathcal P_s(g)$ since $h T_s$ is bounded. Thus the $C_4$
norm of the free evolution is $O(\frac{\zeta}{R})$. This proves the remaining
bounds for the free evolution,
including on $u\le\frac{\tau}{4}$, where $R\sim\tau$.

For the projected evolution the sources with $s>R^{1/4}$ have
total $\mathcal P_s$ norm at most
$C\zeta\int_{R^{1/4}}^\infty k(s)\dd s\lesssim\zeta/L_R$.
Thus both terms in Duhamel's formula contribute
$C_K\frac{\zeta}{R L_R}$, by the bound on $d_a(w)$ and $\int k<\infty$. It remains to use
\eqref{in:cancel} for the terms with $s\le R^{\frac{1}{4}}$. Put
$\psi(w):=\mathcal K(w,\tau-s+\alpha)g$. If $0\le u-w\le\sqrt R$, then
\begin{equation}\label{in:flat}
 \|\chi(\psi(w)-\psi(u,0))\|_{H^4_x}
       \lesssim_K R^{-\frac{3}{2}}\mathcal P_s(g).
\end{equation}

For the spatial difference and up to four derivatives, use the kernel at $w$ and the
bound for the derivatives of the phase, giving
\[
 C_K R^{-1}\left(R^{-1}+\sum_{j=1}^4(\frac{T_s}{R})^j\right)\mathcal P_s(g)
\]
in the local norm. For the difference of values at zero, the derivative of
$\frac{1-aw}{d_a(w)}$ is $-\frac{1}{d_a(w)^2}$. Indeed
\[
 -a d_a(w)-(1-aw)d_a'(w)=-ad-(1-ad)=-1,
\]
so the derivative is bounded by $C R^{-2}$ uniformly in $s$.  Including the derivative of the prefactor gives the bound
$C_K R^{-1}\sqrt R(R^{-1}+\frac{T_s^2}{R^2})\mathcal P_s(g)$.
This proves \eqref{in:flat}. We may use any sufficiently small positive
exponent in the exponential weight. Writing $c_u:=\psi(u,0)$ and subtracting
\eqref{in:cancel}, we obtain for the projected evolution of $\psi$
\begin{align*}
 &P I_1(\psi(u)-c_u)
   -i\int_0^u E(v)V I_1(\psi(u-v)-c_u)\dd v\\
 &\hspace{38mm}{}+i c_u\int_u^\infty E(v)V e_1\dd v .
\end{align*}
Here $P$ on a constant is defined locally by Lemma~\ref{loc}. For $u\ge\frac{\tau}{4}$ the
omitted part of the stationary integral contributes $O_K(\frac{\mathcal P_s(g)}{R L_R})$
since $\int_u^\infty k\lesssim\frac{1}{L_R}$. For $u-w\ge\sqrt R$ the same bound follows from
$\int_{\sqrt R}^\infty k\lesssim\frac{1}{L_R}$ and the uniform spatial estimate. For
smaller $u-w$ we use \eqref{in:flat}. Summing over the sources proves
\eqref{in:locest}. For bounded $R$ the initial $O(\zeta)$ energy bound suffices
since the projected group is uniformly bounded and the intervals have bounded
length.
\end{proof}

\subsubsection{Nonlinear evolution in the second time variable}
\begin{proof}[Conclusion of the proof of Theorem~\ref{outward}]
We now use Lemma~\ref{incident} to estimate the nonlinear evolution
from $q=-\tau$ to $q=0$. Write $Z,z$ for the radiation variables
of $U$ at $q=-\tau+u$ and put $Y:=PZ$ in the fixed coordinates at
unit scale. Put $\mathcal A_4:=\|\chi Z\|_{H^4_x}$ and
$H_*:=\|Z\|_{H^4_x}$. For $\omega$ near one the global and localized
$H^4_x$ norms of $Z$ and $Y$ are comparable by Lemma~\ref{loc}.

Fix large absolute constants $C_B,C_z$.
Choose $\theta$ small in terms of these constants, then $K$ large in terms of
$\theta$ and finally $r_1,\eps,h$ as above. On an initial subinterval of $0\le u\le\tau$
we assume
\begin{align}
 |\omega-1|&\le\theta,& |B|&\le C_B \frac{h}{K}+\theta \frac{1}{TL_T^2},&
 |D|&\le 3h^2+\theta^2 \frac{1}{T^2L_T^2},\label{in:boot1}\\
 H_*&\le\theta,& \mathcal A_4&\le \theta T^{-1},\nonumber\\
 \|\mathcal A_4\|_{L^2_u(J_R)}&\le\theta \frac{R^{-\frac{1}{2}}}{L_R},&
 \|C_4(z)\|_{L^2_u(J_R)}&\le C_z\theta R^{-1/2} .\label{in:boot2}
\end{align}
Here we intersect each $J_R$ with the subinterval under consideration. The
inequalities are strict initially by \eqref{in:entry}, \eqref{in:zt} and the weighted
estimates of the preceding subsections. In particular $h\le \frac{3}{KT}$ and $\zeta$ can be
made arbitrarily small at fixed $K$ and $r_1$.

For the scalars let $X:=\mathcal A_4+|B|+|D|$. The equations give
\[
 |D'|\le C X^3,\qquad |B'|\le C(|D|+X^2),\qquad
 |\omega'|\le C(|B|+X^2).
\]
By \eqref{in:boot1}--\eqref{in:boot2}, for $j=2,3$,
\[
 \int_{J_R} X^j\dd u
 \le C\left(\frac{\theta^j}{R^{j-1} L_R^2}
            +R(C_B\frac{h}{K}+3h^2)^j\right).
\]
For $\mathcal A_4^3$ we bound one factor in $L^\infty_u$ and the other two in
$L^2_u$. We sum over the preceding intervals with dyadic parameter $\gtrsim T$. The first sum is bounded by $C\theta^j \frac{1}{T^{j-1}L_T^2}$ and the
second by $C\tau(C_B\frac{h}{K}+3h^2)^j$. Thus
\begin{align*}
 |D|&\le (2+C \frac{C_B^3}{K^4})h^2+C\theta^3 \frac{1}{T^2L_T^2},\\
 |B|&\le C(1+\frac{C_B^2}{K^2})\frac{h}{K}+C\theta^2\frac{1}{TL_T^2},\\
 |\omega-1|&\le C(K^{-2}+\theta^2).
\end{align*}
To verify the last two bounds, put $b_h:=C_B\frac{h}{K}+3h^2$. To integrate the
modulation equations we use
\begin{align*}
 \int_0^u |D(-\tau+w)|\dd w
 &\lesssim \tau(h^2+\tau b_h^3)
             +\theta^3 T^{-1} L_T^{-2},\\
 \int_0^u |B(-\tau+w)|\dd w
 &\lesssim \tau(1+\frac{C_B^2}{K^2})\frac{h}{K}
             +\theta^2\sum_{R\ {\rm dyadic}}L_R^{-2}.
\end{align*}
Indeed $\sum_{R\gtrsim T}R^{-1}L_R^{-2}\lesssim T^{-1} L_T^{-2}$
over dyadic $R$. For the constant terms,
$\tau b_h^2\lesssim C_B^2 \frac{h}{K^3}$ and
$\tau^2 b_h^3\lesssim C_B^3 \frac{h}{K^5}$ for small $h$.
Use the first integral to estimate $B$, then the second for
$\omega$. The last series converges since $L_{2^n}\sim1+n$. Choose $C_B$ larger than
four times the absolute leading constant in the bound for $B$. These estimates improve
\eqref{in:boot1}.

For the radiation use
\begin{align*}
 (i\p_u-(H-1))Y&=P(I_1N_3(z)+\mathfrak f),&
 \|\chi^{-1}\mathfrak f\|_{H^4_x}&\lesssim \theta \mathcal A_4+X^2,\\
 (i\p_u+\Delta)z&=N_3(z)+\mathfrak g,&
 \|\chi^{-1}\mathfrak g\|_{H^4_x}&\lesssim \mathcal A_4+X^2 .
\end{align*}
We have used \eqref{lab} and its projection, retaining the original first
component in the cubic term. On each $J_R$ the source terms satisfy
\begin{align*}
 \|\chi^{-1}\mathfrak f(u)\|_{H^4_x}&\lesssim\theta^2 T^{-1},&
 \|\chi^{-1}\mathfrak f\|_{L^2_u H^4_x(J_R)}&\lesssim\theta^2 \frac{R^{-\frac{1}{2}}}{L_R},\\
 \|\chi^{-1}\mathfrak g\|_{L^2_u H^4_x(J_R)}&\lesssim\theta \frac{R^{-\frac{1}{2}}}{L_R},&
 \int_{J_R}\|N_3(z)\|_{H^4_x}\dd u&\lesssim C_z^2\frac{\theta^3}{R} .
\end{align*}
Indeed $X\lesssim\theta/T$ gives
$\|X^2\|_{L^2_u(J_R)}\lesssim\theta^2R^{-3/2}$.
For the cubic the product bound on unit cubes gives
$\|N_3(z)\|_{H^4_x}\lesssim H_* C_4(z)^2$, so the last bound
follows by \eqref{in:boot2}.

Apply \eqref{tr:smoothing} to the initial datum and
\eqref{endpointdual} with $m=4$, $F=\mathfrak f$ and $G=I_1N_3(z)$.
Summing over the dyadic intervals we obtain
\[
 H_*\lesssim\zeta+
 \theta^2\left(\sum_R\frac{1}{R L_R^2}\right)^{1/2}
 +C_z^2\theta^3\sum_R\frac1R
 \lesssim\zeta+\theta^2+C_z^2\theta^3 .
\]
For $\mathcal A_4$ use \eqref{in:entry} on $0\le u\le\frac{\tau}{4}$.
On the remaining portion of $J_R$ use \eqref{in:locest} and Duhamel's
formula. By \eqref{endpointdual} the cubic contribution is bounded
both pointwise and in local $L^2_u$ by
$C C_z^2\theta^3\sum_{R'\ge R}(R')^{-1}\lesssim C_z^2\theta^3/R$.

For $\mathfrak f$ the pointwise estimate follows by convolution
with $k$, since $(1+\tau-w)^{-1}\le T^{-1}$ for $w\le u$. For the local
$L^2_u$ estimate use \eqref{endpointdual} up to the right endpoint
of $J_R$. The norm of $\chi^{-1}\mathfrak f$ in $L^2_u H^4_x$ up
to this time is bounded by
$C\theta^2(\sum_{R'\ge R}1/(R'L_{R'}^2))^{1/2}
\lesssim\theta^2 R^{-1/2}/L_R$. Thus
\[
 \sup T \mathcal A_4+\sup_R\sqrt R L_R\|\mathcal A_4\|_{L^2_u(J_R)}
 \le C(\zeta+\theta^2+C_z^2\theta^3).
\]

For $C_4(z)$ we use the free Duhamel formula. The initial term
satisfies \eqref{in:freeest} and the cubic integral is $O(C_z^2\theta^3/R)$
in $H^4_x$. The source
$\mathfrak g$ on $J_R$ and $J_{2R}$ contributes $C\theta R^{-\frac{1}{2}}$ in
$L^2_u$ by Young's inequality, since truncating $d$ at $4R$ gives an $L^1_u$ norm
of order $L_R$. For earlier intervals $J_{R'}$, $R'\ge4R$, use the pointwise bound
\[
 C\sum_{R'\ge4R}(R')^{-1}\sqrt{R'}\|\chi^{-1}\mathfrak g\|_{L^2_u H^4_x(J_{R'})}
 \lesssim \frac{\theta}{R} .
\]
Consequently
$\sup_R\sqrt R\|C_4(z)\|_{L^2_u(J_R)}\le C(\zeta+\theta+C_z^2\theta^3)$.
Take $C\ge1$ larger than the constants in the last three
radiation estimates. The choices
\[
 C_z\ge8C,\qquad C(\theta+C_z^2\theta^2)\le\frac{1}{8},
 \qquad C\zeta\le\frac{\theta}{8}
\]
give $H_*\le\frac{\theta}{4}$ and
$\sup T \mathcal A_4+\sup_R\sqrt R L_R\|\mathcal A_4\|_{L^2_u(J_R)}\le\frac{\theta}{4}$.
The bound for $C_4(z)$ is at most $\frac{1}{2}C_z\theta R^{-1/2}$
in $L^2_u(J_R)$. The scalar bounds improve for $K$ sufficiently
large as above. In particular $|\omega-1|\le\theta$.
Thus \eqref{recon} gives an $H^1_x$ bound up to
$q=0$. The interval has finite length for each $h>0$, so
Section~\ref{sec:local} gives continuation in $X_N$ through zero.

\parahead{Return to physical time.}
For $b\le \frac{a}{2}$ it suffices to use the first conformal change of variables.
Indeed $s=\frac{t}{1+(a-b)t}$ tends to $(a-b)^{-1}\le\tau$.
The free profile of $\mathcal C_{b-a}v$ then converges in $X_N$
to $\mathcal L_{b-a}e^{-\frac{i\Delta}{a-b}}v((a-b)^{-1})$.

For $b>\frac{a}{2}$ we have $u_{\delta,b}=\mathcal C_{b-a}v$ up to time
\[
 t_*:=\frac{\tau}{b\tau-1}>\frac{1}{b} .
\]
Indeed, at $t_*$ the denominator $1-(b-a)t_*=\frac{1}{b\tau-1}$ is positive and $\frac{t_*}{1-(b-a)t_*}=\tau$. For $t\ge t_*$ use the conformal expression
\[
 (1-bt)^{-1}e^{-\frac{ib|x|^2}{4(1-bt)}}\,
 U\left(\frac{t}{1-bt},\frac{x}{1-bt}\right).
\]
Here $q=t/(1-bt)$ increases from $-\tau$ to $-1/b\in(-\tau,0)$.
Just to the right of $t_*$, substitution of the formula for $U$ gives
$(1-bt)(1+aq)=1-(b-a)t>0$ and $q/(1+aq)=t/(1-(b-a)t)$.
With $d:=1-bt$ the coefficient of $i|x|^2/4$ in the combined phase is
\[
 -\frac b d+\frac{a}{d^2(1+aq)}
 =\frac{-b(1+(a-b)t)+a}{d(1+(a-b)t)}
 =\frac{a-b}{1+(a-b)t}.
\]
Thus the two formulas agree on the overlap.

The free identity \eqref{free-conformal} extends to $d<0$ with
the signed factor $1/d$. Indeed, the transformed kernel has prefactor
$\frac{1}{4\pi i d q}=\frac{1}{4\pi i t}$ and
\[
 -\frac{b|x|^2}{4d}+\frac{|\frac{x}{d}-y|^2}{4q}
  =\frac{|x-y|^2}{4t}-\frac{b|y|^2}{4}.
\]
By density and boundedness on $X_N$ at each regular time,
we may apply the identity to $e^{-iq\Delta}U(q)$. Since $-1/b$
is an interior time for $U$, we obtain
\[
 e^{-it\Delta}u_{\delta,b}(t)=\mathcal L_b e^{-iq\Delta}U(q)
 \longrightarrow\mathcal L_b e^{i\Delta/b}U(-1/b)
 \quad\text{in }X_N\quad(t\to\infty).
\]
This proves scattering for the remaining quadratic phases.
\end{proof}

\section{Motion of the center and finite-time blow-up}\label{generalentry}
We first extend the comparison of Section~\ref{sec:radial} to
nonradial data. Even in the frame in which the reference soliton
has zero limiting velocity, the center may move by much more than
the final scale $h$. To estimate the contribution at time $t$ of
a source at time $s$, we measure the displacement of the center
from $s$ to $t$ relative to the earlier scale $\ell(s)$.

For $\delta=h^2$ and $b=0$ we still have to pass from
$\ell(t_e)=h$ to finite-time blow-up. The mixed terms in the
equation for $B$ have no sign. By averaging the local radiation
over a fixed interval of rescaled time, we obtain a blow-up
criterion in $H^1_x$ which bounds the remaining lifespan by
a constant times $\ell(t_e)^2/B(t_e)$, see
Proposition~\ref{exitcrit}. We then determine the effect of
restoring the quadratic phase on the lifespan.

For the comparison with the reference solution take $N\ge12$.
With $b=b(f)$ and $v,\delta$ as in \eqref{hyper}, we have
\[
 f_\delta=\mathcal G_{-v}\mathcal L_{-b}f,\qquad
 F_\beta(f_\delta)=F_B(f_\delta)=0,\qquad F_D(f_\delta)=\delta .
\]
Near $\mathcal L_{b_0}Q$ we first apply these coordinates to
$\mathcal L_{-b_0}f$ and add $b_0$ to the resulting phase parameter.
Subtracting $\delta$ from $D(0)$ with all other coordinates fixed
gives $f_*\in\cM$ with zero limiting velocity. By \eqref{recon},
$f_\delta-f_*$ is a multiple of $\Phi_A$ in the initial soliton frame.

If $u$ is the solution with initial datum $\mathcal L_b f_\delta$, then
\[
 u_v(t,x)=e^{iv\cdot x-it|v|^2}u(t,x-2tv),\qquad
 e^{-it\Delta}u_v(t)=\mathcal G_v e^{-it\Delta}u(t)
\]
give the solution with datum $f$ and its free profile. The Galilean transformation
preserves the lifespan, the local mass criterion, the $L^4_{t,x}$ norm and
scattering in $X_N$. Differentiating in $x$ gives
\[
 \big|\|\nabla u_v(t)\|_{L^2_x}-\|\nabla u(t)\|_{L^2_x}\big|
 \le |v|\|u(t)\|_{L^2_x}=|v|\|f\|_{L^2_x}.
\]
In what follows $x_c$ denotes the center to avoid confusion
with the quadratic phase parameter $a=Kh$ in Section~\ref{incoming}.

\pagebreak[3]
\begin{samepage}
\begin{proposition}\label{nonradialcompare}
Let $N\ge12$ and let $f_*\in\cM$ have zero limiting velocity.
Assume $\|f_*-Q\|_{X_N}\le\eps$ with $\eps$ sufficiently small.
Vary $D(0)$ as in Section~\ref{tr:main}, keeping also $a_0,\beta_0$ fixed.
\begin{enumerate}
\item For $\delta<0$ sufficiently small in absolute value, the
solution with initial datum $\mathcal L_b f_\delta$ scatters
forward in $X_N$ for every $b\in\R$, with the same uniformity
as in Theorem~\ref{outward}.

\item For $\delta=h^2>0$ sufficiently small, the solution $u$ with
initial datum $f_\delta$ satisfies $\ell(t_e)=h$ at some time $t_e$.
Set $a_e:=x_c(t_e)$, $\beta_e:=\beta(t_e)$ and $\gamma_e:=\gamma(t_e)$.
Define $w_e$ by
\[
 h e^{-i\gamma_e-ih\beta_e\cdot y}u(t_e,a_e+hy)=Q(y)+w_e(y).
\]
Then
\[
 t_e\sim h^{-1},\qquad
 B(t_e)\sim h,\qquad \|w_e\|_{H^1_y}\lesssim\eps+o_h(1).
\]
\end{enumerate}
\end{proposition}
\end{samepage}

\subsection{The center and the boost up to the first rescaling}

Write $d:=1-Kht,\ \vartheta:=K\frac{h}{d},\ \tau:=\frac{t}{d}$. Before
multiplication by the quadratic phase the reference parameters are
$\Omega_c=\frac{\omega_*(\tau)}{d^2},\ X=d x_{c,*}(\tau),\ V=\frac{\beta_*(\tau)}{d}$.
Since
\[
 -\vartheta \frac{|x|^2}{4}
 =-\vartheta \frac{|X|^2}{4}-(\frac{\vartheta}{2})X\cdot(x-X)
                       -\frac{\vartheta|x-X|^2}{4},
\]
we absorb the first two terms in the phase and boost. We impose the six
orthogonality conditions after multiplication by $e^{-i\vartheta
\frac{|x-X|^2}{4}}$. In addition to the radial modulation formulas we obtain
\[
 x_{c,c}=X+O(h^2+h\eps k),\quad
 \beta_c=V-\vartheta \frac{X}{2}+O(h^2+h\eps k),\quad
 \gamma_c=\gamma_*(\tau)-\vartheta \frac{|X|^2}{4}+O(h).
\]
The first variation $-i|y|^2\frac{Q_{\Omega_c}(y)}{4}$ is even. In particular
$\int |y|^2 Q_{\Omega_c}\p_j Q_{\Omega_c}=0$ for $j=1,2$. Thus the errors in
the center and boost are at least quadratic in the phase parameter or contain a
factor of the local perturbation. The
orthogonalization, scale and projection errors obey the same
bounds after one local time derivative in order $m-1$ as in the proof of
Lemma~\ref{tr:early}.

Since $D$ is invariant under phase rotations and Galilean transformations,
we remove the constant and linear phases before estimating $D_c$.
Differentiating the errors in the center and boost gives $O(h^2+h\eps k)$.
Indeed, when the derivative falls on the phase of the local perturbation,
the resulting $O(\eps k)$ term is multiplied by $h$. For the leading term in the dilation of $Z_*$ we use one
spatial derivative and the preceding scaling estimate.

The changes
to the kernels are conjugations of localized operators. The leading
local bound $\p_tY_c=O(\frac{W}{T})$ and the estimates on $B_c,D_c$
are unchanged. Here $|\beta_c|\lesssim_K \eps^2 j+h\eps+h^2$,
$|x_{c,c}'|\lesssim_K W$ and $|\beta_c'|\lesssim_K W^2$.

We supplement the initial bootstrap assumptions by $\frac{|\Delta\beta|}{h^2T}$
and $\frac{|\Delta x_c|}{h^2T^2}$. Let $F$ denote either initial coordinate
$a_0$ or $\beta_0$. Along the curve $f_r$ of Lemma~\ref{tr:early},
$F(f_r)$ is constant. In the localized pairings defining $F$,
differentiating the phase inserts $-\frac{i}{4}|x|^2$, which is
absorbed by the exponential weights. Thus, for $0\le\frac{r}{\delta}\le1$,
\[
 \big|\p_r F(\mathcal L_{Kh}f_r)\big|
 =\left|\int_0^{Kh}\p_b\p_r F(\mathcal L_b f_r)\dd b\right|
 \lesssim_K h .
\]
Integration from $0$ to $\delta$ bounds both initial differences
by $C_K h|\delta|=C_K h^3$. In the original coordinates, varying the
translation or boost changes the linear coefficient by $O(h^2 T^2)$, and $\Delta |\beta|^2=O(h^2TW)$.
In particular $|\Delta(\gamma'-\omega)|$ has the bound used in Lemma~\ref{tr:early}.

At fixed phase the quadratic term $\mathfrak e_2$ in the boost equation
satisfies the same estimates as $\mathfrak b_2$, with reference amplitude
derivative $O(W^2/T)$. Apply \eqref{phaseparts} to each term
with $r\ne0$, using $|\Psi|\lesssim h^2T^3$ and
$|\Delta\gamma'|\lesssim h^2T^2$. There is no $2\omega D$ term. The estimate for
$\Delta c_0$ is that for $\Delta\mathfrak w$. Thus
\[
 |\Delta\beta|\le o_*(1) h^2T,\qquad
 |\Delta x_c|\le o_*(1) h^2T^2 .
\]
Here we choose the parameters as in Lemma~\ref{tr:early}. We can make
$|x_c(t_1)|+\frac{|\beta(t_1)|}{h}$ arbitrarily small by decreasing
$r_1,\eps,h$ successively at fixed $K$. Decreasing $h$ alone need not suffice.

\subsection{Displacement of the center under rescaling}

We center the instantaneous norms at $x_c(t)$. On each interval
and its predecessor we use the same coordinates $x=X+\mu y$,
where $\mu$ and $X$ are the scale and center at the left endpoint
of the current interval. Thus the change of spatial variables
introduces no time derivative of the center.

Suppose for now that $\ell|\beta|\le C_\beta h$. With
$\dd s=\ell^{-2}\dd t$ and $\mathcal A_m$ the local radiation norm
centered at $x_c(t)$, we claim that the equations
for $B,D,\ell$ are unchanged and
\[
 \ell|\beta_s|+\ell^{-1}|(x_c)_s-2\ell^2\beta|\le C(h+\mathcal A_m)\mathcal A_m.
\]
Indeed, after removal of the boost, uniqueness in the modulation equations
forces the odd components of the modulation vector field to vanish on radial
combinations of generalized null vectors.
Their derivatives in the radiation are $O(h+\mathcal A_m)$ since the nonlinear
terms vanish quadratically. Conjugation by the rescaled boost is
bounded on the weighted local norms.

To compute the two velocities at
$t=t_*$ we use a fixed change of frame. Freeze
$\mu=\ell(t_*)$, $X=x_c(t_*)$, $V=\beta(t_*)$ and use
$v=(t-t_*)/\mu^2$. Since $\dd s/\dd v=\mu^2/\ell^2=1$ at $v=0$,
the derivatives of the center and boost in this frame are
\begin{align*}
 \left.\frac{\dd}{\dd v}\frac{x_c(t)-X-2V(t-t_*)}{\mu}\right|_{v=0}
  &=\left.\ell^{-1}\big((x_c)_s-2\ell^2\beta\big)\right|_{t=t_*},\\
 \left.\frac{\dd}{\dd v}\big(\mu(\beta(t)-V)\big)\right|_{v=0}
  &=\left.\ell\beta_s\right|_{t=t_*}.
\end{align*}
The fixed dilation preserves $B$ and $D$ at all times. No derivative
of a rescaling parameter enters the radiation equation.

As long as $\mathcal A_m\le M_\infty h$, $|(x_c)_s|\le (2 C_\beta+1)h\ell$
after shrinking $h$ for the fixed bootstrap constants. Consequently
on two adjacent intervals at scale $\mu$ the center moves by
$O_{C_\beta}(\theta\mu)$ and the rescaled boost is $O_{C_\beta}(h)$. For the
additional initial interval we use the estimates on
$[\frac{t_1}{2},t_1]$.

In \eqref{lab} the rescaled parameters for a fixed frame $(\mu,X)$ are
$(\mu^2\omega,\frac{x_c-X}{\mu},\mu\beta)$ and phase velocity $\mu^2\gamma'$. The
phase velocity differs from $\mu^2\omega$ by $O(h^2+\mathcal A_m^2)$ according
to the rescaled equation \eqref{vel}. Therefore the frozen equation has the same inverse and
localized error estimate with coefficient $C_{C_\beta}\theta$
on $\mathcal A_m$, since $h\mathcal A_m\lesssim h^2+\mathcal A_m^2$. The upper scalar equation
in translated coordinates is unchanged.

Consider the contribution of a source at time $s'$ centered at $X'$ on scale
$\nu$ to the solution at time $s$ near $X$ on scale $\mu$.
To apply the weighted estimate of Section~\ref{tr:main} we need
$|X-X'|\lesssim\nu$ uniformly in the number of intervals.
In the contracting regime this follows from
\[
 |X-X'|\lesssim_{C_\beta}\int_{s'}^s h\ell(v)\dd v
 \le \ell(s')\int_{s'}^s h e^{-c_0h(v-s')}\dd v
 \le\frac{\ell(s')}{c_0}\lesssim\nu .
\]
On the preceding compact interval use $h(s-s')\lesssim1$ and
the upper and lower bounds on $\ell$. For sources before the first rescaling we
may thus take $X'=0$ and $\nu=1$. In the new variables the source is
$\frac{\mu}{\nu}g(z)$, where $z:=\frac{X-X'}{\nu}+\frac{\mu}{\nu}y$.
Since $|X-X'|\lesssim\nu$, we have
\[
 2+|y|\lesssim (1+\frac{\nu}{\mu})(2+|z|),\qquad
 w(y)\lesssim (1+|\log(\frac{\nu}{\mu})|^2)w(z).
\]
Using $\p_{y_j}=(\mu/\nu)\p_{z_j}$ and $\dd y=(\nu/\mu)^2\dd z$
gives, for each multi-index $\kappa$ in the weighted estimate,
\[
 \left\|w(y)\p_y^\kappa\left[\frac{\mu}{\nu}g(z)\right]\right\|_{L^1_y}
 \lesssim \left(\frac{\mu}{\nu}\right)^{|\kappa|-1}
 \left(1+\left|\log\frac{\nu}{\mu}\right|^2\right)
 \|w\p^\kappa g\|_{L^1_z}.
\]
Here $\mu\lesssim\nu$. Translation preserves the unweighted
norms and does not change the time gaps. The lower component
is localized at distance $O_{C_\beta}(\theta)$ from the frozen
center, so its exponential weight changes by a bounded factor.
These estimates give \eqref{tr:windowbounds} with constants
independent of the number of intervals.

Finally $\int_{J_j} \mathcal A_m\dd s\lesssim M_A\frac{\mu_j^\alpha}{L}$, hence
\[
 |\beta(t)|\le |\beta(t_1)|+
 C h M_A \frac{\mu^{\alpha-1}}{L},\qquad \mu\sim \ell(t).
\]
Indeed, with a bounded number of intervals per dyadic scale,
the sum in this estimate satisfies
\[
 \sum_{\nu\gtrsim\mu}\nu^{\alpha-1}
 \lesssim_{\theta}\mu^{\alpha-1}
           \sum_{k\ge0}2^{-k(1-\alpha)}
 =\frac{\mu^{\alpha-1}}{1-2^{\alpha-1}}.
\]
We choose $C_\beta$ larger than twice the product of the initial bound and the
upper bound for $\ell$. We then fix $\theta$. This strictly improves the
bootstrap uniformly for $\ell\ge h$, and at $\ell=h$ even the
physical boost is $O(h+\frac{h^\alpha}{L})=o_h(1)$.
On compact intervals the preceding choice of parameters makes
$\sup(|x_c|+\frac{|\beta|}{h})$ arbitrarily small. For $\delta<0$ the bounds on
$hs$ and the upper and lower bounds on $\ell$ depend only on $K$. Thus the
coefficient of the initial value is independent of $r_1$.

\subsection{The center and the boost after the second conformal transformation}

For nonradial data we must retain the reflection $\mathcal Rg(x):=g(-x)$.
At $q=-\tau$ we have $U=-\mathcal L_a\mathcal Rv(\tau)$.
Thus $z(-\tau)=-\mathcal L_a\mathcal Rz_v(\tau)+O_{\rm exp,K}(h^2)$,
$x_{c,U}=-x_{c,v}+O_K(h^2)$ and
$\beta_U=-\beta_v+a \frac{x_{c,v}}{2}+O_K(h^2)$.
Indeed, throughout the overlap the dilated center is
$X=d_q x_{c,v}$ and the dilated boost is $\frac{\beta_v}{d_q}$.
Writing $x=X+y$, the phase supplied by the signed change is
\[
 \pi+\frac{a|X|^2}{4d_q}
       +\frac{aX\cdot y}{2d_q}+\frac{a|y|^2}{4d_q}.
\]
The linear term adds $a \frac{x_{c,v}}{2}$ to the boost.
The residual centered quadratic phase adds $-a I d_q \frac{\ell_v^2}{4}$ to $B_v$
up to $O_K(h^2)$. Its first variation at the solitary wave is even and purely
imaginary, so the corrections from the two odd tests are $O_K(h^2)$. Reflection commutes with
the fixed unboosted groups, quadratic phases and projections centered at the origin in
the incoming estimates, conjugates each boost to its negative and preserves the
weighted norms.

In \eqref{in:cancel} the function being tested is constant even for
nonradial incoming data. The projection of a constant is radial and the resolvent
calculation is unchanged. The test calculations on $[-\tau,-\frac{3\tau}{4}]$ use spatial
dilation, reflection, and expansion about the instantaneous center, just as at
$-\tau$. In particular \eqref{in:entry} holds.

The compact center bound allows all
exponential weights there
to be taken at the origin. Choose the earlier smallness thresholds
so that $|\beta_U(-\tau)|\le \frac{h}{K}$, $|x_{c,U}(-\tau)|\le K^{-2}$.
This does not require $\zeta$ to absorb an error at fixed $r_1$.

For $U$ we supplement the bootstrap assumptions by $|x_c|\le\theta$ and
$|\beta|\le C_B\frac{h}{K}+\theta \frac{1}{TL_T^2}$.
Set $X:=\mathcal A_4+|B|+|D|$. The dyadic estimates for $X^2$ and
$|\beta'|+|x_c'-2\beta|\lesssim X^2$ imply
\[
 |\beta|\le (1+C \frac{C_B^2}{K^2})\frac{h}{K}+C\theta^2\frac{1}{TL_T^2},\qquad
 |x_c|\le C(K^{-2}+\theta^2).
\]
Indeed, let $\tau=2/(Kh)$ and $q=-\tau+u$, so that $T=1+\tau-u$.
Summing the quadratic estimates over the preceding dyadic intervals yields
\[
 \int_0^u X^2\dd v
 \lesssim C_B^2\frac{h^2}{K^2}\tau
     +\theta^2\sum_{R\ge \frac{T}{2}}\frac{1}{R L_R^2}
 \lesssim C_B^2\frac{h}{K^3}+\theta^2\frac{1}{TL_T^2}.
\]
For the displacement we use
\[
 \int_0^u|\beta(v)|\dd v
 \lesssim \frac{h\tau}{K}
  +\theta^2\int_1^{1+\tau}\frac{\dd r}{r\log^2(2+r)}
 \lesssim K^{-2}+\theta^2 .
\]
Choose $C_B>2$, then $\theta$ small and $K$ sufficiently
large so that $1+CC_B^2K^{-2}<C_B$ and
$C(K^{-2}+\theta^2)<\frac{\theta}{2}$. The coefficient
$C\theta^2$ in the bound on $\beta$ is at most $\frac{\theta}{2}$.
This improves both bounds strictly. The localized linear
errors in the projected equation are therefore $O(\theta \mathcal A_4)$. The
cancellation for a constant incoming wave uses only the radial symmetry of the
potential about the origin.

\begin{proof}[Completion of the proof of Proposition~\ref{nonradialcompare}]
Since translations and Galilean transformations preserve $B,D$,
we compute their derivatives in a fixed frame in which the center
and boost vanish at the time of evaluation. In particular \eqref{tr:reduced} holds with the same errors.
For $\delta>0$ the bounds on $p$ and $\log\ell$ in
Section~\ref{tr:main} give $t_e\sim h^{-1}$ and $B(t_e)\sim h$.
After removing the boost in the definition of $w_e$ we have
\[
 \|w_e\|_{H^1_y}\lesssim H_*+|B_e|+|D_e|+\mathcal A_m(t_e)^2
             \lesssim\eps+o_h(1)
\]
by \eqref{recon}, \eqref{mcharge} and \eqref{tr:windowbounds}.

For $\delta<0$ we have continued $U$ to $q=0$. At $q=-\tau$
we have $U(-\tau,x)=-\mathcal L_a v(\tau,-x)$. The reflection
cancels the reflection in the formula for $\mathcal C_b U$ at
$t_*$. Thus for $b>a/2$ the limiting free profile is
$\mathcal L_b e^{i\Delta/b}U(-1/b)$, whereas for $b\le a/2$ it is
$\mathcal L_{b-a}e^{-i\Delta/(a-b)}v(1/(a-b))$ by
Section~\ref{incoming}. Both limits hold in $X_N$.
\end{proof}
\subsection{Finite-time concentration without radial symmetry}\label{nonradialexit}

Merle and Rapha\"el~\cite[(65)--(66) and proof of Proposition~6, Step~1]{MR1}
integrate a local virial estimate between times at which the soliton
scales have a prescribed ratio. This choice of intervals goes back to
Martel and Merle~\cite[(40)]{MMprofile} for the critical gKdV equation.
Here we fix the length $J$ of each interval after rescaling at its left
endpoint. We use the dispersive estimate \eqref{local-propagator} for the
linearized flow to gain a factor $1/\log(2+J)$ in the time average
\eqref{exitavg}. This allows us to absorb the mixed terms in the equation for $B$.

For a nonzero solution set $m_u:=\|u\|_{L^2_x}^2$,
$P_u:=\Ima\int_{\R^2}\bar u\nabla u\dd x$,
$E_G:=E(u)-\frac{|P_u|^2}{2m_u}$ and $e:=|E_G|$.
At any modulation time let $\ell:=\omega^{-1/2}$ and write
\[
 u(t,x)=\ell^{-1}e^{i\gamma+i\beta\cdot(x-a)}(Q+w)\left(\frac{x-a}{\ell}\right),
\]
where $w$ satisfies the six conditions in Section~\ref{mod} at
unit scale. We evaluate $A,B,D$ in this frame, with the subscript $e$
denoting evaluation at $t_e$.

\begin{proposition}\label{exitcrit}
There exists an absolute constant $c_{\rm exit}>0$ with the
following property. Let $u$ be an $H^1_x$ solution of \eqref{nls}
with mass $m_u>M$. Suppose that at time $t_e$ the decomposition
above satisfies
\[
  \|w_e\|_{H^1_y}\ll 1,\qquad
  B_e>0,\qquad \ell_e^2 e\le c_{\rm exit}B_e^2.
\]
Then $u$ blows up at a finite time $T>t_e$ and
\[
 T-t_e\lesssim \frac{\ell_e^2}{B_e},\qquad
 \lim_{t\uparrow T}(T-t)\|\nabla u(t)\|_{L^2_x}=0.
\]
\end{proposition}

\begin{proof}
\parahead{Radiation energy and its local time average.}
On $\Ran P$ with the inner product $(\cdot,\cdot)_\sigma$ used
in \eqref{tr:smoothing}, write $H_+:=(H-1)|_{\Ran P}$ and
let $C_\chi f:=\chi f$. Then $H_+$ is nonnegative and self-adjoint,
$C_\chi^*=P\sigma\chi$ and $e^{-ivH_+}f=E(v)f$ on this subspace.
For $g=(g_1,g_2)^t\in\Ran P\cap H^1_x$ set
\[
 X(g)^2:=\tfrac12\pair{\sigma(H-1)g}{g}
        =\tfrac12\|H_+^{1/2}g\|_\sigma^2 .
\]
Indeed, adding a large multiple of $\|g\|_\sigma^2$ to the form
gives a norm squared equivalent to $\|g\|_{H^1_x}^2$ on
$\Ran P\cap H^2_x$. Its closure has domain $\Ran P\cap H^1_x$
since $P$ is bounded on $H^1_x$.

We prove, for an absolute constant $C$,
\begin{align}
 X(g)^2&\sim\|\nabla g\|_{L^2_x}^2+\|g_2\|_{L^2_x}^2
             +\|\chi g\|_{L^2_x}^2,\label{exitcoerc}\\
 \frac1J\int_0^J\|\chi e^{-ivH}g\|_{L^2_x}^2\dd v
 &\le\nu(J) X(g)^2,\qquad
 \nu(J):=\frac{C}{\log(2+J)},\quad J\ge1 .\label{exitavg}
\end{align}
To pass from $L^2_x$ to the energy we need one inverse power
of $H_+$ in the $TT^*$ kernel. For $\rho>0$ and $v\ge0$ we have
\[
 C_\chi e^{-ivH_+}(H_+ +\rho)^{-1}C_\chi^*
 =i\int_0^\infty e^{-is\rho} C_\chi e^{-i(v+s)H_+}C_\chi^*\dd s .
\]
In fact, inserting $e^{-\eta s}$ on the right gives the resolvent
$(H_+ +\rho-i\eta)^{-1}$ in place of $(H_+ +\rho)^{-1}$. For fixed
$\rho>0$ the resolvents converge in operator norm as $\eta\downarrow0$.
On the right \eqref{local-propagator} gives the integrable
majorant $C k(v+s)$ for the operator norm, so we can pass to the
limit in each pairing. Taking adjoints for $v<0$ gives, uniformly in $\rho$,
\[
 \|C_\chi e^{-ivH_+}(H_+ +\rho)^{-1}C_\chi^*\|_{L^2_x\to L^2_x}
 \lesssim\int_{|v|}^\infty k(s)\dd s\lesssim\frac1{\log(2+|v|)} .
\]

At $v=0$ this bounds $\|C_\chi(H_+ +\rho)^{-1/2}\|^2$. Applying the
operator to $(H_+ +\rho)^{1/2}g$ and letting $\rho\downarrow0$ gives
$\|\chi g\|_{L^2_x}^2\lesssim X(g)^2$. Since
\[
 2X(g)^2=\|\nabla g\|_{L^2_x}^2+2\|g_2\|_{L^2_x}^2
                 +\pair{\sigma Vg}{g},\qquad
 |\pair{\sigma Vg}{g}|\lesssim\|\chi g\|_{L^2_x}^2,
\]
we obtain \eqref{exitcoerc}.

On $[0,J]$ put $T_\rho f(v):=C_\chi e^{-ivH_+}(H_+ +\rho)^{-1/2}f$.
The kernel of $T_\rho T_\rho^*$ is the same operator with $v$
replaced by $v-s$. Young's inequality gives
\[
 \|T_\rho T_\rho^*\|_{L^2_{v,x}\to L^2_{v,x}}
 \lesssim\int_0^J\frac{\dd v}{\log(2+v)}
 \lesssim\frac{J}{\log(2+J)},
\]
where we split at $\sqrt J$. By $\|T_\rho\|^2=\|T_\rho T_\rho^*\|$,
applying $T_\rho$ to $(H_+ +\rho)^{1/2}g$ yields
\[
 \int_0^J\|\chi e^{-ivH}g\|_{L^2_x}^2\dd v
 \lesssim\frac{J}{\log(2+J)}\big(2X(g)^2+\rho\|g\|_\sigma^2\big),
\]
since $e^{-ivH}g=e^{-iv}e^{-ivH_+}g$. Letting $\rho\downarrow0$
proves \eqref{exitavg}.

\parahead{Instantaneous bounds.}
In these estimates $y:=\frac{x-a}{\ell}$ denotes the normalized space variable.
Now let $g:=P\vct w$, $X:=X(g)$, $U:=\|\chi g\|_{L^2_y}$, and
$W^2:=B^2+X^2+\ell^2e$. Write $\mu$ for a small upper bound on
$\|w\|_{H^1_y}+\ell\sqrt e$ during a continuation argument.
Energy in the normalized frame satisfies
\[
 E(Q+w)=\ell^2 E_G+\frac{|\Ima\int\bar w\nabla w|^2}{2m_u}.
\]
In fact
\[
 \ell(P_u-m_u\beta)=P_{Q+w}
   =-2\int (\Ima w)\nabla Q+P_w=P_w
\]
by orthogonality. Subtracting the kinetic energy of the mean
velocity gives the identity.

Expand the energy using
\eqref{mcharge} to get
\[
 E(Q+w)=-D+\frac{1}{4}\pair{(\sigma H-\mathscr S_1)\vct w}{\vct w}
       -\int Q(\Rea w)|w|^2-\frac{1}{4}\int |w|^4 .
\]
We compute the quadratic term. By \eqref{recon} the continuous
part of $\vct w$ is $g+\cJ g$. The two branches are orthogonal for the form
$\sigma H-\mathscr S_1=\sigma(H-S_1)$, and
$\cJ$ gives equal real quadratic forms on them. Their total
contribution is $\frac{1}{2}\pair{\sigma(H-1)g}{g}=X^2$.

On the generalized kernel the real and imaginary parts are orthogonal for this form.
With $\Phi_B:=i\frac{cQ-R}{I}$ its imaginary contribution is
\[
 \frac{B^2}{2I^2}\,(L_-(R-cQ),R-cQ)
   =\frac{2B^2}{I},
\]
independently of $c$. The real component $A\Phi_A$ contributes $O(A^2)$.

We have
$\|\nabla w\|_{L^2_y}+\|\chi w\|_{L^2_y}\lesssim |A|+|B|+X$,
and $A-D=O((|A|+|B|+X)^2)$ by localization.
For $c>0$ small, Sobolev embedding and the Gagliardo--Nirenberg
inequality give
\begin{align*}
 \int Q |w|^3 &\lesssim\|e^{-c\la y\ra}w\|_{H^1_y}^3
                     \lesssim (|A|+|B|+X)^3,\\
 \|w\|_{L^4_y}^4+|P_w|^2&\lesssim\|w\|_{L^2_y}^2\|\nabla w\|_{L^2_y}^2
                     \lesssim\mu^2\|\nabla w\|_{L^2_y}^2.
\end{align*}
Since $|A|+W\lesssim\mu$, the energy identity now gives
$|D|\lesssim W^2+A^2$. Hence $|A|\le |D|+C(|A|+W)^2
\lesssim W^2+\mu|A|$. Absorbing the last term and substituting
$|A|\lesssim W^2$ in the energy identity, we obtain
\begin{equation}\label{exitenergy}
 |A|+|D|\lesssim W^2,\qquad
 D=\frac{2B^2}{I}+X^2-\ell^2E_G+O(\mu W^2).
\end{equation}
In particular
\begin{equation}\label{exitmass}
 W^2\lesssim m_u-M+\ell^2e,\qquad
 \|w\|_{H^1_y}^2\lesssim m_u-M+\ell^2e .
\end{equation}
Indeed $D\le \frac{m_u-M}{2}$ by positivity of $\mathscr S_1$ on both
branches and its vanishing on the generalized kernel. Use also
$\|w\|_{L^2_y}^2=m_u-M-2A$.

With $\dd s=\ell^{-2}\dd t$, the equations of Section~\ref{mod} give
\begin{align}
 (\log \ell)_s&=-\frac{4B}{I}+O(W^2),\quad |D_s|\lesssim W^3,\nonumber\\
 B_s&=2D-\frac{4B^2}{I}+O(|B|U+U^2+W^3).\label{exitode}
\end{align}
To derive \eqref{exitode}, fix the time of evaluation and apply
a constant dilation and a Galilean transformation. In these variables
the localized $H^1_y$ norms of the perturbation are $O(W)$. Thus the
cubic terms in \eqref{drhs}, paired with the smooth tests or the
localized operators, are $O(W^3)$.

In \eqref{brhs} the
quadratic terms after substitution of \eqref{mcharge} involve only
undifferentiated perturbations paired with exponentially decreasing
coefficients or kernels. The term containing $c_0\cdot\nabla q$
has degree at least three. Thus a factor from the continuous spectral subspace
contributes at most $U$ to each quadratic term. The coefficient of $B^2$ is
determined by the exact conformal solution as in \eqref{tr:scaled}.

For $H^1_x$ data, approximate in $C_tH^1_x$ by smooth solutions
on a compact interval of modulation. The six modulation parameters
converge uniformly and the normalized perturbations converge in
$C_t H^1_y$. For each approximant cancel the identity term paired
with $i\mathcal W$ in \eqref{drhs} as in Section~\ref{mod}.

The remaining terms are continuous in the exponentially weighted
local $H^1_y$ norms. In particular, \eqref{mcharge} gives continuity
of $D$ and the commutator following \eqref{drhs} requires no first moment.
Thus the right-hand sides converge uniformly. Passing to the limit in
the integral equations gives \eqref{exitode} without differentiating
the Galilean action on $H^1_x$.

\parahead{Averaging the equation for $B$.}
Write $\ell_j:=\ell(t_j)$ and similarly for the other parameters.
In a fixed frame normalize $\ell_j=1$, $a_j=\beta_j=\gamma_j=0$ and put
$v:=(t-t_j)/\ell_j^2$. Fix $J$ large independently of the data.
In the original variables we claim that for $0\le v\le J$,
\begin{equation}\label{exitwindow}
 W\lesssim W_j,\quad \frac{\ell}{\ell_j}=1+O_J(W_j),\quad
 B-B_j=O_J(W_j^2),\quad D-D_j=O_J(W_j^3).
\end{equation}
Assume on a subinterval starting at $v=0$ that
$\ell/\ell_j\in[1/2,2]$, $W\le C_0 W_j$ and
$\|w\|_{H^1_y}+\ell\sqrt e\le\mu$. Since
$\dd s/\dd v=(\ell_j/\ell)^2$, integration of \eqref{exitode}
gives the last three estimates in \eqref{exitwindow} with constants
depending on $C_0$ and $J$. In particular, by \eqref{exitenergy},
\[
 W^2\lesssim |D_j|+C_{J,C_0}W_j^3+4\ell_j^2e
        \lesssim (1+C_{J,C_0}W_j)W_j^2 .
\]
Fix $C_0$ large, then take $\mu$ small depending on $C_0,J$. This gives
$W\le C_0W_j/2$ and $|\ell/\ell_j-1|\le1/4$.
By \eqref{exitmass},
$\|w\|_{H^1_y}+\ell\sqrt e\lesssim(m_u-M+4\ell_j^2e)^{1/2}$,
which is at most $\mu/2$ for sufficiently small $m_u-M+\ell_j^2e$.

In the fixed frame \eqref{vel} gives $|\beta|+|a|\lesssim_J W_j^2$
and $|\gamma-v|\lesssim_J W_j$. Thus the $H^1_x$ norm stays bounded,
and the orthogonality conditions still determine the parameters.
Local existence and the strict inequalities above extend the estimates
to $v=J$.

Denote the solution in these fixed coordinates by $u^{(j)}$ and put
$f(v):=e^{-iv}u^{(j)}(v)-Q$. Thus
$\|\nabla f\|_{L^2_y}+\|\chi f\|_{L^2_y}\lesssim_J W_j$ and $\|f\|_{L^2_y}\lesssim1$,
using \eqref{exitwindow}, the parameter bounds and the reconstruction.
The nonlinear remainder in the equation for $f$ has $L^2_y$ norm
$O_J(W_j^2)$ by the local $H^1_y$ bound and
$\|f\|_{L^6_y}^3\lesssim\|f\|_{L^2_y}\|\nabla f\|_{L^2_y}^2$.
Duhamel's formula gives
\[
 P\vct f(v)=e^{-ivH}g_j+O_{L^2_y,J}(W_j^2).
\]
Moreover $\|\chi(g(v)-P\vct f(v))\|_{L^2_y}\lesssim_J W_j^2$.
Indeed, in the fixed coordinates write
\[
 Q(y)+f(y)=\lambda^{-1} e^{i\vartheta+i b\cdot(y-a)}
                    (Q+w)\left(\frac{y-a}{\lambda}\right),
\]
with $|\lambda-1|+|\vartheta|+|a|+|b|\lesssim_J W_j$.
The first variation on $Q$ is
\[
 -(\lambda-1)\Lambda Q+i\vartheta Q
                      -a\cdot\nabla Q+i b\cdot y Q,
\]
which belongs to the generalized kernel. Thus $P$ annihilates the first
variation, and the Taylor remainder is $O_J(W_j^2)$ in $H^1_y$. For $w$ we use
\[
 \left\|\chi\left(\lambda^{-1} e^{i\vartheta+i b\cdot(y-a)}
      w\left(\frac{y-a}{\lambda}\right)-w(y)\right)\right\|_{L^2_y}
  \lesssim_J W_j\|e^{-c\la y\ra} w\|_{H^1_y}\lesssim_J W_j^2.
\]
Integrate the parameter derivatives along the segment and decrease
$c$ to absorb powers of $y$. Poincar\'e's
inequality on $B_R$, $R\ge1$, gives
\[
 \|w\|_{L^2_y(B_R)}\lesssim R^2
 \big(\|w\|_{L^2_y(B_1)}+\|\nabla w\|_{L^2_y}\big).
\]
Indeed, the mean $w_{B_R}$ satisfies
$|w_{B_R}|\lesssim\|w\|_{L^2_y(B_1)}+\|w-w_{B_R}\|_{L^2_y(B_R)}$,
and the last term is bounded by $CR\|\nabla w\|_{L^2_y}$.
Summation over annuli gives the bound with weight $e^{-c\la y\ra}$. Lemma~\ref{loc}
gives the same estimate after projection. Hence \eqref{exitavg} yields
\[
 J^{-1}\int_0^J U(v)^2\dd v\le 2\nu(J)X_j^2+C_J W_j^4.
\]

Put $t_{j+1}:=t_j+J \ell_j^2$ in the original time variable. Integrating
\eqref{exitode}, using $\frac{\mathrm{d} s}{\mathrm{d} v}=1+O_J(W_j)$ and
\eqref{exitenergy} at the left endpoint, gives
\begin{align}
 \log(\frac{\ell_{j+1}}{\ell_j})&=-\frac{4JB_j}{I}+O_J(W_j^2),\nonumber\\
 \frac{B_{j+1}-B_j}{J}&\ge X_j^2-\eta B_j^2-C \ell_j^2 e .\label{exitstep}
\end{align}
Indeed, the leading terms in the second line are
$2X_j^2-2\ell_j^2 E_G$. The error is bounded by
$C(\sqrt{\nu(J)}+\nu(J)+\mu)W_j^2+C_JW_j^3$, uniformly in the
initial scale. In particular, Cauchy--Schwarz gives
\[
 \frac{1}{J}\int_0^J |B(v)| U(v)\dd v
 \le (|B_j|+C_J W_j^2)
       \big(\sqrt{2\nu(J)}\,X_j+C_J W_j^2\big).
\]
Since $W_j\lesssim\mu$ and $\nu(J)\to0$, for $0<\eta<1$ we can
make the error at most $\eta W_j^2$ by taking $J$ large and
then $\mu$ small. The cancellation
$2D_j-\frac{4B_j^2}{I}=2X_j^2-2\ell_j^2 E_G+O(\mu W_j^2)$
is at the initial time of the interval, so the averaging step
requires no estimate of the variation of $X$.

\parahead{Iteration.}
Fix $\eta<1/(4I)$ and $J$ as in \eqref{exitstep}. Choose $0<c\le1$
with $\eta+Cc\le1/(2I)$ and take $c_{\rm exit}:=c/2$.
To absorb the $X_j^2$ term in the equation for $\log\ell$, take
$\kappa$ so large that the error in the first line of \eqref{exitstep}
is bounded by $\kappa J W_j^2$ and set $L_j:=\ell_j e^{-\kappa B_j}$.

Starting with $t_0=t_e$, assume that $B_j>0$, $\ell_j\le2\ell_e$ and
$\ell_j^2 e\le c B_j^2$. The smallness needed for \eqref{exitwindow}
is uniform in $j$ since
\[
 m_u-M+4\ell_j^2e
 \le 2\sqrt M\|w_e\|_{L^2_y}+\|w_e\|_{L^2_y}^2+8cB_e^2,
 \qquad |B_e|\le\|\Lambda Q\|_{L^2_y}\|w_e\|_{L^2_y}.
\]
We may thus take $\|w_e\|_{H^1_y}$ so small that throughout each
such interval
\[
 \kappa(1+c+1/(2I))B_j\le2/I,\qquad
 3JB_j/I\le1,\qquad \kappa|B|\le(\log2)/4.
\]
Using $W_j^2\le (1+c)B_j^2+X_j^2$ in \eqref{exitstep} gives
\begin{align*}
 B_{j+1}&\ge B_j\left(1-\frac{JB_j}{2I}\right)+JX_j^2,\\
 \log\frac{L_{j+1}}{L_j}
 &\le -\frac{4JB_j}{I}+\kappa J(W_j^2-X_j^2)
                +\frac{\kappa J B_j^2}{2I}
 \le -\frac{2JB_j}{I}.
\end{align*}
Since $-\log(1-x)\le2x$ for $0\le x\le\frac{1}{2}$, we obtain
\[
 \frac{B_{j+1}}{B_j}\ge e^{-\frac{JB_j}{I}}
 \ge\sqrt{\frac{L_{j+1}}{L_j}} .
\]
Multiplying over $0,\ldots,j$ gives $B_{j+1}>0$,
$\ell_{j+1}\le e^{\kappa(B_{j+1}-B_e)}\ell_e\le2^{1/4}\ell_e$ and
\[
 \frac{\ell_{j+1}^2e}{B_{j+1}^2}
 \le e^{2\kappa(B_{j+1}-B_e)}\frac{L_{j+1}}{L_0}
          \frac{\ell_e^2e}{B_e^2}\le\sqrt 2\,c_{\rm exit}<c .
\]
This proves the inductive bounds.

\parahead{The remaining lifespan.}
The preceding estimates give
\[
 \frac{L_{j+1}^2}{B_{j+1}}\le
 \left(\frac{L_{j+1}}{L_j}\right)^{3/2}\frac{L_j^2}{B_j}
 \le e^{-3JB_j/I}\frac{L_j^2}{B_j}.
\]
Since $1-e^{-x}\ge x/2$ for $0\le x\le1$ and $L_j\sim\ell_j$, we obtain
\[
 \frac{L_j^2}{B_j}-\frac{L_{j+1}^2}{B_{j+1}}
 \ge\frac{3J}{2I}L_j^2\gtrsim t_{j+1}-t_j .
\]
Summing from $j$ to any later index gives $t_j\uparrow T<\infty$
and $T-t_j\lesssim L_j^2/B_j\sim\ell_j^2/B_j$.
In particular $J\ell_j^2=t_{j+1}-t_j\to0$.
In the frame of zero total momentum
the momentum identity above gives
\[
 |\ell\beta|=\frac{|P_w|}{m_u}
 \le\frac{\|w\|_{L^2_y}\|\nabla w\|_{L^2_y}}{m_u}.
\]
Consequently on $[t_j,t_{j+1}]$,
\[
 \left|\ell\|\nabla u(t)\|_{L^2_x}-\|\nabla Q\|_{L^2_y}\right|
 \le\|\nabla w\|_{L^2_y}+|\ell\beta|\sqrt{m_u}\ll1.
\]
Since $\ell\sim\ell_j$ there and a fixed Galilean boost of
velocity $v$ changes the gradient norm by at most $|v|\sqrt{m_u}$,
we have $\|\nabla u(t)\|_{L^2_x}\sim\ell_j^{-1}$ as $j\to\infty$.
Thus $T$ is the maximal forward time and
\[
 (T-t)\|\nabla u(t)\|_{L^2_x}\lesssim\frac{\ell_j}{B_j}
 \lesssim\frac{\sqrt{\ell_e\ell_j}}{B_e}\longrightarrow0,
 \qquad t_j\le t<t_{j+1},
\]
where we used $B_j/B_e\ge (L_j/L_0)^{1/2}$ and $B_e>0$.
Taking $j=0$ in the time estimate proves the bound on the remaining lifespan.
\end{proof}

\subsection{The effect of a quadratic phase on the blow-up time}\label{phase-time}
Proposition~\ref{exitcrit} gives finite-time blow-up with
$(T-t)\|\nabla u(t)\|_{L^2_x}\to0$. This suffices to determine the
lifespan after restoring the quadratic phase. We identify the log-log
rate in Section~\ref{generalclass} after checking the mass condition.

\begin{samepage}
\begin{lemma}\label{finiteclock}
Let $w$ solve \eqref{nls} with $w(0)\in\Sigma$. Suppose that
its forward lifespan $T_0$ is finite and that
\[
 \lim_{s\uparrow T_0}(T_0-s)\|\nabla w(s)\|_{L^2_x}=0 .
\]
For $b\in\R$, set $u:=\mathcal C_b w$.
\begin{enumerate}
\item If $1+bT_0>0$, then $u$ blows up at $T=T_0/(1+bT_0)$ and
\[
 \lim_{t\uparrow T}(T-t)\|\nabla u(t)\|_{L^2_x}=0 .
\]
If $w$ satisfies the log-log law, so does $u$.

\item If $1+bT_0<0$, then $u$ scatters forward in $\Sigma$.
If $w(0)\in X_N$ for an integer $N\ge1$, then $u$ scatters in $X_N$.

\item If $1+bT_0=0$, then $u$ is forward global, does not
scatter and has vanishing local mass.
\end{enumerate}
\end{lemma}
\end{samepage}

\begin{proof}
Write $d:=1-bt$ and $s:=\frac{t}{d}$. If $1+bT_0>0$, then
\[
 T_0-s=\frac{1+bT_0}{d}(T-t),\qquad
 d\longrightarrow (1+bT_0)^{-1}.
\]
By the formula for $\mathcal C_b$ and the virial identity,
\begin{align*}
 \left|\|\nabla u(t)\|_{L^2_x}-d^{-1}\|\nabla w(s)\|_{L^2_x}\right|
 &\le\frac{|b|}{2}\|xw(s)\|_{L^2_x},\\
 \|xw(s)\|_{L^2_x}^2&=V(0)+sV'(0)+8s^2E(w(0)),
 \qquad V(s):=\|xw(s)\|_{L^2_x}^2 .
\end{align*}
The right hand side of the first inequality stays bounded.
Thus $\|\nabla u(t)\|_{L^2_x}\to\infty$ while its product with
$T-t$ tends to zero. The change of variables takes a
concentrating profile at scale $\lambda(s)$ to one at scale $d\lambda(s)$. The
constant in the log-log law is unchanged since
\[
 d\sqrt{\frac{T_0-s}{T-t}}\longrightarrow1,\qquad
 \frac{\log|\log(T_0-s)|}{\log|\log(T-t)|}\longrightarrow1 .
\]

If $1+bT_0<0$, then $s\uparrow |b|^{-1}<T_0$. By \eqref{free-conformal},
\[
 e^{-it\Delta}u(t)=\mathcal L_b e^{-is\Delta}w(s)
 \longrightarrow \mathcal L_b e^{-\frac{i\Delta}{|b|}}w(|b|^{-1})
\]
in each stated space by persistence of regularity.

If $1+bT_0=0$, then $s<T_0$ for each finite $t\ge0$, so $u$ is
forward global. As $t\to\infty$ we have $s\uparrow T_0$. Since
$\dd s=d^{-2}\dd t$ and $w$ cannot be continued through $T_0$,
the continuation criterion in Section~\ref{local-estimates} gives
\[
 \int_0^\infty\|u(t)\|_{L^4_x}^4\dd t
 =\int_0^{T_0}\|w(s)\|_{L^4_x}^4\dd s=\infty .
\]
On the other hand, $d^{-1}=\frac{T_0-s}{T_0}$. Changing variables
on a unit disk and applying H\"older's inequality and the
Gagliardo--Nirenberg inequality, we obtain
\begin{align*}
 \sup_y\|u(t)\|_{L^2_x(B_1(y))}^2
 &=\sup_z\|w(s)\|_{L^2_x(B_{d^{-1}}(z))}^2
 \le\frac{\sqrt\pi}{d}\|w(s)\|_{L^4_x}^2\\
 &\lesssim\frac{\|w(0)\|_{L^2_x}}{T_0}
          (T_0-s)\|\nabla w(s)\|_{L^2_x}\longrightarrow0 .
\end{align*}
Thus the local mass vanishes uniformly in the center, while the
divergence of the space-time integral precludes scattering.
\end{proof}
\section{Classification of the forward dynamics}\label{sec:three}
In Sections~\ref{sec:radial} and~\ref{generalentry} we assumed $N\ge12$
both to follow the contracting soliton down to scale $h$ and to
continue the solution through the second conformal transformation
on the scattering side. We now prove both assertions in $X_3$.

At $N=3$ two difficulties arise already in the construction of
the manifolds. The dispersive estimate for two derivatives of
the radiation loses a logarithmic factor, and differentiation
with respect to the quadratic phase introduces the factor $|x|^2$.
We first resolve these difficulties on $\mathcal H$ and then
extend the comparison to data off $\mathcal H$. This gives
Theorems~\ref{forward} and~\ref{main} and Corollary~\ref{asymptotic}
in $X_3$. The assertions for more regular data follow by restriction
and persistence of regularity.

\subsection{The two manifolds in \texorpdfstring{$X_3$}{X3}}\label{third}
After taking two derivatives of the initial radiation we have only
one power of $x$ left to estimate its weighted $L^1_x$ norm.
Indeed, for $|\nu|=2$ and $w(x):=\log^2(2+|x|)$, Cauchy--Schwarz gives
\[
 \|w\p^\nu f\|_{L^1_x(B_R)}
 \le \|\la x\ra\p^\nu f\|_{L^2_x}
          \|w\la x\ra^{-1}\|_{L^2_x(B_R)}
 \lesssim(\log R)^{5/2}\|f\|_{X_3},\qquad R\ge4 ,
\]
since $\int_2^R r^{-1}\log^4 r\dd r\lesssim(\log R)^5$.
Taking $R=1+t$ for large $t$ and using
$\|\p^\nu f\|_{L^2_x(|x|>R)}\le R^{-1}\|f\|_{X_3}$
on the complement gives the decay rate $g(t):=d(t)L_t^{1/2}$
on unit cubes. Near the soliton we recover the integrable rate
$k(t)$ for two derivatives from the local $L^2_x$ decay, the
equation and the scaling derivative, see Lemma~\ref{two-recovery}.
We need this improvement both in the terminal integrals and in
the estimate for the first moment of the scattering state in
Lemma~\ref{moment-tail}.

The dependence on the quadratic phase determines the norm in
which we estimate differences. Indeed,
\[
 \p_b\mathcal L_{-b}f=\tfrac{i}{4}|x|^2\mathcal L_{-b}f,\qquad
 \|\p_b\mathcal L_{-b}f\|_{X_1}\lesssim\|f\|_{X_3}
 \quad (|b|\le1).
\]
We therefore estimate the first variation for initial data in
$X_1$. In the comparison of two solutions only the local $L^2_x$
norm of the radiation enters the leading quadratic terms. Only the higher order terms require the local $H^2_x$ estimate with its logarithmic loss. For differences we use the weights
\[
 j_1:=T_t kg=d L_t^{-\frac{3}{2}},\qquad
 n_1:=T_t k^2 g=d^2 L_t^{-\frac{7}{2}}.
\]

\subsubsection{Estimates for the radiation and its first variation}
We specify the unit balls for the two norms. For the strong norm we require
\begin{align}
 \|Y\|_{H^2_x}+T_t^{-1}\|xY\|_{L^2_x}&\le1,&
 C_2(Y)&\le g,& \|Y\|_{L^\infty_x}&\le d,\label{strong3}\\
 \|\chi Y\|_{H^2_x}&\le k,&
 \|Y(0)\|_{X_3}&\le1.\nonumber
\end{align}
In \eqref{source} with $m=2$ we allow $g L_t^2$ in the weighted
$L^1_x$ estimate and an additional factor $1+L_t$ in the $H^2_x$
estimate on $G$. For the weak norm we impose the following
bounds on $\dot Y$ and its free sources $F,G$
\begin{align}
 \|\dot Y\|_{L^2_x}&\le1,\quad \|\chi \dot Y\|_{L^2_x}\le g,\quad
 \|\dot Y(0)\|_{X_1}\le1,\label{weak3}\\
 \|\chi^{-1}F\|_{L^2_x}&\le g,\quad
 \|G\|_{L^2_x}\le d^2,\quad \|wG\|_{L^1_x}\le d L_t^2.\nonumber
\end{align}
Thus $\|\dot Y\|_{\rm weak}$ is the least constant multiplying
the right sides of \eqref{weak3}, with the infimum taken over
$(i\p_t-\sigma(-\Delta+1)+1)\dot Y=F+G$ as in Section~\ref{selection}.
Only the upper component of $\dot Y$ enters the nonlocalized cubic.

For a nearby solution with $|\delta|=h^2$ we shall instead
estimate the radiation in the coordinates of the moving
solitary wave. On the intervals $J_j$ of \eqref{thirdwindows}
the two local bounds are
\[
 \mathcal A_0\lesssim h,\qquad
 \mathcal A_2\lesssim h\sqrt{\log(\frac{1}{h})}.
\]
Only $\mathcal A_0$ enters the quadratic terms. We estimate
the mixed cubic term by integrating on $J_j$ and, after the
second conformal change of variables, on the dyadic intervals
$J_R$ of Lemma~\ref{mixed-block}.

Fix $\psi\in C_c^\infty(B_2)$ equal to one on $B_1$ and set
$\psi_R(x):=\psi(x/R)$ for $R\ge1$. For $m=0,2$ and
$\|f\|_{X_{m+1}}\le1$, Cauchy--Schwarz gives
\begin{align*}
 \|\psi_R f\|_{W^{m,1}_x}
  &\lesssim\|\la x\ra^{-1}\|_{L^2_x(B_{2R})}\lesssim L_R^{\frac{1}{2}},\\
 \|\psi_R f\|_{\cB_m}
  &\lesssim 1+\|w\la x\ra^{-1}\|_{L^2_x(B_{2R})}\lesssim L_R^{\frac{5}{2}},\\
 \|(1-\psi_R) f\|_{H^m_x}&\lesssim R^{-1}.
\end{align*}
In the last bound use the remaining moment on $|x|\ge R$. Thus at time $t$ taking $R=T_t$ gives
\begin{equation}\label{cut3}
 C_m(E(t)f)+\|\chi E(t)f\|_{H^m_x}\lesssim g(t).
\end{equation}
Use the unweighted bound of \cite[Theorem~1.1]{EG} in the cube estimate and
\eqref{disp} for the local one. At $m=2$ the local $L^2_x$ and global $L^\infty_x$
estimates still hold with $k,d$ respectively, by the zeroth order estimates and the
$H^2_x$ bound at small times.

\parahead{The cubic terms.}
We first verify the source bounds used in Lemma~\ref{triple}.
Let $z_1,z_2,z_3$ satisfy \eqref{strong3}. In the product
norms below any factor may be conjugated. For $G:=z_1z_2z_3$,
the product estimate on the unit cubes gives
\[
 \|G\|_{H^2_x}\lesssim C_2(z_1)C_2(z_2)\|z_3\|_{H^2_x}
 \le g^2=d^2 L_t,\qquad
 \|xG\|_{L^2_x}\le d^2\|xz_3\|_{L^2_x}\le d .
\]
In every term of $\p^\alpha G$, $|\alpha|\le2$, one factor,
say $z_3$, is undifferentiated. For $i+j\le2$ on a unit cube
$C$ we have
\[
 \|\nabla^i z_1\,\nabla^j z_2\|_{L^2_x(C)}
 \lesssim\|z_1\|_{H^2_x(C)}\|z_2\|_{H^2_x(C)} .
\]
Indeed, use $L^4_x(C)$ on both factors if $i=j=1$, and
$L^\infty_x(C)$ on an undifferentiated factor otherwise.
By Cauchy--Schwarz in the sum over cubes and \eqref{lowlog},
\begin{equation}\label{weak-cube-product}
 \|w(\nabla^i z_1)(\nabla^j z_2)z_3\|_{L^1_x}
 \lesssim C_2(z_1)\|z_2\|_{H^2_x}\|wz_3\|_{L^2_x}
 \lesssim g L_t^2 .
\end{equation}
If $\dot Y$ satisfies \eqref{weak3}, no derivative is required on
$z_1z_2 \dot Y$. In this case
\[
 \|z_1z_2 \dot Y\|_{L^2_x}\le d^2\|\dot Y\|_{L^2_x},\qquad
 \|wz_1z_2 \dot Y\|_{L^1_x}\le d\|wz_2\|_{L^2_x}\|\dot Y\|_{L^2_x}
 \lesssim d L_t^2 .
\]

In the free evolution we retain the complex conjugation in the cubic term. Take
$G:=z_1\overline{z_2}z_3$, allowing one factor to satisfy \eqref{weak3} in the
mixed case. If all three factors arise from
sources at times in $[0,\frac{s}{4}]$, their free propagation
times $a_j$ lie in $[\frac{3s}{4},s]$. The kernel calculation
in Lemma~\ref{triple} gives
\[
 \frac{2}{3s}\le\frac{1}{a}
 =\frac{1}{a_1}-\frac{1}{a_2}+\frac{1}{a_3}\le\frac{5}{3s}.
\]

For the remaining products we take $a=0$. In either
case we write the product at time $s$ as a sum or integral of
$e^{ia\Delta}f$, $0\le a\lesssim T_s$, with
\begin{equation}\label{thirdpack}
 \int (1+\log(2+a))\|f\|_{\cB_m}\lesssim k(s).
\end{equation}
The integral is over the parameters in the representation. We take $m=2$
for three factors in the strong norm and $m=0$ if one factor satisfies
\eqref{weak3}. For $s\le4$ take $a=0$ and use the preceding product bounds.

For $s>4$ we decompose each factor as in Lemma~\ref{triple}. We group
the evolution of $(1-\psi_{T_s})f$ with the contributions from $[s/4,s]$.
Its $H^m_x$ norm is $O(T_s^{-1})$, and in the strong norm its first moment
is $O(T_s)$ by commutation with the free group. Denote the sum of the
exterior term and the contributions from $[s/4,s]$ by $R$. For the
localized source we use \eqref{dual-late} at order $m$ and for $G$
we use unitarity. Even with the weaker bound $g(s)=d(s)\sqrt{L_s}$ this gives
\[
 \|R\|_{H^m_x}
 \lesssim T_s^{-1}+s^{3/4}g(s)+\int_{s/4}^s d(v)^2(1+L_v)\dd v
 \lesssim T_s^{-1/4}(1+L_s).
\]
Subtracting $R$ from the full solution bounds the earlier part
in $H^2_x$ for a strong factor and in $L^2_x$ for a weak factor.
For a strong factor, free dispersion bounds the uniformly local
$H^2_x$ norm $C_2$ of the earlier part by $Cd(s)(1+L_s)^4$. Indeed, the
truncated datum contributes $O(L_s^{5/2})$ in $\cB_2$ and the source
norms have integral bounded by
$C\int_0^{s/4}(k(v)+g(v)L_v^2)\dd v\lesssim(1+L_s)^{7/2}$.
By \eqref{strong3} the same $C_2$ bound holds for $R$.
Commuting $x$ through the free group as in Lemma~\ref{triple} gives
\[
 \|xR\|_{L^2_x}
 \lesssim T_s+\int_{s/4}^s\big(d(v)+(s-v)(k(v)+d(v)^2(1+L_v))\big)\dd v
 \lesssim T_s .
\]
Thus splitting at radius $T_s^2$ as in \eqref{lowlog} yields
$\|wR\|_{L^2_x}\lesssim T_s^{-1/4}(1+L_s)^3$ for a strong factor.

Consider a product with at least one factor $R$. With three strong
factors we use \eqref{weak-cube-product}. If no derivative falls on
$R$, take $z_3=R$. Otherwise take $z_2=R$ and place the weight on
an undifferentiated factor. In both cases the bound is
$CT_s^{-5/4}(1+L_s)^7$.

If one factor is weak, we need only $m=0$. Put the weak factor
in $L^2_x$. For the other two use $wz_3$ in $L^2_x$ and $z_1$
in $L^\infty_x$, taking $z_3=R$ if $R$ is strong. If $R$ is weak,
the factor $T_s^{-1/4}(1+L_s)$ comes from its unweighted $L^2_x$
norm. This gives the same weighted $L^1_x$ bound.

For the $H^m_x$ estimate, number the factors so that $z_3$ is the
weak one if present. Summing the squared product bounds over cubes gives
\[
 \|z_1\bar z_2 z_3\|_{H^m_x}
 \lesssim C_2(z_1)C_2(z_2)\|z_3\|_{H^m_x}
 \lesssim d(s)^2(1+L_s)^8.
\]
Here the conjugate may fall on any factor. Both parts of the
$\cB_m$ norm are therefore $O(k(s))$.

For three earlier waves the kernel formula of Lemma~\ref{triple}
gives a factor $Cs^{-2}$. For a weak factor the data and source
norms in $\cB_0$ contribute at most
$C(L_s^{5/2}+\int_0^{s/4}(g(v)+d(v)L_v^2)\dd v)\lesssim(1+L_s)^4$.
Using $a\lesssim s$ we obtain $Cs^{-2}(1+L_s)^{13}\lesssim k(s)$
in \eqref{thirdpack}. No moment of the weak factor at positive
times enters the proof.

\parahead{The linear estimates.}
We include a projected localized source of size $O(k)$ in weighted
$H^2_x$ for the strong norm and $O(g)$ in weighted $L^2_x$ for the weak
norm. In the strong norm only the homogeneous evolution loses a
logarithm in the local estimate. We obtain
\[
 \|\chi Y\|_{L^2_x}\lesssim k,\qquad \|\chi Y\|_{H^2_x}\lesssim g.
\]
The same bounds apply to $VY$ with an increasing exponential weight.
Indeed, in \eqref{transfer} the integral over the free propagation
time is bounded by $\int_0^a d(v)\dd v=\log(1+a)$. Hence
\eqref{thirdpack} and the bounds $k*k\lesssim k$, $d*k\lesssim d$
give the two decay estimates for the cubic term at the indicated order.

For the global $L^\infty_x$ estimate on strong products, we use the unweighted
bound when the elapsed time is at least one. This includes the entire transfer
integral in this case. For shorter times we use the $H^2_x$ norm of the original
product.

For the weak bound, $k*g\lesssim g$ by
splitting at half the time. Indeed, the range $s\le \frac{t}{2}$ contributes
$Ck(t)\int_0^{\frac{t}{2}}g(s)\dd s\lesssim k(t)(1+L_t)^{\frac{3}{2}}$,
and the rest contributes $Cg(t)\int_0^\infty k$. For a localized
source with $\|\chi^{-1}F(t)\|_{L^2_x}\le g(t)$, \eqref{endpointdual}
bounds its Duhamel integral in $L^\infty_t L^2_x$ by $C\|g\|_{L^2_t}$.

For the first moment we commute $x$ through the free group only after improving
the local bound below. The preliminary bound $\sqrt{kg}$ for the weighted
$H^1_x$ norm is not integrable.

\subsubsection{Local elliptic estimates and the choice of the initial parameters}\label{endpoint-selection}
Use \eqref{strong3} for $Y$ and \eqref{weak3} for $U=P\cD Y$. Under the strong
bounds the localized source $\mathfrak F$ satisfies the same estimate as before
at order two. Its scaling
derivative at order zero satisfies \eqref{sf} with right side $O(\eps^2g)$. Indeed
$t\|\chi^2Y_t\|_{L^2_x}\lesssim\eps g$. Differentiating the phase
contributes $O(t\eps^2 k^2)$ on the localized quadratic terms, and differentiation of
the other factors uses at most one weak factor in $L^2_x$.

For $\cD N_3$ we use the mixed product estimate. In \eqref{scaleeq} the linear source on $Y^+$ only
needs the improved zeroth order bound. The weak estimate gives
\[
 \|U^+\|_{\rm weak}\lesssim \|Y_0\|_{X_3}
                  +\|\chi \frac{Y^+}{k}\|_{L^\infty_tL^2_x([0,\infty))}+O(\eps^2).
\]
For the initial value we use $x\cdot\nabla Y_0\in X_1$.
Indeed $xY^+$ is continuous in $L^2_x$ on finite intervals by
the moment formula, and $t\p_tY^+\to0$ in $L^2_x$ at zero by
the equation and the $H^2_x$ bound. Since
$x\cdot\nabla Y^+=\operatorname{div}(xY^+)-2Y^+$,
\[
 P\cD Y^+(t)\longrightarrow \tfrac12 P(x\cdot\nabla Y_0)
 \quad\text{in }H^{-1}_x .
\]
If $U^+$ solves \eqref{scaleeq} with this trace, the free
Duhamel formula and boundedness of the potential on $H^{-1}_x$ give
\[
 \|U^+(t)-P\cD Y^+(t)\|_{H^{-1}_x}
 \lesssim\int_0^t\|U^+(s)-P\cD Y^+(s)\|_{H^{-1}_x}\dd s .
\]
Hence $U^+=P\cD Y^+$ by Gronwall's inequality.

The factor $t$ in $\cD$ allows us to recover the faster local
decay of two spatial derivatives from the weaker bound on $U^+$.

\begin{samepage}
\begin{lemma}\label{two-recovery}
Let $Y^+=PY^+$ solve $(i\p_t-H+1)Y^+=Pf$ and set
$U^+:=P\cD Y^+$. Suppose that for $t\ge1$,
\begin{align*}
 \|\chi^{1/4}Y^+(t)\|_{L^2_x}&\le A k(t),\\
 C_2(Y^+(t))+\|\chi^{1/4}U^+(t)\|_{L^2_x}&\le A g(t),\\
 \|\chi^{1/2}Pf(t)\|_{L^2_x}&\le A k(t).
\end{align*}
Then $\|\chi Y^+(t)\|_{H^2_x}\lesssim A k(t)$ for all $t\ge1$.
\end{lemma}
\end{samepage}

\begin{proof}
Since $Y^+=PY^+$,
\[
 t\p_tY^+=U^++[\cD,P]Y^+-\frac{1}{2}x\cdot\nabla Y^+ .
\]
The commutator is localized by Lemma~\ref{loc}. On the unit
cubes $C$ we have
\[
 \|\chi^{\frac{1}{2}}x\cdot\nabla Y^+\|_{L^2_x}^2
 \le C_2(Y^+)^2\sum_C\sup_C(|x|^2\chi)\lesssim A^2g^2 .
\]
It follows that $t\|\chi^{\frac{1}{2}}\p_tY^+\|_{L^2_x}\lesssim Ag$.
Solving the equation for $\Delta Y^+$ and using the boundedness
of the coefficients of order zero, we obtain
\[
 \|\chi^{\frac{1}{2}}\Delta Y^+\|_{L^2_x}
 \lesssim A\left(k+\frac{g}{t}\right)\lesssim Ak,\qquad
 \frac{g}{tk}=\frac{L_t^{\frac{5}{2}}}{t}\lesssim1 .
\]
The interior estimate on $C\subset 2C$ and finite overlap give
\postdisplaypenalty=10000
\[
 \|\chi Y^+\|_{H^2_x}^2
 \lesssim\sum_C\sup_C\chi^2
 \left(\|\Delta Y^+\|_{L^2_x(2C)}^2+\|Y^+\|_{L^2_x(2C)}^2\right)
 \lesssim A^2 k^2 .
\]
Taking square roots gives the desired estimate.
\end{proof}

We apply the lemma with $A=C\|Y_0\|_{X_3}+O(\eps^2)$, with $C$
independent of the radii of the balls in the iteration. The preliminary
estimates give the bounds for $Y^+$ and $C_2(Y^+)$. The linear term
in \eqref{scaleeq} only requires the local $L^2_x$ bound on $Y^+$.
For $U^+$ use \eqref{endpointdual} globally and $k*g\lesssim g$
locally. It remains to estimate $Pf$.

By \eqref{strong3} and the $L^2_x$ bound for $P$ we have $\|P I_1N_3(Y_1)\|_{L^2_x}\lesssim
\|Y_1\|_{L^\infty_x}^2\|Y_1\|_{L^2_x}\lesssim\eps^3d^2\lesssim\eps^3 k$
since $L_t^2\lesssim T_t$. Together with the localized bound on $\mathfrak F$, this gives the last hypothesis for $f=I_1N_3(Y_1)+\mathfrak F$.
Apply Lemma~\ref{two-recovery} for $t\ge1$ and the global $H^2_x$
estimate for $0\le t\le1$.
Now $\|\chi^{-1}VY^+\|_{H^2_x}\lesssim A k$.

In the free moment
formula the resulting derivative loss is bounded by
$CA\int_0^t(t-s)(k(s)+d(s)^2(1+L_s))\dd s\lesssim A T_t$,
and the contribution of the source moment by $CA\int_0^t(k+d)\dd s$.
This yields the first moment without integrating the preliminary
local $H^2_x$ estimate. The same computation applies to the initial iterate $E(t)Y_0$.
This proves the bounds in the strong norm.

\parahead{Contraction in the weaker norm.}
For two trajectories $u_1,u_2$ write $\Delta Y:=Y^{(1)}-Y^{(2)}$
and likewise for the scalar components. The distance is
\[
 \begin{aligned}
 \Delta_*:=\|u_1-u_2\|_{\mathcal W_{\mathrm{var}}}
 &=\|\Delta Y\|_{\rm weak}
 +\sup_{t\ge0}\left(\frac{|\Delta B|+|\Delta\beta|}{j_1}
                  +\frac{|\Delta D|}{n_1}\right)\\
 &\quad+\sup_{t\ge0}\left(|\Delta\omega|+|\Delta a|
             +T_t^{-1}|\Delta\gamma|+|\Delta\gamma'|\right).
 \end{aligned}
\]

We verify that the distance between successive iterates is finite. The strong
source bounds alone allow additional logarithmic losses. The nonlocalized source
vanishes for the initial iterate. At each subsequent step it equals
$I_1N_3(Y_1)$, where $Y$ is the preceding iterate. For two iterates
$Y,\widetilde Y$ denote the difference of these sources by $G_\Delta$. Then
\begin{align*}
 \|G_\Delta\|_{L^2_x} &\lesssim\eps^2 d^2\|Y-\widetilde Y\|_{L^2_x},\\
 \|wG_\Delta\|_{L^1_x} &\lesssim\eps^2 d L_t^2\|Y-\widetilde Y\|_{L^2_x} .
\end{align*}
Use two global $L^\infty_x$ bounds in the first line, and one such
bound and \eqref{lowlog} in the second. At the first step use
$Y=E(t)Y_0$ and $\widetilde Y=0$ in these inequalities.
The localized free sources
have the required weak bound by \eqref{dradlocal}, the order-zero
bound on $VY^+$ and localization of $P-\pi_1$. Thus successive iterates have finite distance in the weak norm.
The same estimates hold for the two solutions compared in the proof
of local invariance.

We take the radiation in $C_{\rm loc}([0,\infty);L^2_x)$ with
values in $\Ran P$ and the phase in $C^1$. The space $\mathcal W_{\mathrm{var}}$ is complete
by the quotient construction in Section~\ref{selection}. The free
equation is closed in distributions and the $X_1$ trace agrees
with the $L^2_x$ limit at zero.

For two iterates with the same prescribed data $p=(Y_0,\omega_0,a_0,\gamma_0)$,
\eqref{dradlocal} gives
\[
 \|\chi^{-1}\Delta\mathfrak F\|_{L^2_x}
 \lesssim\eps\Delta_*\big(g+k(g+j_1+n_1+1)+\eps T_t k^2\big)
 \lesssim\eps\Delta_*g .
\]
Here each iterate satisfies $\|\chi Y^{(i)}\|_{H^2_x}\lesssim\eps k$
and $T_tk^2\lesssim g$. In the cubic difference we use
\eqref{thirdpack} with one weak and two strong factors. Thus
\[
 \|\Delta Y^+\|_{\rm weak}
 \lesssim\sup_{t\ge0}\frac{\|\chi^{-1}\Delta\mathfrak F(t)\|_{L^2_x}}{g(t)}
      +\eps^2\|\Delta Y\|_{\rm weak}
 \lesssim\eps\Delta_* .
\]

In a terminal integral of degree $\ell$ the difference of amplitudes at fixed
phase contributes $C\eps^{\ell-1}\Delta_* k^{\ell-1}g$. The time derivative of
one amplitude contributes $C\eps^\ell k^{\ell-1}\frac{g}{T_t}$ for $t\ge1$. In
higher order terms the phase variation satisfies the same bound as the amplitude
difference since $T_t k^2\lesssim g$. A variation of $D$ contributes
$n_1\lesssim kg$. In differentiating \eqref{drhs} a gradient in
$\mathcal W$ can fall on the variation. The identity part of
$\mathscr S_\omega$ cancels by skew-adjointness. For the remaining
term we use
\[
 \big|\pair{K_\omega\vct h}{\p_j\delta\vct h}\big|
 =\big|\pair{\p_j(K_\omega\vct h)}{\delta\vct h}\big|
 \le\|\chi^{-1}\p_j(K_\omega\vct h)\|_{L^2_y}
           \|\chi\delta\vct h\|_{L^2_y}.
\]
The first factor is controlled by Lemma~\ref{loc}. Thus only
the undifferentiated variation of the radiation occurs. With
$|\Psi|\lesssim T_t\Delta_*$ and $|\Delta\gamma'|\le\Delta_*$,
\eqref{phaseparts} bounds the phase contribution for $t\ge1$ by
\[
 C\eps^\ell\Delta_*
 \left(T_t k(t)^\ell+\int_t^\infty k(s)^{\ell-1}g(s)\dd s\right)
 \lesssim\eps^\ell\Delta_* T_t k(t)^{\ell-1}g(t).
\]
For $\ell=2,3$ the weights are $j_1,n_1$, respectively. In particular
\[
 \int_t^\infty n_1(s)\dd s
 \le T_t^{-1}L_t^{-\frac{7}{2}}\lesssim j_1(t),\qquad
 \int_t^\infty j_1(s)\dd s\le 4L_t^{-\frac{1}{2}}.
\]
By \eqref{update} we first obtain
$|\Delta D^+|\lesssim\eps^2\Delta_* n_1$ and
$|\Delta\beta^+|\lesssim\eps\Delta_* j_1$. Inserting the new
$D^+$ in $B^+$ gives
\[
 |\Delta B^+(t)|\lesssim\eps\Delta_* j_1(t)
 +\int_t^\infty\big(|\Delta D^+|+|\Delta\omega|\,\eps^3 n\big)\dd s
 \lesssim\eps\Delta_* j_1(t).
\]
The terms $\mathfrak w,c_0,\mathfrak g$ have differences bounded by
$C\eps\Delta_*(kg+j)$. Using the new $B^+,\beta^+$
in the forward equations and $kg+j\lesssim j_1$ gives
\[
 |\Delta\omega^+|+|\Delta a^+|+|(\Delta\gamma^+)'|+
 T_t^{-1}|\Delta\gamma^+|\lesssim\eps\Delta_*
 \left(1+\int_0^\infty j_1(s)\dd s\right)\lesssim\eps\Delta_* .
\]

For increments put
$|p|_w:=\|Y_0\|_{X_1}+|\omega_0|+|a_0|+|\gamma_0|$.
When the prescribed data differ, the additional terms are $E(t)\Delta Y_0$,
$\Delta\omega_0$, $\Delta a_0$ and $\Delta\gamma_0+t\Delta\omega_0$.
By \eqref{cut3} at $m=0$ and the global $L^2_x$ bound,
$\|E(t)\Delta Y_0\|_{\rm weak}\lesssim\|\Delta Y_0\|_{X_1}$.
The only free source is the localized potential term.
Denoting the iteration map at fixed initial data $p$ by $\Phi_p$, we obtain
\begin{equation}\label{weaklinear}
 \|\Phi_{p_1}(u_1)-\Phi_{p_2}(u_2)\|_{\mathcal W_{\mathrm{var}}}
     \le C|p_1-p_2|_w+C\eps\|u_1-u_2\|_{\mathcal W_{\mathrm{var}}}
\end{equation}
on these iterates.

At a fixed point let $\mathscr L$ denote the linearization of $\Phi_p$ in $u$.
At fixed $p$ the radiation variation has zero initial value. Each
differentiated cubic contains one factor in the weak norm. In
\eqref{phaseparts} with $\Psi=ir e^{ir\gamma}\delta\gamma$ the only
time derivative of a variation is $\delta\gamma'$.
Thus on the unit ball of $\mathcal W_{\mathrm{var}}$ the preceding estimates
give $C\eps^2 n_1$ for the variation of $D^+$ and $C\eps j_1$ for those of
$B^+,\beta^+$. Inserting these in the forward equations as above yields
$\|\mathscr L\|\le C\eps$. Variation of the initial parameters contributes
at most $C|\delta p|_w$.

Fix the constants in the strong bounds and choose $\eps$ so
that $C\eps\le\frac{1}{2}$ in both \eqref{weaklinear} and the
bound for $\mathscr L$. At fixed $p$ we obtain
$\Delta_*^+\le\Delta_*/2$. Absorption in
\eqref{weaklinear} at two fixed points and the Neumann series give
\[
 \|u(p_1)-u(p_2)\|_{\mathcal W_{\mathrm{var}}}
 \le 2C|p_1-p_2|_w,\qquad
 \|(\mathrm{Id}-\mathscr L)^{-1}\|_{\mathcal W_{\mathrm{var}}\to\mathcal W_{\mathrm{var}}}\le
               \sum_{n\ge0}(C\eps)^n\le2 .
\]

The strong moment, derivative, source and pointwise bounds pass to
the limit by the weak compactness argument after \eqref{update}, including the
identification of $U$. On each fixed interval $[0,T]$ we have strong
convergence in $C_t L^2_x$ and a uniform bound in $L^\infty_t H^2_x$. For $1<s<2$ this gives
\[
 \sup_{0\le t\le T}\|Y_n(t)-Y(t)\|_{H^s_x}
 \le C_T\left(\sup_{0\le t\le T}\|Y_n(t)-Y(t)\|_{L^2_x}\right)^{1-\frac{s}{2}}\longrightarrow0 .
\]
Hence the products converge in $L^2_x$ and we may pass to the limit in the
pairings with gradients and in the modulation equations. The terminal integrals
converge by dominated convergence. The
resulting mild equation has integrable $H^2_x$ source on compact intervals by the
inherited bounds, hence a continuous $H^2_x$ representative. The free moment formula
gives $xY\in C_{\rm loc}L^2_x$. Section~\ref{mod} then gives a solution of \eqref{nls}.

For $j=1,3$ let $E_j$ be the space of data
$p:=(Y_0,\omega_0,a_0,\gamma_0)$ with $Y_0\in X_j\cap\Ran P$,
equipped with the sum norm. Thus $\|p\|_{E_1}=|p|_w$.
Only the following finite-dimensional part of the solution
map is needed to impose the initial conditions.

\begin{lemma}\label{weak-selection}
For $p=(Y_0,\omega_0,a_0,\gamma_0)$ near $(0,1,0,0)$ in $E_3$,
let
\[
 S(p):=(D(0),B(0),\beta(0),\omega_\infty,a_\infty).
\]
At each such $p\in E_3$ the differential $DS(p)$ extends to a
bounded linear map $E_1\to\R^7$. The extension depends continuously
on $p$ in the operator norm. For increments $h\in E_3$ we have
\[
 |S(p+h)-S(p)-DS(p)h|=o(\|h\|_{E_1})
             \quad\text{as }\|h\|_{E_3}\to0 .
\]
\end{lemma}
\begin{proof}
Write $u_p$ for the selected trajectory and $\mathscr L_p$
for the linearization above. The dependence on $p$ in
\eqref{rad} and \eqref{update} is affine. In the order
$(Y,\omega,a,\gamma,D,\beta,B)$ its linear part is
\[
 \mathscr I q=(E(t)q_Y,q_\omega,q_a,q_\gamma+tq_\omega,0,0,0).
\]
The preceding estimate on the free evolution and the contraction give
\[
 V_p q=(1-\mathscr L_p)^{-1}\mathscr I q,\qquad
 \|V_p q\|_{\mathcal W_{\mathrm{var}}}\lesssim\|q\|_{E_1}.
\]
For $0\ne h\in E_3$ put
\[
 v_h:=\frac{u_{p+h}-u_p}{|h|_w},\qquad
 e_h:=(1-\mathscr L_p)v_h-\mathscr I\Big(\frac{h}{|h|_w}\Big).
\]
Both are bounded in $\mathcal W_{\mathrm{var}}$ by
\eqref{weaklinear}. We show that $(1-\mathscr L_p)^{-1}e_h$ tends to zero on
every compact time interval.

Let $\rho_T$ denote the norm of $\mathcal W_{\mathrm{var}}$
restricted to $[0,T]$, with the infimum over decompositions
of the free source on this interval. For $2\le T\le R\le R'$
put
\[
 \eta(R):=\int_R^\infty(T_t k^2+kg+n_1)\dd t\lesssim L_R^{-3}.
\]
We claim that
\begin{align*}
 \rho_T(\mathscr L_p v)
 &\le C_{T,R,R'}\rho_{R'}(v)
  +C_T\big(\eta(R)+R\eta(R')\big)\|v\|_{\mathcal W_{\mathrm{var}}},\\
 \rho_T(e_h)
 &\le C_{T,R,R'}o_h(1)+C_T\big(\eta(R)+R\eta(R')\big).
\end{align*}
Indeed, in the terminal integrals a variation of an amplitude
is bounded by $Ckg$ and a variation of a phase by $CT_t k^2$
on the unit ball. The same bounds hold for normalized
differences since $|e^{ir\gamma_1}-e^{ir\gamma_2}|
\le |r||\gamma_1-\gamma_2|$.

In the equation for $B^+$ we
first estimate the variation of $\omega D^+$ using the full
integral for $D^+$. The contraction estimates bound this variation by $Cn_1$.
Hence the tail of each outer integral beyond $R$ is at most $C\eta(R)$. In the remaining integral for $B^+$
truncating the integral for $D^+$ at $R'$ introduces an error of at most
$C\int_0^R\eta(R')\dd t=CR\eta(R')$.

On $[0,R']$ the scalar coordinates converge uniformly by
\eqref{weaklinear}. In particular the selected initial values
converge. Reconstruction by \eqref{recon}, continuous dependence
in $X_3$ from Section~\ref{sec:local} and projection back to $Y$
give
\[
 \sup_{0\le t\le R'}\|Y_{p+h}(t)-Y_p(t)\|_{X_3}=o_h(1).
\]
For the cubic remainder take $a$ to be the radiation increment
divided by $|h|_w$, $b$ the radiation increment and $c$ a
component of either trajectory. Up to complex conjugation,
\[
 \|abc\|_{L^2_x}+\|wabc\|_{L^1_x}
 \le\|a\|_{L^2_x}
   \big(\|b\|_{L^\infty_x}+\|wb\|_{L^2_x}\big)\|c\|_{L^\infty_x}
 =o_h(1).
\]
For the localized terms in \eqref{dradlocal} we use
Lemma~\ref{loc} and the same product bound in $L^2_x$.
In each pairing with a gradient in \eqref{drhs} we integrate by parts to move
the derivative off the weak factor. For a
smooth localized coefficient $\psi$,
\[
 \left|\int\psi b\,\p_j a\dd x\right|
 =\left|\int a\,\p_j(\psi b)\dd x\right|
 \lesssim_\psi\|a\|_{L^2_x}\|b\|_{H^1_x}.
\]
For the scalar equations write $\Delta u:=u_{p+h}-u_p$.
After the preceding integration by parts the remainder of each
right hand side $F$, divided by $|h|_w$, is
\[
 \int_0^1(1-\theta)D^2F(u_p+\theta\Delta u)
                         [v_h,\Delta u]\dd\theta .
\]
The same product estimates bound this by
$C_{R'}\big(\sup_{[0,R']}\|\Delta Y\|_{X_3}+|h|_w\big)=o_h(1)$.
Each linear term contains just one weak factor. Applying
the finite-time $L^2_x$ estimate in \eqref{rad} and integrating
\eqref{update} on the truncated intervals gives the factor
$C_{T,R,R'}\rho_{R'}(v)$. This proves both estimates.

For fixed $T$ we choose $R$ large, then $R'$ large and finally
let $\|h\|_{E_3}\to0$. Thus $\rho_T(e_h)\to0$, and the first
estimate gives $\rho_T(\mathscr L_p^j e_h)\to0$ by induction for every fixed
$j$. The constants in the first estimate are uniform in the
base point. Moreover,
\[
 \left\|\sum_{j>J}\mathscr L_p^j e_h\right\|_{\mathcal W_{\mathrm{var}}}
 \le 2^{-J}\|e_h\|_{\mathcal W_{\mathrm{var}}}.
\]
Choosing $J$ first and then taking the limit in the finite sum
proves
\[
 \rho_T\left(v_h-V_p\Big(\frac{h}{|h|_w}\Big)\right)\longrightarrow0 .
\]
For continuity use
\[
 V_{p'}-V_p=(1-\mathscr L_{p'})^{-1}
              (\mathscr L_{p'}-\mathscr L_p)V_p.
\]
On $[0,R']$ the difference of coefficients tends to zero by
the preceding product estimates with $V_p q$ in place of $a$,
uniformly for $\|q\|_{E_1}\le1$. The two tails obey the same
bounds. Combining the finite sum with the geometric tail yields
$\sup_{\|q\|_{E_1}\le1}\rho_T((V_{p'}-V_p)q)\to0$ as $p'\to p$
in $E_3$.

It remains to take the limits of $\omega(t)$ and $a(t)$ as $t\to\infty$.
For $v=v_h$ or $V_p q$ with $\|q\|_{E_1}\le1$,
\eqref{update} and the estimates preceding \eqref{weaklinear}
give
\[
 \int_T^\infty (|\p_t v_\omega|+|\p_t v_a|)\dd t
 \lesssim \int_T^\infty(j_1+kg+j)\dd t
 \lesssim L_T^{-\frac{1}{2}}.
\]
For such $v$ define
\[
 \mathcal E_T v:=(v_D(0),v_B(0),v_\beta(0),v_\omega(T),v_a(T))
       \in\R^7,\qquad
 \mathcal E_\infty v=\lim_{T\to\infty}\mathcal E_T v .
\]
Thus $|(\mathcal E_\infty-\mathcal E_T)v|\lesssim L_T^{-\frac{1}{2}}$.
Since $\mathcal E_\infty v_h=\frac{S(p+h)-S(p)}{\|h\|_{E_1}}$,
we obtain
\begin{align*}
 \frac{|S(p+h)-S(p)-\mathcal E_\infty V_p h|}{\|h\|_{E_1}}
 &\le C_T\rho_T\left(v_h-\frac{V_p h}{\|h\|_{E_1}}\right)
       +C L_T^{-\frac{1}{2}},\\
 \|\mathcal E_\infty(V_{p'}-V_p)\|_{E_1\to\R^7}
 &\le C_T\sup_{\|q\|_{E_1}\le1}\rho_T((V_{p'}-V_p)q)
      +C L_T^{-\frac{1}{2}} .
\end{align*}
At fixed $T$ the first terms on the right tend to zero as
$h\to0$ and $p'\to p$ in $E_3$, respectively. Letting $T\to\infty$
gives $DS(p)=\mathcal E_\infty V_p$ and continuity of the extension.
\end{proof}

\parahead{Differentiation of the Galilean and quadratic phases.}
Set
$A(v,b)f:=\mathcal G_{-v}\mathcal L_{-b}f$ and $F:=(F_\beta,F_B,F_D)$.
Apply the phase estimate of Section~\ref{graph-coordinates}
with $j=1$ and $p(x)=(-x_1,-x_2,|x|^2/4)$. The largest degree
is two. Hence $(v,b,f)\mapsto A(v,b)f$ is continuous into $X_3$
and $C^1$ into $X_1$, with differential
\[
 A(v,b)\big[h-i(\dot v\cdot x)f+\tfrac i4\dot b\,|x|^2f\big].
\]

Put $\Delta f:=A(v+\dot v,b+\dot b)(f+h)-A(v,b)f$. Then
\[
 \|\Delta f\|_{X_3}=o(1),\qquad
 \|\Delta f\|_{X_1}\lesssim |\dot v|+|\dot b|+\|h\|_{X_3}.
\]
Set $z:=A(v,b)f$. The map $p(z):=(Y_0,\omega_0,a_0,\gamma_0)$
is smooth from $X_j$ to $E_j$, $j=1,3$, by the formula
$Y_0=P I_1z+\mathcal K(z)$ in the proof of Lemma~\ref{tr:early}.
Thus $\Delta p=p(z+\Delta f)-p(z)$ tends to zero in $E_3$ and
$\|\Delta p-Dp(z)\Delta f\|_{E_1}\lesssim\|\Delta f\|_{X_1}^2$.
In Lemma~\ref{weak-selection} the convergence in $E_3$ allows us
to expand $S$, while $\|\Delta p\|_{E_1}\lesssim\|\Delta f\|_{X_1}$
controls the remainder. Thus
\[
 S(p(z+\Delta f))-S(p(z))
 =DS(p(z))Dp(z)\Delta f+o(\|\Delta f\|_{X_1}).
\]
The error is $o(|\dot v|+|\dot b|+\|h\|_{X_3})$. Since $DS(p(z))$
varies continuously in operator norm on $E_1$ and the initial values of
$\beta,B,D$ depend smoothly on the datum in $X_1$, the map
$(v,b,f)\mapsto F(A(v,b)f)$ is $C^1$.

At $(v,b,f)=(0,0,Q)$ the derivatives of the defining equations are
\[
 \p_{(v,b)}(F_\beta,F_B)=
 \begin{pmatrix}-\mathrm{Id}_2&0\\0&-\frac{I}{4}\end{pmatrix},\qquad
 \p_{(v,b)}F_D=0,\qquad D_fF_D[h]=(\Rea h,Q).
\]
Parity gives the off-diagonal zeros and
$(|x|^2Q,\Lambda Q)=-I$ gives the derivative in $b$. Solving the boost
equations alone at $b=0$ leaves two independent constraints.
Solving the three equations jointly leaves one, with differential
$(\Rea h,Q)$. In particular if $f\in\mathcal L_c\cM$ for small
$c$, then $\mathcal L_{-c}f\in\cM$ solves the same three equations
after removal of the boost. Uniqueness gives $c=b(f)$. This proves
both graph assertions and disjointness of the leaves in $X_3$.

The solutions constructed in Section~\ref{selection} satisfy
\eqref{strong3} and the bound \eqref{weak3} for $P\cD Y$ by
\eqref{it}, since $k\lesssim g$ and $d\lesssim g$. Uniqueness in
the weaker norm identifies the two constructions on their common
domain.

\parahead{Local invariance.}
It suffices to verify the estimates for a time translate in the uniqueness
class at order three. In the notation of Section~\ref{graphs} we have
$s=\frac{\tau}{c}+\frac{t}{c^2}$,
$y=\frac{x-2v\tau}{c}$ and $\widetilde z(t,x)=c^{-1}z(s,y)$
up to a constant phase. Thus for $t\ge1$ and $|\tau|$ small,
\[
 \|\widetilde z(t)\|_{L^\infty_x}=c^{-1}\|z(s)\|_{L^\infty_y},
 \qquad
 \|x\widetilde z(t)\|_{L^2_x}\le
 c\|yz(s)\|_{L^2_y}+2|v\tau|\|z(s)\|_{L^2_y}.
\]
As $\frac{1}{2}<c<2$, the image of a unit cube in the $y$
coordinates meets at most a fixed number of unit cubes. Hence
$C_2(\widetilde z(t))\lesssim C_2(z(s))$, and
$e^{-\rho\la x\ra}\lesssim e^{-\frac{\rho}{2}\la y\ra}$
gives the localized bound with the weaker weight. By Lemma~\ref{loc} the
projected radiation satisfies the same bounds. For $t\le1$
we use persistence in $X_3$. The terminal conditions are preserved
since the transformed $B,D$ equal $B(s),D(s)$, respectively,
and the transformed boost tends to zero. Uniqueness now gives
the claimed invariance.

\subsubsection{The first moment of the radiation profile}\label{third-moment}
We verify the hypotheses of Lemma~\ref{moment-tail} at order three.
In \eqref{slow} the localized operator defining $g_0$ has
time derivative of size $O(|a'|+|\beta'|+|\omega'|)$. Applying
it to $tY_t=U+[\cD,P]Y-\frac{1}{2}x\cdot\nabla Y$ as in
Lemma~\ref{two-recovery}, we obtain
\[
 \|\chi^{-1}g_0\|_{L^2_x}\lesssim\eps k,\qquad
 t\|\chi^{-1}\p_t g_0\|_{L^2_x}
 \lesssim\eps g+\eps tk(|a'|+|\beta'|+|\omega'|)
 \lesssim\eps g .
\]
On compact intervals the equation gives $\p_t Y\in L^\infty_tL^2_x$,
so the localized source is locally absolutely continuous in the
weighted space of Lemma~\ref{moment-tail}. The estimate of $g_1$ in
\eqref{slow} holds in $H^1_x$ by \eqref{strong3} and the product
rule. Moreover,
\[
 \||z|^2z\|_{H^1_x}\lesssim\|z\|_{L^\infty_x}^2\|z\|_{H^1_x}
 \lesssim\eps^3d^2 .
\]
Thus $e^{-it\Delta}z(t)$ converges in $H^1_x$. The preceding
bounds on $g_0$, $g_1$ and $\|z\|_{L^\infty_x}$ give the same
estimate for $\mathcal J_tz$ as in the proof following
Lemma~\ref{moment-tail}. In particular, for $b>a\ge2$,
\[
 \|e^{-ib\Delta}r(b)-e^{-ia\Delta}r(a)\|_\Sigma
 \lesssim\eps(L_a^{-1/4}+T_a k(a))\longrightarrow0
 \quad\text{as }a\to\infty,
\]
where the last term bounds the contribution of $r-z$. This proves
\eqref{scatter} for data in $X_3$.

\subsection{Evolution off the hypersurface}\label{third-off}
We extend the two assertions of Proposition~\ref{nonradialcompare}
to $N=3$. First we compare the solutions with the same initial
radiation. We then estimate the radiation in the rescaled coordinates
up to $\ell=h$ for $\delta>0$ and through the second conformal
change of variables for $\delta<0$.

\subsubsection{Comparison up to the first rescaling}\label{third-early}
We compare $u_{\delta,Kh}$ and $\mathcal C_{Kh}u_*$ on
$[0,t_1]$, where $t_1=r_1/h$ as in Lemma~\ref{tr:early}.
We replace the $\mathcal R_4$ norm in that lemma by the norms
in \eqref{strong3}, both for $Y$ and for $\Delta Y$.
For the reference solution, the differentiated dilation formula
in the proof of Lemma~\ref{tr:early} applies. Since $d_c\sim1$,
$\tau\sim t$, $|\theta|\lesssim_K h$ and $hT\lesssim1$, it gives,
for $1\le t\le t_1$,
\[
 \|\chi\p_t Y_c(t)\|_{L^2_x}
 \lesssim_K \eps\frac{g(t)}{T}+h^2+h\eps k(t)
 \lesssim_K\frac{\eps g(t)+h}{T}.
\]
Here the scaling derivative is estimated by \eqref{weak3},
and the term containing $\theta\Lambda Z_*$ by the localized
$H^2_x$ estimate in \eqref{strong3}. The latter estimate also
bounds the localized source at order two. The global $H^2_x$ bound, the first moment,
the bounds on unit cubes and the $L^\infty_x$ estimate follow from
\eqref{thirdpack} since the initial data have $X_3$ size $O(\eps+h)$.

The localized formulas for the initial coordinates give an $O(h^3)$ bound
in $X_3$ for the difference of the initial radiation terms. Since
$g(t)/k(t)=L_t^{5/2}$, we have
\[
 \frac{h^3g(t)}{h^2 T_t^2 k(t)}
 = h\frac{L_t^{5/2}}{T_t^2}\lesssim h .
\]
Thus the extra factor of $h$ compensates for the logarithmic loss
in the local $H^2_x$ estimate \eqref{cut3}.
\parahead{The local estimate for the perturbed solution.}
A direct use of \eqref{cut3} on its entire initial datum would
lose $\frac{g}{k}=L_t^{\frac{5}{2}}$ in the local norm. Instead let
$R(t)$ be the strong norm of $Y-Y_c$ on $[0,t]$, including
the free source bounds, and use the known local estimate
for $Y_c$. Fix the bootstrap constants of Lemma~\ref{tr:early}.
Assume that $R(t)\lesssim h^2 T_t^2$ and that both strong norms are
$O(\eps+r_1^2)+o_h(1)$. With $L:=\log(\frac{1}{h})$ the linear estimates for the
difference yield
\[
 R(t)\le C\left(h^3(1+L)^{\frac{5}{2}}
       +\sup_{v\le t}\frac{\|\chi^{-1}
         (\mathfrak F-\mathfrak F_c)(v)\|_{H^2_x}}{k(v)}\right)
       +C(\eps+r_1^2+o_h(1))^2 R(t).
\]
Indeed, only the homogeneous difference loses the logarithm.

The localized source uses $k*k\lesssim k$ and the cubic uses
\eqref{thirdpack} by polarization with one difference measured in the strong norm. The
free moment and the localized free source are then
bounded using this same local norm.

We first estimate the two localized nonlinearities separately by
\eqref{fbound}.
Since $|B|+|D|\lesssim W$ on both trajectories, their combined
bound divided by $k$ is at most
\[
 C\left(\eps+o_h(1)+\sup_{v\le t}\frac{h^2}{k(v)}\right)
   + C(\eps+r_1+o_h(1))R(t).
\]
Indeed, the local norm divided by $k$ is at most the reference
bound plus $R(t)$. Since $t\le r_1 h^{-1}$,
\[
 \sup_{v\le t}\frac{h^2}{k(v)}
 \le h(h+r_1)\log^2(2+r_1 h^{-1})=o_h(1).
\]
Choose $r_1,\eps$ and then $h$ so small that the combined
coefficient of $R(t)$ is at most $\frac{1}{2}$. Absorption gives
$R(t)\lesssim\eps+o_h(1)$, proving the first bound of
\eqref{tr:earlybasic}.

We can now estimate the difference of the
localized sources as in Lemma~\ref{tr:early}. This uses only
the time derivative of the reference radiation. After absorption
and division by $h^2 T_t^2$ the resulting estimate reads
\[
 \frac{R(t)}{h^2T_t^2}\lesssim
 \frac{h(1+L)^{\frac{5}{2}}}{T_t^2}+o_*(1)=o_*(1) .
\]
This improves the assumed difference estimate uniformly up to
the first rescaling.

For the oscillatory terms of degree $\ell=2,3$ we again use
\eqref{phaseparts} with the reference trajectory as the second
one. Since $\omega\sim1$,
\[
 |\Psi|\lesssim\min(h^2T^3,1),\qquad
 |\Delta\gamma'|\lesssim h^2T^2,\qquad
 T(|\omega'|+|\gamma'-\omega|)\lesssim1 ,
\]
the boundary terms and the integrals in which no derivative falls on
$C_{r,2}$ have the bounds in Lemma~\ref{tr:early}. For the derivative
of the reference amplitude we now have only
\[
 |C_{r,2}'|\lesssim W^{\ell-1}\frac{\eps g+h}{T}.
\]
The corresponding integrand is bounded by
$C\min(h^2T^3,1)W^{\ell-1}(\eps g+h)/T$.

For $\ell=3$ the new part is bounded after integration by
\[
 C\eps^3 h^2\int T^2 k^2g\dd t+
 C\eps h^2\int \frac{g}{T}\dd t\lesssim\eps h^2 .
\]
For $\ell=2$ the corresponding bound is
\[
 C\eps^2 h^2\int_0^t T_v^2 k(v)g(v)\dd v+
 C\eps h^2\int_0^t T_v^{\frac{1}{2}}g(v)\dd v
 \lesssim \eps h^2 T_t ,
\]
using $\min(h^2T^3,1)\le hT^{\frac{3}{2}}$ on the second term. For $\ell=3$ the
integral over times greater than $S$ is $O(h^2 L_S^{-2})$. In fact $T^2 k^2
g=T^{-1}L_t^{-\frac{7}{2}}$ and
$\frac{g}{T}=T^{-2}L_t^{\frac{1}{2}}$. More precisely,
\[
 \int_S^\infty T^2 k^2g\dd t\le\frac{4}{5} L_S^{-\frac{5}{2}},\qquad
 \int_S^\infty \frac{g}{T}\dd t
 \lesssim T_S^{-1}\sum_{j\ge0}2^{-j}\sqrt{L_S+1+j}
 \lesssim T_S^{-1}\sqrt{L_S}.
\]
For the first estimate we use $T^{-1}\le2L_t'$.
For the second we sum over $2^jT_S\le T<2^{j+1}T_S$.

\parahead{The first variation of the corrected mass.}
To obtain the coefficient $d_*$ of Theorem~\ref{quantitative-transverse}
we estimate the change in the difference quotient after a time $S$.
The comparison on $[0,t_1]$ uses only $|\delta|=h^2$, so we may take
$K=0$ for both signs. Put
$\Delta D(t):=D(t;f_\delta)-D(t;f_*)$. Then
\begin{equation}\label{sharpD}
 \frac{|\Delta D(t)-\Delta D(S)|}{h^2}
 \lesssim L_S^{-2}+(ht)^2,\qquad 2\le S\le t\le r_1/h .
\end{equation}
Indeed, restrict the integrations in the proof of \eqref{tr:diff1}
to $[S,t]$. The changes of center and boost add terms bounded
by $Ch^2(T^2W^3+TW^2)$, since
$|\Delta x_c|+T|\Delta\beta|\lesssim h^2T^2$.
After division by $h^2$, the endpoint terms and the integrals
at fixed phase, including the terms of degree at least four,
are bounded by
\[
 C\sum_{v=S,t}T_v^3W(v)^3+
 C\sum_{j=2}^4\int_S^t T_v^{j-1}W(v)^j\dd v
 \lesssim \eps^2 L_S^{-3}+(ht)^2 .
\]
Here $T_vW(v)\le\eps L_v^{-2}+hT_v$, $ht\le r_1$ and
$\int_S^\infty T_v^{-1}L_v^{-2j}\dd v\lesssim L_S^{1-2j}$.
The additional term from differentiating the reference amplitude
is bounded by
\[
 C\eps^3 L_S^{-5/2}
 +C\eps\int_S^t\min(h^2T_v^3,1)\frac{g(v)}{T_v}\dd v .
\]
The last integral is $O(T_S^{-1}\sqrt{L_S})$ by the preceding
calculation. This proves \eqref{sharpD}.

To estimate the derivative at $\delta=0$, repeat the calculation
on $[0,t]$ with $\Delta D(0)=\delta$. At fixed $t$ the last
integral tends to zero with $h$ by dominated convergence. In the
other terms $W$ tends to $\eps k$. Their limit superior is
bounded by $C\eps^2$ uniformly in $t$. Smooth
dependence at finite time therefore gives
\[
 \dot D(t):=\left.\p_\delta D(t;f_\delta)\right|_{\delta=0},
 \qquad |\dot D(t)-1|\lesssim\eps^2,\qquad
 |\dot D(t)-\dot D(S)|\lesssim L_S^{-2}\quad(t\ge S\ge2).
\]
In particular $d_*:=\lim_{t\to\infty}\dot D(t)$ exists and
$|d_*-1|\lesssim\eps^2$. The tail bound is uniform for the
reference data in the small ball in $X_3$.
\subsubsection{Two local estimates on the rescaled intervals}
The logarithmic loss at order two can be absorbed in the cubic
terms but would be too large in the quadratic modulation
equations. For the latter we use the local $L^2_x$ estimate.

We take $H_*$ at order two and use $\mathcal A_i$ at orders $i=0,2$.
For the upper component we estimate its spatial supremum in place
of the uniformly local Sobolev norm. With $L:=\log(1/h)$ and
$0<\alpha<1/2$ as in Lemma~\ref{tr:windows}, we prove
\begin{align}
 &\sup H_*\lesssim\eps+o_h(1),\quad
 \sup \mathcal A_0\lesssim h,\quad \sup \mathcal A_2\lesssim h\sqrt L,\nonumber\\
 &\|\mathcal A_0\|_{L^2_s(J_j)}\lesssim\sqrt h\,\frac{\mu_j^\alpha}{L},\qquad
 \|\mathcal A_2\|_{L^2_s(J_j)}\lesssim\sqrt{hL}\,\mu_j^\alpha,\nonumber\\
 &\|\mathcal U_\ell Z_1\|_{L^2_s L^\infty_x(J_j)}
 \lesssim\sqrt h\,\mu_j^\alpha .\label{thirdwindows}
\end{align}
We use a continuity argument for
the six estimates with fixed bootstrap constants. The pure cubic has the same
$L^1_v H^2_x$ and $L^1_v L^1_x$ bounds as in \eqref{tr:sourcewindows} using
\[
 \||z|^2z\|_{H^2_x}\lesssim\|z\|_{L^\infty_x}^2\|z\|_{H^2_x},\qquad
 \||z|^2z\|_{L^1_x}\le\|z\|_{L^\infty_x}\|z\|_{L^2_x}^2 .
\]
For the terms with two first derivatives use
\[
 \|\nabla z\|_{L^4_x}^4
 =-\Rea\int\bar z\,\operatorname{div}(|\nabla z|^2\nabla z)
 \lesssim\|z\|_{L^\infty_x}\|\nabla z\|_{L^4_x}^2\|\nabla^2 z\|_{L^2_x},
\]
first for smooth compactly supported functions and then by
approximation. For the local sources in \eqref{tr:F} and \eqref{tr:frozen}, at order
$i=0,2$ use respectively
\[
 C(\mathcal A_i+(h+\mathcal A_2)^2),\qquad C(\theta \mathcal A_i+(h+\mathcal A_2)^2)
\]
with exponential localization. The linear terms require no additional
derivatives. On each interval the quadratic error is $O(h^2 L)$ pointwise, so
its normalized contribution tends to zero even at $\mu=h$.

To sum the localized terms in the global $H^2_x$ estimate use, on an interval $J$ of
length $O(\frac{1}{h})$,
\begin{equation}\label{thirdTT}
 \left\|\int_J e^{-iv\Delta}F(v)\dd v\right\|_{H^2_x}
 \lesssim\sqrt L\,\|\chi^{-1}F\|_{L^2_vH^2_x(J)} .
\end{equation}
Indeed, writing $a(v)=\|\chi^{-1}F(v)\|_{H^2_x}$, the square of
the left-hand side is bounded by
\[
 C\int_J\int_J\frac{a(v)a(w)}{1+|v-w|}\dd v\,\dd w
 \lesssim\log(2+|J|)\|a\|_{L^2_v(J)}^2.
\]
After differentiating the sources we used the free dispersive estimate or
unitarity, followed by Young's inequality. The localized bound summed over the intervals is
$O(\sqrt h\,L\sum_j\mu_j^\alpha+h^{\frac{3}{2}}L^{\frac{3}{2}}(1+L))=o_h(1)$, since
the change to each subsequent scale is bounded. The lower component is $O(\mathcal A_2)$. This gives
the first bound of \eqref{thirdwindows}.

At each change of scale we estimate $\mathcal A_0$ for sources up to
$\frac{t_1}{2}$ as in Lemma~\ref{tr:windows}, using \eqref{thirdpack} and the
initial $\cB_0$ bound. For $\mathcal A_2$ only the initial datum requires a
different estimate. We split it at radius $h^{-1}$. Write $\eps_0:=\eps+h$ to include the added quadratic phase
even when $f_*=Q$.

The outer part is $O(\eps_0 h)$
in $H^2_x$, hence has this bound also in the local $L^2_s H^2_x$
estimate by \eqref{tr:smoothing}. This contributes
$O(\eps_0 \frac{h^{\frac{1}{2}-\alpha}}{\sqrt L})$ in the normalized estimate. On the inner
part use the bounds before \eqref{cut3}. In \eqref{tr:transfer} the elapsed time is
$\gtrsim_{r_1} \frac{1}{h\mu^2}$ and $\tau\gtrsim_\theta \frac{1}{h}$, so its contribution is
at most
\[
 C_{r_1,\theta}\eps_0 h\mu
 \left(\frac{L^{\frac{5}{2}}+(1+|\log\mu|^2)\sqrt L}{L^2}
       +\frac{\sqrt L}{L}\right)
 \lesssim C_{r_1,\theta}\eps_0 h\mu^\alpha\sqrt L .
\]
The shifts of centers have bounded size in the original coordinates and preserve this bound.

At either order the coefficient of a localized source from an earlier interval
at scale $\nu$ is
\[
 h(\frac{\mu}{\nu})(\frac{1+|\log(\frac{\nu}{\mu})|^2}{L^2}+\frac{1}{L}).
\]
At orders zero and two the $L^1_v$ norms of the sources are $O(\frac{\nu^\alpha}{L}+h L)$ and
$O(\nu^\alpha\sqrt L+hL)$, respectively. After normalization the sums are
$o_h(1)$ in both the supremum and the local space-time norms. The cubic terms
from $\frac{t_1}{2}$ through the current interval still contribute
$O(M_0 M_C^2 h)$ in $H^2_x$ and local $L^2_s H^2_x$, where
$M_0,M_C$ now denote the constants in the first and last bounds
of \eqref{thirdwindows}.

At each change of scale the lower component of the datum can be as large as
$O(h\sqrt L)$. Its pointwise contribution at both orders is $O_\theta(h^2
L^{-\frac{3}{2}})$ by \eqref{disp}. The two current localized sources have coefficient
$O(\theta)$ on the corresponding $\mathcal A_i$ ratios by convolution with $k$. This proves the
analogues of \eqref{tr:closeA} at order zero. At order two both the supremum
and the $L^2_s(J_j)$ norm, after normalization as in \eqref{thirdwindows}, are bounded
by $C_{r_1,\theta}\eps+C\theta M+o_h(1)$, where $M$ denotes the corresponding ratio.

For the last bound in \eqref{thirdwindows}, only the $L^1_x$ norm
of the earlier sources is needed.
For the localized source on the current and preceding intervals we
split at time difference $L^{-2}$. Below $L^{-2}$, unitarity in $H^2_x$ and
Sobolev embedding give the factor $L^{-2}$ multiplying the $L^2_s$ bound
on $\mathcal A_2$. Above $L^{-2}$, the $L^1_x$ to $L^\infty_x$ estimate gives the
factor $O(L)$ multiplying the $L^2_s$ bound on $\mathcal A_0$.

The normalized contribution of $\mathcal A_2$ is
$O(L^{-\frac{3}{2}})$, and that of $\mathcal A_0$ is precisely the one in the preceding
bootstrap argument. Indeed, on the two adjacent intervals $J$ together, the
localized contribution to the unnormalized time norm is bounded by
\[
 C L^{-2}\|\mathcal A_2\|_{L^2_s(J)}+C L\|\mathcal A_0\|_{L^2_s(J)}
    +C h^{\frac{3}{2}}L^2 .
\]
Division by $\sqrt h\,\mu^\alpha$ contributes at most
$C h^{1-\alpha}L^2$ on the last term. This split uses unitarity
only on time differences below $L^{-2}$, where the free dispersive
kernel itself is nonintegrable. For the cubic use the $L^1_v H^2_x$ bound. We
close all six estimates by choosing the constants as in Lemma~\ref{tr:windows}
and fixing the additional bounds at order two. On compact intervals substitution
of the improved bounds gives $O_{K,r_1,\theta}(\eps)+o_h(1)$ for each ratio.

The quadratic terms in the modulation equations require only $\mathcal A_0$. Set $P_2:=h+\mathcal A_2$. The errors in
$(\log \ell)_s,B_s,D_s$ relative to the three displayed leading terms in
\eqref{tr:scaled} are bounded respectively by
\begin{align*}
 &C((h+\mathcal A_0)^2+P_2^3),\\
 &C(h \mathcal A_0+\mathcal A_0^2+P_2^3),\\
 &C(h^2 \mathcal A_0+h \mathcal A_0^2+\mathcal A_0^2\sqrt{\mathcal A_0 \mathcal A_2}+P_2^4).
\end{align*}
For the last estimate we use \eqref{qpart} and the two-dimensional
interpolation inequality
$\|\chi^2 Z\|_{L^\infty_x}\lesssim\sqrt{\mathcal A_0 \mathcal A_2}$
in rescaled coordinates. We estimate the higher order terms, including
those with a derivative in $\mathcal W$, in local $H^2_x$.

To check the cubic bound, write $\vct
h_0=B\vct{\Phi}_B+R_c$
in the instantaneous frame in \eqref{qpart}, where
$\|\chi R_c\|_{L^2_x}\lesssim \mathcal A_0$ and
$\|\chi R_c\|_{H^2_x}\lesssim \mathcal A_2$.
The $B^3$ coefficient in $\mathfrak d_3$ is zero. The terms linear and quadratic in $R_c$ are bounded by
$C(h^2 \mathcal A_0+h \mathcal A_0^2)$ since the coefficients are
localized and no derivative falls on $R_c$.

In the term cubic in $R_c$, $\mathscr S_1 R_c$ contributes $C\mathcal A_0$
in local $L^2_x$,
and $N_2(R_c)$ contributes $C \mathcal A_0\sqrt{\mathcal A_0 \mathcal A_2}$ in the dual weighted
norm by placing one factor in weighted $L^\infty_x$.

Every term
omitted in \eqref{qpart} contributes $O(P_2^4)$ in this equation
since $|D|\lesssim h^2$. The odd velocities after scaling obey the second line by
parity. By \eqref{thirdwindows} the contribution of the cubic
term to the variation of $\frac{D}{h^2}$ on $J_j$ is bounded by
\[
 h^{-2}\|\mathcal A_0\|_{L^2_s(J_j)}^2
     \big(\sup_{J_j}\mathcal A_0\sup_{J_j}\mathcal A_2\big)^{\frac{1}{2}}
 \lesssim h^{-2}\frac{h\mu_j^{2\alpha}}{L^2}\,hL^{\frac{1}{4}}
 =\mu_j^{2\alpha} L^{-\frac{7}{4}} .
\]
Terms $P_2^3$ in the second line and $P_2^4$ in the last contribute $O(h L^2)$ or less
per interval after normalization. Both sums tend to zero. The odd velocity bound
acquires an extra $O(h^3L^{\frac{3}{2}})$, whose integrated bound per interval is
$o(h\mu_j^\alpha/L)$ since $\mu_j\ge h$ and $\alpha<1/2$.
Thus the integrated errors in \eqref{tr:reduced} are still $o_h(1)$,
and the pointwise error in $(\log\ell)_\xi$ is
$O(h+h^2L^{3/2})$. For $\delta<0$ the bound for
$G'$ in \eqref{scale-primitive} therefore gives the same strict
improvement as in Section~\ref{tr:main}. For $\delta>0$ the total
error in the equation for $p$ is less than $\min(r_1/2,P_0/2)$
for small $h$. The argument there gives
\[
 \ell(t_e)=h,\qquad B(t_e)\ge r_1 h/2,\qquad
 \|w_e\|_{H^1_y}\lesssim H_*+|B_e|+|D_e|+\mathcal A_0(t_e)^2
 \lesssim\eps+o_h(1).
\]
In the last estimate the quadratic form in \eqref{mcharge}
is bounded on the localized $L^2_x$ space by Lemma~\ref{loc}.
This proves the second assertion of Proposition~\ref{nonradialcompare}
at order three.

\subsubsection{The second conformal transformation at the endpoint}\label{third-incoming}
Use the notation $v,U,t_1,\tau,\zeta$ of Section~\ref{incoming}.
On the compact intervals replace \eqref{in:v} by
\eqref{thirdwindows}, with small coefficient $\zeta$ in every estimate. In particular
the localized sources $F_v$ in orders $0,2$ have respectively $L^2_t$ bounds
$\zeta\frac{\sqrt h}{L},\zeta\sqrt{hL}$ and $L^1_t$ bounds $\frac{\zeta}{L},\zeta\sqrt L$. The errors
in the changes of $B,D$ at the joining time require only local $L^2_x$ bounds
since the quadratic form and the test functions are localized.

The error $e$ in \eqref{in:zt} is $O_K(h^2)$ in
localized $L^2_x$ and $O_K(h^2\sqrt L)$ in localized $H^2_x$, and the lower component is
$O(\zeta h)$ and $O(\zeta h\sqrt L)$ respectively. We again subtract the
projections and use that the first variation of the quadratic phase acting on
the solitary wave belongs to the generalized kernel. The signed change of variables gives the local
estimates on $0\le u\le\frac{\tau}{4}$ at both orders as in \eqref{in:entry}.

To propagate the moments put
\[
 M(t):=\sum_{|\beta|+|\nu|\le2}
      T_t^{-|\beta|}\|x^\beta\p^\nu z_v(t)\|_{L^2_x} .
\]
When $b$ of the $j$ factors of $x$ are replaced by derivatives
in commuting through $e^{i(t-s)\Delta}$, the coefficient after
normalization satisfies
\[
             \frac{(t-s)^b T_s^{j-b}}{T_t^j}\le1,\qquad
             0\le b\le j\le2.
\]
Terms from $[\partial_j,x_k]=\delta_{jk}$ have lower total order and satisfy the same bound.
For the cubic with one derivative and one moment put the moment
on the differentiated factor. With two moments no derivative
remains. The $H^2_x$ product estimate therefore bounds the cubic
contribution by $\int_0^t\|z_v(s)\|_{L^\infty_x}^2 M(s)\dd s$.
For the localized source absorb the monomials into the exponential
weight. Its contribution before $t_1$ is bounded by
$C\zeta\int_0^{t_1}k(s)\dd s$. On $[t_1,t]$ the estimate
\eqref{thirdTT} gives $C\sqrt L\,\zeta\sqrt{hL}=C\zeta\sqrt h\,L$.
Hence
\[
 M(t)\lesssim\zeta+\int_0^t\|z_v(s)\|_{L^\infty_x}^2 M(s)\dd s .
\]
Up to $t_1$ we have $\|z_v(s)\|_{L^\infty_x}^2\lesssim\zeta^2d(s)^2$.
Thereafter \eqref{thirdwindows} bounds the integral of this
coefficient by $C_K\zeta^2 h$. Hence $M(t)\lesssim_K\zeta$ by
Gronwall's inequality. Since $hT_t\lesssim_K1$, substitution in
the cubic estimate gives \eqref{in:lateN} and \eqref{in:earlyN}
at order two. For the product of two first derivatives we use
the integration by parts following \eqref{thirdwindows}.

We next estimate the early sources in the norm $\mathcal P_s$
of Section~\ref{incoming}, now with combined order two. For a
unit cube $C$ write
\[
 M_C(f):=\sum_{|\beta|+|\nu|\le2}
 T_s^{-|\beta|}\|x^\beta\p^\nu f\|_{L^2_x(C)} .
\]
Put all moments on $f_1$. For $j=|\beta|\le2$ we have
\[
 \|T_s^{-j}x^\beta f_1 f_2 f_3\|_{H^{2-j}_x(C)}
 \lesssim M_C(f_1)\|f_2\|_{H^2_x(C)}\|f_3\|_{H^2_x(C)} .
\]
Indeed $H^2_x(C)\subset L^\infty_x(C)\cap W^{1,4}_x(C)$, and the
terms with two first derivatives use $L^4_x\cdot L^4_x\subset L^2_x$.
Derivatives of the monomial lower its degree. Summing the squares
gives the $L^2_x$ bound with both local $H^2_x$ norms in the supremum.
For the $L^1_x$ bound use $|C|=1$ and Cauchy--Schwarz in $C$
on the first two factors. For three copies of $z_v(s)$, allowing
conjugation, this gives $C\zeta^3g(s)$ in the combined $L^1_x$ norm.

At time $s\ge4$ split the initial datum at radius $T_s$.
After commuting the normalized moments the exterior part is
$O(\zeta/T_s)$ in the combined $L^2_x$ norm since one power of $x$
is available in $X_3$. The interior part of the datum contributes
$O(\zeta\sqrt{L_s})$ in the combined $L^1_x$ norm by
Cauchy--Schwarz. The localized sources and cubic terms up to
$s/4$ contribute at most
\[
 C\int_0^{s/4}(\zeta k(v)+\zeta^3 g(v))\dd v
 \lesssim\zeta(1+L_s)^2 .
\]
For the contribution $R$ from $[s/4,s]$ we commute the normalized
moments as in Section~\ref{incoming}. Each resulting localized term
has $L^{4/3}_x$ norm $O(\zeta k(s))$ by H\"older's inequality. By
\eqref{dual-late} for these terms and \eqref{in:earlyN} with the
normalized moments for the cubic, we have
\[
 \left(\sum_C M_C(R)^2\right)^{1/2}
 \lesssim \zeta s^{3/4}k(s)+\zeta^3 T_s^{-1}
 \lesssim\zeta T_s^{-1/4}.
\]
We may include the exterior part in $R$. In a product containing
$R$ take $f_1=R$ in the cube estimate. Each other factor, either
the full wave or its earlier part, has $H^2_x$ norm $O(\zeta)$
and local $H^2_x$ norm $O(\zeta d(s)(1+L_s)^2)$ by
\eqref{strong3} and free dispersion. This gives
$O(\zeta^3T_s^{-5/4}(1+L_s)^2)$ in the combined $L^1_x$ norm, which is
$O(\zeta^3 k(s))$.
The $L^2_x$ bound has an additional factor $d(s)(1+L_s)^2$.
For three earlier factors the representation in Lemma~\ref{triple}
gives $O(\zeta^3 s^{-2}(1+L_s)^6)$ since differentiation and
the formula for the center preserve the combined order.
For $0\le s\le4$ the cube estimate gives $O(\zeta^3)$ directly.

We claim that \eqref{in:freeest}--\eqref{in:locest} hold for the $L^\infty_x$
norm of the free wave and the local $L^2_x$ norm of the projected wave. On $J_R'$ the pointwise and $L^2_u$ bounds
for the local $H^2_x$ norm of the projected wave become
\begin{equation}\label{thirdincident}
 C\zeta R^{-1}\sqrt{L_R},\qquad C\zeta R^{-\frac{1}{2}}\sqrt{L_R},
\end{equation}
respectively. As in Section~\ref{incoming}, $\zeta$ may be
made arbitrarily small. For $R<4$ we use the global $H^2_x$ bound for the
initial radiation, uniform boundedness of the group and Sobolev embedding.
In the following kernel estimates on $J_R'$ take $R\ge4$.
\begin{enumerate}
\item The initial datum in \eqref{in:kernel} is the upper component $f=z_v(0)$. Its $X_3$ norm is $O(\zeta)$ by the initial chart,
so $\|\la x\ra f\|_{L^1_x}\le\|\la x\ra^{-2}\|_{L^2_x}
\|\la x\ra^3 f\|_{L^2_x}\lesssim\zeta$. For the zeroth order cancellation
\eqref{in:flat} use just this first moment.

In the difference of phases at zero use
$|e^{ic}-1|\le 2|c|^{\frac{1}{2}}$ and $|c|\lesssim R^{-\frac{3}{2}}|y|^2$ for
$u-w\le\sqrt R$. The spatial estimate also requires only the first moment. The
sum of the errors from the spatial variation, the prefactor and the time
variation of the phase is bounded by
\[
 C R^{-1}(R^{-1}+R^{-\frac{1}{2}}+R^{-\frac{3}{4}})\|\la x\ra f\|_{L^1_x}
 \lesssim\zeta R^{-\frac{3}{2}}.
\]
At order two we split the datum at radius $R$. The outer part contributes $O(\frac{\zeta}{R})$ globally
at order two, uniformly after both free evolutions and multiplication by the
quadratic phase, by the differentiation formula for \eqref{in:kernel} and the
$X_3$ tail bound. Apply \eqref{tr:smoothing}
for its local time norm.

For the inner part the combined $L^1_x$ bound is
$O(\zeta\sqrt{L_R})$. Indeed, for $|\beta|+|\nu|\le2$,
$\|\la x\ra x^\beta\p^\nu f\|_{L^2_x}\lesssim\zeta$, and
$\|\la x\ra^{-1}\|_{L^2_x(|x|\le2R)}\lesssim\sqrt{L_R}$.
Derivatives on the smooth cutoff only improve these estimates. For $d_a(w)\gtrsim R$ the free kernel gives the factor $C/R$.
Since $\int_0^u k(u-w)\dd w\lesssim1$, the Duhamel formula in
the proof of Lemma~\ref{incident} gives \eqref{thirdincident} without cancellation.
\item For sources preceding the overlap interval we apply the combined
estimates above. For the part of the early cubic with $s\ge cR$
we use the original $H^2_x$
estimate and \eqref{tr:smoothing}. The late cubics contribute $O(\zeta h)$ globally by
\eqref{in:lateN} at order two.

For the later localized sources on $w\le\frac{\tau}{4}$ we split the integral
into $w+\tau-s<L^{-2}$ and its complement. On the first part use the order two
bound with convolution factor $O(L^{-2})$. On the complement the free dispersive estimate gives a factor $O(L)$
multiplying the zeroth order bound. This gives $O(\zeta\sqrt h)$
in $L^2_w L^\infty_x$.

For the local $H^2_x$ norm the corresponding bound is $O(\zeta\sqrt h\,
L^{\frac{3}{2}})$, using the order two source on both parts. Equivalently, we
may reflect the source in time and extend it by zero in the convolution.
\item For $w\ge\frac{\tau}{8}$ the late localized terms contribute $O(\frac{\zeta}{\tau L})$
pointwise at order zero and $O(\zeta\frac{\sqrt L}{\tau})$ at order two by their respective
time $L^1_s$ norms and the lower bound on $d_a(w)$. For $u\ge\frac{\tau}{4}$ and $w<\frac{\tau}{8}$ we have
$k(u-w)\lesssim(\tau L^2)^{-1}$. Thus Cauchy--Schwarz in $w$ gives
the factor $C\sqrt\tau/(\tau L^2)$ times the preceding $L^2_w$ bounds.

The bounds at orders zero and two are therefore
$O_K(\frac{\zeta}{\tau L^2})$ and $O_K(\frac{\zeta}{\tau\sqrt L})$,
respectively, using $\tau h=\frac{2}{K}$. For the rest use $\int k<\infty$. The inequalities
$\frac{\sqrt L}{\tau}\lesssim\frac{\sqrt{L_R}}{R}$ and $R\le1+\tau$ give the claim for each $J_R$.
The errors in \eqref{in:zt} are smaller by their stated norms and localized dispersion.
\end{enumerate}

For $U$ we impose \eqref{in:boot1}--\eqref{in:boot2} with
$\mathcal A_0$ in place of $\mathcal A_4$, $H_*$ at order two
and $\|z\|_{L^\infty_x}$ in place of $C_4(z)$. In the bounds
for $B,D$ and the additional bound on $\beta$, replace $L_T^2$ by
$L_T^{\frac{7}{4}}$. Also impose
\[
 \mathcal A_2\le\theta T^{-1}\sqrt{L_T},\qquad
 \|\mathcal A_2\|_{L^2_u(J_R)}\le\theta R^{-\frac{1}{2}}\sqrt{L_R}.
\]
We absorb the constants for intervals of comparable lengths by taking the initial bounds sufficiently small.
For the scalar bounds set $P_i:=\mathcal A_i+|B|+|D|$ for $i=0,2$.
The quadratic errors are bounded by
$C(P_0^2+P_2^3)$, the cubic equation by
\[
 C\left((|B|+|D|)^3+\mathcal A_0^3+\mathcal A_0^2\sqrt{\mathcal A_0\mathcal A_2}+P_2^4\right).
\]
Here we count $D$ as a first-order term, since we do not assume
$|D|\lesssim P_2^2$ pointwise. By \eqref{mcharge}, $A-D=O(P_0^2)$,
so the linear part of \eqref{recon} is $D\vct{\Phi}_A+B\vct{\Phi}_B+R_c$.
As $\omega'-\kappa_\omega B$ and the coefficients of $\mathcal W$
are quadratic, the cubic terms of \eqref{drhs} are given by
\eqref{qpart} with this linear part.

If one factor is $D\vct{\Phi}_A$ or $B\vct{\Phi}_B$, we estimate the radiation
factors in local $L^2_x$.
We use $a^2b\le(2a^3+b^3)/3$ for $a,b\ge0$ to separate the
scalar and radiation terms. For the term cubic in $R_c$ we use
$\|\chi^2 R_c\|_{L^\infty_x}\lesssim\sqrt{\mathcal A_0\mathcal A_2}$
and place the two remaining factors in $L^2_u$.

\begin{lemma}\label{mixed-block}
Suppose that on each dyadic interval $J_R$,
\[
 \mathcal A_0\le\theta T^{-1},\qquad
 \mathcal A_2\le\theta T^{-1}\sqrt{L_T},\qquad
 \|\mathcal A_0\|_{L^2_u(J_R)}\le\frac{\theta}{\sqrt R\,L_R}.
\]
Uniformly in $\tau$ and in the length of the last interval, we have
\begin{align*}
 \int_{J_R}\mathcal A_0^2\sqrt{\mathcal A_0\mathcal A_2}\dd u
   &\lesssim\theta^3R^{-2}L_R^{-\frac{7}{4}},\\*
 \sum_R R^2\int_{J_R}\mathcal A_0^2\sqrt{\mathcal A_0\mathcal A_2}\dd u
   &\lesssim\theta^3 .
\end{align*}
\end{lemma}

\begin{proof}
Since $T\sim R$ on $J_R$, the three bounds give
\[
 \|\mathcal A_0\|_{L^2_u(J_R)}^2\big(\sup_{J_R}\mathcal A_0\sup_{J_R}\mathcal A_2\big)^{\frac{1}{2}}
 \lesssim\frac{\theta^2}{R L_R^2}\,
             \frac{\theta L_R^{\frac{1}{4}}}{R}.
\]
The time integral of the square contributes $L_R^{-2}$, while interpolation
introduces the factor $L_R^{\frac{1}{4}}$. Multiplying by the factor $R^2$ from the two time integrations
and summing over $R$, we obtain
\[
 \sum_{R=2^j} R^2\int_{J_R}\mathcal A_0^2
       \sqrt{\mathcal A_0\mathcal A_2}\dd u
 \lesssim\theta^3\sum_{j\ge0}(1+j)^{-\frac{7}{4}}<\infty .
\]
Truncating the last interval only decreases the sum.
\end{proof}
Take $K$ large enough and then $h$ small enough that
$C_B\frac{h}{K}+3h^2\le\theta T^{-1}$ throughout the interval.
The integrals over $J_R$ of $P_2^3,P_2^4$ are bounded by
$C\theta^3 R^{-2}L_R^{\frac{3}{2}}$ and
$C\theta^4 R^{-3}L_R^2$, respectively. Since
$\sup_{R\ge1}R^{-1}(1+L_R)^4<\infty$, these terms in the
quadratic and cubic equations, respectively, are bounded by
$C\theta^3R^{-1}L_R^{-\frac{7}{4}}$ and
$C\theta^4R^{-2}L_R^{-\frac{7}{4}}$. We may thus sum them
with the contribution of Lemma~\ref{mixed-block}.

Explicitly, write $b_h:=C_B \frac{h}{K}+3h^2$ and $p:=\frac{7}{4}$.
For $j=2,3$ the integral over $J_R$ of
$(|B|+|D|)^j$ contributes
$C(R b_h^j+\theta^j R^{1-j}L_R^{-jp})$, while that of
$\mathcal A_0^j$ contributes $C\theta^j R^{1-j}L_R^{-2}$.
Summing the preceding estimates over the intervals up to time $u$ gives
\begin{align*}
 |D(u)-D(0)|&\lesssim \tau b_h^3+\theta^3 T^{-2}L_T^{-p},\\
 \int_0^u\!\big(|D|+P_0^2+P_2^3\big)\dd w
 &\lesssim \tau(h^2+\tau b_h^3+b_h^2)
                    +\theta^2 T^{-1} L_T^{-p}.
\end{align*}
Here the argument in both estimates is elapsed time
$u=q+\tau$. Since $\tau=\frac{2}{Kh}$, the first constant term is
$O(C_B^3 \frac{h^2}{K^4})$, and the second is $O(\frac{h}{K})$ for $K$
sufficiently large. The latter controls the changes in $B$ and $\beta$.
Integrating the corresponding bounds for $\omega'$ and the velocity
of the center gives $O(K^{-2}+\theta^2\sum_R L_R^{-p})$.

The projected localized source at order $i$ contributes $O(\theta \mathcal A_i+P_2^2)$, and the
free localized source contributes $O(\mathcal A_i+P_2^2)$. The quadratic part has pointwise
bound $C\theta^2 T^{-2} L_T$, which gives the required estimates on $J_R$ since $T^{-1}
L_T^2$ is bounded. The projected contributions at order zero obey the previous
estimates.

At order two use the proof there with $L_R^{-1}$ replaced by $\sqrt{L_R}$
in the local time norm and the same $\sqrt{L_R}$ in the pointwise norm. For adjacent
intervals use $\int k<\infty$. For earlier intervals use
\[
 \sum_{R'\ge4R} k(R')\sqrt{R'}\,(R')^{-\frac{1}{2}}\sqrt{L_{R'}}
 \lesssim R^{-1}L_R^{-\frac{3}{2}}.
\]
For the projected localized source, \eqref{endpointdual} with $m=2$
bounds the global $H^2_x$ norm of its Duhamel integral by
\[
 C\theta^2\left(\sum_{R\ {\rm dyadic}}R^{-1}L_R\right)^{1/2}
 \lesssim\theta^2 .
\]

The pure cubic uses the unchanged $L^1_u H^2_x$ bound by the
supremum product estimate. On $J_R\cup J_{2R}$ the free localized source
$\mathfrak g$ has time $L^2_u$ norms at most
$C\theta R^{-\frac{1}{2}}L_R^{-1}$ and
$C\theta R^{-\frac{1}{2}}\sqrt{L_R}$ at orders zero and two.
Split the time lag at $L_R^{-2}$. The resulting norm in $L^2_u L^\infty_x$
on $J_R$ is bounded by
\[
 C\theta R^{-\frac{1}{2}}
 \left(L_R^{-2}\sqrt{L_R}
       +L_R^{-1}\int_{L_R^{-2}}^{4R}\frac{\dd v}{v}\right)
 \lesssim\theta R^{-\frac{1}{2}}.
\]
On earlier intervals the order zero dispersive estimate contributes
$O(\frac{\theta}{R})$ pointwise.

After division by the weights in the bootstrap assumptions, the bounds
for $H_*,\mathcal A_0,\mathcal A_2$ are at most
$C(\zeta+\theta^2+C_z^2\theta^3)$. Moreover,
\[
 \sqrt R\|z\|_{L^2_uL^\infty_x(J_R)}
 \le C(\zeta+\theta+C_z^2\theta^3).
\]
The coefficient of $\theta$ is independent of $C_z$.
Choose $C_z\ge8C$ and take $\theta$ so small that
\[
 C(\theta+C_z^2\theta^2)\le\frac{1}{8},\qquad
 C\theta\sum_{j\ge0}(\log(2+2^j))^{-\frac{7}{4}}\le\frac{1}{8} .
\]
Take $C_B$ larger than four times the constant in the $\frac{h}{K}$
bound for $B$ and $\beta$. Increasing $K$ next, we may assume
$C C_B^3 K^{-4}\le\frac{1}{8}$ and $C K^{-2}\le\frac{1}{8}\theta$.
Finally take the entry errors so small that $C\zeta\le\frac{\theta}{8}$,
using the choice of $r_1,\eps,h$ in Section~\ref{incoming}.

Thus the bounds for $H_*$ and the localized norms improve by a
factor of at least two, and $\sqrt R\|z\|_{L^2_uL^\infty_x(J_R)}
\le C_z\theta/2$. The preceding scalar estimates
strictly improve the bounds on $B,D,\beta$, the scale and the
center, since the terms with
weights $T^{-2}L_T^{-\frac{7}{4}}$ and $T^{-1}L_T^{-\frac{7}{4}}$ have coefficients
$O(\theta^3)$ and $O(\theta^2)$, respectively. All inequalities
hold also on truncated intervals $J_R$. By continuity they extend to
$u=\tau$, with persistence in $X_3$ on compact time intervals
by Section~\ref{sec:local}.

The free profile formulas at the end of Section~\ref{incoming}
now apply in $X_3$, with the reflection at $q=-\tau$ as in
Section~\ref{generalentry}. In both formulas the transformed time tends to a finite time at which the solution is regular. This proves scattering for $\delta<0$
and every $b\in\R$, and completes the proof of
Proposition~\ref{nonradialcompare} at order three.

\subsection{Proof of the classification}\label{generalclass}
\begin{proof}[Proof of Theorems~\ref{forward} and~\ref{main}
and Corollary~\ref{asymptotic}]
We first work in $X_3$ near $Q$. By Lemma~\ref{weak-selection}
and the chain rule in Section~\ref{third}, we have
\[
 f=\mathcal L_b\mathcal G_v f_\delta,\qquad
 \mathrm d\delta(Q)g=(\Rea g,Q),\qquad
 \mathrm db(Q)g=\frac4I(\Ima g,\Lambda Q).
\]
Here $f_*$ has zero limiting velocity and $f_\delta$ is obtained
by changing only $D(0)$ by $\delta$. In particular
\[
 \mathrm d(b,\delta)(Q)\left[-\frac{i}{4}|x|^2Q\right]=(1,0),
 \qquad
 \mathrm d(b,\delta)(Q)\left[\frac{Q}{M}\right]=(0,1).
\]
The two directions are radial and belong to every $X_N$. By
continuity the differentials remain independent near $Q$.
Thus $\{b=\delta=0\}$ has tangent space \eqref{tangent} at $Q$
and $\{\delta=0\}$ has tangent space $\{g:(\Rea g,Q)=0\}$ there.
The two sets are locally invariant by Section~\ref{third}.
The uniqueness of $b$ gives the disjoint union in Theorem~\ref{main}.

\parahead{Data on the hypersurface.}
For $\delta=0$ remove the quadratic phase and the boost.
At order three we use \eqref{strong3} for the radiation and
only the scalar bounds in \eqref{it}. In particular,
\[
 \int_t^\infty(|\omega'|+|a'|)\dd s
 \lesssim\eps^2\int_t^\infty\frac{\dd s}{T_sL_s^4}
 \lesssim\eps^2 L_t^{-3}.
\]
Together with \eqref{vel} this gives \eqref{par}--\eqref{par2}.
Section~\ref{third-moment} gives \eqref{scatter}.
To see its consequence for $b>0$, put
$s:=\frac{t}{1-bt}$ and $r_s:=e^{-is\Delta}r(s)$. Identity \eqref{free-conformal} gives
\[
 \mathcal C_b\mathcal V_v r(t)
   =e^{it\Delta}\mathcal L_b\mathcal G_v r_s,\qquad
 \|\mathcal L_b\mathcal G_v(r_s-r_+)\|_{H^1_x}
 \le C_{b,v}\|r_s-r_+\|_{\Sigma}\longrightarrow0 .
\]
Strong continuity of $e^{it\Delta}$ on $H^1_x$ gives the limit
in Corollary~\ref{asymptotic}. In particular the gradient of this term
is bounded. For the solitary wave term the gradient computation
in Section~\ref{graphs} gives
\[
 (1-bt)^2\|\nabla\mathcal C_b\mathcal V_v S(t)\|_{L^2_x}^2
 =\|\nabla Q_{\omega(s)}\|_{L^2_x}^2
   +O_{b,v}\big(|\beta(s)|^2+(1-bt)^2\big).
\]
Since $\|\nabla Q_{\omega(s)}\|_{L^2_x}^2
=\omega(s)\|\nabla Q\|_{L^2_x}^2$ and $\beta(s)\to0$, we conclude
\[
 \lim_{t\uparrow\frac{1}{b}}
   \left(\frac{1}{b}-t\right)\|\nabla u(t)\|_{L^2_x}
 =\frac{\sqrt{\omega_\infty}}{b}\|\nabla Q\|_{L^2_x}>0 .
\]
Persistence on compact intervals therefore identifies $1/b$ as the
maximal time. For $b<0$, $s\uparrow1/|b|$ as $t\to\infty$.
Applying \eqref{free-conformal} to the full solution at this regular
time gives scattering in $X_3$ as in Section~\ref{graphs}.

\parahead{Data off the hypersurface.}
For $\delta<0$ the solution scatters in $X_3$ by
Section~\ref{third-off}, since the Galilean boost acts on the free profile by $\mathcal G_v$. Suppose now that $\delta=h^2>0$.
Let $r_+$ be the scattering state of the remainder for the reference
datum $f_*$. For the solution with datum $f_\delta$ we have
\[
 m_u-M=\|f_\delta\|_{L^2_x}^2-M=\|r_+\|_{L^2_x}^2+2\delta>0 .
\]
Since $-\Delta Q-Q^3=-Q$ and $E(Q)=0$, expansion at $Q$
gives
\begin{align*}
 E(f_\delta)
 & =-(Q,\Rea(f_\delta-Q))+O(\|f_\delta-Q\|_{H^1_x}^2)\\*
 & =-\frac{1}{2}\big(\|r_+\|_{L^2_x}^2+2\delta\big)
                  +O(\|f_\delta-Q\|_{H^1_x}^2).
\end{align*}
The initial coordinates give $\|f_\delta-Q\|_{H^1_x}\lesssim
\eps+h^2$. Expanding the momentum and integrating by parts yields
\[
 P_{f_\delta}=-2\int_{\R^2}\Ima(f_\delta-Q)\nabla Q\dd x
              +P_{f_\delta-Q}=O(\eps+h^2).
\]
Thus $|E_G|\lesssim\eps^2+h^2$. At the first time $t_e$
when $\ell=h$, Section~\ref{third-off} gives $B_e\ge r_1 h/2$
and $\|w_e\|_{H^1_y}\lesssim\eps+o_h(1)$. In particular
\[
 \frac{\ell_e^2|E_G|}{B_e^2}\le C_{r_1}(\eps^2+h^2)\le c_{\rm exit}
\]
for $r_1$ fixed and $\eps,h$ sufficiently small.
Thus all three hypotheses at $t_e$ in Proposition~\ref{exitcrit}
hold for $u_{\delta,0}$. Its forward lifespan $T_\delta$ satisfies
\begin{equation}\label{exit-time}
 0<T_\delta-t_e\lesssim h,\qquad
 \lim_{s\uparrow T_\delta}(T_\delta-s)
          \|\nabla u_{\delta,0}(s)\|_{L^2_x}=0.
\end{equation}
Let $w:=\mathcal V_v u_{\delta,0}$, so that $w(0)=\mathcal L_{-b}f$
and $u=\mathcal C_b w$. The Galilean transformation preserves the
lifespan. Since $\nabla w=\mathcal V_v(\nabla u_{\delta,0}+iv u_{\delta,0})$,
the triangle inequality, mass conservation and \eqref{exit-time} give
\[
 (T_\delta-s)\|\nabla w(s)\|_{L^2_x}
 \le (T_\delta-s)\big(\|\nabla u_{\delta,0}(s)\|_{L^2_x}
                     +|v|\sqrt{m_u}\big)\longrightarrow0
 \qquad (s\uparrow T_\delta).
\]

We apply the blow-up theory of Merle and Rapha\"el to $w$.
Indeed $w\in C([0,T_\delta),H^1_x)$ and, with $\alpha^*$ as in
\cite[(11)]{MMRS}, the mass identity gives
\[
 \|Q\|_{L^2_x}<\|w(0)\|_{L^2_x}
 =\big(M+\|r_+\|_{L^2_x}^2+2\delta\big)^{1/2}
 <\|Q\|_{L^2_x}+\alpha^*
\]
after shrinking the neighborhood. Proposition~\ref{virialprop}
gives the required virial coercivity in the formulation of
\cite[(1.8)--(1.15)]{YRZ}. The limit above excludes the lower
bound $\|\nabla w(s)\|_{L^2_x}\ge c(w(0))/(T_\delta-s)$.
By \cite{MRquant} and \cite[Theorem~4(i)--(ii)]{MMRS}, there exist
$w^*\in L^2_x$, $x_w(s)\in\R^2$, $\gamma_w(s)\in\R$ and
$\lambda(s)>0$ such that, as $s\uparrow T_\delta$,
\[
 w(s,x)=\frac{e^{i\gamma_w(s)}}{\lambda(s)}
 Q\left(\frac{x-x_w(s)}{\lambda(s)}\right)+w^*(x)+o_{L^2_x}(1),
 \qquad
 \frac{\lambda(s)^2\log|\log(T_\delta-s)|}{T_\delta-s}\longrightarrow2\pi .
\]
Since $w(0)=\mathcal L_{-b}f\in X_3$, Lemma~\ref{finiteclock}
with $T_0=T_\delta$ gives scattering in $X_3$ if $1+bT_\delta<0$
and log-log blow-up at $T_\delta/(1+bT_\delta)$ if $1+bT_\delta>0$.

\parahead{The expanding soliton.}
Take $b=-1/T_\delta$ and put $d:=1+t/T_\delta$, $s:=t/d$.
Then $T_\delta-s=T_\delta/d$ and $-b/d=1/(t+T_\delta)$.
Substituting the decomposition of $w(s)$ into
$u(t,x)=d^{-1}e^{i|x|^2/(4(t+T_\delta))}w(s,x/d)$, we obtain
\[
 u(t,x)=\frac{e^{i\gamma_w(s)+i|x|^2/(4(t+T_\delta))}}{d\lambda(s)}
 Q\left(\frac{x-d x_w(s)}{d\lambda(s)}\right)
 +\frac{e^{i|x|^2/(4(t+T_\delta))}}{d}w^*(x/d)+o_{L^2_x}(1).
\]
The error remains $o_{L^2_x}(1)$ by unitarity in \eqref{free-conformal}.
The first term has center $a(t):=d x_w(s)$, phase parameter
$\gamma(t):=\gamma_w(s)$ and scale $\ell(t):=d\lambda(s)$.
Since $d^2(T_\delta-s)=t+T_\delta$,
\[
 \frac{\ell(t)^2\log\log t}{t}
 =\frac{\lambda(s)^2\log|\log(T_\delta-s)|}{T_\delta-s}
 \frac{t+T_\delta}{t}
 \frac{\log\log t}{\log|\log(T_\delta^2/(t+T_\delta))|}
 \longrightarrow2\pi .
\]
Set $g_+:=\mathcal L_b e^{-iT_\delta\Delta}w^*$. By \eqref{free-conformal}
with $F=w^*$ and dilation factor $d$,
\[
 \left\|d^{-1}e^{i|x|^2/(4(t+T_\delta))}w^*(x/d)
               -e^{it\Delta}g_+\right\|_{L^2_x}
 =\|(e^{-is\Delta}-e^{-iT_\delta\Delta})w^*\|_{L^2_x}
 \longrightarrow0
\]
by strong continuity on $L^2_x$. This proves \eqref{expanding}.

\parahead{Local mass and the blow-up time.}
For $f\in\cM$, \eqref{res} and \eqref{par2} give
\[
 \|u(t)\|_{L^2_x(B_1(a(t)+2vt))}
 =\|Q_{\omega(t)}\|_{L^2_x(B_1)}+O(\eps d(t))
 \longrightarrow \|Q_{\omega_\infty}\|_{L^2_x(B_1)}>0 .
\]
Every other forward global solution with datum near $Q$ either scatters
or satisfies $1+bT_\delta=0$ with $\delta>0$. Its local mass vanishes
by Section~\ref{intro:localmass} or Lemma~\ref{finiteclock}, respectively.
Near $\mathcal L_{b_0}Q$ for fixed $b_0>0$, apply the coordinates
to $\mathcal L_{-b_0}f$ and add $b_0$ to the resulting $b$.
After shrinking the neighborhood we have $b>b_0/2$. The preceding
alternatives show that conformal blow-up at a prescribed time $T$
occurs precisely on $\{b=1/T,\ \delta=0\}=\mathcal L_{1/T}\cM$.

Finally $X_N\hookrightarrow X_3$ continuously for every integer
$N\ge3$. Restricting $b,\delta$ preserves the rank by the two
test directions above. Since $\mathcal L_b$ is an isomorphism of
$X_N$ and the flow preserves $X_N$ on compact intervals of existence,
the submanifolds in $X_N$ are the intersections with those in $X_3$
and are locally invariant. For radial data uniqueness gives $a=\beta=v=0$.
This completes the proof.
\end{proof}

\subsection{Persistence in the weighted spaces}\label{common}
The same restriction argument applies between integer orders.
For integers $j\ge0$ and $0<\theta<1$ set
$X_{j+\theta}:=[X_j,X_{j+1}]_\theta$, using complex interpolation
of the spaces of complex-valued functions. We regard the resulting
space as a real Banach space for the manifold assertions.
For every real $s\ge3$ the classification and the manifold
assertions of Theorems~\ref{forward} and~\ref{main} hold in $X_s$.
In every scattering case the free profile converges in $X_s$
for data in $X_s$.

To see this, we only need persistence on compact intervals.
Indeed, the free profile in each scattering case is obtained
by evaluating a transformed solution at a regular finite time,
see Sections~\ref{graphs}, \ref{incoming} and~\ref{phase-time}.
The free group and the linear and quadratic phase factors are
locally uniformly bounded on $X_s$ by interpolation and strongly
continuous by density. The same holds for translations, reflections
and dilations with scale in a compact subset of $(0,\infty)$.

It remains to estimate the cubic term in $X_s$. We first express
the norm of order $s$ in terms of derivatives and moments of order
$s-1$. If $f=\sum_n c_n h_n$ in the Hermite basis of $L^2_x$,
$n\in\mathbb N_0^2$, then
\[
 \|f\|_{X_s}^2\sim_s\sum_n(1+|n|)^s|c_n|^2 .
\]
For an integer $k$ each word of length $k$ in $x_i\pm\p_i$
shifts $n$ by a fixed vector with coefficient $O_k((1+|n|)^{k/2})$,
see \cite[Chapter~1]{Thangavelu}. The reverse bound follows by
orthogonality from
\[
 \sum_{i=1}^2\|(x_i-\p_i)^k h_n\|_{L^2_x}^2
 =2^k\sum_{i=1}^2\frac{(n_i+k)!}{n_i!}
 \gtrsim_k(1+|n|)^k .
\]

The identity $[\p_i,x_j]=\delta_{ij}$ allows us to put all
powers of $x$ to the left of the derivatives. This proves the
norm equivalence at integer orders. Interpolating the coefficient
map and its inverse between orders $j$ and $j+1$ gives the weight
$(1+|n|)^{j(1-\theta)+(j+1)\theta}$ at $s=j+\theta$,
see \cite[Chapter~4]{BL}. Applying the same shifts once gives
\[
 \|f\|_{X_s}\sim_s
 \|f\|_{X_{s-1}}+\sum_{i=1}^2
 \big(\|x_i f\|_{X_{s-1}}+\|\p_i f\|_{X_{s-1}}\big).
\]
Put $j:=\lfloor s\rfloor\ge3$. For $k=j-1,j$ we claim that
$\|vf\|_{X_k}\lesssim_j\|v\|_{X_j}\|f\|_{X_k}$. Consider a term
$x^\alpha(\p^\beta v)(\p^\nu f)$ with $|\alpha|+|\beta|+|\nu|\le k$.
If $|\beta|\le j-2$, put $\p^\beta v$ in $L^\infty_x$ and
$x^\alpha\p^\nu f$ in $L^2_x$. Otherwise $|\beta|\ge2$ and
$|\nu|\le k-2$, so we put $\p^\nu f$ in $L^\infty_x$ and
$x^\alpha\p^\beta v$ in $L^2_x$. Both estimates follow from
$H^2_x\subset L^\infty_x$. Interpolating with $v$ fixed gives the
same bound on $X_{s-1}$.

Applying this bound twice after placing $x_i$ or $\p_i$ on one
factor, we obtain
\[
 \|f_1 f_2 f_3\|_{X_s}\lesssim_s
 \sum_{i=1}^3\|f_i\|_{X_s}\prod_{k\ne i}\|f_k\|_{X_j}.
\]
Conjugation preserves these norms. The same estimate with one
factor replaced by a difference gives local existence and uniqueness
by contraction in $C_tX_s$ on a sufficiently short interval.
On any compact interval $J$ of existence in $X_j$ containing zero,
Gronwall's inequality gives
\[
 \|u(t)\|_{X_s}
 \le C_{s,J}\|u(0)\|_{X_s}
 \exp\left(C_{s,J}\int_J\|u(v)\|_{X_j}^2\dd v\right)
\]
as long as the $X_s$ solution exists in $J$. The bound is uniform
on $J$, so the $X_s$ solution extends throughout $J$. This proves
persistence of regularity and the asserted convergence.
\section{The lifespan and the scattering size}\label{sec:uniform-rates}
Fix $f_*\in\cM$ with zero limiting velocity and vary only $D(0)$
by $\delta$. For $b=0$ the blow-up time for $\delta>0$ and the
scattering size for $\delta<0$ both grow like $|\delta|^{-1/2}$.
The error $O_K(\eps+r_1)$ in \eqref{tr:entry} need not tend to zero
with $h:=\sqrt{|\delta|}$. To determine the leading coefficients
in Theorem~\ref{quantitative-transverse} we therefore compare the
scales of the perturbed and reference solutions at a time $t\ll h^{-1}$. We put $L:=\log(1/h)$ and retain
the notation $d_*,\ell_*,c_*$ of that theorem.

For $\delta=h^2$ and $b=0$ let $t_e$ be the first time at which
$\ell=h$. Since $T_{h^2}=t_e+O(h)$ by \eqref{exit-time}, we may
replace $T_{h^2}$ by $t_e$ in~\eqref{quant-t}. For $\delta=-h^2$
the identity $\|Q_\omega\|_{L^4_x}^4=\ell^{-2}\|Q\|_{L^4_x}^4$
leads us to integrate $\ell^{-2}$ in each of the two conformal
time variables. We first estimate the contribution of the
radiation to the space-time integral in~\eqref{quant-four}
uniformly in $b\in\R$.

\subsection{The contribution of the radiation}\label{constant}
On each interval where we use the decomposition
in Section~\ref{nonradialexit}, write
\[
 u(t,x)=\ell^{-1}e^{i\gamma+i\beta\cdot(x-a)}
      (Q+w)\left(t,\frac{x-a}{\ell}\right),\qquad
 \dd s=\ell^{-2}\dd t .
\]
Here $t$ also denotes the time in either set of conformal coordinates.
In dimension two the change of variables gives the exact identity
$\|u(t)\|_{L^4_x}^4\dd t=\|Q+w\|_{L^4_y}^4\dd s$.

\pagebreak[3]
\begin{samepage}
\begin{lemma}\label{radiation-fourth}
Let $J$ be any subinterval of one of the following intervals.
\begin{enumerate}
\item For $\delta=h^2$ take $[0,t_e]$ for the solution with datum $f_{h^2}$.
\item For $\delta=-h^2$ take $[0,\tau]$ for $v$ or $[-\tau,0]$
for $U$ in Section~\ref{incoming}, where $\tau=2/(Kh)$.
\end{enumerate}
In each case let $u$ denote the indicated solution in the time
variable of $J$. Then $\int_{s(J)}\|w\|_{L^4_y}^4\dd s\lesssim_K1$ and
\begin{equation}\label{fourth-error}
 \left| h\int_J\|u(t)\|_{L^4_x}^4\dd t
    -\|Q\|_{L^4_x}^4 h\int_J\ell(t)^{-2}\dd t\right|
 \lesssim_K h^{1/4}\left(h\int_J\ell(t)^{-2}\dd t\right)^{3/4}+h .
\end{equation}
\end{lemma}
\end{samepage}
\begin{proof}
At unit scale write $w=z+w_{\rm loc}$, where $z$ is the first
component of the projection onto the positive continuous spectral
subspace. Up to translation and a factor of modulus one this is
$\mathcal U_\ell Z_1$, so $\|z\|_{L^\infty_y}=\ell\|Z_1\|_{L^\infty_x}$.
The lower component has $H^1_y$ norm $O(\mathcal A_2)$ by
Lemma~\ref{loc}. By \eqref{recon} and \eqref{mcharge},
\[
 |A-D|\lesssim(\mathcal A_2+|A|+|B|)^2,\qquad
 \|w_{\rm loc}\|_{H^1_y}\lesssim\mathcal A_2+|A|+|B|.
\]
Absorb the term quadratic in $A$ and use
$\|z\|_{L^2_y}\lesssim1$. Sobolev embedding gives
\[
 \|w\|_{L^4_y}^4
 \lesssim\|z\|_{L^2_y}^2\|z\|_{L^\infty_y}^2
         +(\mathcal A_2+|B|+|D|)^4 .
\]

Up to $t_1=r_1/h$ both signs of $\delta$ give $\ell\sim1$.
Section~\ref{third-early} gives \eqref{strong3} for the perturbed
radiation with a constant depending on $K$. Since $\Tr-1$ is
exponentially localized, we obtain
\[
 \|z\|_{L^\infty_y}\lesssim_K d(t)+k(t),\qquad
 \mathcal A_2\lesssim_K k(t),\qquad |B|+|D|\lesssim_K k(t)+h .
\]
The integral up to $s(t_1)$ is therefore bounded by
$C_K\int_0^{t_1}((d+k)^2+(k+h)^4)\dd t\lesssim_K1$.

On the subsequent intervals $J_j$ of Lemma~\ref{tr:windows},
$\mathcal A_2+|B|+|D|\lesssim_K h\sqrt L$. For $\delta>0$
we have $\mu_j\lesssim e^{-c j}$ and $O(1+L)$ intervals
up to $t_e$. For $\delta<0$ the scale stays bounded above and
away from zero up to $\tau$ by the comparison in
Section~\ref{third-off}, so there are $O_K(1)$ intervals.
In either case \eqref{thirdwindows} gives
\[
 \sum_j\int_{J_j}\|w\|_{L^4_y}^4\dd s
 \lesssim_K \sum_j\|z\|_{L^2_s L^\infty_y(J_j)}^2+h^4L^2\sum_j|J_j|
 \lesssim_K h\sum_j\mu_j^{2\alpha}+h^3L^3\lesssim_K h .
\]

For $U$ we have $\ell\sim1$ by \eqref{in:boot1}, so $\dd s\sim\dd u$
with $u=q+\tau$ and $\|z\|_{L^\infty_y}\sim\|Z_1\|_{L^\infty_x}$.
On $J_R$ we have $1-q\sim R$ and $R\lesssim_K h^{-1}$.
The order two estimates in Section~\ref{third-incoming} therefore give
\[
 \|z\|_{L^2_u L^\infty_y(J_R)}^2\lesssim_K R^{-1},\qquad
 \sup_{J_R}(\mathcal A_2+|B|+|D|)
      \lesssim_K R^{-1}\sqrt{L_R}.
\]
Since $|J_R|\le R$, the integral for $U$ is bounded by
\[
 C_K\sum_{R=2^j,\,j\ge0}\big(R^{-1}+R^{-3}L_R^2\big)<\infty .
\]
By the change of variables $\dd s=\ell^{-2}\dd t$ and the
triangle inequality,
\[
 \left|\|u\|_{L^4_{t,x}(J)}-\|Q\|_{L^4_y}|s(J)|^{1/4}\right|
 \le\|w\|_{L^4_{s,y}(s(J))}\lesssim_K1.
\]
Factoring the difference of the fourth powers and multiplying by
$h$ gives $O_K(h(|s(J)|^{3/4}+1))$, as claimed.
\end{proof}

\subsection{Uniform estimates for the scale}\label{scale-rates}
Put $m:=\ell^2$, $p:=B/h$ and $\widehat D:=D/h^2$.
We first determine their values at $ht=1/L$. We linearize in
$D(0)$ up to time $S=h^{-1/5}$ and use \eqref{sharpD} thereafter.
For $\delta>0$ we then need a relative estimate for $m$ until
$m=h^2$. For $\delta<0$ the scale stays bounded away from zero.
In this case \eqref{scale-primitive} gives the requisite estimate
even when $\widehat D$ grows near the end of the second time interval.
\begin{proof}[Proof of Theorem~\ref{quantitative-transverse}]
\parahead{Linearization in the transverse direction.}
Write $T:=1+t$ and $S:=h^{-\frac{1}{5}}$. We first compare
$f_\delta$ and $f_*$ without an auxiliary phase. For $K=0$
the only nonzero initial difference is $\Delta D(0)=\delta$.
Up to $t=\frac{r_1}{h}$ the estimates for $\Delta D-\delta$
and $\Delta B-2t\delta$ in Lemma~\ref{tr:early} and
Section~\ref{third-early} use only $|\delta|=h^2$.

Denote the original coordinates by $\mathbf u:=(Y,D,B,\beta,\omega,x_c,\gamma)$,
choosing a continuous lift of the phase from $t=0$. Put
\[
 R:=\mathbf u_\delta-\mathbf u_*-\delta\dot{\mathbf u},
 \qquad |\delta|=h^2,\qquad
 \dot{\mathbf u}:=\p_\delta\mathbf u_\delta|_{\delta=0}.
\]
By construction $R(0)$ vanishes. The derivative exists on each fixed finite
interval by smooth dependence on the initial data and smoothness of the
coordinates.
We prove
\begin{equation}\label{quant-chord}
 |R_D(t)|\lesssim h^4 T^7,\qquad 0\le t\le S.
\end{equation}

Let $C_D,C_B,C_P,C_G,C_Y$ be the suprema on $[0,S]$ of
the following expressions, respectively,
\begin{gather*}
 T^{-7}|R_D|,\quad T^{-8}(|R_B|+|R_\beta|),\quad
 T^{-9}(|R_\omega|+|R_{x_c}|),\\
 T^{-10}|R_\gamma|+T^{-9}|R_{\gamma'}|,\qquad
 T^{-8}\|\chi R_Y\|_{L^2_x}+T^{-9}\|R_Y\|_{L^2_x} .
\end{gather*}
These suprema are finite for each fixed $h$. Denote their sum by $C_\Sigma$.

Linearizing at $\mathbf u_*$, we obtain an inhomogeneous linear system for $R$.
The Taylor remainders are $O(h^4T^6)$ in the scalar equations, in exponentially
weighted $L^2_x$ for $\mathfrak F$ and in $L^2_x$ for $N_3$.
Indeed, Lemma~\ref{tr:early} and its endpoint version give
\[
 \|\Delta Y\|_{H^2_x}+|\Delta D|+|\Delta B|+|\Delta\beta|
 +|\Delta\omega|+|\Delta x_c|+T^{-1}|\Delta\gamma|
 \lesssim h^2T^2 .
\]
Second derivatives of the localized operators in
\eqref{dradlocal} are bounded by Lemma~\ref{loc}. In the velocity equations
first move all gradients in the tests by integration by parts
and use the commutator after \eqref{drhs}. The implicit scalar
and matrix inverses have bounded second derivatives on the ball.
All other second derivatives are products estimated by
$H^2_x\subset L^\infty_x$ and the bounded derivatives of the periodic
coefficients.

For example, writing $\Delta Y=Y_\delta-Y_*$,
we bound the Taylor remainder of the pure cubic by
\[
 C(\|Y_*\|_{H^2_x}+\|\Delta Y\|_{H^2_x})\|\Delta Y\|_{H^2_x}^2
 \lesssim h^4 T^4 .
\]
For a localized right hand side $F$ let
$w:=\mathbf u_\delta-\mathbf u_*$. Then
\[
 F(\mathbf u_\delta)-F(\mathbf u_*)-DF(\mathbf u_*)w
 =\int_0^1(1-\sigma)D^2F(\mathbf u_*+\sigma w)[w,w]\dd\sigma .
\]
The product estimates above bound the norm of this integral by
$C(\|\Delta Y\|_{H^2_x}+|w_{\rm scalar}|)^2$, where
$w_{\rm scalar}$ consists of the parameter differences.
Subtracting the Duhamel formulas avoids differentiating the free group.

In the linearized radiation equation the localized term contributes
$C\eps C_\Sigma T^8$, since $z_*\lesssim\eps k$ on the reference solution, $k T^9\lesssim T^8$ and $k^2T^{10}\lesssim T^8$.
The pure cubic variation contributes $C\eps^2 d^2\|R_Y\|_{L^2_x}$.
For the localized term we use the local decay estimate
\eqref{disp} and boundedness of the group on $L^2_x$. For the
cubic term boundedness alone suffices since $d^2T^9=T^7$.
With $a_h:=h^4+\eps C_\Sigma$ this gives
\begin{align*}
 \|\chi R_Y(t)\|_{L^2_x}
 &\lesssim a_h\int_0^t\big(k(t-v)T_v^8+T_v^7\big)\dd v
     \le a_h(\|k\|_{L^1_t([0,\infty))}+\frac{1}{8})T^8,\\
 \|R_Y(t)\|_{L^2_x}&\lesssim a_h\int_0^t T_v^8\dd v\le a_h\frac{T^9}{9} .
\end{align*}
Here the $T_v^7$ term covers $d(v)^2 T_v^9$ and the $T_v^6$
Taylor error. This gives
\[
 C_Y\lesssim h^4+\eps C_\Sigma.
\]

For terms of degree $j=2,3$ in \eqref{qpart}, the variation at fixed phase is
bounded by
\[
 C\eps C_\Sigma
      (k^{j-1}T^8+k^j T^9)\lesssim\eps C_\Sigma T^{9-j}.
\]
A derivative in $D$ in the higher terms can replace two factors
and contributes $C(\eps k)^{j-1} C_\Sigma T^7$.
A phase derivative in these terms contributes
$C(\eps k)^{j+1} C_\Sigma T^{10}$. Both obey the same bound.
For the term $in e^{in\gamma_*}R_\gamma C_n$, $n\ne0$, use the
linearized identity \eqref{phaseparts} at the reference solution
with $\Psi=in e^{in\gamma_*}R_\gamma$ and $\delta\gamma'=R_{\gamma'}$.
By the definitions of $C_G$ and $C_\Sigma$,
\[
 |\Psi|\lesssim C_\Sigma T^{10},\qquad
 |R_{\gamma'}|\le C_\Sigma T^9 .
\]
Also $|C_n|\lesssim\eps^j k^j$ and
$|C_n'|\lesssim\eps^j k^{j-1}g/T$ for $t\ge1$, where
$g=dL_t^{1/2}$. The boundary terms and the two integrals in
\eqref{phaseparts} are thus bounded in sum by
\[
 C\eps^j C_\Sigma\left(1+T^{10}k(t)^j+
 \int_1^{\max(1,t)}
       T_v^9(k(v)^j+k(v)^{j-1}g(v))\dd v\right)
 \lesssim \eps^j C_\Sigma T^{10-j}.
\]
Indeed, $T(|\omega_*'|+|\gamma_*'-\omega_*|)$ is bounded and
$k^{j-1}g\lesssim T^{-j}$ for $j\ge2$. On $[0,1]$ we estimate
the integrands in absolute value. The variations in
$\mathfrak w,c_0,\mathfrak g$, including the phases,
contribute $C\eps C_\Sigma(k T^8+k^2 T^{10})\lesssim
 C\eps C_\Sigma T^8$. The derivatives of $\kappa_\omega B$
and $2\omega D$ leave the triangular terms
$\kappa_{\omega_*}R_B$ and $2\omega_*R_D$ and errors bounded
by $C\eps C_\Sigma T^8$ and $C\eps C_\Sigma T^7$,
respectively. Thus
\[
 C_D\lesssim a_h,\quad C_B\lesssim a_h+C_D,\quad
 C_P\lesssim a_h+C_B,\quad C_G\lesssim a_h+C_P .
\]
The last two bounds include the integrals of $2R_\beta$ and $R_\omega$ in the
center and phase equations. Summing in this order and absorbing the term $O(\eps
C_\Sigma)$ gives $C_\Sigma\lesssim h^4$ and proves \eqref{quant-chord}.

\parahead{The corrected mass at the comparison time.}
Write $D_\delta(t):=D(t;f_\delta)$ and $D_*(t):=D(t;f_*)$.
By \eqref{quant-chord} at $S=h^{-1/5}$,
\[
 \left|\frac{D_\delta(S)-D_*(S)}{\delta}-\dot D(S)\right|
 \lesssim h^2(1+S)^7\lesssim h^{\frac{3}{5}}.
\]
We compare at $t_{\rm in}:=1/(hL)$ as in Section~\ref{intro:ideas}.
Thus $r_0:=ht_{\rm in}=L^{-1}$ and $S<t_{\rm in}<2t_{\rm in}<t_1=r_1/h$
for small $h$. For $t_{\rm in}\le t\le2t_{\rm in}$, \eqref{sharpD}
and $|\dot D(S)-d_*|\lesssim L_S^{-2}$ give
\[
 \left|\frac{D_\delta(t)-D_*(t)}{\delta}-d_*\right|
 \lesssim L_S^{-2}+(ht)^2+h^{3/5}\lesssim L^{-2}.
\]
Since $|D_*(t)|\lesssim T_t^{-2}L_t^{-6}\lesssim h^2L^{-4}$,
\[
 D_\delta(t)=d_*\delta+O(h^2L^{-2}),\qquad
 \frac8I D_\delta(t)=-\eta+O(h^2L^{-2}),\qquad \eta=-c_*^2\delta .
\]
This identifies the coefficient in \eqref{comparison-scale} uniformly
in $f_*$. We need uniformity on this interval since the auxiliary
quadratic phase changes the time of evaluation.

Take $K=0$ for $\delta>0$ and $K$ as in Section~\ref{incoming}
for $\delta<0$. At time $t_{\rm in}$ the transformation $\mathcal C_{Kh}$
evaluates the solution with datum $f_\delta$ at
\[
 t=\frac{r_K}{h},\qquad r_K:=\frac{r_0}{d_c},\qquad
 d_c:=1-Kr_0\in[1/2,1] .
\]
At this time $h^{-2}D_\delta(t)=\iota d_*+O(L^{-2})$ with $\iota:=\sgn\delta$.
Taking a slightly smaller exponent in the weight $\chi$ in
Section~\ref{third-early}, we also obtain
\[
 \ell=\ell_*+O(L^{-2}),\qquad B=O(\frac{h}{L}),\qquad
 \|\chi Y\|_{H^2_x}+|\beta|=O(\frac{h}{L}).
\]
For instance $B_*=O(h L^{-3})$ and $\Delta B=O(h^2T)$. For the scale we use
$|\omega_*(t)-\omega_{*,\infty}|\lesssim L_t^{-3}$ and
$|\Delta\omega|\lesssim h^2T^2$.

Denote the values at $t=r_K/h$ by bars. Centering the quadratic
phase in $\mathcal C_{Kh}$ gives at $t_{\rm in}$
\[
 \ell^2=d_c^2\bar \ell^2+O_K(h^2),\qquad
 B=\bar B+Kh I d_c\frac{\bar \ell^2}{4}+O_K(h^2).
\]
At $t=\frac{r_K}{h}$ the local size of the perturbation
is $O_K(h)$. The quadratic form estimate in the proof of
Lemma~\ref{tr:early} thus gives $D-\bar D=O_K(h^3)$ after
application of $\mathcal C_{Kh}$. In terms of $m,p,\widehat D$ we obtain
\begin{equation}\label{quant-entry}
 m=\ell_*^2+O_K(L^{-1}),\quad p=KI \frac{\ell_*^2}{4}+O_K(L^{-1}),\quad
 \widehat D=\iota d_*+O_K(L^{-2}).
\end{equation}
These estimates give the initial values for the comparison in
rescaled time.

\parahead{Accumulated error before the second change of variables.}
Set $r:=ht$ and $\xi(t):=h\int_0^t\ell(v)^{-2}\dd v$.
Then $\dd\xi=h\dd s$ and $\dd r=m\dd\xi$. The equations become
\begin{align*}
 (\log m)_\xi&=-\frac{8p}{I}+e_m,\qquad
 p_\xi=2\widehat D-\frac{4p^2}{I}+e_p,\qquad (\widehat D)_\xi=h^{-3}D_s=:e_d .
\end{align*}
For $r_0\le r\le r_1$, Lemma~\ref{tr:early} and Section~\ref{third-early}
give $m\sim1$, $B=O_K(h)$, $D=O_K(h^2)$ and
\[
 \frac{\mathcal A_0}{h}\le\frac{\mathcal A_2}{h}
 \lesssim_K\frac{k(r/h)}h\lesssim\frac1{rL^2}\le\frac1L .
\]
Dividing the three error bounds following \eqref{thirdwindows}
by $h,h^2,h^3$, respectively, gives
$|e_m|+|e_p|+|e_d|\lesssim_K h+\mathcal A_2/h\lesssim_K L^{-1}$.
Since $\dd\xi=\dd r/m$, their integral is $O_K(L^{-1})$.
On each subsequent interval $J_j$ we use \eqref{thirdwindows}
with $\mu=\mu_j$ and obtain
\begin{align*}
 \int_{J_j}(|e_m|+|e_p|+|e_d|)\dd\xi
 &\lesssim hL^2+\int_{J_j}
     (\mathcal A_0+h^{-1}\mathcal A_0^2+h^{-2}\mathcal A_0^2\sqrt{\mathcal A_0 \mathcal A_2})\dd s\\
 &\lesssim hL^2+\frac{\mu^\alpha}{L}.
\end{align*}
Indeed, $|J_j|\lesssim h^{-1}$ in $s$ and
$\int_{J_j}\mathcal A_0^2\dd s\lesssim h\mu^{2\alpha}L^{-2}$.
Cauchy--Schwarz gives the bound $\mu^\alpha/L$ for the linear term.
Since $\sup\sqrt{\mathcal A_0\mathcal A_2}\lesssim hL^{1/4}$,
the last two terms contribute at most $C\mu^{2\alpha}L^{-7/4}$.
Summing over $O(1+L)$ intervals and using $\sum_j\mu_j^\alpha\lesssim1$
and \eqref{quant-entry}, we obtain up to exit or the second change of variables
\begin{subequations}
\begin{equation}\label{quant-block}
 \sup|\widehat D-\iota d_*|+\int(|e_m|+|e_p|+|e_d|)\dd\xi
 \lesssim L^{-1}.
\end{equation}
The supremum and integral include the initial interval $r_0\le r\le r_1$
and the images of the subsequent intervals $J_j$ in the variable $\xi$.

\parahead{The contracting branch.}
Take $\delta=h^2$ and $K=0$.
Write $\xi_0:=\xi(t_{\rm in})$ and $\xi_e:=\xi(t_e)$.
Put $d_e:=\widehat D(\xi_e)$ and $c_e:=\sqrt{\frac{8d_e}{I}}$.
By \eqref{quant-block}, $d_e=d_*+O(L^{-1})$ and
$c_e=c_*+O(L^{-1})$, so $c_e$ stays bounded away from zero.
Integrating backwards from exit gives
\[
 \int_{\xi_0}^{\xi_e}|\widehat D-d_e|\dd\xi
 \le\int_{\xi_0}^{\xi_e}\int_\xi^{\xi_e}|e_d(v)|\dd v\dd\xi
 =\int_{\xi_0}^{\xi_e}(v-\xi_0)|e_d(v)|\dd v .
\]
Up to $t_1=\frac{r_1}{h}$ we have $\xi=O(1)$ by
\eqref{tr:earlybasic}, so the contribution is $O(L^{-1})$
by \eqref{quant-block}. Thereafter the continuation argument
in Section~\ref{tr:main} gives $p\ge\frac{r_1}{2}$. By the
scalar estimates following \eqref{thirdwindows},
\[
 (\log\ell)_\xi\le-\frac{2r_1}{I}
 +\frac{C}{h}\big((h+\mathcal A_0)^2+(h+\mathcal A_2)^3\big)
 \le-\frac{2r_1}{I}+C(h+h^2L^{\frac{3}{2}})\le-c_0
\]
for some fixed $c_0>0$ and all sufficiently small $h$. Number
the intervals $J_j$ of Lemma~\ref{tr:windows} from $j=0$.
Each has $\xi$-length $\theta$ except possibly the last.
Thus $\mu_j\lesssim e^{-c_0\theta j}$ and $v-\xi_0\lesssim1+j$
on the image of $J_j$. Since $\ell_e=h$, there are $O(L)$
intervals. The estimate preceding \eqref{quant-block} gives
\begin{align*}
 \int_{\xi(t_1)}^{\xi_e}(v-\xi_0)|e_d(v)|\dd v
 &\lesssim\sum_{0\le j\le CL}(1+j)
 \left(hL^2+\frac{e^{-c_0\theta\alpha j}}{L}
             +\frac{e^{-2c_0\theta\alpha j}}{L^{\frac{7}{4}}}\right)\\
 &\lesssim hL^4+L^{-1}\lesssim L^{-1},
\end{align*}
since $\sum_{j\ge0}(1+j)e^{-c_0\theta\alpha j}
=(1-e^{-c_0\theta\alpha})^{-2}$.

Set $\bar p:=\frac{Ic_e}{4}\tanh(c_e\xi)$. Subtracting
$\bar p_\xi=2d_e-\frac{4}{I}\bar p^2$ from the equation for $p$
gives
\[
 \left(\p_\xi+\frac{4}{I}(p+\bar p)\right)(p-\bar p)
       =2(\widehat D-d_e)+e_p .
\]
On $[\xi_0,\xi(t_1)]$ we have $|p|\lesssim1$ and
$\xi(t_1)\lesssim1$. Afterwards $p>0$. Thus for
$\xi_0\le v\le\xi\le\xi_e$,
\[
 \exp\left(-\frac{4}{I}\int_v^\xi(p+\bar p)\dd w\right)
 =\exp\left(-\frac{4}{I}\int_v^\xi p\dd w\right)
    \frac{\cosh(c_e v)}{\cosh(c_e\xi)}
 \lesssim e^{-c_e(\xi-v)}.
\]
By \eqref{tr:earlybasic} and \eqref{quant-entry},
$\xi_0+|p(\xi_0)|\lesssim L^{-1}$. Since
$\int_v^\infty e^{-c_e(\xi-v)}\dd\xi=c_e^{-1}$, variation
of constants gives
\begin{align*}
 \sup_{\xi_0\le\xi\le\xi_e}|p-\bar p|
    +\int_{\xi_0}^{\xi_e}|p-\bar p|\dd\xi
 &\lesssim (1+c_e^{-1})\left(L^{-1}
   +\int_{\xi_0}^{\xi_e}(2|\widehat D-d_e|+|e_p|)\dd v\right)
 \lesssim L^{-1}.
\end{align*}
Since $m(\xi_0)=\ell_*^2+O(L^{-1})$, \eqref{quant-block} and
the equation for $\log m$ give
\[
 \log\frac{m(\xi)\cosh^2(c_e\xi)}{\ell_*^2}
 =O(L^{-1})+\int_{\xi_0}^\xi
       \left(-\frac{8}{I}(p-\bar p)+e_m\right)\dd v=O(L^{-1}) .
\]
In particular $m=\ell_*^2\cosh^{-2}(c_e\xi)(1+O(L^{-1}))$
uniformly up to exit. As $m(\xi_e)=h^2$, the omitted integral is
\[
 \int_{\xi_e}^\infty\frac{\ell_*^2}{\cosh^2(c_e v)}\dd v
 =\frac{\ell_*^2}{c_e\cosh^2(c_e\xi_e)(1+\tanh(c_e\xi_e))}
 \lesssim h^2 .
\]
By \eqref{exit-time}, $h(T_{h^2}-t_e)=O(h^2)$. Thus for
$\xi=\xi(t)\in[\xi_0,\xi_e]$,
\begin{equation}\label{time-remainder}
 h(T_{h^2}-t)=\int_\xi^{\xi_e}m(v)\dd v+h(T_{h^2}-t_e)
 =\frac{\ell_*^2}{c_e}(1-\tanh(c_e\xi))(1+O(L^{-1}))+O(h^2).
\end{equation}
\end{subequations}
Taking $ht=r_0=L^{-1}$ gives
$hT_{h^2}=\frac{\ell_*^2}{c_e}+O(L^{-1})=\frac{\ell_*^2}{c_*}+O(L^{-1})$,
which proves \eqref{quant-t}.

For bounded $\xi$, integration of $r_\xi=m$ also gives
\[
 r=\frac{\ell_*^2}{c_e}\tanh(c_e\xi)+O(L^{-1}),\qquad
 m=\ell_*^2-\frac{c_*^2}{\ell_*^2}r^2+O(L^{-1}).
\]
This yields the asserted convergence in Figure~\ref{fig:lengths}
on compact subintervals of $0<r<\ell_*^2/c_*$, since the limiting
derivative of $r$ with respect to $\xi$ is strictly positive there.

\parahead{The scale on the scattering side.}
Fix $K$ as in Section~\ref{incoming}. For the two successive
times $r=ht$ and $r'=hq$ of $v$ and $U$ put
\begin{equation}\label{lcurve}
 m_-(r):=\ell_*^2(1-Kr)^2+\frac{c_*^2}{\ell_*^2}r^2,\qquad
 m_U(r'):=\ell_*^2+\frac{c_*^2}{\ell_*^2}(r')^2 .
\end{equation}
Both are bounded below by a positive constant depending only on
$K$, since $\min m_-=\ell_*^2c_*^2/(K^2\ell_*^4+c_*^2)$.

For $v$ on $[r_0,2/K]$ we already know $m\sim_K1$ and
$|p|+|\widehat D|\lesssim_K1$ from Section~\ref{third-off}.
Thus \eqref{quant-block} and $\dd r=m\dd\xi$ give
\[
 \int_{r_0}^{2/K}(|f_m|+|f_p|+|f_d|+|G'|)\dd r\lesssim_K L^{-1}
\]
in \eqref{scale-system}. At $r_0=1/L$, \eqref{quant-entry} gives
\[
 G(r_0)=-\frac{2d_*}{\ell_*^2}-\frac{IK^2\ell_*^2}{4}
             +O_K(L^{-1})=-\frac I8m_-''+O_K(L^{-1}).
\]
Integrating $p'=G+f_p$ and using \eqref{scale-primitive} gives
\[
 |m-m_-|+\left|p+\frac I8 m_-'\right|+|\widehat D+d_*|
 \lesssim_K L^{-1}.
\]
In particular for $b=0$ we recover the expanding scale in
Figure~\ref{fig:lengths}. Indeed, applying $\mathcal C_{-Kh}$
to $v$ replaces $m_-$ at rescaled time $r$ by
\[
 (1+Kr)^2m_-\left(\frac{r}{1+Kr}\right)
       =\ell_*^2+\frac{c_*^2r^2}{\ell_*^2}.
\]
On a fixed compact subinterval of $r>0$ the scale factor is
bounded and the centered quadratic phase is $O_K(h)|y|^2$ at
unit scale. Its contribution to each localized modulation test
is $O_K(h)$ by $|e^{i\theta}-1|\le|\theta|$. The inverse matrix
in Section~\ref{mod} is bounded, so this change does not affect
the limit.

At $r'=-2/K$ the change of variables in
Section~\ref{incoming} adds $KIm/4+O_K(h)$ to $p$ and changes
$m,\widehat D$ by $O_K(h)$. The same computation applies after
reflection and removal of the linear phase as in
Section~\ref{generalentry}. Since
\[
 m_-(2/K)=m_U(-2/K),\qquad
 -\frac I8m_-'(2/K)+\frac{KI}{4}m_-(2/K)
 =\frac{4d_*}{K\ell_*^2}=-\frac I8m_U'(-2/K),
\]
the initial errors in $m,p,G$ relative to $m_U,-Im_U'/8,-Im_U''/8$
are $O_K(L^{-1})$.
On each dyadic interval meeting $\mathcal I=[-\frac{2}{K},-\frac{1}{L}]$ we have
$\lambda=hR\gtrsim \frac{1}{L}$, $\lambda\lesssim_K1$ and $L_R\sim L$.
Using $R^{-1}\lesssim hL$ in the bounds of Section~\ref{third-incoming}
with $L_T^{7/4}$ in place of $L_T^2$ in \eqref{in:boot1}, we obtain
\[
 |B|\lesssim_K h,\qquad
 |D|\lesssim_K h^2+R^{-2}L_R^{-7/4}\lesssim_K h^2 L^{1/4},\qquad m\sim1 .
\]
We again use \eqref{scale-system}, now with derivatives in $r'$.
With $P_2:=\mathcal A_2+|B|+|D|$, the bounds needed on this interval are
\begin{align*}
 h|f_m|&\lesssim (h+\mathcal A_0)^2+P_2^3,\\
 h^2|f_p|&\lesssim h\mathcal A_0+\mathcal A_0^2+h|D|+P_2^3,\\
 h^3|f_d|&\lesssim h^2 \mathcal A_0+h \mathcal A_0^2+
                        \mathcal A_0^2\sqrt{\mathcal A_0 \mathcal A_2}+P_2^4 .
\end{align*}
To verify these bounds we retain the term $D\vct{\Phi}_A$ in the generalized
kernel when we linearize. In the equation for $B$ the quadratic terms in $B,D$ other than
$-\frac{4B^2}{I}$ are $O(h|D|)$.
The cubic vanishes on the generalized kernel by \eqref{drhs}.
Thus mixed terms contribute $O(h^2\mathcal A_0+h\mathcal A_0^2)$ and the remaining
terms have the estimates just proved. The change of time introduces only bounded factors $m^{\pm1}$.

We estimate the integral in \eqref{scale-primitive} before summing
over $R$. For $y\le x$ in $\mathcal I$, with $y$ in the image of
$J_R$ under $r'=hq$, we have $0\le x-y\le -y\le2\lambda$.
Since $m\sim1$, $p=O_K(1)$ and $G=O_K(L^{1/4})$, the identity for
$mG'$ following \eqref{scale-system} gives
\[
 |f_m(y)|+(x-y)|f_p(y)|+(x-y)^2|G'(y)|
 \lesssim_K L^{1/4}|f_m(y)|+\lambda|f_p(y)|+\lambda^2|f_d(y)|.
\]

The factor $\lambda^2$ is needed for the cubic term in $f_d$.
Indeed, $\dd r'=h\dd u$ and $\lambda=hR$, so its contribution is at most
\[
 C_K\frac{\lambda^2}{h^2}
 \int_{J_R}\mathcal A_0^2\sqrt{\mathcal A_0\mathcal A_2}\dd u
 \lesssim_K R^2 R^{-2} L^{-7/4}=L^{-7/4}.
\]
For the terms in $f_p,f_d$ linear and quadratic in $\mathcal A_0$,
use $\lambda\lesssim_K1$ and Cauchy--Schwarz to obtain
\[
 \lambda\int_{J_R}\mathcal A_0\dd u+
 \frac{\lambda}{h}\int_{J_R}\mathcal A_0^2\dd u
 \lesssim_K\lambda L^{-1}+L^{-2}.
\]

Finally $P_2\lesssim_K R^{-1}\sqrt{L_R}\lesssim_K hL^{3/2}$.
Thus $L^{1/4}|f_m|$, $|D|/h$, $P_2^3/h^2$ and $P_2^4/h^3$ are
all $O_K(hL^6)$ on an interval of bounded length in $r'$.
There are $O_K(1+\log L)$ values of $R$ and $\sum_R\lambda\lesssim_K1$.
Including the initial errors at $-2/K$, we conclude that
\[
 \sup_{\mathcal I}|m-m_U|
 \lesssim_K L^{-1}+(1+\log L)(L^{-7/4}+hL^6)\lesssim_K L^{-1}.
\]
\parahead{Uniformity in the quadratic phase.}
On $[0,r_0]$ we have $m,m_-\sim_K1$, and on $[-1/L,0]$ we
have $m,m_U\sim_K1$. The integrals of their reciprocals on these
intervals are therefore $O_K(L^{-1})$.
On the full intervals for $v$ and $U$ we have
$h\int\ell^{-2}\dd t\lesssim_K1$ in the respective time variables.
By \eqref{fourth-error} the contribution of the radiation to the
rescaled integral on any subinterval is $O_K(h^{1/4})$.
Let $m_{\rm ref}$ denote $m_-$ or $m_U$ according to the time variable. The
positive lower bounds for these functions and the estimates for $m$ give, on
every subinterval $J$ where the comparison holds,
\[
 \left|\int_J(m^{-1}-m_{\rm ref}^{-1})\right|
 \le\int_J\frac{|m-m_{\rm ref}|}{m m_{\rm ref}}
 \lesssim_K \frac{|J|}{L} .
\]
Under $\mathcal C_\kappa$ we have
$s=t/(1-\kappa t)$ and $z=x/(1-\kappa t)$. Hence
\[
 \dd t\,\dd x=|1-\kappa t|^4\dd s\,\dd z,\qquad
 |(\mathcal C_\kappa v)(t,x)|^4=|1-\kappa t|^{-4}|v(s,z)|^4.
\]
For the invariance of the critical norm see also Tao~\cite{TaoLens}.
In the physical time $t$ put $y:=(b-1/t)/h$. The two formulas
at the end of Section~\ref{incoming} give
\[
 \begin{array}{lll}
 r=ht/(1-(b-Kh)t),& y=K-1/r,&
 m_-(r)=r^2(\ell_*^2y^2+c_*^2/\ell_*^2),\\
 r'=ht/(1-bt),& y=-1/r',&
 m_U(r')=(r')^2(\ell_*^2y^2+c_*^2/\ell_*^2).
 \end{array}
\]
In the first interval $\dd y=r^{-2}\dd r$ and in the second
$\dd y=(r')^{-2}\dd r'$. If $b>Kh/2$ the two intervals meet
at $y=K/2$. Otherwise only the first interval occurs. In either
case $y$ runs from $-\infty$ to $b/h$. Consequently
\begin{align*}
 \frac{h}{\|Q\|_{L^4_x}^4}
 \int_0^\infty\|u_{-h^2,b}(t)\|_{L^4_x}^4\dd t
 &=\int_{-\infty}^{b/h}\frac{\dd y}{\ell_*^2y^2+c_*^2/\ell_*^2}
                  +O_K(L^{-1})\\
 &=\frac1{c_*}\left(\frac\pi2+\arctan\frac{b\ell_*^2}{hc_*}\right)
                  +O_K(L^{-1}).
\end{align*}
The error bound is uniform in the upper limit $b/h$. This proves \eqref{quant-four}.

Finally $\ell_*=\omega_\infty^{-1/2}$ is continuous by
Lemma~\ref{weak-selection}. For fixed $R\ge2$ the map
\[
 f_*\longmapsto\dot D(R;f_*)=
 D_f(R;f_*)\big[\left.\p_\delta f_\delta\right|_{\delta=0}\big]
\]
is continuous in $X_3$ by the finite-time flow in
Section~\ref{local-estimates} and the $C^1$ inverse coordinate map
in Section~\ref{graphs}. Since $|\dot D(R;f_*)-d_*(f_*)|
\lesssim L_R^{-2}$ uniformly in $f_*$, the limit $d_*$ is continuous.
The same follows for $c_*=\sqrt{8d_*/I}$ since $d_*=1+O(\eps^2)>0$.
\end{proof}

For fixed $f_*$ and any $b=b(h)$ with $b/h\to\beta\in[-\infty,\infty]$,
\eqref{quant-four} gives
\[
 \lim_{h\downarrow0} h\int_0^\infty\|u_{-h^2,b}(t)\|_{L^4_x}^4\dd t
 =\frac{\|Q\|_{L^4_x}^4}{c_*}
       \left(\frac\pi2+\arctan\frac{\beta\ell_*^2}{c_*}\right),
\]
where $\arctan(\pm\infty)=\pm\pi/2$. For fixed $b>0$ this limit is
twice the limit for $b=0$. For fixed $b<0$ it is zero, whereas the
unscaled integral has a positive limit. Indeed, $s=t/(1-bt)$ and
continuous dependence on the compact interval $[0,1/|b|]$ give
\[
 \int_0^\infty\|u_{-h^2,b}(t)\|_{L^4_x}^4\dd t
 =\int_0^{1/|b|}\|u_{-h^2,0}(s)\|_{L^4_x}^4\dd s
 \longrightarrow\int_0^{1/|b|}\|u_{0,0}(s)\|_{L^4_x}^4\dd s>0 .
\]
On the blow-up side \eqref{quant-t} gives, for fixed $b>0$,
\[
 \frac1b-\frac{T_{h^2}}{1+bT_{h^2}}
 =\frac1{b(1+bT_{h^2})}
 =\frac{c_* h}{b^2\ell_*^2}+O_b(h/L).
\]

\subsection{Scattering near the boundary on the contracting side}
For $\delta=h^2$ and $b<-1/T_{h^2}$, the conformal time
$t/(1-bt)$ increases to $-1/b<T_{h^2}$. We relate the scattering
size to the distance of this endpoint from $T_{h^2}$.
\begin{lemma}\label{before-exit}
Under the assumptions of Theorem~\ref{quantitative-transverse},
let $U:=u_{h^2,0}$, $T:=T_{h^2}$ and $L:=\log(1/h)$. Denote by
$t_e$ the first time at which $\ell=h$. Set
\[
 N_Q:=\|Q\|_{L^4_x}^4,\qquad
 J(t):=\int_0^t\|U(v)\|_{L^4_x}^4\dd v .
\]
Uniformly in $f_*$ and $0\le t\le t_e$ we have
\[
 ht=\frac{\ell_*^2}{c_*}\tanh\left(\frac{c_*hJ(t)}{N_Q}\right)
        +O(L^{-1}).
\]

For the relative time remaining until blow-up, set
\[
 d_e:=\frac{D(t_e)}{h^2},\qquad c_e:=\sqrt{\frac{8d_e}{I}}.
\]
Then $c_e=c_*+O(L^{-1})$ and, with the same uniformity,
\[
 \frac{T-t}{T}
 =\left(1-\tanh\left(\frac{c_e hJ(t)}{N_Q}\right)\right)
     (1+O(L^{-1}))+O(h^2).
\]
\end{lemma}
\begin{proof}
Write $\xi(t):=h\int_0^t\ell(v)^{-2}\dd v$ and let
$\xi_0,\xi_e$ be as in the proof of Theorem~\ref{quantitative-transverse}.
Dividing \eqref{time-remainder} by $hT=\frac{\ell_*^2}{c_e}+O(L^{-1})$
gives
\[
 \frac{T-t}{T}=(1-\tanh(c_e\xi))(1+O(L^{-1}))+O(h^2)
\]
for $\xi_0\le\xi\le\xi_e$. For $0\le\xi\le\xi_0$, both
$\frac{t}{T}$ and $\tanh(c_e\xi)$ are $O(L^{-1})$ since
$ht\le L^{-1}$ and $\xi_0=O(L^{-1})$.

By \eqref{fourth-error} on $[0,t]$, using
$\xi_e=h\int_0^{t_e}\ell(v)^{-2}\dd v\lesssim L$, we have
\[
 |hJ(t)-N_Q\xi(t)|
 \lesssim h^{1/4}\xi_e^{3/4}+h
 \lesssim h^{1/4} L^{3/4}+h\lesssim L^{-1}.
\]
Since $\frac{\dd}{\dd z}\log(1-\tanh z)=-(1+\tanh z)$,
replacing $\xi$ by $\frac{hJ(t)}{N_Q}$ changes $1-\tanh(c_e\xi)$
by a factor $1+O(L^{-1})$. This proves the second formula.
For the first, use \eqref{quant-t} and
\[
 \sup_{x\ge0}|\tanh(c_ex)-\tanh(c_*x)|
 \le \left|\log\frac{c_e}{c_*}\right|
     \sup_{z\ge0}\frac{z}{\cosh^2 z}\lesssim L^{-1},
\]
where we differentiated with respect to the logarithm of the
coefficient of $x$. Substitution in the second formula and multiplication by
$hT$ now give the first assertion.
\end{proof}

\begin{corollary}\label{near-curve}
Under the assumptions of Lemma~\ref{before-exit}, let $b<-1/T$.
The conformal time $\tau_b:=-1/b$ lies in $(0,T)$. Set
\[
 \Delta_b:=\frac{T-\tau_b}{T},\qquad
 S_b:=\int_0^\infty\|u_{h^2,b}(t)\|_{L^4_x}^4\dd t .
\]
There is a constant $C_0>0$ such that for all sufficiently small
$h>0$ and $C_0h^2\le\Delta_b<1$,
\[
 \left|\frac{2c_eh}{N_Q}S_b-\log\frac{2-\Delta_b}{\Delta_b}\right|
 \lesssim \frac{1}{L}+\frac{h^2}{\Delta_b}.
\]
Both $C_0$ and the implicit constant are independent of $f_*,h,b$.
\end{corollary}
\begin{proof}
The map $t\mapsto\frac{t}{1-bt}$ has derivative $(1-bt)^{-2}$,
so $S_b=J(\tau_b)$ by the conformal transformation.
Since $\frac{T-t_e}{T}\lesssim h^2$, taking $C_0$ large ensures
$\tau_b\le t_e$. Put $u:=1-\tanh(\frac{c_e h S_b}{N_Q})$.
Lemma~\ref{before-exit} gives
\[
 |\Delta_b-u|\le C L^{-1}u+Ch^2.
\]
Choose $C_0\ge4C$ and $L\ge4C$. Then
$Ch^2\le\Delta_b/4$, so $u\sim\Delta_b$. Since
$\log\frac{2-u}{u}=2c_ehS_b/N_Q$ and
$v\frac{\dd}{\dd v}\log\frac{2-v}{v}=-\frac{2}{2-v}$ on $(0,1]$,
the mean value theorem in $\log v$ gives
\[
 \left|\frac{2c_e hS_b}{N_Q}-\log\frac{2-\Delta_b}{\Delta_b}\right|
 \le 2\left|\log\frac{\Delta_b}{u}\right|
 \lesssim\frac{|\Delta_b-u|}{\Delta_b}
 \lesssim L^{-1}+\frac{h^2}{\Delta_b}.
\]
This proves the corollary.
\end{proof}

For example, fix $0<\gamma<2$ and take
$b=-\frac{1}{(1-h^\gamma)T}$. Then $\Delta_b=h^\gamma$ and
\[
 \frac{2c_e h S_b}{N_Q}
 =\gamma L+\log 2+O_\gamma(L^{-1}),
\]
since $h^\gamma+h^{2-\gamma}=O_\gamma(L^{-1})$.
For fixed $f_*$ this gives $\frac{hS_b}{L}\to\frac{\gamma N_Q}{2c_*}$.
In the formula for $hS_b$, replacing $c_e$ by $c_*$ would allow
an error of order $L|c_e-c_*|=O(1)$ in the constant term.
\section{The radiation map and perturbations at fixed mass}\label{massmetric}
In Section~\ref{sec:uniform-rates} we varied the mass while
keeping the initial radiation fixed. We now show how to cross
$\mathcal H$ at fixed mass by varying the radiation. For the
reference datum $f_*$ associated with $f$, recall from
Section~\ref{intro:sides} that
\[
 2\delta(f)=\|f\|_{L^2_x}^2-M-\|r_+(f_*)\|_{L^2_x}^2 .
\]
Here $r_+(f_*)$ is the scattering state of the remainder in the
reference solution. For a prescribed mass $m>M$, the sign of
$\delta$ changes as $\|r_+(f_*)\|_{L^2_x}^2$ passes through
$m-M$.

We first compare $\|r_+(f_*)\|_{L^2_x}$ with the $L^2_x$
norm of the initial radiation $y:=Y(0)$ of the reference solution. An error of order
$\|y\|_{X_3}^2$ in the linear approximation to $r_+$ need not be
small compared with $\|y\|_{L^2_x}$. We assume smallness in $X_3$
and estimate differences in $L^2_x$, see Theorem~\ref{masslip}.

At masses slightly above $M$ the first variation of the radiation
mass suffices to construct transverse curves. At $Q$ this variation
vanishes. We compute the quadratic terms in the defining equations
of the two manifolds at $Q$ to study tangent curves and to exhibit
a circle of data of constant mass which meets $\mathcal H$ at
exactly four points, see Figure~\ref{fig:circle}.

In the frame of zero limiting velocity put $c:=(\omega_0,a_0,\gamma_0)$,
using a local lift of the phase. Write $S_B,S_D,S_\beta$ for the initial
values of $B,D,\beta$ selected by the conditions at infinity. We denote
by $\Delta$ the difference of a quantity along two solutions on this graph.

\pagebreak[3]
\begin{theorem}\label{masslip}
For $f\in\Ran P$ the limit
\[
 \mathscr W f:=\lim_{t\to\infty}e^{-it\Delta}(E(t)f)_1
 \quad\text{in } L^2_x
\]
exists and defines an isomorphism of $\Ran P$ onto $L^2_x$ with
$\|\mathscr W f\|_{L^2_x}^2=\pair{\sigma f}{f}$.

In the chart of Section~\ref{third}, let $(c_j,y_j)$,
$j=1,2$, satisfy $|c_j-(1,0,0)|+\|y_j\|_{X_3}\le\eps$ with
$\eps$ sufficiently small. Set $d_{\mathrm{in}}:=|\Delta c|+\|\Delta y\|_{L^2_x}$.
\begin{enumerate}
\item The initial parameters on the graph and the scattering states satisfy
\begin{align}
 |\Delta S_B|+|\Delta S_\beta|&\lesssim\eps d_{\mathrm{in}},\qquad
 |\Delta S_D|\lesssim\eps^2 d_{\mathrm{in}},\label{massbound}\\*
 \|\Delta r_+-\mathscr W\Delta y\|_{L^2_x}&\lesssim\eps d_{\mathrm{in}}.\label{masswave}
\end{align}
For fixed $c$, the map $y\mapsto r_+$ is bi-Lipschitz onto its
image in the $L^2_x$ metric.

\item For each selected datum $f_*$ we have
\[
 \|f_*\|_{L^2_x}^2-M=\|r_+\|_{L^2_x}^2\sim\|y\|_{L^2_x}^2 .
\]
For $f=\mathcal L_b\mathcal G_v f_*$ we have
$\|f\|_{L^2_x}=\|f_*\|_{L^2_x}$, so the same identity holds with
$f$ on the left and $r_+,y$ still evaluated at $f_*$. The mass-$M$
data on $\mathcal H$ are precisely the images of $Q$ under scaling,
translation, phase rotation, Galilean boosts and multiplication by
a quadratic phase.

\item The defining functions $\mathfrak B,\mathfrak D,b,\delta$
are Lipschitz in the $L^2_x$ metric on their respective
neighborhoods in $X_3$.
\end{enumerate}
\end{theorem}

\subsection{Difference estimates in \texorpdfstring{$L^2_x$}{L2}}\label{massdifferences}
Local smoothing controls the radiation difference in $L^2_t$ near the solitary
wave. We use the same time norm for the differences of $B$ and $\beta$.
Integration of $\omega'=\kappa_\omega B+\mathfrak w$ and
$a'=2\beta+c_0$ allows $|\Delta\omega|+|\Delta a|$ to grow like
$\sqrt{T_t}$. Integrating $\gamma'=\omega+\mathfrak g$ once more allows the
phase difference to grow like $T_t^{\frac{3}{2}}$. All the time norms in this comparison are taken over $[0,\infty)$. Set
\begin{align*}
 \mathcal Y&:=\|\Delta Y\|_{L^\infty_t L^2_x}
                +\|\chi\Delta Y\|_{L^2_{t,x}},\\
 \mathcal B_*&:=\|\Delta B\|_{L^2_t}+\|\Delta\beta\|_{L^2_t}
                              +\|T_t\Delta D\|_{L^2_t},\\
 \mathcal P_*&:=\sup_{t\ge0}
 \left(\frac{|\Delta\omega|+|\Delta a|+|\Delta\gamma'|}{\sqrt{T_t}}
          +\frac{|\Delta\gamma|}{T_t^{\frac{3}{2}}}\right).
\end{align*}
These norms are finite by the individual bounds. Set $M_*:=\mathcal Y+\mathcal B_*+\mathcal P_*$ and
$e(t):=\|\chi\Delta Y\|_{L^2_x}+|\Delta B|+|\Delta D|+|\Delta\beta|$.

\pagebreak[3]
\begin{samepage}
\begin{lemma}\label{massdiff}
For the two solutions in Theorem~\ref{masslip}, the differences
of the radiation and modulation parameters satisfy
\[
 M_*\lesssim d_{\mathrm{in}},\qquad
 \mathcal B_*+\|\Delta B\|_{L^\infty_t}+
 \|\Delta\beta\|_{L^\infty_t}+\eps^{-1}\|\Delta D\|_{L^\infty_t}
 \lesssim\eps d_{\mathrm{in}} .
\]
The differences of the localized and cubic terms satisfy
\begin{align}
 \|\chi^{-1}\Delta\mathfrak F\|_{L^2_x}
 &\lesssim \eps e(t)+C\eps M_*
           \left(\sqrt{T_t}k+T_t^{\frac{3}{2}}k^2\right),\label{masssource}\\*
 \|\Delta N_3\|_{L^1_t L^2_x}
 &\lesssim\eps^2\mathcal Y .\nonumber
\end{align}
\end{lemma}
\end{samepage}
\begin{proof}
Along the segment joining the two solutions in modulation coordinates at time $t$ we have
$\delta_0\lesssim\eps$, $z_*\lesssim\eps k$ and
\[
 |\Delta\pi|\lesssim\sqrt{T_t}M_*+|\Delta\beta|,\qquad
 |\Delta\gamma|\le T_t^{3/2}M_* .
\]
In \eqref{dradlocal} the variation of $Y,B,D$ contributes at most
$C\eps e(t)$. The remaining terms are bounded by
\[
 z_*|\Delta\pi|+z_*^2|\Delta\gamma|
 \lesssim\eps e(t)+\eps M_*
       \big(\sqrt{T_t}k+T_t^{3/2}k^2\big).
\]
Integration along the segment proves the first estimate in
\eqref{masssource}. The factor $k^2$ in the phase term comes
from the absence of $\gamma$ in the linear part of \eqref{rad}.

For the cubic term we use
\[
 |N_3(z)-N_3(w)|\lesssim (|z|^2+|w|^2)|z-w|,\qquad
 \|Y_1(t)\|_{L^\infty_x}\lesssim\eps d(t)
\]
on each solution. Since $d^2\in L^1_t$, the pointwise bound
on $N_3(z)-N_3(w)$ gives
\[
 \|\Delta N_3\|_{L^1_t L^2_x}
 \lesssim\eps^2\|d^2\|_{L^1_t}\|\Delta Y\|_{L^\infty_tL^2_x}
 \lesssim\eps^2\mathcal Y .
\]
The two time weights in \eqref{masssource} are
$T_t^{-\frac{1}{2}}L_t^{-2}$ and $T_t^{-\frac{1}{2}}L_t^{-4}$, both in $L^2_t$.
We apply \eqref{tr:smoothing} to $\Delta y$ and
\eqref{endpointdual} with $m=0$, $F=\Delta\mathfrak F$ and
$G=I_1\Delta N_3$. Since $\|e\|_{L^2_t}\lesssim\mathcal Y+\mathcal B_*$,
\[
 \|\chi^{-1}\Delta\mathfrak F\|_{L^2_{t,x}}+
 \|\Delta N_3\|_{L^1_t L^2_x}
 \lesssim\eps M_*+\eps^2\mathcal Y .
\]
The radiation equation therefore gives
\begin{equation}\label{masslin}
 \mathcal Y\lesssim\|\Delta y\|_{L^2_x}+\eps M_* .
\end{equation}

\parahead{The terminal equations.}
We estimate $\Delta\mathfrak b,\Delta\mathfrak e$ for $\ell=2$ and
$\Delta\mathfrak d$ for $\ell=3$. First set aside the phase difference
in the homogeneous terms of \eqref{qpart}. The remaining terms satisfy
the pointwise bound
\begin{equation}\label{masshom}
 C\eps^{\ell-1}\left[k^{\ell-1}e(t)+M_*
       \left(\sqrt{T_t} k^\ell+T_t^{\frac{3}{2}} k^{\ell+1}\right)\right].
\end{equation}
Indeed, varying one of the $\ell$ factors gives the first term. A change
in the coefficients depending on $\pi$ gives the second term, and a
change of phase in the remainder gives the last term since there is
one additional factor of $\eps k$. For the implicit variable
$A$ we use \eqref{mcharge} and \eqref{dradlocal}, which give
\[
 |A|\lesssim |D|+\eps^2 k^2\lesssim\eps^2 k^2,\qquad
 |\Delta A|\lesssim|\Delta D|+\eps k e(t)
     +\eps^2 k^2 T_t^{\frac{3}{2}}M_* .
\]
Here $|D|\lesssim\eps^3 n$. Each occurrence of $A$ in the
remainders is accompanied by at least $\ell-1$ other factors, counting each
additional $A$ as quadratic. The commutator identity following \eqref{drhs}
allows us to estimate the variation in local $L^2_x$.

For each $r\ne0$ we use \eqref{phaseparts} with $F=C_{r,2}$.
This time the norm $\mathcal P_*$ gives
\[
 |\Psi|\lesssim T_t^{3/2}M_*,\qquad
 |\Delta\gamma'|\le T_t^{1/2}M_* .
\]
By Section~\ref{third} we have $|F|\lesssim\eps^\ell k^\ell$
and $|F'|\lesssim\eps^\ell k^{\ell-1}g/T_t$ for $t\ge1$.
Since $\omega_1\sim1$ and
$|\omega_1'|+|\gamma_1'-\omega_1|\lesssim T_t^{-1}$, the two
integrands on the right of \eqref{phaseparts} are bounded by
\[
 C\eps^\ell M_* T_t^{1/2} k^{\ell-1}g .
\]
Here we used $k\lesssim g$. Integrating on $[t,\infty)$ therefore
bounds the phase contribution by
\[
 C\eps^\ell M_*\left[
 T_t^{\frac{3}{2}}k(t)^\ell+\int_t^\infty T_s^{\frac{1}{2}}k(s)^{\ell-1}g(s)\dd s\right].
\]
The endpoint at infinity vanishes since $\ell\ge2$. For $t<1$ we
estimate the integral up to time one absolutely.

To estimate the integrals from infinity we use the following weighted
Hardy inequality for $a\ge0$,
\[
 \left\|T_t^a\int_t^\infty F(s)\dd s\right\|_{L^2_t}
 \le \frac{2}{2a+1}\|T_t^{a+1}F(t)\|_{L^2_t}.
\]
Indeed, for compactly supported $F$, put
$G(t):=\int_t^\infty |F(s)|\dd s$ and $I_a:=\|T_t^aG\|_{L^2_t}^2$. Then
\[
 (2a+1)I_a=-G(0)^2+2\int_0^\infty T_t^{2a+1} G |F|\dd t
       \le 2 I_a^{\frac{1}{2}}\|T_t^{a+1}F\|_{L^2_t}.
\]
Truncation and monotone convergence give the general case.

Apply this inequality with $a=\ell-2$. In the first term of
\eqref{masshom} we use $(T_t k)^{\ell-1}\lesssim1$. For the other
terms, including the derivative of the amplitude in the oscillatory term, we use
\begin{align*}
 T_t^{\ell-1+\frac{1}{2}}k^\ell &= T_t^{-\frac{1}{2}}L_t^{-2\ell},\\
 T_t^{\ell-1+\frac{3}{2}}k^{\ell+1} &= T_t^{-\frac{1}{2}}L_t^{-2\ell-2},\\
 T_t^{\ell-1+\frac{1}{2}}k^{\ell-1}g &= T_t^{-\frac{1}{2}}L_t^{\frac{5}{2}-2\ell}.
\end{align*}
The first line also bounds the endpoint term $T_t^{\ell-2+\frac{3}{2}}k^\ell$.
The least decay occurs in the last line for $\ell=2$, where
\[
 \int_0^\infty T_t^{-1}L_t^{-3}\dd t
 \le 2\int_{\log 2}^\infty r^{-3}\dd r=(\log 2)^{-2}.
\]

For the supremum of each unweighted primitive we use
\[
 \sup_{t\ge0}\left|\int_t^\infty F(s)\dd s\right|
 \le\|T_s^{-1}\|_{L^2_s}\|T_sF\|_{L^2_s}=\|T_sF\|_{L^2_s}.
\]
For the oscillatory terms we apply this inequality after
integration by parts and use the pointwise bound on the boundary
term.
In particular,
\[
 \|T_t\Delta D\|_{L^2_t}+\|\Delta D\|_{L^\infty_t}
    \lesssim\eps^2 M_* .
\]

We can now include the term $2\omega D$ in the equation for $B$,
since
\[
 \|T_t\Delta(\omega D)\|_{L^2_t}
 \lesssim\|T_t\Delta D\|_{L^2_t}
       +\eps^3 M_*\|T_t^{\frac{3}{2}}n\|_{L^2_t}
 \lesssim\eps^2 M_* .
\]
The same inequality for primitives with $a=0$ yields
\[
 \mathcal B_*+\|\Delta B\|_{L^\infty_t}
    +\|\Delta\beta\|_{L^\infty_t}
    +\eps^{-1}\|\Delta D\|_{L^\infty_t}
 \lesssim\eps M_* .
\]
This proves the required bounds for the terminal variables.

\parahead{The forward equations.}
For $\mathfrak w,c_0,\mathfrak g$ the pointwise bound on the right
of \eqref{masssource} follows from \eqref{vel} and \eqref{fin},
since the three terms vanish to second order in the local variables.
It is $O(\eps M_*)$ in $L^2_t\cap L^\infty_t$ by the preceding
bounds. In the remaining term $\kappa_\omega B$ we use
\[
 |\Delta(\kappa_\omega B)|
   \lesssim|\Delta B|+\eps^2\sqrt{T_t}\,j M_*,
       \qquad \sqrt{T_t}\,j\in L^2_t .
\]
Thus $\|\Delta\omega'\|_{L^2_t}+\|\Delta a'\|_{L^2_t}
\lesssim\eps M_*$. Integration and the equation for $\gamma'$
give
\begin{align*}
 |\Delta\omega|+|\Delta a|+|\Delta\gamma'|
 &\lesssim|\Delta c|+\eps\sqrt{T_t}\,M_*,\\
 |\Delta\gamma|&\lesssim T_t|\Delta c|+\eps T_t^{\frac{3}{2}}M_* .
\end{align*}
Combining these estimates with \eqref{masslin} gives
$M_*\lesssim d_{\mathrm{in}}+\eps M_*$. For $C\eps\le\frac{1}{2}$, where $C$ is
the constant in the last inequality, we have $M_*\le 2C d_{\mathrm{in}}$.
This and the bounds for the primitives give the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{masslip}]
Evaluating the terminal coordinates at $t=0$ in
Lemma~\ref{massdiff} gives \eqref{massbound}. To prove
\eqref{masswave} we first construct the linear scattering map.

\parahead{Linear comparison.}
By duality, \eqref{polar-time} with $w=1$ gives
$\|\chi e^{it\Delta}b_0\|_{L^2_{t,x}}\lesssim\|b_0\|_{L^2_x}$. For $f\in\Ran P$ and $b_0\in L^2_x$ we have
\begin{align*}
 \p_t\big(e^{-it\Delta}(E(t)f)_1\big)
       &=-i e^{-it\Delta}(VE(t)f)_1,\\
 \p_t\big(E(-t)I_1e^{it\Delta}b_0\big)
       &=i E(-t)VI_1e^{it\Delta}b_0 .
\end{align*}
The integrated identities hold by approximation from $H^2_x$.
Since $|V|\lesssim\chi^2$, \eqref{polar-time} with $w=1$ and
\eqref{tr:smoothing} bound the respective increments on $[a,b]$ by
\[
 C\|\chi E(t)f\|_{L^2_{t,x}([a,b]\times\R^2)},\qquad
 C\|\chi e^{it\Delta}b_0\|_{L^2_{t,x}([a,b]\times\R^2)} .
\]
Both tend to zero as $a\to\infty$, uniformly in $b>a$. Hence in
$L^2_x$ we have
\[
 e^{-it\Delta}(E(t)f)_1\longrightarrow\mathscr W f,\qquad
 E(-t)I_1 e^{it\Delta}b_0\longrightarrow f_\infty\in\Ran P .
\]

The second component of $E(t)f$ tends to zero by the proof of
\eqref{tr:smoothing}. Thus
\[
 \|E(t)f-I_1e^{it\Delta}\mathscr W f\|_{L^2_x}\to0,\qquad
 \|\mathscr W f\|_{L^2_x}^2=\pair{\sigma f}{f}\sim\|f\|_{L^2_x}^2 .
\]
Conversely, by Lemma~\ref{loc},
\[
 \|E(t)f_\infty-I_1e^{it\Delta}b_0\|_{L^2_x}
 \lesssim\|f_\infty-E(-t)I_1e^{it\Delta}b_0\|_{L^2_x}
       +\|\chi e^{it\Delta}b_0\|_{L^2_x}\to0 .
\]
The last term tends to zero by free dispersion for Schwartz data
and density in $L^2_x$. Hence $\mathscr W f_\infty=b_0$.

\parahead{Passage to the scattering state.}
Applying the dual estimate and the $L^1_t L^2_x$ estimate to
\eqref{rad} gives the convergent integral
\[
 y_+:=\lim_{t\to\infty}E(-t)Y(t)
    =y-i\int_0^\infty E(-s)\{I_1N_3(Y_1)+\mathfrak F\}(s)\dd s .
\]
By \eqref{masssource}, $\|\Delta(y_+-y)\|_{L^2_x}\lesssim\eps d_{\mathrm{in}}$.
Since $\|Y(t)-E(t)y_+\|_{L^2_x}+\|r(t)-Y_1(t)\|_{L^2_x}\to0$, we have
$r_+=\mathscr W y_+$, proving \eqref{masswave}. At fixed $c$,
\[
 \|\Delta r_+\|_{L^2_x}\ge
 \big(\|\mathscr W^{-1}\|_{L^2_x\to L^2_x}^{-1}-C\eps\big)\|\Delta y\|_{L^2_x} .
\]
The reverse bound follows from \eqref{masswave}. Comparison with the soliton corresponding to $y=0$ gives $\|r_+\|_{L^2_x}\sim\|y\|_{L^2_x}$. In the mass
identity the mixed term between the soliton and $r$ is bounded by
$C\|\chi r(t)\|_{L^2_x}=o(1)$ since the center stays bounded. Taking
$t\to\infty$ yields $\|f_*\|_{L^2_x}^2=M+\|r_+\|_{L^2_x}^2$.

\parahead{Dependence on the boost and the quadratic phase.}
By the localized initial coordinate formulas and \eqref{massbound},
$(F_\beta,F_B,F_D)$ is Lipschitz in $L^2_x$ on the given weighted neighborhood. For $p:=(v,b)$ write
\[
 A(p):=\mathcal G_{-v}\mathcal L_{-b},\qquad
 G(p,f):=(F_\beta,F_B)(A(p)f).
\]
Let $G(p_i,f_i)=0$ for $i=1,2$. By the $C^1$ estimates of
Section~\ref{third}, $D_pG$ is uniformly close to
$D_pG(0,Q)=\diag(-\mathrm{Id},-\frac{I}{4})$. Restrict the
neighborhood so that
\[
 \|D_pG(p,f)-D_pG(0,Q)\|_{\R^3\to\R^3}
 \le\frac{1}{2}\min\left(1,\frac{I}{4}\right).
\]
Since $|D_pG(0,Q)q|\ge\min(1,\frac{I}{4})|q|$,
integration along the segment from $p_1$ to $p_2$ gives
\begin{align*}
 |p_1-p_2|&\lesssim|G(p_1,f_1)-G(p_2,f_1)|\\
 &=|G(p_2,f_2)-G(p_2,f_1)|\lesssim\|f_1-f_2\|_{L^2_x} .
\end{align*}
For $\cM$ we use only the first equation with $b=0$.
Finally
\[
 \|D_p(A(p)f)\|_{\R^3\to L^2_x}
      \lesssim\|xf\|_{L^2_x}+\||x|^2f\|_{L^2_x}
\]
is uniformly bounded on this neighborhood. Consequently
\begin{align*}
 \|A(p_1)f_1-A(p_2)f_2\|_{L^2_x}
 &\le \|f_1-f_2\|_{L^2_x}
     +\|(A(p_1)-A(p_2))f_2\|_{L^2_x}\\
 &\le \|f_1-f_2\|_{L^2_x}+C|p_1-p_2|
 \lesssim\|f_1-f_2\|_{L^2_x}.
\end{align*}
Composing with $F_B,F_D$ proves the estimates for the
defining functions. Since $A(p)$ is unitary in $L^2_x$, the mass on either graph
equals $M$ precisely when $r_+=0$, or equivalently $y=0$.
Uniqueness of the selected solution then gives the solitary wave
in the frame of zero limiting velocity. Restoring the boost and
quadratic phase yields the asserted characterization.
\end{proof}

\subsection{Expansion of the graph at the ground state}
By the cancellation in the equation for $D$, the cubic terms of \eqref{drhs}
determine the first correction to the mass of the linear radiation. To compute it, fix $c=(1,0,0)$, $\|y\|_{X_3}\le\eps$,
and in the homogeneous forms of \eqref{qpart} put
\[
         B=0,\quad \omega=1,\qquad
 \vct h_L:=e^{-itH}y+\cJ e^{-itH}y .
\]
Denote the resulting forms by $\mathfrak b_L,\mathfrak e_L,\mathfrak d_L$. The
first two are quadratic and the third is cubic. Then
\begin{align}
 S_B&=-\int_0^\infty \mathfrak b_L(t)\dd t+O(\eps^3),&
 S_\beta&=-\int_0^\infty\mathfrak e_L(t)\dd t+O(\eps^3),\nonumber\\
 S_D&=-\int_0^\infty\mathfrak d_L(t)\dd t+O(\eps^4),&
 A(0)&=\frac{1}{4}\pair{K_1\vct h_L(0)}{\vct h_L(0)}+O(\eps^3).
 \label{graphcoef}
\end{align}
In particular
\[
 \|f_*\|_{L^2_x}^2=M+\pair{\sigma y}{y}
                   -2\int_0^\infty \mathfrak d_L(t)\dd t+O(\eps^4).
\]
All remainders are uniform in the indicated norm.

To prove these expansions, first integrate \eqref{vel} and use
the terminal bounds for $B,\beta$. This gives
\[
 |\omega-1|+|a|+|\beta|\lesssim\eps^2,\qquad
 |\gamma-t|\lesssim\eps^2 T_t .
\]
Duhamel's formula and \eqref{thirdpack} yield
$\|\chi(Y(t)-E(t)y)\|_{H^2_x}\lesssim\eps^2 k(t)$
since the difference has zero initial data. In a homogeneous form of degree
$\ell$, replacing one factor by this error or by $B=O(\eps^2 j)$ contributes
$O(\eps^{\ell+1}k^\ell)$. For each harmonic,
$|e^{ir\gamma}-e^{irt}|\le |r|\,|\gamma-t|$. Including the errors
from the parameter dependence of the coefficients and the higher
order terms after \eqref{qpart}, the integrated error is at most
\[
 C\int_0^\infty
 (\eps^{\ell+1} k^\ell+\eps^{\ell+2} T_t k^\ell)\dd t
 \lesssim\eps^{\ell+1},\qquad \ell=2,3 .
\]
Also $\int_0^\infty|\omega D|\dd t\lesssim\eps^3\int_0^\infty n\dd t$.
This proves the first three expansions in \eqref{graphcoef}.
The fourth follows from \eqref{mcharge} at $t=0$.

Using the identity after \eqref{mcharge} at $t=0$ gives
\[
 \|f_*\|_{L^2_x}^2-M=2S_D+\pair{\sigma Z(0)}{Z(0)} .
\]
Since $\omega_0=1$, $a_0=0$ and $|\beta(0)|\lesssim\eps^2$,
Lemma~\ref{loc} gives
$\|Z(0)-y\|_{L^2_x}\lesssim|\beta(0)|\,\|y\|_{L^2_x}\lesssim\eps^3$.
Substitution gives the claimed mass expansion.

\subsection{Variation at fixed mass}\label{spheres}
Write $m(f):=\|f\|_{L^2_x}^2$ and, in the frame of zero limiting
velocity, let $R(c,y):=r_+$ be the scattering state of the radiation.
To vary $\delta$ at fixed mass, we differentiate
$\|R(c,y)\|_{L^2_x}^2$ in the direction $y$. We first establish
the differentiability of $R$ with respect to the initial
parameters in $X_3$.

\begin{proposition}\label{submass}
The map $(c,y)\mapsto R(c,y)$ is $C^1$ from the $X_3$ chart of
Section~\ref{third} into $L^2_x$. At each point $D_yR(c,y)$
extends by continuity to a bounded real-linear isomorphism from
$\Ran P\subset L^2(\R^2,\mathbb C^2)$ onto $L^2(\R^2,\mathbb C)$.
Moreover,
\begin{equation}\label{radiationmass}
 D_y\|R(c,y)\|_{L^2_x}^2[y]=2\pair{\sigma y}{y}
                                      +O(\eps\|y\|_{L^2_x}^2).
\end{equation}

Let $N\ge3$. In $X_N$ the restriction of $m$ to either manifold
is a submersion at every point of mass greater than $M$. For
$m_0>M$, the intersections $\mathcal H\cap\{m=m_0\}$ and
$\cM\cap\{m=m_0\}$ have codimensions one and two, respectively,
in $\{m=m_0\}$ wherever the manifolds are defined. The same
assertions hold in the radial subspace.
\end{proposition}

\begin{proof}
For finite $t$ the map $(c,y)\mapsto E(-t)Y(t)$ is $C^1$ by the choice of
initial parameters and smooth dependence of the flow. For variations
with $|\delta c|+\|\delta y\|_{X_3}\le1$ the localized difference estimate in
Section~\ref{third} and \eqref{weak3} give
\[
 \|\chi^{-1}\delta\mathfrak F(t)\|_{L^2_x}\lesssim\eps g(t),
 \qquad
 \|\delta N_3(t)\|_{L^2_x}\lesssim\eps^2 d(t)^2 .
\]
Indeed, $|\delta N_3|\le 3|Y_1|^2|\delta Y_1|$, and we use \eqref{strong3} for
$\|Y_1\|_{L^\infty_x}$. For $t\ge T$ we apply the dual estimate in \eqref{tr:smoothing} to $\delta\mathfrak F$ on
$[T,t]$ and integrate the cubic term in $L^2_x$. This gives
\begin{align*}
 \big\|\delta\big(E(-t)Y(t)-E(-T)Y(T)\big)\big\|_{L^2_x}
 &\lesssim\eps\|g\|_{L^2_t(T,\infty)}+\eps^2\|d^2\|_{L^1_t(T,\infty)}
 \longrightarrow0
\end{align*}
as $T\to\infty$, uniformly in the initial parameters and the variations.
Thus the derivatives converge in operator norm and the limit $y_+$ is
$C^1$ with values in $L^2_x$. The same holds for $R=\mathscr W y_+$.

Taking difference quotients in \eqref{masswave} at fixed $c$ yields
\[
 \|(D_y R-\mathscr W)h\|_{L^2_x}\lesssim\eps\|h\|_{L^2_x} .
\]
By density $D_y R$ extends to $\Ran P$ equipped with the $L^2_x$ norm.
For $\eps$ small we have
$\|\mathrm{Id}-\mathscr W^{-1}D_yR\|_{L^2_x\to L^2_x}\le\frac12$. Hence
\[
 (D_yR)^{-1}
 =\sum_{k\ge0}(\mathrm{Id}-\mathscr W^{-1}D_yR)^k\mathscr W^{-1},
 \qquad \|(D_yR)^{-1}\|_{L^2_x\to L^2_x}\le2\|\mathscr W^{-1}\|_{L^2_x\to L^2_x}.
\]
The extension to $\Ran P$ in the $L^2_x$ norm concerns only $D_yR$.
The nonlinear map $R$ is defined for small data in $X_3$. At a radial base point the operators commute
with rotations, so the same series gives the inverse on the radial subspaces.

Since $R(c,0)=0$, \eqref{masswave} gives
$\|R(c,y)-\mathscr W y\|_{L^2_x}\lesssim\eps\|y\|_{L^2_x}$. Consequently
\[
 D_y\|R(c,y)\|_{L^2_x}^2[y]
  =2\Rea\int_{\R^2}\overline{R(c,y)}\,D_yR(c,y)[y]\dd x
  =2\|\mathscr W y\|_{L^2_x}^2+O(\eps\|y\|_{L^2_x}^2),
\]
which is \eqref{radiationmass} since
$\|\mathscr W y\|_{L^2_x}^2=\pair{\sigma y}{y}$.

Fix $f^\circ\in\mathcal H$ with coordinates $b^\circ,v,c,y$.
Vary the initial radiation from $y$ to $(1+r)y$ at fixed $c$.
In the selected datum add $\alpha$ to $D(0)$, keeping $B(0)$
and $\beta(0)$ at their selected values for $(1+r)y$.
Denote the resulting datum after applying the fixed operator
$\mathcal L_{b^\circ}\mathcal G_v$ by $g(r,\alpha)$.
Thus $g(0,0)=f^\circ$.

The map $(r,\alpha)\mapsto g(r,\alpha)$ is $C^1$ into $X_N$.
Indeed, the selected parameters $B,D,\beta$ are $C^1$ in $r$ by
Lemma~\ref{weak-selection}. In the inverse coordinate formula
of Section~\ref{graphs} the two radiation terms contain $\Tr Y$
and $\cJ\Tr Y$. With $Y:=(1+r)y$ and $c$ fixed, we have
\[
 \p_r(\Tr Y)=\Tr y+(1+r)\big(\beta'(r)\cdot\p_\beta\Tr\big)y .
\]
Both terms belong to $X_N$ by the localization of $\Tr-1$
and its derivatives. The remaining factors acted on by $G$
are smooth exponentially decaying profiles. Finally
$\mathcal L_{b^\circ}\mathcal G_v$ is bounded on $X_N$.

By uniqueness in the equations for $v,b$ we have
$b(g(r,\alpha))=b^\circ$. Changing $D(0)$ does not change
$Z(0)=\Tr((1+r)y)$. The mass identity after \eqref{mcharge} therefore gives
\begin{equation}\label{mass-variation}
 \delta(g(r,\alpha))=\alpha,\qquad
 m(g(r,\alpha))=M+F(r)+2\alpha,\qquad
 F(r):=\|R(c,(1+r)y)\|_{L^2_x}^2 .
\end{equation}
If $m(f^\circ)>M$, then $y\ne0$ and \eqref{radiationmass} gives
\[
 F'(0)\ge\big(2\|\mathscr W^{-1}\|_{L^2_x\to L^2_x}^{-2}
               -C\eps\big)\|y\|_{L^2_x}^2>0 .
\]
Thus the mass differential is nonzero on the tangent vector
$\p_r g(0,0)$ to $\mathcal H$, and to $\cM$ when $b^\circ=0$.
Appending it to the defining differentials increases their rank
by one. The implicit function theorem gives the stated codimensions.
For radial $f^\circ$ the construction preserves radial symmetry.
\end{proof}
\begin{corollary}\label{masscurve}
Let $N\ge3$ be an integer and fix $b_0>0$. Let $f^\circ\in\mathcal H$
be sufficiently close to $\mathcal L_{b_0}Q$ in $X_N$ and suppose
$m(f^\circ)>M$. Put $b^\circ:=b(f^\circ)>0$. There exists a $C^1$
curve $\alpha\mapsto f(\alpha)$ in $X_N$ such that, for $|\alpha|$
sufficiently small,
\[
 f(0)=f^\circ,\quad m(f(\alpha))=m(f^\circ),\quad
 b(f(\alpha))=b^\circ,\quad\delta(f(\alpha))=\alpha .
\]
For radial $f^\circ$ the curve can be chosen radial.

The solution with initial datum $f(\alpha)$ scatters for $\alpha<0$, blows up
at the conformal rate for $\alpha=0$ and blows up in the log-log
regime for $\alpha>0$.
\end{corollary}
\begin{proof}
With $g$ and $F$ as in \eqref{mass-variation}, set
\[
 r(\alpha):=F^{-1}(F(0)-2\alpha),\qquad
 f(\alpha):=g(r(\alpha),\alpha).
\]
The local inverse exists since $F'(0)>0$. In particular,
$r'(0)=-2/F'(0)$ and $|r'(0)|\sim\|y\|_{L^2_x}^{-2}$ by
\eqref{radiationmass}. Now \eqref{mass-variation} gives the three
constraints. Since $b^\circ>0$, Theorem~\ref{forward} gives
scattering for $\alpha<0$, conformal blow-up at $1/b^\circ$ for
$\alpha=0$ and log-log blow-up for $\alpha>0$.
\end{proof}
\subsection{Second derivatives of the manifolds at the ground state}\label{curvature}
Along a curve tangent to $\mathcal H$ at $Q$ the first variation
of $\delta$ vanishes. We compute the quadratic term in the
original initial data. To prove transversality along the curves of
fixed mass in the next subsection, we also estimate the derivative
of the remainder.

Write $h_{\rm ph}:=-\tfrac i4|x|^2Q$ for the tangent to $\mathcal L_bQ$ at $b=0$. Set
\[
 A_1(h):=(\Rea h,Q),\quad B_1(h):=(\Ima h,\Lambda Q),\quad
 V_1:=\ker A_1,\quad V_2:=V_1\cap\ker B_1 .
\]
We work at unit scale. Let $\mathfrak b_L$ be the quadratic
form in \eqref{graphcoef}. For $y\in\Ran P$ and $h\in X_3$ set
\[
 \mathcal I(y):=\int_0^\infty\mathfrak b_L(t;y)\dd t,\qquad
 \mathcal Q(h):=\frac{1}{2}\big(\|h\|_{L^2_x}^2-\pair{\sigma P\vct h}{P\vct h}\big).
\]
Both forms are bounded in $L^2_x$. Indeed, $P$ is bounded
on $L^2_x$ and by localization and \eqref{tr:smoothing},
\[
 |\mathcal I(y)|\lesssim\int_0^\infty\|\chi E(t)y\|_{L^2_x}^2\dd t
                  \lesssim\|y\|_{L^2_x}^2 .
\]
Denote by $B_{\rm in}(f)$ the initial coordinate $B$ before selection and set
\[
 \mathcal P_B(h):=\frac{1}{2} D^2 B_{\rm in}(Q)[h,h]+\mathcal I(P\vct h).
\]

\begin{samepage}
\begin{proposition}\label{curv}
Near $Q$ in $X_3$, the manifolds $\mathcal H$ and $\cM$ admit
the unique parametrizations
\begin{align*}
 \mathcal H&:\quad Q+h+\alpha_1(h)Q,\qquad h\in V_1,\\
 \cM&:\quad Q+h+\alpha_2(h)Q+\tau(h)h_{\rm ph},\qquad h\in V_2 .
\end{align*}
The functions $\alpha_1,\alpha_2,\tau$ are twice Fr\'echet
differentiable at the origin. With $\eps:=\|h\|_{X_3}$ we have
\begin{equation}\label{curvform}
\begin{aligned}
 \alpha_i(h)&=-M^{-1}\mathcal Q(h)+O(\eps^3)
       &&(h\in V_i,\ i=1,2),\\
 \tau(h)&=-4I^{-1}\mathcal P_B(h)+O(\eps^3)
       &&(h\in V_2).
\end{aligned}
\end{equation}
The differential of each remainder has norm $O(\eps^2)$ on the
corresponding subspace of $X_3$. The quadratic forms extend
continuously to the $L^2_x$ closures of the tangent spaces.
\end{proposition}
\end{samepage}

We compute the local term of $\mathcal P_B$ explicitly. For $h=p+iq$ put
\[
 \mu:=\frac{(p,R)}{(\dot Q,R)},\qquad
 z_j:=\frac{2(p,x_jQ)}{M},\qquad
 \theta(x):=\frac{(q,\rho)}{(Q,\rho)}
               -\frac{2}{M}\sum_j(q,\p_j Q)x_j .
\]
Then
\[
 \frac{1}{2}D^2 B_{\rm in}(Q)[h,h]
  =(z\cdot\nabla q-\theta(p+z\cdot\nabla Q),\Lambda Q)
                +\mu(q-\theta Q,\Lambda\dot Q).
\]
Indeed, differentiation of the orthogonality conditions in
Section~\ref{mod} gives
\[
 (p+z\cdot\nabla Q-\mu\dot Q,R)
   =(p+z\cdot\nabla Q-\mu\dot Q,x_jQ)=0,\qquad
 (q-\theta Q,\rho)=(q-\theta Q,\p_jQ)=0 .
\]
Thus $\mu,z,\theta$ are the first variations of $\omega,a,\gamma+\beta\cdot x$
by \eqref{pairing}. For $f=Q+sh$ write
$\gamma+\beta\cdot x=s\theta+s^2\theta_2+O_x(s^3)$, where $\theta_2$
is affine in $x$. For smooth $h$, expansion in the pairing defining
$B_{\rm in}$ gives
\begin{align*}
 \Ima\big(e^{-i\gamma-i\beta\cdot x}f(x+a)\big)
 &=s(q-\theta Q)\\
 &\quad+s^2\big(z\cdot\nabla q-\theta(p+z\cdot\nabla Q)
       -\theta_2 Q\big)+O(s^3),\\
 \Lambda Q_\omega&=\Lambda Q+s\mu\Lambda\dot Q+O(s^2).
\end{align*}
The term $(\theta_2 Q,\Lambda Q)$ vanishes by parity and
$(Q,\Lambda Q)=0$. This proves the formula. It extends to $L^2_x$
since $(z\cdot\nabla q,\Lambda Q)=-(q,z\cdot\nabla\Lambda Q)$
and all derivatives in the initial orthogonality conditions can be
placed on the smooth localized tests.

\begin{proof}[Proof of Proposition~\ref{curv}]
We first estimate the selected initial parameters and their first variations. For prescribed $(c,y)$ with
$|c-(1,0,0)|+\|y\|_{X_3}\le\eps$, we claim
\begin{equation}\label{secondsel}
 S_B(c,y)=-\mathcal I(y)+O(\eps^3),\qquad
 S_D(c,y)=O(\eps^3),
\end{equation}
with derivatives of the errors bounded by $C\eps^2$ on increments $|\delta c|+\|\delta y\|_{X_1}\le1$.
Use $\delta$ here for the first variation. The estimates in Section~\ref{third} and
the Duhamel formula give
\begin{align*}
 \|\chi(Y-E(t)y)\|_{H^2_x}&\lesssim\eps^2 k,&
 \|\chi(\delta Y-E(t)\delta y)\|_{L^2_x}&\lesssim\eps g,\\
 |\delta B|+|\delta\beta|&\lesssim\eps j_1,&
 |\delta D|&\lesssim\eps^2 n_1,\\
 |\delta\omega|+|\delta a|+T_t^{-1}|\delta\gamma|&\lesssim1 .
\end{align*}
In the first line both differences vanish initially. The localized
sources are bounded by $C\eps^2 k$ in weighted $H^2_x$ and
$C\eps g$ in weighted $L^2_x$ after variation. For the cubic we use
\eqref{thirdpack} with three factors in the strong norm before differentiation
and one factor in the weak norm afterwards. For the second line we used the estimates for the
terminal equations in Section~\ref{third}. Evaluating at zero proves
\eqref{secondsel} for $S_D$.

To estimate $S_B$ consider a harmonic $e^{ir\gamma}C$ of
$\mathfrak b_2$ in \eqref{qpart} and the corresponding term
$e^{irt}C_L$ of $\mathfrak b_L$. The phase in the latter is fixed
when varying the base point. Hence
\begin{align*}
 \delta(e^{ir\gamma}C-e^{irt}C_L)
   &=e^{ir\gamma}\delta(C-C_L)
       +(e^{ir\gamma}-e^{irt})\delta C_L
       +ir e^{ir\gamma}C\,\delta\gamma .
\end{align*}
We claim that
\[
 |\delta(C-C_L)|\lesssim\eps^2 kg,\qquad
 |\delta C_L|\lesssim\eps kg,\qquad |C|\lesssim\eps^2 k^2 .
\]
In the original coordinates the two arguments of $C$ have local $H^2_x$ norm
$O(\eps k)$ and differ from their linear approximations by $O(\eps^2 k)$ in this
norm. For their variations the
corresponding $L^2_x$ bounds are $O(g)$ and $O(\eps g)$.
These estimates include $B$ by $j\lesssim k$ and $j_1\lesssim g$.
The bilinear product rule therefore gives
$O(\eps^2 k\,g+\eps k\,\eps g)$. The coefficient
difference is $O(\eps)$ with bounded variation by
Lemma~\ref{loc}, giving the same bound.

For the higher order terms use \eqref{mcharge} to estimate
\[
 |A|\lesssim\eps^2 k^2,\qquad
 |\delta A|\lesssim\eps kg+\eps^2 T_t k^2 .
\]
Every term containing $\delta A$ has at least one further factor
$O(\eps k)$, and $T_t k^2\lesssim g$. The other cubic and higher
terms after variation are bounded by
$C(\eps^2 k^2 g+\eps^3 T_t k^3)$.
Since $|\gamma-t|\lesssim\eps T_t$ and
$|\delta\gamma|\lesssim T_t$, we conclude
\[
 |\delta\mathfrak b-\delta\mathfrak b_L|
   \lesssim\eps^2(kg+T_t kg+T_t k^2),\qquad
 |\delta(\omega D)|\lesssim\eps^2 n_1 .
\]
All these bounds are integrable, in particular
$T_t kg=T_t^{-1}L_t^{-\frac{3}{2}}$. They justify differentiation under
the terminal integral and give
$|\delta(S_B+\mathcal I(y))|\lesssim\eps^2$.
Integrating along the segment from $(c,0)$ to $(c,y)$ proves
\eqref{secondsel}.

Take $f=Q+u$ with $\|u\|_{X_3}\le\eps$. In the two equations defining $\cM$ let
$F:=\mathcal G_{-v_0(f)}f$, and in \eqref{hyper} let
$F:=\mathcal G_{-v(f)}\mathcal L_{-b(f)} f$.
Both transformations preserve mass. Denote the parameters of these transformations by $v,b$,
with $b=0$ in the first case. Their values are $O(\eps)$ and their first derivatives
are bounded. We have
\[
 F=Q+u-iv\cdot x\,Q-bh_{\rm ph}+O_{L^2_x}(\eps^2).
\]
With $\psi:=-v\cdot x+\frac{b|x|^2}{4}$ the remainder is
$(e^{i\psi}-1)u+(e^{i\psi}-1-i\psi)Q$.
For $\|\delta u\|_{X_3}\le1$, $|\psi|\lesssim\eps\la x\ra^2$
and $|\delta\psi|\lesssim\la x\ra^2$, whence its derivative has
$L^2_x$ norm bounded by
\[
 C\left(\eps\|\la x\ra^2\delta u\|_{L^2_x}+
        \|\la x\ra^2u\|_{L^2_x}+\eps\|\la x\ra^4 Q\|_{L^2_x}\right)
 \lesssim\eps .
\]
The initial maps $F\mapsto Z,Y$ are smooth on an $L^2_x$ neighborhood of $Q$.
Indeed,
\[
 G\vct h=e^{-i\gamma\sigma}\vct F-G\vct Q_\omega,\qquad
 Z=e^{i\gamma}\Pi G\vct h,\qquad Y=PZ ,
\]
and Lemma~\ref{loc} gives smooth dependence on translation and boost. At $Q$
both differentials equal $w\mapsto P\vct w$, which annihilates $ix_1Q,ix_2Q$ and
$h_{\rm ph}$. Thus
\[
 Z(F)=P\vct u+O_{L^2_x}(\eps^2),\qquad
 Y(F)=P\vct u+O_{L^2_x}(\eps^2)
\]
with first derivatives of the remainders bounded by $O(\eps)$. Both $c(F)$ and
$Y(F)$ differ from their values at $Q$ by $O(\eps)$ in the strong norm and have
bounded derivatives in the weak norm. Thus \eqref{secondsel} applies.

In both cases the mass identity after \eqref{graphcoef} gives
\begin{align*}
 F_D(F)&=\frac{1}{2}(\|f\|_{L^2_x}^2-M)
         -\frac{1}{2}\pair{\sigma Z(F)}{Z(F)}-S_D(c(F),Y(F))\\
       &= A_1(u)+\mathcal Q(u)+O(\eps^3).
\end{align*}
For $\cM$ we have $B_{\rm in}(\mathcal G_{-v}f)=B_{\rm in}(f)$ since the boost
changes the velocity and phase by $-v$ and $-v\cdot a$ but leaves the centered
perturbation unchanged. Thus
\[
 F_B(F)=B_1(u)+\mathcal P_B(u)+O(\eps^3).
\]
The scalar errors have derivatives $O(\eps^2)$ on $X_3$ by the preceding bounds
and continuity of the quadratic forms on $L^2_x$.

Finally $A_1(Q)=M$, $B_1(h_{\rm ph})=I/4$ and $A_1(h_{\rm ph})=B_1(Q)=0$.
The two graphs follow by the implicit function theorem. For $\cM$ write
\[
 a(h):=(\alpha_2(h),\tau(h)),\qquad L(s,t):=sQ+th_{\rm ph},\qquad u:=h+La(h).
\]
Set $C:=\diag(M,I/4)$ and $q:=(\mathcal Q,\mathcal P_B)$. Writing the equations
in the order $D,B$ with remainder $R$ gives
\[
 C a(h)+q(u)+R(u)=0,\qquad
 |R(u)|+\|u\|_{X_3}\|DR(u)\|_{X_3\to\R^2}\lesssim\|u\|_{X_3}^3 .
\]
Since $Da(0)=0$, we have $\|u\|_{X_3}\lesssim\eps$ and hence
$|a(h)|\lesssim\eps^2$. By polarization,
\[
 |q(u)-q(h)|\lesssim\eps\|u-h\|_{X_3}\lesssim\eps^3,\qquad
 \|Dq(u)-Dq(h)\|_{X_3\to\R^2}\lesssim\|u-h\|_{X_3}\lesssim\eps^2 .
\]
In particular $a(h)=-C^{-1}q(h)+O(\eps^3)$. Differentiating the
equation for $a$ and setting $E_u=Dq(u)+DR(u)$ gives
\[
 (C+E_u L)Da(h)=-E_u|_{V_2}.
\]
Since $\|E_u\|_{X_3\to\R^2}\lesssim\eps$, we may take $\eps$
so small that $\|C^{-1}E_u L\|_{\R^2\to\R^2}\le1/2$. Hence
$(C+E_uL)^{-1}=C^{-1}+O(\eps)$. Using the bound for $DR(u)$
and the polarization estimate above, we obtain
\[
 \|Da(h)+C^{-1}Dq(h)|_{V_2}\|_{V_2\to\R^2}\lesssim\eps^2.
\]
For $\mathcal H$ take $a:=\alpha_1$, $Ls:=sQ$, $C:=M$, $q:=\mathcal Q$
and restrict to $V_1$. This proves \eqref{curvform} and shows that
both graphing functions are twice Fr\'echet differentiable at zero.
\end{proof}

In either graph parametrization $f_i(h)$ of Proposition~\ref{curv},
\[
 m(f_i(h))-M=\|h\|_{L^2_x}^2+2M\alpha_i(h)+O(\eps^3)
   =\|\mathscr W P\vct h\|_{L^2_x}^2+O(\eps^3).
\]
Thus the second variation of mass in the direction $h$ is
$2\|\mathscr W P\vct h\|_{L^2_x}^2$. Its null space on $V_2$ consists of the phase,
scaling, translation and boost directions, by the description of the generalized kernel in
Section~\ref{linear}. On $V_1$ there is the additional quadratic phase direction. We have used only the existence of the second differential at $Q$.

The sign of $\mathcal Q$ in \eqref{curvform} measures displacement
from the tangent plane. To compare $\mathcal H$ with
$\{m=M\}$, take $h\in V_1$ and put
$a_M(h):=-1+\sqrt{1-\frac{\|h\|_{L^2_x}^2}{M}}$. Since
$(\Rea h,Q)=0$, we have $m(Q+h+a_M(h)Q)=M$ and
\[
 M(\alpha_1(h)-a_M(h))(2+\alpha_1(h)+a_M(h))
 =m(f_1(h))-M=\|r_+(f_*)\|_{L^2_x}^2\ge0 .
\]
Here $f_*$ is the reference datum of $f_1(h)$. Thus
$\alpha_1(h)\ge a_M(h)$ even though $\alpha_1$ changes sign.
\subsection{Varying the phase of the perturbation at fixed mass}
Multiplying the entire datum by a constant phase preserves the
dynamics. We keep $Q$ fixed and rotate only the perturbation.
For complex $p$,
\[
 \|Q+se^{i\theta}p\|_{L^2_x}^2
 =M+s^2\|p\|_{L^2_x}^2+
    2s\Rea\left(e^{i\theta}\int_{\R^2}p\overline Q\dd x\right).
\]
Thus for $s>0$ the mass is independent of $\theta$ precisely
when $\int_{\R^2}p\overline Q\dd x=0$. Even when the mass is constant, the
coupling through $Q^2$ in the linearized equation can make $\mathcal
Q(e^{i\theta}p)$ depend on $\theta$. We compute this dependence for a rapidly
oscillating radial perturbation.

\pagebreak[3]
\begin{proposition}\label{circle}
Fix $b_0\ge0$ and a nonzero real function $a\in C_c^\infty((1,2))$.
Let $p_n$ be the orthogonal projection of $a(|x|)\cos(n|x|)$
onto the orthogonal complement of the real span of
$Q,R,\Lambda Q,\rho$ in $L^2_x$.

Fix $n$ sufficiently large. For all sufficiently small $s>0$,
the circle
\begin{equation}\label{circledata}
 f_\theta:=\mathcal L_{b_0}(Q+s e^{i\theta}p_n),
               \qquad \theta\in[0,2\pi)
\end{equation}
intersects $\mathcal H$ transversely at exactly four points.
For every $\theta$ we have $m(f_\theta)=M+s^2\|p_n\|_{L^2_x}^2$.

The function $\theta\mapsto\delta(f_\theta)$ is positive on the
two arcs containing $0$ and $\pi$ and negative on the two arcs
containing $\pi/2$ and $3\pi/2$.
\end{proposition}

For $b_0>0$ we have $b(f_\theta)>0$ for small $s$, so the two
signs give the two regimes in Figure~\ref{fig:circle}. When $b_0=0$, on the arcs
where $\delta>0$ we must also determine the sign of $1+bT_\delta$,
see Theorem~\ref{forward}.

The second harmonic in $\theta$ determines the number of intersections.
We shall prove, uniformly with one derivative in $\theta$, that
\begin{equation}\label{circleq}
 \mathcal Q(e^{i\theta}p_n)=
 \frac{\cos(2\theta)}{2(1+n^2)}\int Q^2 p_n^2\dd x+O(n^{-3}).
\end{equation}
The coefficient of $\cos(2\theta)$ is comparable to $n^{-2}$.
Thus the angular derivative of the main term dominates the
error near each of its four zeros.

\begin{proof}
It suffices to work at $b_0=0$ by the definition of the
translated hypersurface. For $\psi\in\{Q,R,\Lambda Q,\rho\}$
and every integer $m\ge1$, integration by parts gives
\[
 \big|(a(|x|)\cos(n|x|),\psi)\big|
 \le \frac{2\pi}{n^m}\int_1^2
       |\p_r^m(ra(r)\psi(r))|\dd r .
\]
The Gram matrix of the test functions is fixed and invertible. Hence
$p_n-a(|x|)\cos(n|x|)$ is $O_m(n^{-m})$ in each fixed Schwartz seminorm.
We use the support condition only before projection. By radiality
and \eqref{perp}, the pair associated with $e^{i\theta}p_n$ lies in the continuous
spectral subspace for every $\theta$.

Set $\lambda:=1+n^2$, $A:=-\Delta+1-2Q^2$ and $I_2 f:=(0,f)^t$.
For $f_j:=(A-\lambda)^jp_n$ we have
$\|f_j\|_{L^2_x}\lesssim n^j$ for $0\le j\le3$ and
$\|(A-\lambda)Q^2p_n\|_{L^2_x}\lesssim n$. Indeed, for every smooth
amplitude $u$ supported in the annulus,
\[
 (A-\lambda)(e^{\pm inr}u)
 =e^{\pm inr}\left[-u''-r^{-1}u'-2Q^2u
             \mp in(2u'+r^{-1}u)\right].
\]
Each application increases the degree in $n$ by at most one.
The projection corrections decay faster than any power of $n$.

Recall that $P=P_{+,1}$ and put $P_-:=P_{-,1}$. On $\Ran P_-$
the spectrum of $H$ lies in $(-\infty,-1]$ and $H$ is self-adjoint
in an equivalent inner product. Thus
$\|(H-\lambda)^{-1}P_-\|_{L^2_x\to L^2_x}\lesssim n^{-2}$, where
the inverse is taken on $\Ran P_-$. Since
$(H-\lambda)I_1 f_j=I_1 f_{j+1}+I_2Q^2 f_j$, we have
\[
 \|P_- I_1 f_j\|_{L^2_x}
 \lesssim n^{-2}\big(\|P_- I_1 f_{j+1}\|_{L^2_x}+n^j\big).
\]
Taking $j=2$ and then $j=1$ gives
$\|P_- I_1 f_2\|_{L^2_x}\lesssim n$ and
$\|P_- I_1 f_1\|_{L^2_x}\lesssim n^{-1}$.

To compute the leading term, we cancel $I_2Q^2p_n$ in
$(H-\lambda)I_1p_n$ by adding a second component. Indeed,
\[
 (H-\lambda)\left(I_1p_n+\frac{I_2 Q^2 p_n}{2\lambda}\right)
 =I_1 f_1-\frac{I_1 Q^4p_n+I_2(A-\lambda)Q^2p_n}{2\lambda}.
\]
After projection by $P_-$ the right side is $O(n^{-1})$ in $L^2_x$.
Applying the resolvent therefore gives
\[
 \left\|P_-\left(I_1p_n+\frac{I_2Q^2p_n}{2\lambda}\right)\right\|_{L^2_x}
 \lesssim n^{-3}.
\]
The same resolvent bound applied to
$(H-\lambda)I_1Q^2p_n=I_1(A-\lambda)Q^2p_n+I_2Q^4p_n$
gives $\|P_- I_1 Q^2p_n\|_{L^2_x}\lesssim n^{-1}$.
By the symmetry $\cJ$ this also bounds $\|P I_2 Q^2p_n\|_{L^2_x}$.
The projection $P_{0,1}I_2Q^2p_n$ is $O_m(n^{-m})$ in $L^2_x$
by integration by parts against the generalized null vectors.
Using $P_-=1-P-P_{0,1}$ in the second term, we conclude that
\[
 P_- I_1 p_n=-(2\lambda)^{-1}I_2 Q^2 p_n+O_{L^2_x}(n^{-3}).
\]
Since $K_1 I_1=-\sigma(2P_-+P_{0,1})I_1$ and $P_{0,1}I_1p_n=0$ by
\eqref{perp}, we obtain
\[
 K_1 I_1 p_n=-\lambda^{-1}I_2 Q^2 p_n+O_{L^2_x}(n^{-3}).
\]
For $z:=e^{i\theta}$ and $h:=zp_n$, we have $\vct h=z I_1p_n+\bar z\cJ I_1p_n$.
Using $K_1\cJ=\cJ K_1$ and pairing with $\vct h$ gives
\[
 -\frac{1}{4}\pair{K_1\vct h}{\vct h}
 =\frac{z^2+\bar z^2}{4\lambda}\int Q^2p_n^2\dd x+O(n^{-3}),
\]
which equals $\mathcal Q(h)$ and proves \eqref{circleq}. The angular derivative bound
follows from the same identity since the two scalar factors are $e^{\pm i\theta}$.

Since $2\cos^2(nr)=1+\cos(2nr)$, integration by parts on the
annulus gives, for every $m\ge1$,
\[
 \int Q^2 p_n^2\dd x=\frac{1}{2}\int Q^2a^2\dd x+O_m(n^{-m}),
 \qquad \int Q^2a^2\dd x>0 .
\]
Put
\[
 \nu_n:=\frac{1}{2(1+n^2)}\int Q^2p_n^2\dd x\sim n^{-2}.
\]
By the definition of the translated chart,
$\delta(f_\theta)=\delta(\mathcal L_{-b_0}f_\theta)=\delta(Q+se^{i\theta}p_n)$.
Since $A_1(e^{i\theta}p_n)=0$, the scalar expansion in the
proof of Proposition~\ref{curv} gives
\[
 s^{-2}\delta(Q+se^{i\theta}p_n)
          =\mathcal Q(e^{i\theta}p_n)+O_{C^1_\theta,n}(s).
\]
Indeed, the differential of the cubic remainder is $O_n(s^2)$
and $\|\p_\theta(se^{i\theta}p_n)\|_{X_3}=s\|p_n\|_{X_3}$.
Dividing by $\nu_n$ and using \eqref{circleq}, we obtain
\begin{equation}\label{angle-error}
 \left\|\frac{\delta(f_\theta)}{s^2\nu_n}-\cos(2\theta)\right\|_{C^1_\theta}
        \le \frac{C}{n}+C_n s .
\end{equation}
Fix $n$ sufficiently large and then take $s$ sufficiently small
so that this error is less than $\frac{1}{4}$. On each interval
\[
 |\theta-\frac{\pi}{4}-\frac{j\pi}{2}|\le\frac{\pi}{12},\qquad j=0,1,2,3,
\]
the endpoint values of $\cos(2\theta)$ are $\pm1/2$ with opposite
signs and $\sqrt3\le 2|\sin(2\theta)|\le2$. Hence $\delta(f_\theta)$
changes sign and
\[
 \sqrt3-\tfrac14\le
 \frac{|\p_\theta\delta(f_\theta)|}{s^2\nu_n}\le2+\tfrac14 .
\]
There is exactly one zero $\theta_j$ in each interval and the crossing
is transverse. By \eqref{angle-error} and the mean value theorem,
\[
 \left|\theta_j-\frac{\pi}{4}-\frac{j\pi}{2}\right|
 \le\frac{1}{\sqrt3}\left(\frac{C}{n}+C_ns\right).
\]
Outside these intervals $|\cos(2\theta)|\ge1/2$, so there are no
other zeros and $\sgn\delta(f_{j\pi/2})=(-1)^j$. The mass formula
follows from $(p_n,Q)=0$.
\end{proof}

In fact, let $a$ vary on the unit sphere of a fixed finite-dimensional
real space of smooth radial functions supported in the annulus.
All the preceding estimates are uniform there and $\int Q^2a^2$
has a positive minimum. Writing $p_n(a)$ for the corresponding
projection, we obtain for sufficiently large $n$
\[
 \mathcal Q(p_n(a))\gtrsim n^{-2},\qquad
 -\mathcal Q(i p_n(a))\gtrsim n^{-2} .
\]
In particular $a\mapsto p_n(a)$ is injective on this space and each
sign occurs on subspaces of arbitrarily large dimension.

\noindent\parahead{Lifespan and scattering size along transverse curves.}
Both the reference datum and the quadratic phase parameter may vary
along the circle in Proposition~\ref{circle}. We derive the asymptotics of
Section~\ref{intro:lifespan} at a transverse intersection with $\mathcal H$.
Write $N_Q:=\|Q\|_{L^4_x}^4$ and let $T(f)$ be the forward lifespan
of the solution $u$ with datum $f$. When $u$ scatters forward we set
\[
 S(f):=\int_0^\infty\|u(t)\|_{L^4_x}^4\dd t .
\]

\pagebreak[3]
\begin{samepage}
\begin{corollary}\label{circleclass}
Fix $b_0>0$. Let $g\in C^1((-\alpha_0,\alpha_0),X_3)$ take values in the
neighborhood of $\mathcal L_{b_0}Q$ in Theorem~\ref{forward} and
suppose that
\[
 \delta(g(0))=0,\qquad \kappa:=(\delta\circ g)'(0)>0.
\]
Let $u_0$ be the solution with datum $g(0)$. Put $b_c:=b(g(0))$ and
$T_0:=1/b_c$. Denote by $\ell_c,c_c$ the coefficients of
Theorem~\ref{quantitative-transverse} at the reference datum
of $g(0)$.

For all sufficiently small $\alpha>0$, the solution with datum $g(\alpha)$
blows up in the log-log regime and the one with datum $g(-\alpha)$
scatters. Moreover,
\begin{align*}
 \lim_{\alpha\downarrow0}\frac{T_0-T(g(\alpha))}{\sqrt\alpha}
   &=\frac{c_c\sqrt\kappa}{b_c^2\ell_c^2},\\*
 \lim_{\alpha\downarrow0}\sqrt\alpha\, S(g(-\alpha))
   &=\frac{\pi N_Q}{c_c\sqrt\kappa}.
\end{align*}
The product of the two limits depends only on the datum $g(0)$ at the crossing. In fact,
\[
 \lim_{\alpha\downarrow0}
 \big(T_0-T(g(\alpha))\big)S(g(-\alpha))
 =\frac{\pi N_Q}{b_c^2\ell_c^2}
 =2\pi\left(\lim_{t\uparrow T_0}(T_0-t)\|\nabla u_0(t)\|_{L^2_x}\right)^2.
\]
\end{corollary}
\end{samepage}
\begin{proof}
By transversality,
\[
 \delta(g(\pm\alpha))=\pm\kappa\alpha+o(\alpha),\qquad
 h_\pm:=\sqrt{|\delta(g(\pm\alpha))|}
       =\sqrt{\kappa\alpha}+o(\sqrt\alpha).
\]
The signs of $\delta$ give the two alternatives by
Theorem~\ref{forward}. Since $b$ is $C^1$ and $b_c>0$, we have
$b_\pm:=b(g(\pm\alpha))=b_c+O(\alpha)$ and
$b_\pm^{-1}=b_c^{-1}+O(\alpha)$.

The two reference data converge in $X_3$ to the reference datum
of $g(0)$ by the coordinate construction in
Section~\ref{graphs} and the chain rule in Section~\ref{third}.
Hence their coefficients converge to $\ell_c,c_c$ by
Theorem~\ref{quantitative-transverse}. We may omit the boosts since
$|(\mathcal V_v u)(t,x)|=|u(t,x-2vt)|$ and the time variable
is unchanged. By Theorem~\ref{forward} and \eqref{quant-t},
\[
 \frac{b_+^{-1}-T(g(\alpha))}{h_+}
 =\frac{1}{b_+(h_++b_+ h_+T_{h_+^2})}
 \longrightarrow \frac{c_c}{b_c^2\ell_c^2}.
\]
On the scattering side $\frac{b_-}{h_-}\to+\infty$.
Since $\ell_*$ and $c_*$ stay bounded above and away from zero,
the arctangent in \eqref{quant-four} is
$\frac{\pi}{2}+O(h_-)$. Consequently
\[
 h_-S(g(-\alpha))=\frac{\pi N_Q}{c_*}
   +O\left(\frac{1}{\log(\frac{1}{h_-})}\right)
 \longrightarrow\frac{\pi N_Q}{c_c}.
\]
Here $c_*$ is evaluated at the reference datum of $g(-\alpha)$.
Substituting $h_\pm=\sqrt{\kappa\alpha}+o(\sqrt\alpha)$ gives
the two limits since $b_c^{-1}-b_+^{-1}=O(\alpha)$.
In the product both $c_c$ and $\sqrt\kappa$ cancel.

At the crossing $g(0)=\mathcal G_{v_c}\mathcal L_{b_c}f_*$,
where $f_*\in\cM$ is the reference datum. Let $w$ be the solution with datum $\mathcal L_{b_c}f_*$. Since $u_0=\mathcal V_{v_c}w$, we have
\[
 \left|\|\nabla u_0(t)\|_{L^2_x}-\|\nabla w(t)\|_{L^2_x}\right|
 =\left|\|(\nabla+iv_c)w(t)\|_{L^2_x}-\|\nabla w(t)\|_{L^2_x}\right|
 \le |v_c|\|f_*\|_{L^2_x}.
\]
It follows from Theorem~\ref{main} and
$\ell_c=\omega_\infty(f_*)^{-\frac{1}{2}}$ that
\[
 \lim_{t\uparrow T_0}(T_0-t)\|\nabla u_0(t)\|_{L^2_x}
 =\frac{\|\nabla Q\|_{L^2_x}}{b_c\ell_c}.
\]
Substituting $N_Q=2\|\nabla Q\|_{L^2_x}^2$ from
\eqref{ground-identities} gives the stated product.
\end{proof}

For the curve in Corollary~\ref{masscurve} we have
$\delta(f(\alpha))=\alpha$ and $b(f(\alpha))=b^\circ$, so
$\kappa=1$ and $b_c=b^\circ$. For the circle \eqref{circledata}, fix
$n$ large and then take $s>0$ small.
In the chart at $\mathcal L_{b_0}Q$ with $b_0>0$,
\[
 \delta(f_\theta)=\delta(Q+se^{i\theta}p_n),
 \qquad b(f_\theta)=b_0+O_n(s)\ge\frac{b_0}{2}.
\]
By Theorem~\ref{forward} and Proposition~\ref{circle}, the arcs through
$1$ and $-1$ in Figure~\ref{fig:circle} give log-log blow-up, the arcs
through $i$ and $-i$ give scattering and the four intersections give
blow-up at the conformal rate.

At each crossing $\theta_j$ orient the circle towards $\delta>0$
and take $\alpha$ to be the signed angular displacement from $\theta_j$.
By the derivative bound following \eqref{angle-error},
$\kappa=|\p_\theta\delta(f_\theta)|_{\theta=\theta_j}\sim s^2\nu_n
\sim s^2n^{-2}$. Thus Corollary~\ref{circleclass} applies at all
four crossings.

\subsection{Curves tangent to \texorpdfstring{$\mathcal H$}{H} at \texorpdfstring{$Q$}{Q}}\label{sec:tangent-curves}
Since $\mathrm{d}\delta(Q)[h]=(\Rea h,Q)=\tfrac12\mathrm{d}m(Q)[h]$,
a curve through $Q$ is tangent to $\mathcal H$ precisely when the
first variation of its mass vanishes.
Consider data $f_s\to Q$ in $X_3$ with $\delta(f_s)=s^2d_2+o(s^2)$
and $b(f_s)=sb_1+o(s)$. Put $c_Q:=\sqrt{8/I}$ and $\rho:=st$.
As the reference datum tends to $Q$, $\ell_*\to1$ and $d_*\to1$
by Theorem~\ref{quantitative-transverse}. Substituting $t=\rho/s$
in the comparison polynomial \eqref{comparison-scale} and letting
$s\downarrow0$, we obtain
\[
 P_2(\rho):=(1-b_1\rho)^2-c_Q^2d_2\rho^2.
\]
For $d_2>0$ we have
\[
 P_2(\rho)=\big(1-(b_1+c_Q\sqrt{d_2})\rho\big)
           \big(1-(b_1-c_Q\sqrt{d_2})\rho\big).
\]
If $b_1>-c_Q\sqrt{d_2}$, the first positive zero
$(b_1+c_Q\sqrt{d_2})^{-1}$ is simple and gives the limit of
$sT(f_s)$. If $b_1=-c_Q\sqrt{d_2}$, then $P_2(\rho)=1+2c_Q\sqrt{d_2}\rho$,
so the integral of $1/P_2$ diverges logarithmically at infinity.
For $d_2=0$, $P_2$ has a double positive zero if $b_1>0$ and
$P_2\equiv1$ if $b_1=0$. In these three borderline cases the
second-order expansion alone does not determine whether the
solution scatters.

If $d_2<0$, or if $d_2\ge0$ and $b_1<-c_Q\sqrt{d_2}$, then
$P_2$ is positive on $[0,\infty)$ and grows quadratically at
infinity. The substitution $y=b_1-1/\rho$ gives
\[
 \int_0^\infty\frac{\dd\rho}{P_2(\rho)}
 =\int_{-\infty}^{b_1}\frac{\dd y}{y^2-c_Q^2d_2}.
\]
This integral determines the limit of $sS(f_s)$ in the scattering regime.

\pagebreak[3]
\begin{samepage}
\begin{corollary}\label{tangenttest}
Let $u_s$ solve \eqref{nls} with initial datum
\[
 f_s=Q+sh+s^2w+o_{X_3}(s^2)\qquad(s\downarrow0),
\]
where $h,w\in X_3$ and $A_1(h)=0$. Set
\[
 d_2:=A_1(w)+\mathcal Q(h),\qquad
 b_1:=\frac{4B_1(h)}{I}.
\]
Then
\[
 2d_2=\lim_{s\downarrow0}\frac{m(f_s)-M}{s^2}
            -\|\mathscr W P\vct h\|_{L^2_x}^2 .
\]
In particular, if $m(f_s)=M$ and $P\vct h\ne0$, then $d_2<0$.

\begin{enumerate}
\item If $d_2>0$ and $b_1>-c_Q\sqrt{d_2}$, then $u_s$ blows up
in the log-log regime for all sufficiently small $s>0$ and
\[
 \lim_{s\downarrow0}sT(f_s)=\frac{1}{b_1+c_Q\sqrt{d_2}} .
\]

\item If $d_2<0$, or if $d_2\ge0$ and $b_1<-c_Q\sqrt{d_2}$, then
$u_s$ scatters for all small $s>0$ and
\[
 \lim_{s\downarrow0}sS(f_s)
      =N_Q\int_{-\infty}^{b_1}\frac{\dd y}{y^2-c_Q^2d_2}.
\]

\item Suppose $d_2>0$ and $b_1=-c_Q\sqrt{d_2}$, or $d_2=0$ and
$b_1\ge0$. If $s_n\downarrow0$ and each $u_{s_n}$ scatters, then
$s_n S(f_{s_n})\to\infty$.
\end{enumerate}
\end{corollary}
\end{samepage}

\begin{proof}
Since $A_1(h)=0$, expansion of the mass gives
\[
 m(f_s)-M=s^2\big(2A_1(w)+\|h\|_{L^2_x}^2\big)+o(s^2).
\]
The identity for $2d_2$ follows from the definition of
$\mathcal Q$ and
$\pair{\sigma P\vct h}{P\vct h}=\|\mathscr W P\vct h\|_{L^2_x}^2$
in Theorem~\ref{masslip}. The strict inequality follows from
the injectivity of $\mathscr W$.

By the scalar expansion in the proof of Proposition~\ref{curv}
and the differential of $b$ at $Q$,
\[
 \delta_s:=\delta(f_s)=s^2d_2+o(s^2),\qquad
 b_s:=b(f_s)=s b_1+o(s).
\]
Let $h_s:=\sqrt{|\delta_s|}$. The reference data converge to
$Q$ in $X_3$. Thus $\ell_*\to1$ and $c_*\to c_Q$ by
Theorem~\ref{quantitative-transverse}, and all these data
belong to a single ball on which its estimates are uniform.

Suppose first that $d_2<0$. Then $\delta_s<0$ for small $s$,
so Theorem~\ref{forward} gives scattering. Since
$\frac{h_s}{s}\to\sqrt{-d_2}$, the error in \eqref{quant-four}
after multiplication by $\frac{s}{h_s}$ is
$O(\frac{s}{h_s\log(\frac{1}{h_s})})=o(1)$. The boost preserves
the spatial $L^4_x$ norm. We obtain
\begin{align*}
 \lim_{s\downarrow0}sS(f_s)
 &=\frac{N_Q}{c_Q\sqrt{-d_2}}\left(
     \frac{\pi}{2}+\arctan\frac{b_1}{c_Q\sqrt{-d_2}}\right)
 =N_Q\int_{-\infty}^{b_1}\frac{\dd y}{y^2-c_Q^2d_2}.
\end{align*}

For $d_2\ge0$ write $f_s=\mathcal L_{b_s}\mathcal G_v f_{\delta_s}$
as in Section~\ref{generalentry} and let $U_s$ be the solution with datum $f_{\delta_s}$. Thus $u_s=\mathcal V_v\mathcal C_{b_s}U_s$.
For $1-b_st>0$ the change of variables gives
\[
 \tau=\frac{t}{1-b_st},\qquad t=\frac{\tau}{1+b_s\tau},\qquad
 \|u_s(t)\|_{L^4_x}^4\dd t=\|U_s(\tau)\|_{L^4_x}^4\dd\tau ,
\]
since $\frac{\dd\tau}{\dd t}=(1-b_st)^{-2}$. The rescaled
times $\rho=st$ and $r=s\tau$ satisfy
\[
 r=\frac{\rho}{1-\frac{b_s}{s}\rho},\qquad
 -\frac{1}{r}=\frac{b_s}{s}-\frac{1}{\rho}.
\]
In particular, if $b_s<0$ and the solution scatters, then
\[
 S(f_s)=\int_0^{-\frac{1}{b_s}}\|U_s(\tau)\|_{L^4_x}^4\dd\tau .
\]
When $\delta_s>0$, scattering requires
$b_s<-T_{\delta_s}^{-1}$ by Theorem~\ref{forward}, hence
$-\frac{1}{b_s}<T_{\delta_s}$. Along the values of $s$ with
$\delta_s>0$, \eqref{quant-t} gives
\[
 \frac{T_{\delta_s}^{-1}+b_s}{s}
 =\frac{h_s}{s}\left(\frac{\ell_*^2}{c_*}
      +O\left(\frac{1}{\log(\frac{1}{h_s})}\right)\right)^{-1}
       +\frac{b_s}{s}\longrightarrow c_Q\sqrt{d_2}+b_1 .
\]
Hence for $\delta_s>0$ and $s$ small we have blow-up if
$b_1>-c_Q\sqrt{d_2}$ and scattering if $b_1<-c_Q\sqrt{d_2}$.

\parahead{Positive second-order displacement.}
Let $d_2>0$ and put $a:=c_Q\sqrt{d_2}$. Then $\delta_s>0$
for small $s$. If $b_1>-a$, Theorem~\ref{forward} gives log-log
blow-up and $sT(f_s)=\frac{s}{T_{\delta_s}^{-1}+b_s}\to
\frac{1}{b_1+a}$.

If $b_1<-a$, the preceding limit and Theorem~\ref{forward}
give scattering for all sufficiently small $s$. In the case
$b_1=-a$ we restrict to a scattering sequence. In both cases
set $\tau_s:=\min\{t_e,-\frac{1}{b_s}\}$.
Since $h_s(T_{\delta_s}-t_e)=O(h_s^2)$ by
Proposition~\ref{exitcrit}, \eqref{quant-t} gives
\[
 h_s t_e\longrightarrow\frac{1}{c_Q},\qquad
 h_s\tau_s\longrightarrow
 \min\left\{\frac{1}{c_Q},\frac{\sqrt{d_2}}{-b_1}\right\}
 =\frac{\sqrt{d_2}}{-b_1}.
\]
Applying Lemma~\ref{before-exit} at $\tau_s$, we find
\[
 \tanh\left(\frac{c_* h_s}{N_Q}
       \int_0^{\tau_s}\|U_s(\tau)\|_{L^4_x}^4\dd\tau\right)
 =\frac{c_*h_s\tau_s}{\ell_*^2}+o(1)
 \longrightarrow\frac{a}{-b_1}.
\]
For $b_1=-a$ the limit is one, so the argument of $\tanh$ tends
to infinity. The integral is bounded above by $S(f_s)<\infty$ for
each $s$ in the scattering sequence. Since $h_s/s\to\sqrt{d_2}>0$,
we obtain $sS(f_s)\to\infty$ along this sequence. For $b_1<-a$ we have
$\tau_s=-\frac{1}{b_s}<t_e$ for small $s$, so the integral equals
$S(f_s)$. Inverting the hyperbolic tangent and setting
$y=-\frac{1}{r}$ gives
\[
 \lim_{s\downarrow0}\frac{sS(f_s)}{N_Q}
 =\frac{1}{a}\operatorname{arctanh}\frac{a}{-b_1}
 =\int_0^{-\frac{1}{b_1}}\frac{\dd r}{1-a^2r^2}
 =\int_{-\infty}^{b_1}\frac{\dd y}{y^2-a^2}.
\]
This proves the scattering asymptotic for $d_2>0$.

\parahead{The case $d_2=0$.}
If $d_2=0$, then $h_s=o(s)$. For instance, if $\delta_s=-s^4$,
multiplication by $\frac{s}{h_s}$ turns the error bound in
\eqref{quant-four} into $O((s\log(\frac{1}{s}))^{-1})$.
We show directly that for each fixed $R>0$,
\begin{equation}\label{short-limit}
 \sup_{0\le r\le R}\left|\|U_s(\frac{r}{s})\|_{L^4_x}^4-N_Q\right|
 \longrightarrow0 .
\end{equation}
For $h_s>0$ put $k_s:=Kh_s$ if $\delta_s<0$ and $k_s:=0$
otherwise, with $K$ as in Lemma~\ref{tr:early}. Write
$v_s:=\mathcal C_{k_s}U_s$. Then
\[
 \|U_s(\tau)\|_{L^4_x}^4
 =(1+k_s\tau)^{-2}\|v_s(t)\|_{L^4_x}^4,\qquad
 t=\frac{\tau}{1+k_s\tau}\le\tau\le\frac{R}{s}.
\]
Here $\sup k_s\tau=o(1)$ and $\frac{R}{s}\le\frac{r_1}{h_s}$
for small $s$. Since $\|Q_\omega\|_{L^4_x}^4=\omega N_Q$,
\eqref{mcharge}, \eqref{recon} and $H^1_x\hookrightarrow L^4_x$
give, by \eqref{tr:earlybasic} and Section~\ref{third-early},
\begin{align*}
 \big|\|v_s(t)\|_{L^4_x}^4-N_Q\big|
 &\lesssim |\omega-1|+\|Y\|_{H^2_x}+|B|+|D|\\
 &\lesssim_K r_1+\eps+o_{h_s}(1).
\end{align*}
For fixed small $r_1$ and then $\eps$, the reference data lie
in the $\eps$-ball for all sufficiently small $s$. Taking the
upper limit as $s\downarrow0$, then letting $\eps$ and finally
$r_1$ tend to zero proves the claim. When $h_s=0$, $U_s$ is the
reference solution. Denote its radiation in \eqref{res} by
$r_{\rm rad}$. By Corollary~\ref{asymptotic} and mass
conservation, uniformly in time,
\[
 |\omega-1|+\|r_{\rm rad}\|_{L^\infty_x}=o(1),\qquad
 \|r_{\rm rad}\|_{L^4_x}^4
 \le\|r_{\rm rad}\|_{L^2_x}^2\|r_{\rm rad}\|_{L^\infty_x}^2=o(1).
\]

If $b_1<0$, then $b_s<0$ for small $s$. For $\delta_s>0$
we have $T_{\delta_s}^{-1}+b_s=s(b_1+o(1))<0$. Thus
Theorem~\ref{forward} gives scattering in all three cases, by this
inequality for $\delta_s>0$, by $b_s<0$ for $\delta_s=0$ and
independently of $b_s$ for $\delta_s<0$.
Taking $R>-\frac{1}{b_1}$ in \eqref{short-limit} gives
\[
 sS(f_s)=\int_0^{-\frac{s}{b_s}}\|U_s(\frac{r}{s})\|_{L^4_x}^4\dd r
 \longrightarrow\frac{N_Q}{-b_1}
 =N_Q\int_{-\infty}^{b_1}\frac{\dd y}{y^2}.
\]
If $b_1\ge0$, fix $R>0$. Then $1+b_s\frac{R}{s}>0$ for
small $s$. Hence the change of time covers $0\le r\le R$.
Along any scattering sequence, \eqref{short-limit} gives
\[
 sS(f_s)\ge\int_0^R\|U_s(\frac{r}{s})\|_{L^4_x}^4\dd r
          =RN_Q+o(1).
\]
Letting $R\to\infty$ proves the divergence.
\end{proof}

\noindent\parahead{Fixing the mass and the quadratic phase parameter when $d_2=0$.}
Fix $\nu\ge0$. Take $b_s:=\nu s$ if $\nu>0$ and $b_s:=s^3$
if $\nu=0$. For each fixed $s$ we adjust the phase along the circle in
Proposition~\ref{circle} to keep $b(f)$ fixed. For $n$ sufficiently
large and $0<\eps_s=o(s^2)$ set
\[
 g_{s,\theta}:=Q+\eps_s e^{i\theta}p_n,\qquad
 f_{s,\theta}:=\mathcal L_{b_s-b(g_{s,\theta})}g_{s,\theta}.
\]
Since $\mathcal L_{-(b(g)+\lambda)}\mathcal L_\lambda g
=\mathcal L_{-b(g)}g$, uniqueness in the definition of $b$,
\eqref{hyper} and $(p_n,Q)=0$ give
\[
 b(f_{s,\theta})=b_s,\quad
 \delta(f_{s,\theta})=\delta(g_{s,\theta}),\quad
 m(f_{s,\theta})=M+\eps_s^2\|p_n\|_{L^2_x}^2 .
\]
Put $h_s:=\eps_s\sqrt{\nu_n/2}$. Applying \eqref{angle-error}
with $b_0=0$ and $\eps_s$ in place of $s$, we obtain for $n$ large
and then $s$ small
\[
 \sup_\theta\left|
 \frac{\delta(g_{s,\theta})}{2h_s^2}-\cos(2\theta)\right|
 \le\frac{C}{n}+C_n\eps_s<\frac{1}{4}.
\]
Thus $\delta(g_{s,0})>\frac{3}{2}h_s^2$ and
$\delta(g_{s,\frac{\pi}{2}})<-\frac{3}{2}h_s^2$.
By continuity the arc with this choice of quadratic phase contains three points
$f_s^-,f_s^0,f_s^+$ with $\delta=-h_s^2,0,h_s^2$, respectively.
Since $b_s>0$, Theorem~\ref{forward} gives scattering, blow-up
at the conformal rate at time $b_s^{-1}$ and log-log blow-up,
respectively.

The product rule on $X_3$ and the exponential decay of $Q$
and its derivatives give, for $|\lambda|\le1$ and $j\ge0$,
\[
 \|\p_\lambda^j\mathcal L_\lambda Q\|_{X_3}
 =4^{-j}\|\mathcal L_\lambda(|x|^{2j}Q)\|_{X_3}
 \lesssim_j\||x|^{2j}Q\|_{X_3}<\infty .
\]
Since $b(Q)=0$ and $b$ is $C^1$, uniformly in $\theta$ we have
\[
 \|f_{s,\theta}-\mathcal L_{b_s}Q\|_{X_3}
 \lesssim_n\eps_s+|b(g_{s,\theta})|\lesssim_n\eps_s .
\]
Taylor's formula therefore gives, for every integer $k\ge0$,
\[
 f_{s,\theta}
 =\sum_{j=0}^k\frac{1}{j!}
       \left(-\frac{ib_s|x|^2}{4}\right)^j Q
       +O_{X_3,k,n,\nu}(\eps_s+s^{k+1}).
\]
For $k=2$ the error is $o(s^2)$, and $b_1=\nu$, $d_2=0$
since $h_s^2=o(s^2)$. Taking $\nu=1$ and
$\eps_s=e^{-\frac{1}{s^2}}$ gives the three families of
Section~\ref{intro:sides}. The estimates are uniform in the angles, which may depend
arbitrarily on the parameter.

\noindent\parahead{The product as $b_s\to0$.}
Corollary~\ref{circleclass} concerns a transverse crossing at a fixed
$b_c>0$. Here $f_s^-,f_s^0,f_s^+$ all approach $Q$, and
$b_s$ tends to zero with $h_s$. Put $z_s:=b_s/(c_Qh_s)$ and let
$T_{h_s^2}$ be the lifespan of the solution with datum $\mathcal L_{-b_s}f_s^+$.
The reference data for $f_s^\pm$ both tend to $Q$ in $X_3$.
Thus $\ell_*\to1$, $c_*\to c_Q$ and $c_Qh_sT_{h_s^2}\to1$
by Theorem~\ref{quantitative-transverse}.
By Theorem~\ref{forward} and \eqref{quant-four},
\begin{align*}
 \frac{b_s^2(T(f_s^0)-T(f_s^+))}{c_Q h_s}
 &=\frac{z_s}{1+z_s c_Q h_s T_{h_s^2}}
   =\frac{z_s}{1+z_s}(1+o(1)),\\*
 \frac{c_Q h_s S(f_s^-)}{N_Q}
 &=\frac{c_Q}{c_*}\left(\frac{\pi}{2}
   +\arctan\left(\frac{c_Q\ell_*^2}{c_*}z_s\right)\right)
   +o(1)=\frac{\pi}{2}+\arctan z_s+o(1).
\end{align*}
In the second line $\ell_*,c_*$ refer to $f_s^-$. The errors are
uniform in $z_s\ge0$ since $z_s/(1+z_s)\le1$ and, for $\lambda\in\R$,
$|\p_\lambda\arctan(e^\lambda z_s)|
=e^\lambda z_s/(1+e^{2\lambda}z_s^2)\le1/2$.
Multiplying and using $\frac{\pi}{2}+\arctan z_s\ge\frac{\pi}{2}$ gives
\[
 \frac{b_s^2(T(f_s^0)-T(f_s^+))S(f_s^-)}{N_Q}
 =\frac{z_s}{1+z_s}\left(\frac{\pi}{2}+\arctan z_s\right)(1+o(1)).
\]
For $\eps_s=e^{-\frac{1}{s^2}}$ we have $z_s\to\infty$, so
the normalized product on the left tends to $\pi$. For $\nu=0$ and $\eps_s=s^3$ the
ratio $z_s=\frac{1}{c_Q}\sqrt{\frac{2}{\nu_n}}$ is constant,
and the limit is strictly smaller than $\pi$.

\noindent\parahead{Cancellation when $d_2>0$.}
At $b_1=-c_Q\sqrt{d_2}$ we fix the quadratic phase and vary
$D(0)$ so that the change in the reciprocal lifespan dominates
the error in \eqref{quant-t}.
Let $F_\delta$ be obtained from $Q$ by changing only $D(0)$
to $\delta$. Since $Y_0=B_0=0$, \eqref{recon} and
\eqref{mcharge} at unit scale give
\[
 F_\delta=Q+A\Phi_A,\qquad
 A+\frac{1}{2}\|\Phi_A\|_{L^2_x}^2 A^2=\delta,\qquad
 A=\delta+O(\delta^2).
\]
By uniqueness of the initial coordinates,
\[
 b(\mathcal L_b F_\delta)=b,\qquad
 \delta(\mathcal L_b F_\delta)=\delta,\qquad
 \|\mathcal L_b F_\delta\|_{L^2_x}^2=M+2\delta.
\]

Fix $a>0$, $\nu=-c_Q\sqrt a$ and $0<s<e^{-1}$. Set
\[
 L:=\log(\frac{1}{s}),\qquad b_s:=\nu s,\qquad
 \delta_\pm:=as^2(1\pm L^{-\frac{1}{2}}),\qquad
 F_s^\pm:=\mathcal L_{b_s} F_{\delta_\pm}.
\]
The masses differ by $\frac{4as^2}{\sqrt L}=o(s^2)$.
The preceding Taylor bound on $Q$, $A=\delta_\pm+O(\delta_\pm^2)$
and $\mathcal L_{b_s}\Phi_A\to\Phi_A$ in $X_3$ give
\[
 F_s^\pm=Q-\frac{i\nu s}{4}|x|^2 Q+
 s^2\left(a\Phi_A-\frac{\nu^2}{32}|x|^4Q\right)+o_{X_3}(s^2).
\]
Thus $\frac{b(F_s^\pm)}{s}=\nu$ and
$\frac{\delta(F_s^\pm)}{s^2}\to a$, so $b_1+c_Q\sqrt{d_2}=0$.

For $f_*=Q$ we have $\ell_*=1$ and $c_*=c_Q$ since
$Z(t;Q)=0$ and $\dot D(t)=1$. As
$\log(\frac{1}{\sqrt{\delta_\pm}})=L+O_a(1)$,
Theorem~\ref{quantitative-transverse} gives
\begin{align*}
 T_{\delta_\pm}^{-1}+b_s
 &=c_Q\sqrt{\delta_\pm}-c_Q\sqrt a\,s
                         +O_a\left(\frac{s}{L}\right)\\
 &=\pm\frac{c_Q\sqrt a\,s}{2\sqrt L}
                         +O_a\left(\frac{s}{L}\right).
\end{align*}
Since $\frac{s}{L}=o(\frac{s}{\sqrt L})$, we have
$T_{\delta_-}^{-1}+b_s<0<T_{\delta_+}^{-1}+b_s$ for small $s$.
By Theorem~\ref{forward} the solution with datum $F_s^-$ scatters
and the solution with datum $F_s^+$ blows up in the log-log regime at time
\[
 \frac{1}{T_{\delta_+}^{-1}+b_s}
 =\frac{2\sqrt L}{c_Q\sqrt a\,s}
       \left(1+O_a(L^{-\frac{1}{2}})\right).
\]

For the scattering family set $h_s:=\sqrt{\delta_-}$.
The estimate for $T_{\delta_-}^{-1}$ gives the following value of the parameter
in Corollary~\ref{near-curve},
\[
 \Delta_{b_s}=1-\frac{T_{\delta_-}^{-1}}{-b_s}
 =\frac{1}{2\sqrt L}+O_a(L^{-1})
 =\frac{1}{2\sqrt L}\big(1+O_a(L^{-\frac{1}{2}})\big).
\]
Since $\frac{h_s^2}{\Delta_{b_s}}\lesssim_a s^2\sqrt L=o(L^{-1})$,
Corollary~\ref{near-curve} gives
\[
 \frac{2c_e h_s S(F_s^-)}{N_Q}
 =\log\frac{2-\Delta_{b_s}}{\Delta_{b_s}}+O_a(L^{-1})
 =\frac{1}{2}\log L+\log 4+O_a(L^{-\frac{1}{2}}).
\]
Here $c_e=c_Q+O_a(L^{-1})$ and
$\frac{s}{h_s}=a^{-\frac{1}{2}}(1+O(L^{-\frac{1}{2}}))$.
Both errors multiplied by $\log L$ tend to zero. Consequently
\[
 sS(F_s^-)=\frac{N_Q}{4c_Q\sqrt a}\log L
                +\frac{N_Q}{2c_Q\sqrt a}\log 4+o(1).
\]
Thus the two families agree to second order in $X_3$, yet one
scatters and the other blows up in the log-log regime.

\appendix
\section{The spectral gap and the regularity of the thresholds}\label{gap}
We give a second proof of two assertions in Lemma~\ref{spec}.
At unit scale we exclude eigenvalues in $0<|\lambda|<1$ and
nonzero bounded solutions at $\lambda=\pm1$. We compare the
quadratic form at the threshold with two scalar forms. In the
radial sector we count the zeros of two regular solutions. In the
first angular harmonics we estimate the norm of point evaluation
subject to one Dirichlet condition. Of the numerical bounds proved
below, only those on $Q(0)$ enter the proof of
Proposition~\ref{virialprop} in Appendix~\ref{virial}.

For the relation between the spectrum of the matrix operator and
the spectra of its scalar factors, see Chang, Gustafson, Nakanishi
and Tsai~\cite{CGNT}. For the three-dimensional cubic equation,
Demanet and Schlag~\cite{DS} studied the scalar gap numerically.
Costin, Huang and Schlag~\cite{CHS} proved the gap property in the
radial class, and D.~Li and Yang~\cite{LY} proved it without a
symmetry assumption by a comparison argument. Marzuola and
Simpson~\cite{MS} used a virial form to study embedded eigenvalues
of the three-dimensional matrix operator.

\subsection{The comparison argument}
By scaling we may assume $\omega=1$. In the sum and difference variables, replacing
$g$ by $-g$ interchanges $\lambda$ and $-\lambda$.
We may therefore consider
\[
 L_+f=\lambda g,\qquad L_-g=\lambda f,\qquad 0<\lambda\le1 .
\]
For $0<\lambda<1$ we consider $L^2_x$ eigenfunctions and at $\lambda=1$
we allow bounded solutions. Since the coefficients are real and radial,
we may work with a real pair in a single angular harmonic. Put
$u:=\frac{f+g}{\sqrt2}$ and $v:=\frac{f-g}{\sqrt2}$. Then
\[
 (-\Delta+1-\lambda)u=Q^2(2u+v),\qquad
 (-\Delta+1+\lambda)v=Q^2(u+2v).
\]
At $\lambda=1$ convolution with the Green function of $-\Delta+2$ gives
exponential decay of $v$. For $u$ we use only the representation
formula for the radial Poisson equation derived in the proof of
Lemma~\ref{spec}, with $b$ the coefficient of $Q^2(2u+v)$ in the
harmonic of order $\ell$. For $\ell\ge1$ the two terms
in that formula and their derivatives give $|u|+r|u'|=O(r^{-\ell})$.
For $\ell=0$ boundedness implies $\int_0^\infty sb(s)\dd s=0$. Thus
$ru'=\int_r^\infty sb(s)\dd s$ and $u$ tends to a constant with exponentially
small error.

At $\lambda=1$ the quadratic form of the system is
\[
 \mathcal Q(f,g):=\int\big(|\nabla u|^2+|\nabla v|^2+2v^2
                 -Q^2(2u^2+2uv+2v^2)\big).
\]
Equivalently $\mathcal Q=(L_+f,f)+(L_-g,g)-2(f,g)$ on $H^1_x$.
For an eigenpair with $0<\lambda<1$,
\[
 \mathcal Q(f,g)=2(\lambda-1)(f,g)
     =\frac{2(\lambda-1)}{\lambda}(L_-g,g)\le0 .
\]
At the threshold take $\chi_R$ equal to one on $r\le R$ and zero on
$r\ge R^2$, linear in $\log r$ on the annulus. Testing the two
equations against $\chi_R^2 u,\chi_R^2 v$ gives
\[
 \mathcal Q(\chi_R f,\chi_R g)
 =\int|\nabla\chi_R|^2(u^2+v^2)
 \le\frac{2\pi}{\log R}\big(\|u\|_{L^\infty_x}^2+\|v\|_{L^\infty_x}^2\big).
\]
By the bounds on $u,v$, each term in the quadratic form converges as
$R\to\infty$. Hence $\mathcal Q(f,g)=0$.

\parahead{The radial sector.} We use the comparison
\begin{equation}\label{compare}
 \mathcal Q\ge \pair{(-\Delta-2.51Q^2)u}{u}
 +\pair{(-\Delta+2-4.01Q^2)v}{v}
 +.01\int Q^2(u^2+v^2),
\end{equation}
since the difference of the two sides is
$\frac{1}{2}\int Q^2(u-2v)^2$. We show below that each regular
zero-energy solution for the scalar operators in \eqref{compare},
normalized to equal one at zero, has exactly one zero. If $w$ is
one such solution with potential $V$ and zero $r_0$, impose
$h(r_0)=0$. On any interval $[a,b]$ avoiding the node,
\[
 \int_a^b (|h'|^2+Vh^2)r\dd r
 =\int_a^b w^2|(\frac{h}{w})'|^2r\dd r+
   \left[r\frac{w'}{w} h^2\right]_a^b .
\]
At zero the boundary term vanishes by regularity. At $r_0$ we have
$w'/w=O(|r-r_0|^{-1})$ and $h^2=O((r-r_0)^2)$ for smooth $h$ vanishing
there. We apply the identity on both sides of $r_0$ to $\chi_R h$
and pass to the limit. If $u$ and $v$ each vanish at the zero of the
corresponding comparison solution, the right side of \eqref{compare} is
therefore strictly positive for every nonzero pair under consideration.

On the other hand the three vectors
\[
 (0,Q),\qquad(\Lambda Q,-|x|^2\frac{Q}{4}),\qquad(f,g)
\]
span a three-dimensional subspace on which the form is nonpositive.
Indeed, setting $R_0:=|x|^2Q$, we obtain
\[
 \begin{pmatrix} L_+&-1\\-1&L_-\end{pmatrix}
 \begin{pmatrix}0&\Lambda Q\\Q&-\frac{R_0}{4}\end{pmatrix}
 =
 \begin{pmatrix}-Q&-2Q+\frac{R_0}{4}\\0&0\end{pmatrix},
\]
by \eqref{chain}. Testing the equations successively gives
\[
 \lambda(f,Q)=0,\qquad
 \lambda(g,\Lambda Q)=-2(f,Q)=0,\qquad
 \lambda(f,R_0)=-4(g,\Lambda Q)=0 .
\]
Hence all mixed form pairings vanish, and the first two diagonal
values are $0$ and $-\frac{\|xQ\|_{L^2_x}^2}{4}$. The vectors are independent
because $(\Lambda Q,R_0)\ne0$ and $f=0$ would imply $g=0$.
The two pointwise conditions therefore hold for some nonzero linear
combination of these vectors, contradicting strict positivity.

\parahead{Nonzero angular harmonics.} For $\ell\ge1$ we use
\[
 \mathcal Q
 =\pair{(-\Delta-3Q^2)u}{u}+\pair{(L_++1)v}{v}
      +\int Q^2(u-v)^2 .
\]
Since $v$ has angular order $\ell\ge1$ and $Q$ is radial,
$(v,Q)=0$. Hence $\pair{(L_++1)v}{v}\ge\|v\|_{L^2_x}^2$ by
\cite[Lemma~2.2, (2.8)]{CGNT}.
If $\ell\ge2$, then $\ell^2-3r^2Q^2\ge4-\frac{15}{4}=\frac{1}{4}$ by the bound below,
and the angular term alone gives strict positivity for $u\ne0$.

For $\ell=1$ impose $u(3/4)=0$ on the radial coefficient.
In the variable $s=\log r$ put $s_0:=\log(3/4)$. On either
half-line write $w(t):=u(e^{s_0\pm t})$ for $t\ge0$.
Since $w(0)=w(\infty)=0$,
\[
 w(t)=\int_0^t e^{v-t}(w'+w)(v)\dd v,\qquad
 \int_0^\infty(w'+w)^2\dd v=\int_0^\infty(|w'|^2+w^2)\dd v .
\]
By Cauchy--Schwarz,
\[
 |w(t)|^2\le\frac{1-e^{-2t}}2
        \int_0^\infty(|w'|^2+w^2)\dd v .
\]
For a normalized angular harmonic the integral on the right is
the Dirichlet integral on the corresponding region in $x$.
On each of $(0,\frac{3}{4})$ and $(\frac{3}{4},\infty)$ we verify
\begin{equation}\label{barg}
 \frac{3}{2}\int rQ^2
 \left(1-\min\left\{\frac{4r}{3},\frac{3}{4r}\right\}^2\right)\dd r<0.90 .
\end{equation}
Thus $\int 3rQ^2u^2\dd r$ is at most $.90$ times the Dirichlet
integral and $\mathcal Q$ is strictly positive on nonzero pairs
satisfying $u(3/4)=0$. In each first harmonic $(\p_j Q,0)$ has zero form value,
and its mixed pairing with $(f,g)$ vanishes since
$\lambda(g,\p_j Q)=(f,L_+\p_jQ)=0$. These vectors are independent
by $\lambda\ne0$. Their span intersects the kernel of the evaluation
nontrivially, giving the final contradiction.

\subsection{Compact interval bounds}
Let $q,U,W$ be the regular radial solutions of
\begin{equation}\label{ode}
 y''+r^{-1}y'=(a-bq^2)y,\qquad
 (a,b)=(1,1),(0,\tfrac{251}{100}),(2,\tfrac{401}{100}),
\end{equation}
respectively, with $q'(0)=U'(0)=W'(0)=0$ and $U(0)=W(0)=1$.
To bound $Q(0)$ we solve the first equation with the two initial values
\[
 q_\pm:=2.206200864650746\pm10^{-12}.
\]
Both solutions are positive and strictly decreasing up to $r=4$
and satisfy $|q|<\frac{1}{2}$ on $[4,18]$. The enclosures at $18$ are
\[
 \begin{aligned}
 10^6(q(18),q'(18))&\in(2.07,2.08)\times(1.98,2.00)
                  &&\text{if }q(0)=q_-,\\
 10^6(q(18),q'(18))&\in(-2.05,-2.04)\times(-2.02,-2.01)
                  &&\text{if }q(0)=q_+ .
 \end{aligned}
\]
While $|q|<\frac{1}{2}$ the sign of $(rq')'$ is the sign of $q$. On this
interval $rq'$ continues to decrease after a first zero of $q$ and to increase
after a positive minimum. The solution with initial value $q_-$ therefore has a
positive minimum, while the one with initial value $q_+$ has a zero.

For any initial value in the bracket the energy satisfies
\[
 \frac{\dd}{\dd r}
 \left(\frac{q'^2}{2}-\frac{q^2}{2}+\frac{q^4}{4}\right)=-\frac{q'^2}{r} .
\]
The potential is bounded below and tends to infinity with $|q|$,
so the solution continues for $r>0$. At a first zero we have
$q'\ne0$ by uniqueness. A first positive minimum occurs below one,
since $(rq')'<0$ while $q>1$ and the data $q=1,q'=0$ determine
the constant solution. At the minimum $q''=q(1-q^2)>0$. The initial values for which
either event occurs first thus form two disjoint open subsets of the interval.
By connectedness some solution remains positive and strictly decreasing.
Its limit must be zero or one, since otherwise $(rq')'=r(q-q^3)$
would have a fixed sign and magnitude bounded below by a positive
multiple of $r$ for large $r$. If the limit were one, then
$r q'(r)\le q'(1)<0$ for $r\ge1$, contradicting positivity after
integration. Hence $q(r)\to0$. Choose $R$ with $q(R)<\frac{1}{2}$.
For $r\ge R$,
\[
 (-\Delta+\frac{3}{4})q=(q^2-\frac{1}{4})q\le0,\qquad
 (-\Delta+\frac{3}{4})e^{-\frac{r-R}{2}}
 =\left(\frac{1}{2}+\frac{1}{2r}\right)e^{-\frac{r-R}{2}} .
\]
Both functions tend to zero at infinity. Comparison gives
$q(r)\le q(R)e^{-\frac{r-R}{2}}$. Since $(rq')'=r(q-q^3)$
is integrable and $q$ has a finite limit, $rq'\to0$. Thus
$|q'(r)|\le r^{-1}\int_r^\infty s q(s)\dd s=O(e^{-\frac{r}{2}})$.
In particular $q\in H^1(\R^2)$, and uniqueness
\cite{Kwong} gives $q_-<Q(0)<q_+$.

For every $q(0)\in[q_-,q_+]$ the interval estimates below give
$q>0$ and $q',U',W'<0$ on $[\frac{1}{16},4]$. At $r=4$ we obtain
\[
 Q<\frac{1}{25},\qquad -1<U<0,\qquad
 -\frac{1}{40}<U'<-\frac{1}{80},\qquad W<0,\quad W'<0 .
\]
On $[0,\frac{1}{16}]$ the series below bounds the change in each component by
$3\sum_{n\ge1}16^{-n}=\frac{3}{15}$. Hence $q>2$ and $U,W>0$. Equation \eqref{ode} gives
$(ry')'<0$ for each component until $\frac{1}{16}$. Thus $U,W$ each
have precisely one zero before $4$.

For $r\ge4$, $(-\Delta+.81)Q=(Q^2-.19)Q\le0$, whereas
$(-\Delta+.81)e^{-.9(r-4)}=(\frac{.9}{r})e^{-.9(r-4)}$. Thus
$Q(r)\le \frac{e^{-.9(r-4)}}{25}$. Since $2-4.01Q^2>0$, the identity
$(rW')'=r(2-4.01Q^2)W$ preserves $W,W'<0$. For $w=-U$, as
long as $rw'>0$ we have $(rw')'=-2.51rQ^2w<0$. Consequently
\[
 0<w(r)\le1+.1\log(\frac{r}{4})\le1+.025(r-4).
\]
Integrating the flux equation gives
\[
 4w'(4)-rw'(r)
 \le\frac{2.51}{625}\int_0^\infty(4+s)(1+.025s)e^{-1.8s}\dd s
 <.012<4w'(4).
\]
Here the integral including its prefactor equals
$\frac{376249}{36450000}$ and $4w'(4)>\frac{1}{20}$. Thus $rw'$ cannot reach zero.
It follows that $U$ and $W$ each have exactly one zero.

For the angular estimate, interval arithmetic on the grid gives $r^2Q^2<\frac{5}{4}$ on $[\frac{1}{16},4]$. The corresponding
bounds on the two omitted intervals are $(\frac{2.21}{16})^2$ and $\frac{16}{625}$,
since $r e^{-.9(r-4)}$ is decreasing for $r\ge4$.
Dropping the bracket in \eqref{barg}, the omitted contributions
are $\frac{3(2.21)^2}{4\cdot16^2}<.015$ and
\[
 \frac{3}{2\cdot625}\int_0^\infty(4+s)e^{-1.8s}\dd s
  =\frac{41}{6750}<.015 .
\]
It therefore suffices to add $.015$ to each of the two upper
sums on the compact intervals.

\subsection{Interval arithmetic}
We use interval arithmetic with outward rounding as in \cite{MKC}.
For $P=224$ or $256$ put $B:=2^P$. We enclose each quantity between
two integer multiples of $B^{-1}$. For intervals
$\frac{[a,b]}{B},\frac{[c,d]}{B}$ set $p_-:=\min\{ac,ad,bc,bd\}$ and $p_+$
equal to the corresponding maximum. The product endpoints in
the same units are
$\lfloor \frac{p_-}{B}\rfloor,\lfloor\frac{p_++B-1}{B}\rfloor$.

For division by a positive integer $d$, truncate both endpoints
towards zero and add the interval $[-1,1]$ in integer units,
since the error at either endpoint is less than one unit.
A rational constant $\frac{a}{d}$ is represented by
$\frac{[\lfloor \frac{Ba}{d}\rfloor,\lceil \frac{Ba}{d}\rceil]}{B}$.
The initial values for the two shooting solutions are
$\frac{2206200864650746\pm1000}{10^{15}}$. All comparisons
are made with integer endpoints before conversion to decimals.

For the initial step write $y(r)=\sum_{n\ge0} y_n r^{2n}$.
Since $(\p_r^2+r^{-1}\p_r)r^{2n+2}=4(n+1)^2r^{2n}$,
\[
 4(n+1)^2 y_{n+1}=a y_n-b\sum_{i+j+k=n}q_i q_j y_k .
\]
Use the first $49$ coefficients at $r=\frac{1}{16}$. On the complex disk
$|r|\le\frac{1}{4}$ consider the map
\[
 q(r)\mapsto q(0)+r^2\int_0^1\frac{1}{t}\int_0^t
   s\left(q(rs)-q(rs)^3\right)\dd s\dd t .
\]
Since $|r|^2\int_0^1 t^{-1}\int_0^t s\dd s\dd t\le\frac{1}{64}$, this maps
the ball of radius $3$ in the space of even analytic functions into
itself, with increment at most $\frac{30}{64}$ and Lipschitz constant at
most $\frac{28}{64}$. With $q$ fixed the other two equations have multiplier at most
$\frac{39}{64}$, giving a bound $\frac{1}{1-\frac{39}{64}}<3$. Cauchy's inequality bounds
the tails of both value and first derivative at $\frac{1}{16}$ by $300(48+2)16^{-49}$.

In fact a bound $C_0$ in the disk gives a bound
$C_0\,16^{-n}$ on the $n$th summand at $\frac{1}{16}$, using evenness.
For a first omitted degree $p\ge1$ the derivative tail is at most
\[
 32C_0\sum_{n=p}^\infty n16^{-n}
 =32C_0\,16^{-p}\left(\frac{16p}{15}+\frac{16}{225}\right).
\]
For $C_0=3$ and $p=49$ the coefficient of $16^{-p}$ on the
right is less than $15000$. With $p=42$ and $C_0\le8$ it is
less than $16000$.

On a step starting at $r=\frac{j}{h_0}$, $h_0:=128$, put $\theta:=h_0 r-j$, $p:=y'$. For the
Taylor coefficients in $\theta$, define $D_{-1}:=0$ and use
\[
 D_n=\frac{p_n-D_{n-1}}{j},\quad
 y_{n+1}=\frac{p_n}{h_0(n+1)},\quad
 p_{n+1}=\frac{\frac{a y_n-b(q*q*y)_n}{h_0}-D_n}{n+1}.
\]
Use the polynomial through degree $35$ and enclose the degree
$36$ remainder at an arbitrary intermediate point. For the first
exit test let $(A,C,M)=(3,4,10)$ for $q$ and $(32,32,39)$ for
$U,W$. Inside the boxes $|y|\le A$, $|p|\le C$ we have
$|(a-bq^2)y|\le MA$. At the left endpoint of each interval we verify
\[
 |y_0|+\frac{C}{h_0}<A,\qquad |p_0|+\frac{MA}{h_0}+\frac{C}{j}<C .
\]
Integrating up to a first exit would give $|y|<A$ and $|p|<C$
at the exit time. Hence these inequalities hold throughout the step. In the degree $36$ recurrence
start with these symmetric boxes and enclose $\frac{1}{j+\theta}$ by $[0,\frac{1}{j_0}]$ for $j_0$
the largest power of two not exceeding $j$. The same remainder bound then
applies to all steps with the same $j_0$. To justify the bound directly by
Taylor's theorem, write $D:=\frac{p}{j+\theta}$, so
$(j+\theta)D=p$ and $p_\theta=\frac{ay-bq^2y}{h_0}-D$.
Taylor coefficients at an arbitrary $\theta_0\in[0,1]$ satisfy
the same recursions with $j+\theta_0$ in place of $j$. Induction
from the first-exit boxes therefore encloses
$\frac{u^{(36)}(\theta_0)}{36!}$ for each state component $u$.
Consequently, if $M_{36}$ bounds the magnitude of the last
coefficient and $u$ is any state component, then
\[
 \left|u(1)-\sum_{n=0}^{35}u_n\right|\le M_{36},\qquad
 \sup_{0\le\theta\le1}|u(\theta)-u_0|
 \le \sum_{n=1}^{35}|u_n|+M_{36}.
\]
For the second grid we use the polynomial through degree $39$
and enclose the remainder of order $40$ in the same way.

For \eqref{barg} the point $\frac{3}{4}$ is a grid point. On a cell
$[r_-,r_+]$ let $\bar q$ be the upper bound on $q$. The contribution
to the upper sum is
\[
 \frac{3r_+\bar q^2}{2h_0}
 \begin{cases}
 1-\frac{16r_-^2}{9},&r_+\le\frac{3}{4},\\
 1-\frac{9}{16r_+^2},&r_-\ge\frac{3}{4}.
 \end{cases}
\]
Including the estimates on the omitted intervals, we obtain the two upper bounds $.786$ and
$.858$. The second run with $h_0=256$ and units
$2^{-256}$ gives $.771$ and $.842$. Both runs verify the sign
conditions.

\section{Coercivity of the virial form}\label{virial}
The coercivity of the virial form enters both the exclusion of
nonzero eigenvalues in Lemma~\ref{spec} and the proof of the log-log
blow-up rate in Section~\ref{generalclass}. We prove the estimate with
constant $10^{-3}$ under either set of orthogonality conditions in
Proposition~\ref{virialprop}.

The form arises in the log-log analysis of Merle and
Rapha\"el~\cite{MR1,MR2}. Fibich, Merle and
Rapha\"el~\cite{FMR} gave a computer-assisted proof of the
spectral property in dimensions two, three and four. For the
two sets of orthogonality conditions, see Yang, Roudenko and
Zhao~\cite[(1.8)--(1.15), (1.18)]{YRZ}. Z.~Li~\cite[Proposition~2.1 and Section~3.1]{Li}
used the first form of the spectral property to exclude nonzero
eigenvalues of the linearization at $Q$.

We omit the conditions $(g,\p_j Q)=0$ on the imaginary part in
\cite[(1.14)]{YRZ}. Thus we must estimate the first angular harmonics of
$g$ without any orthogonality condition. In each angular harmonic
the change of variables $t=\log r$ reduces the Dirichlet form to
a constant coefficient form on the line. The orthogonality
conditions give explicit finite-rank corrections to its Green
function. It then suffices to estimate integrals of $Q,Q'$ and
their primitives using the bounds on $Q(0)$ in Appendix~\ref{gap}.

\pagebreak[3]
\begin{samepage}
\begin{proposition}\label{virialprop}
Let $u=f+ig\in H^1(\R^2)$ with $f,g$ real-valued and put $r:=|x|$.
Assume in the real $L^2_x$ inner product that
\[
 f\perp Q,\Lambda Q,x_1Q,x_2Q
 \quad\text{and}\quad
 \big(g\perp\Lambda Q,\Lambda^2Q\ \text{ or }\ g\perp Q\big).
\]
Then
\begin{equation}\label{virialbound}
 \int_{\R^2}\big(|\nabla u|^2+rQQ'(3f^2+g^2)\big)\dd x
 \ \ge\ 10^{-3}\int_{\R^2}\big(|\nabla u|^2+e^{-r}|u|^2\big)\dd x .
\end{equation}
Neither alternative requires $g\perp\p_j Q$.
\end{proposition}
\end{samepage}

\subsection{Evaluation kernels}
Use real orthonormal harmonics on the unit circle and $t:=\log r$. Write $v(t)$ for one
coefficient of angular order $\ell$ and put
\[
 E_\ell(v):=\int_{\R} (|v'|^2+\ell^2 v^2)\dd t,\qquad W(t):=-r^3Q(r)Q'(r).
\]
Indeed, for a normalized harmonic $Y_\ell(\theta)$ the gradient
integral of $v(\log r)Y_\ell(\theta)$ is
$\int_0^\infty (|v'(\log r)|^2+\ell^2|v(\log r)|^2)\frac{\dd r}{r}$.
The potential contribution is $-c\int W v^2\dd t$ with $c=3$
for $f$ and $c=1$ for $g$.

On the space satisfying the orthogonality conditions let $k_t$
represent evaluation at $t$ in the inner product induced by $E_\ell$.
We compute $K(t,u):=(k_t,k_u)_{E_\ell}$ below. For a compact interval
$J$ set $\dd\mu(t):=cW(t)\dd t$ on $J$. If $E_\ell(v)=1$, then
\begin{align}
 \int_J v^2\dd\mu &\le\int_J K(t,t)\dd\mu(t),\label{virtrace}\\
 \left(\int_J v^2\dd\mu\right)^2
 &\le\int_{J^2}K(t,u)^2\dd\mu(t)\dd\mu(u).\label{virhs}
\end{align}
Indeed $|v(t)|^2=|(v,k_t)_{E_\ell}|^2\le K(t,t)$ gives
\eqref{virtrace}. For \eqref{virhs} apply Cauchy--Schwarz first
to the pairing of $v$ with $\int_J v(t)k_t\dd\mu(t)$ and then
on $J^2$. This gives
\begin{align*}
 \left(\int_J v^2\dd\mu\right)^2
 &\le\int_{J^2}v(t)K(t,u)v(u)\dd\mu(t)\dd\mu(u)\\
 &\le\int_J v^2\dd\mu
       \left(\int_{J^2}K(t,u)^2\dd\mu(t)\dd\mu(u)\right)^{1/2}.
\end{align*}
Dividing by $\int_J v^2\dd\mu$ when it is positive and squaring
gives the second bound.

\parahead{Nonzero harmonics.} For $\ell\ge1$ the free kernel
$G_\ell(t,u)=\frac{e^{-\ell|t-u|}}{2\ell}$ satisfies
$(-\p_t^2+\ell^2)G_\ell(t,u)=\delta_u$. For $g$ use this kernel
in every nonzero harmonic. For $f$ use $G_\ell$ when $\ell\ge2$.
For $\ell=1$ the conditions $(f,x_j Q)=0$ give
$\int v(t)e^{3t}Q(e^t)\dd t=0$ in both harmonics.
The representing vector $C_1$ of this functional and the kernel
after orthogonal projection are given by
\begin{align*}
 P(r)&:=\int_0^r s^3 Q(s)\dd s,\qquad
 H(r):=\int_r^\infty sQ(s)\dd s,\\
 C_1(t)&:=\int G_1(t,u)e^{3u}Q(e^u)\dd u
          =\frac{1}{2}(\frac{P(r)}{r}+rH(r)),\\
 S_1&:=\int_0^\infty r^2 Q(r) C_1(\log r)\dd r,\qquad
 K(t,u):=G_1(t,u)-C_1(t)\frac{C_1(u)}{S_1} .
\end{align*}
Indeed, splitting the convolution at $u=t$ gives the formula
for $C_1$. We have $E_1(C_1)=\int C_1(t)e^{3t}Q(e^t)\dd t=S_1$,
and the projected evaluation vector is
$G_1(\cdot,t)-C_1(t)\frac{C_1}{S_1}$.

\smallskip\noindent
\parahead{The radial harmonic.}
For $\ell=0$, set $h(t):=r^2Q(r)$, $F(r):=\int_0^r sQ(s)\dd s$
and $A:=F+H$. For a density $m$ write
$F_m(t):=\int_{-\infty}^t m$ and $H_m(t):=\int_t^\infty m$.
Since $(r^2\psi)'=r^2(\psi+\Lambda\psi)$ in the $t$ variable,
the two choices of density and their primitives satisfy
\begin{align*}
 m=h&\quad\Longrightarrow\quad F_m=F,\quad H_m=H,\\
 m=-r^2\Lambda Q=h-h'&\quad\Longrightarrow\quad
 F_m=F-h,\quad H_m=H+h .
\end{align*}
The two constraints are $\int m v=\int m v'=0$. For $f$ we
use $m=h$, so they are the radial pairings with $Q$ and
$-Q-\Lambda Q$. For $g$ we use $m=h-h'$, giving the pairings
with $-\Lambda Q$ and $\Lambda Q+\Lambda^2Q$. Indeed, integration by parts gives $\int m v'=-\int m' v$ without a boundary term,
since $|v(t)|\le |v(0)|+\sqrt{|t|}\|v'\|_{L^2_t}$.
For the alternative $g\perp Q$ we take $m=h$ and keep only
$\int m v=0$.

The energy space with this first condition identifies isometrically with $v'\in
L^2(\R)$, since $\int m=A>0$ fixes the additive constant. The evaluation vector in the
derivative variable is
\[
 \phi_t(s):=\boldsymbol 1_{s<t}-\frac{H_m(s)}{A},
 \qquad v(t)=\int\phi_t(s)v'(s)\dd s ,
\]
by averaging $v(t)-v(y)$ against $\frac{m(y)}{A}$. To justify
interchanging the integrals, the absolute integral before division
is at most
$\|v'\|_{L^2_t}\int |m(y)|\sqrt{|t-y|}\dd y<\infty$.
Conversely, for any $b_0\in L^2(\R)$ the primitive
$\int_0^t b_0(s)\dd s$ grows at most as $\sqrt{|t|}\|b_0\|_{L^2_t}$,
so subtracting $A^{-1}$ times its integral against $m$ gives the unique
representative of zero $m$-integral. Now
$\phi_t(s)=\frac{F_m(s)}{A}$ below $t$ and $-\frac{H_m(s)}{A}$ above it, and
$\int H_m m=\frac{A^2}{2}$ by integrating $-\frac{(H_m^2)'}{2}$.
These identities hold also for the signed density. In particular
\begin{align*}
 L(t)&:=\|\phi_t\|_{L^2_s}^2
   =A^{-2}\left(\int_{-\infty}^t F_m^2+\int_t^\infty H_m^2\right),\\
 C(t)&:=(\phi_t,m)=F_m(t)-\frac{A}{2},\qquad S:=\int m^2\dd t.
\end{align*}
Since $\|\phi_t-\phi_u\|_{L^2_s}^2=|t-u|$, imposing also $v'\perp m$ gives
\[
 K(t,u)=\frac{1}{2}\big(L(t)+L(u)-|t-u|\big)-C(t)\frac{C(u)}{S} .
\]
For the alternative condition omit the last term.

\subsection{Coercivity from the kernel bounds}
Take $a:=\frac{1}{16}$, $b:=10$ and $J:=[\log a,\log b]$.
The integer calculation below gives $L(0)<10$ for both densities.
For $f$ in harmonics $0,1,2$ the respective bounds for the
right side of \eqref{virhs} on $J$ are $.576,.698,.531$.
For radial $g$ the same expression is less than $.657$ with
the two constraints and less than $.174$ with $g\perp Q$.
For $\ell\ge2$ the bound for $f$ at $\ell=2$ suffices since
$E_\ell(v)\ge E_2(v)$.

For $g$ in angular order $\ell\ge1$, the diagonal value $\frac{1}{2\ell}$ of
the free kernel decreases with $\ell$, and the right side of \eqref{virtrace} for
$\ell=1$ is less than $.946$.
Consequently in all harmonics
\[
 c\int_J Wv^2\dd t\le\max\{\sqrt{.698},.946\} E_\ell(v)<.95 E_\ell(v)
\]
when $E_\ell(v)>0$.

Since $K(0,0)\le10$, Cauchy--Schwarz gives
\[
 |v(t)|^2\le 2|v(0)|^2+2\left|\int_0^t v'(s)\dd s\right|^2
 \le(20+2|t|)E_\ell(v).
\]
On $r\le a$, $2<Q<2.21$, so
$|Q'(r)|\le r^{-1}\int_0^r s (Q^3-Q)\dd s\le5r$.
For $r\ge b$ set $Q_{\rm up}(r):=6\cdot10^{-5}e^{-.9(r-b)}$.
The verified bound $Q(b)<6\cdot10^{-5}$ gives
\[
 Q(r)\le Q_{\rm up}(r),\qquad |Q'(r)|\le 2Q_{\rm up}(r)
\]
since $(-\Delta+.81)Q=(Q^2-.19)Q\le0$ and
$(-\Delta+.81)Q_{\rm up}=\frac{.9}{r}Q_{\rm up}>0$. Both functions tend to
zero at infinity. Comparison gives the first bound, and the
radial equation gives the second,
\[
 -Q'(r)=\frac{1}{r}\int_r^\infty s(Q-Q^3)\dd s
 \le Q_{\rm up}(r)\left(\frac{1}{.9}+\frac{1}{.9^2r}\right).
\]
Thus $c\int_{\R\setminus J}Wv^2\dd t\le .005 E_\ell(v)$, since
\[
 3\int_0^a 15r^3(20+2|\log r|)\dd r+
 3\int_b^\infty 2r^2Q_{\rm up}^2(20+2r)\dd r < .005 .
\]
Also
\[
 \int_0^\infty r e^{-r}(20+2|\log r|)\dd r
 \le 20+2\int_0^1 r|\log r|\dd r+
       2\int_0^\infty r^2e^{-r}\dd r
 =24.5<25 .
\]
Combining the two regions gives
\[
 E_\ell(v)-c\int_{\R} W v^2\dd t\ge .045 E_\ell(v)
 \ge 10^{-3}\left(E_\ell(v)+\int_0^\infty r e^{-r}|v(\log r)|^2\dd r\right).
\]
Summing over the harmonics gives \eqref{virialbound} for both
sets of orthogonality conditions.

\subsection{Bounds for the tails and the compact integrals}
On $0<r\le a$ we have $2<Q<2.21$ and $|Q'|\le5r$. Thus
$|m|\le(2.21+5a^2)r^2$ for both densities, and
$a^2\le F(a)\le3a^2/2$, $P(a)\le3a^4/4$. Since $F_m$ is $F$ or
$F-h$ and $0\le F,h\le3r^2$, we obtain
\[
 \int_{-\infty}^{\log a}\max\{m^2,F_m^2\}\dd t
 \le9\int_0^a r^3\dd r=\frac{9a^4}{4}.
\]

For $r\ge b$, $p=1,2$ and $0\le k<.9pr$, use
$(r+s)^k\le r^ke^{ks/r}$ for $s\ge0$ to obtain
\[
 \int_r^\infty s^k Q_{\rm up}(s)^p\dd s
 \le\frac{r^k Q_{\rm up}(r)^p}{.9p-k/r} .
\]
Taking $k=p=1$ gives
$H(r)\le r Q_{\rm up}(r)/(.9-1/r)\le 2r Q_{\rm up}(r)$.
In particular $H(b)\le .00075<.0012$. Since $H_m$ is $H$ or
$H+h$ and $|Q'|\le2Q_{\rm up}$, we have
$|H_m|\le2r^2Q_{\rm up}$ and $|m|\le3r^3Q_{\rm up}$.
Using $\dd t=\dd r/r$ and taking $p=2$ with $k=3,5$ gives
\[
 \int_{\log b}^\infty H_m^2\dd t\le
 \frac{4b^3Q_{\rm up}(b)^2}{1.8-3/b}=\frac{3}{312500}<.00001,\qquad
 \int_{\log b}^\infty m^2\dd t\le
 \frac{9b^5Q_{\rm up}(b)^2}{1.8-5/b}=\frac{81}{32500}<.0025 .
\]

In $S_1$ we truncate only the outer integral. For $a\le r\le b$
we retain $P(a)$ and $H(b)$ in $2C_1(\log r)=P(r)/r+rH(r)$.
The integral of $r^2Q(r)$ is at most $2.21a^3/3<a^3$ on $(0,a)$
and at most $.006/.7<.012$ on $(b,\infty)$ by the bound for $k=2$, $p=1$.
Since $0\le G_1\le1/2$, we obtain
\[
 0\le S_1-\int_a^b r^2Q(r)C_1(\log r)\dd r
 \le\frac{a^3+.012}{2}\int_0^\infty r^2Q(r)\dd r .
\]

Partition $[a,b]$ into cells of length $\frac{1}{R}$. For $Q,Q'$ repeat the scalar
recurrence of Appendix~\ref{gap} on the full initial bracket up to $b$, with the same
Taylor series at the origin, first-exit inequalities and remainder of order $n$. This gives
$Q>0$, $Q'<0$ on each cell and the asserted bound at $b$. As in
Appendix~\ref{gap}, we use interval endpoints in units of $2^{-p}$. For a
positive interval we take reciprocals in reverse order and round outwards. We use the two sets of parameters
\[
 (R,n,p,d)=(256,22,128,4),\qquad (512,24,160,8).
\]
For a cell $I$ of width $\frac{1}{R}$ and an interval $[m,M]$ enclosing
the integrand in $\dd r$, the full and partial cell integrals satisfy
\[
 \int_I f\dd r\in R^{-1}[m,M],\qquad
 \int_{I'} f\dd r\in R^{-1}[\min(0,m),\max(0,M)]
 \quad(I'\subset I\text{ an interval}).
\]
We apply this rule also to integrals in $\dd t$ by including the
factor $\frac{1}{r}$. We first sum the cell integrals for $F,H,P$ and
$\log(\frac{r}{a})$, then those defining $L,S,S_1$. The checks include $2<A<3$,
$S>2$ for $f$, $S>4$ for $g$ and $S_1>4$. In particular all
divisions in the projected kernels have denominators separated
from zero.

Group each $d$ adjacent cells into one interval. Use the hulls of the computed ranges
there for the factors in $K$, and sum the upper cell integrals of $W\dd t$ to get
$w_i$ on group $i$.

For $i\le j$ take $k_{ij}$ to be the upper absolute bound on the
ordered kernel $t\le u$ in groups $i,j$. Here $|t-u|$ is the difference of the two
accumulated logarithms and $e^{-|t-u|}$ is the ratio of radii. When both
variables lie in the same group, we use symmetry. The upper sum for \eqref{virhs} is
\[
 c^2\left(\sum_i w_i^2 k_{ii}^2+2\sum_{i<j} w_iw_j k_{ij}^2\right).
\]
We compute the first five bounds by integer summation. With
$B:=2^p$, write $W_i:=B w_i$ and $K_{ij}:=B k_{ij}$ for the
stored integers. Form the nonnegative integer
\[
 Z:=c^2\sum_{i\le j}(2-\delta_{ij})W_iW_jK_{ij}^2 .
\]
The upper sum is $\frac{Z}{B^4}$, so an upper bound in units
of $B^{-1}$ is $\lfloor\frac{Z}{B^3}\rfloor+1$. For the sixth
bound it suffices to sum $\frac{1}{2}\sum_i w_i$. None of
these operations requires rounded logarithms or exponentials.

In the order $f_0,g_0,f_1,f_2,g_0\ (g\perp Q),g_1$ denote
the six upper bounds by the vector $U_R$. Rounding each component
up to a multiple of $10^{-6}$ gives
\begin{align*}
 10^6 U_{256}&=(575311,656912,697285,530991,173014,945916),\\
 10^6 U_{512}&=(396870,552710,660302,522620,144799,938485).
\end{align*}
The components decrease from $R=256$ to $R=512$. In the same
units the margins for $R=256$ are
\[
 (576000,657000,698000,531000,174000,946000)-10^6 U_{256}
 =(689,88,715,9,986,84).
\]
The smallest margin is $9\cdot10^{-6}$ for $f_2$.

For explicit tail constants, use
$\int_0^\infty t^j e^{-ct}\dd t=j!c^{-j-1}$ and
$\int_0^a r^3|\log r|\dd r=(\frac{a^4}{4})(|\log a|+\frac{1}{4})$.
In the exterior potential integral set $r:=10+t$. Then
$r^2(20+2r)=4000+1000t+80t^2+2t^3$.
Using $\log16<3$ on the interior bound, the sum of the two
bounds for the potential tails above is at most
$\frac{3055199401}{663552000000}<\frac{1}{200}$.
This gives the tail bound used in the coercivity estimate.

\section{An independent enclosure of the compact integrals}\label{indep-calc}
The spectral comparison in Appendix~\ref{gap} and the coercivity
estimate in Appendix~\ref{virial} both depend on bounds for $Q$
and $Q'$ on compact intervals. We verify the bounds on $Q(0)$
and recompute the integrals in the two arguments. We change the
normalization of the power series at the origin, the Taylor order
on the remaining intervals and the partition for the double
integrals. The analytic estimates for the tails remain unchanged.

The supplementary material contains the code and bounds for all three
appendices. We verify the first-exit inequalities, endpoint enclosures
and upper sums by integer arithmetic and the tail bounds by rational
arithmetic.

\subsection{Interval propagation}
Use integer pairs $(\ell,u)$ for $\frac{[\ell,u]}{2^{192}}$. For a positive denominator $d$
round the lower numerator by $\lfloor \frac{\ell}{d}\rfloor$ and the upper one by $-\lfloor
-\frac{u}{d}\rfloor$. For multiplication we take the minimum and maximum of the
four endpoint products before rescaling. For a convolution we sum the minima and
maxima separately and divide only once.

For each equation in \eqref{ode} put $F:=(a-bq^2)y$. Near the
origin use $\zeta:=256r^2$. Since $y_r=512r y_\zeta$,
\[
 y_{rr}+r^{-1}y_r=1024(\zeta y_{\zeta\zeta}+y_\zeta)=F .
\]
Equating coefficients of $\zeta^n$ gives
$y_{n+1}=F_n/(1024(n+1)^2)$.
On $|r|\le\frac{1}{4}$ we use the analytic bounds of Appendix~\ref{gap}.
The regular inverse of the radial Laplacian with zero initial data
has norm at most $\frac{1}{64}$, since
\[
 \left|\int_0^r\frac{1}{s}\int_0^s \tau F(\tau)\dd\tau\dd s\right|
 \le\frac{|r|^2}{4}\sup_{|\tau|\le1/4}|F(\tau)|.
\]
The scalar comparisons with initial value one are bounded by $8$
since $1+39\cdot \frac{8}{64}<8$. Cauchy's estimate on $|\zeta|=16$
therefore gives $|y_n|\le8\cdot16^{-n}$ for each of the three equations. At
$r=\frac{1}{16}$ the first omitted coefficient has index $42$ and the derivative
multiplies the $n$th coefficient by $32n$. The error for either entry is at most
\[
 256\sum_{n\ge42}n16^{-n}
 =256\cdot16^{-42}\left(\frac{42\cdot16}{15}+\frac{16}{225}\right)
 <16000\cdot16^{-42}.
\]

For the remaining cells let $H:=256$ and fix $k\ge16$. On
$[k/H,(k+1)/H]$ put $\theta:=Hr-k$, $p:=y_r$ and $w:=p/(k+\theta)$.
From $Hy_\theta=p$, $Hp_\theta=F-Hw$ and $(k+\theta)w=p$ we obtain
\[
 w_{-1}=0,\qquad w_n=\frac{p_n-w_{n-1}}{k},\qquad
 y_{n+1}=\frac{p_n}{H(n+1)},\qquad
 p_{n+1}=\frac{F_n-H w_n}{H(n+1)} .
\]
In the bounds $|y|\le A$, $|p|\le C$, $|F|\le C_F A$ we use
$(A,C,C_F)=(3,4,10)$ for $q$ and $(32,32,39)$ for the scalar
comparison equations, since $2+4.01\cdot9<39$.
At each left endpoint we check
\[
 |y_0|+\frac{C}{H}<A,\qquad |p_0|+\frac{C_F A}{H}+\frac{C}{k}<C .
\]
Indeed, integrating $y_\theta=\frac{p}{H}$ and
$p_\theta=\frac{F}{H}-\frac{p}{k+\theta}$ up to a first exit would give the
same strict bounds at the exit point, which is impossible.

Compute the polynomial through degree $25$. For the Lagrange
remainder repeat the recurrence through degree $26$ starting from
the full boxes and replacing $\frac{1}{k}$ by
$[0,2^{-\lfloor\log_2 k\rfloor}]$. At a Taylor center $r_*$ in the
cell the denominator is $Hr_*\ge k$ and the independent variable is
$H(r-r_*)$. Induction therefore encloses each normalized derivative
of order $26$ at every intermediate point.

For either component
let $C_0,\ldots,C_{25}$ be the coefficient intervals and $C_{26}$
the symmetric enclosure of the remainder coefficient. The value at the right
endpoint belongs to $\sum_{j=0}^{26} C_j$. To enclose the range on
the whole cell, apply Horner's rule starting at $I_{26}=C_{26}$ and
setting $I_j:=C_j+[0,1] I_{j+1}$ for $j=25,\ldots,0$. The resulting
interval is $I_0$.

\subsection{Endpoint bounds and quadrature}
Denote by $q^{\pm}$ the solutions with $q^{\pm}(0)=q_\pm$ as in
Appendix~\ref{gap}. At $r=18$ we obtain
\begin{align*}
 10^6(q^-(18),(q^-)'(18))&\in [2.0715,2.0716]\times[1.9880,1.9881],\\
 10^6(q^+(18),(q^+)'(18))&\in [-2.0462,-2.0461]\times[-2.0136,-2.0135].
\end{align*}
For the remaining enclosures we take $q(0)\in[q_-,q_+]$.
Including the tail bounds from Appendix~\ref{gap}, the upper sums
in \eqref{barg} are less than $.768$ on $(0,3/4)$ and $.834$ on
$(3/4,\infty)$.

For the virial calculation take $R_k:=[k/H,(k+1)/H]\subset[1/16,10]$. On each
cell, $q(R_k)$ and $q'(R_k)$ enclose the ranges of $Q$ and $Q'$,
respectively, since we used the full bracket for $Q(0)$. Hence
\[
 \Delta t_k:=\int_{R_k}\frac{\dd r}{r}\in (HR_k)^{-1},\qquad
 W_k:=-\int_{R_k}r^2 Q(r)Q'(r)\dd r
      \in -R_k^2 q(R_k)\frac{q'(R_k)}{H}.
\]
The partial cell rule of Appendix~\ref{virial} applies to the
forward and reverse sums for the two primitives, also for signed
integrands. In the double integrals we group three consecutive
cells and take the interval hulls of the evaluation data. Denote
the sum of the upper bounds for $W_k$ in group $i$ by $\overline W_i$.

For $r\le r'$ let $t:=\log r$, $t':=\log r'$. We intersect the
intervals for $t'-t$ and $r/r'$ with $[0,\infty)$ and $[0,1]$,
respectively, to enclose $|t'-t|$ and $e^{-|t'-t|}$. Within one
group the same ordering suffices by symmetry. If $K_{ij}$ encloses
the kernel on groups $i,j$ and $\nu$ is its coefficient, the
upper sum is
\[
 \nu^2\sum_{i\le j}(2-\mathbf 1_{i=j})\,
   \overline W_i\overline W_j\sup|K_{ij}|^2 .
\]
In the order $f_0,g_0,f_1,f_2,g_0\ (g\perp Q),g_1$ of Appendix~\ref{virial},
multiplication of the six upper bounds by $10^6$ and rounding up give
\[
 (481816,\ 592394,\ 658892,\ 514592,\ 159610,\ 938484).
\]
For $E_\ell(v)=1$ the first five entries divided by $10^6$ bound
$(c\int_J Wv^2\dd t)^2$ by \eqref{virhs}. The last entry divided
by $10^6$ bounds $c\int_J Wv^2\dd t$ by \eqref{virtrace}.
Adding the two exterior bounds from Appendix~\ref{virial}
and using $0.658892<(0.938484)^2$, we obtain for $E_\ell(v)>0$
in every harmonic
\[
 \frac{c\int_{\R}Wv^2\dd t}{E_\ell(v)}
 \le\max\{\sqrt{0.658892},0.938484\}
       +\frac{3055199401}{663552000000}
 <0.94309<0.945 .
\]
This recovers the coercivity estimate of Appendix~\ref{virial}.

\end{document}